\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,booktabs,array,tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathmorphing}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B5552B}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Six-vertex electric fields on the torus and the two-arm and mixing-rate exponents of planar random-cluster models},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, random-cluster model, percolation, arm exponents, mixing rate, compactified free field, torus, Heisenberg chain}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Ez}{\mathbf E_0}
\newcommand{\Pz}{\mathbf P_0}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\BB}{\mathcal B}
\newcommand{\TT}{\mathbb T}
\newcommand{\Rs}{\mathsf R}
\newcommand{\Ss}{\mathsf S}
\newcommand{\mx}{\mathsf m}
\newcommand{\AS}{\mathsf A}
\newcommand{\Sb}{\mathbf S}

\newcommand{\inp}[1]{\textup{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\title{\bfseries Six-vertex electric fields on the torus and\\ the two-arm and mixing-rate exponents\\ of planar random-cluster models}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25617083}{doi:10.5281/zenodo.25617083}}
\begin{document}
\maketitle

\begin{abstract}
We consider the critical random-cluster model on the square lattice with cluster weight \(1\le q<4\), and we put \(\kappa=4\pi/\arccos(-\sqrt q/2)\). We prove that the probability of two arms, one open and one dual-open, between the boundaries of two concentric boxes of radii \(r<R\) is \((r/R)^{1-\kappa/8+o(1)}\), and that the mixing rate of Duminil-Copin and Manolescu is \((r/R)^{3\kappa/8-1+o(1)}\). For critical bond percolation on \(\Z^2\) these are the exponents \(\frac14\) of two arms and \(\frac54\) of four alternating arms. The values are not new. For \(q\ne2\) all proofs that we know derive them from the convergence of the interfaces or loops of the model. The present proof does not use such convergence. It starts from the six-vertex model with weights \(a=b=1\), \(c^2=2+\sqrt q\) on tori. We prove that all correlations of certain functions of the four arrows at a vertex, the electric fields, converge on tori to those of the compactified free field, with one normalization per field. We then compare the torus with the plane, with an error that is uniform in the scale. This gives the decay and the limits of the electric correlations in the plane, and the two exponents follow. At \(c=2\) the method on the torus gives a theorem on the isotropic spin-\(\frac12\) Heisenberg antiferromagnet on a ring: products of any number of staggered spins with arbitrary directions converge, after normalization, to an explicit Pfaffian. The Gaussian limit of the six-vertex height function enters through recent preprints that have not been refereed, namely arXiv:2603.06268, arXiv:2610.07454 and a manuscript of OpenAI, and through earlier preprints of the author. The result at \(c=2\) uses one theorem of a second OpenAI manuscript, on the invariance of the height correlations under rotations.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Two exponents of the random-cluster model}\label{ssec:arms}

The random-cluster model, or FK percolation, with cluster weight \(q\) on a finite graph gives a configuration of open and closed bonds a probability proportional to \(p^{\#\mathrm{open}}(1-p)^{\#\mathrm{closed}}q^{\#\mathrm{clusters}}\). For \(q=1\) it is Bernoulli bond percolation. On the square lattice it is critical at \(p_c=\sqrt q/(1+\sqrt q)\), and for \(1\le q\le4\) the phase transition is continuous \cite{DST}. We fix \(1\le q<4\) and put
\begin{equation}\label{eq:param}
 \theta=\arccos\Bigl(-\frac{\sqrt q}2\Bigr)\in\Bigl[\frac{2\pi}3,\pi\Bigr),\qquad \kappa=\frac{4\pi}\theta\in(4,6],\qquad K=\frac\pi{2\theta}=\frac\kappa8\in\Bigl(\frac12,\frac34\Bigr].
\end{equation}
Let \(\Lambda_n\) be the box of radius \(n\) around the origin, and let \(\phi^0_{\Lambda_R}\) and \(\phi^1_{\Lambda_R}\) be the critical measures in \(\Lambda_R\) with free and with wired boundary condition. We study two quantities. The first is the probability \(\pi_2(r,R)\) in the infinite lattice that an open path and a dual-open path both cross the annulus \(\Lambda_R\setminus\Lambda_r\). The second is the influence of the boundary condition,
\begin{equation}\label{eq:mxdef}
 \mx(r,R)=\phi^1_{\Lambda_R}[\mathcal C(\Lambda_r)]-\phi^0_{\Lambda_R}[\mathcal C(\Lambda_r)]\qquad(1<q<4),
\end{equation}
where \(\mathcal C(\Lambda_r)\) is the event that an open path in \(\Lambda_r\) joins its left to its right side. This is the \emph{mixing rate} of Duminil-Copin and Manolescu \cite[Definition~1.5]{DM}. They proved that it determines the thermal exponents of the model. For \(q=1\) the bonds are independent and \eqref{eq:mxdef} is zero. In this case we write \(\mx(r,R)\) for the probability \(\pi_4(r,R)\) of four arms of alternating types, which plays the same role.

\begin{main}[Two arms and mixing rate]\label{thm:arms}
Let \(1\le q<4\). As \(R/r\to\infty\), uniformly in \(r\ge1\),
\begin{equation*}
 \pi_2(r,R)=\Bigl(\frac rR\Bigr)^{1-\frac\kappa8+o(1)},\qquad \mx(r,R)=\Bigl(\frac rR\Bigr)^{\frac{3\kappa}8-1+o(1)} .
\end{equation*}
In particular, for critical bond percolation on \(\Z^2\) the probabilities of two and of four alternating arms are \((r/R)^{\frac14+o(1)}\) and \((r/R)^{\frac54+o(1)}\).
\end{main}

\paragraph{What was known.} The value \(1-\frac\kappa8\) was predicted by Saleur and Duplantier \cite{SD}, together with \(\frac14\) and \(\frac54\) for percolation. The value \(\frac{3\kappa}8-1\) corresponds to the thermal exponent conjectured by den Nijs \cite{dN79}. Smirnov and Werner \cite{SmW} proved the arm exponents for site percolation on the triangular lattice. On the square lattice the exponents of Theorem~\ref{thm:arms} are not new.
\begin{itemize}
\item For \(1\le q<4\) the exponent of two arms is stated in the preprint \cite[Lemma~5.5]{OAI223b}, with bounds up to constants in its Proposition~7.3. Our note \cite{PeiArms} gives such bounds for every even number of alternating arms. For \(q=1\) both exponents are in \cite[Corollary~1.3]{OAI223a}, for a fixed inner radius. The mixing rate for \(1<q<4\) is in our paper \cite{PeiMix}. All these proofs rest on the convergence of the interfaces or loops of the model to \(\mathrm{SLE}_\kappa\) or \(\mathrm{CLE}_\kappa\), which is stated in the \mbox{OpenAI} preprint \cite{OAI223a} and again in the later manuscript \cite{OAI223f} of the same release.
\item Liu, Wu and Zhuang \cite{LWZ} derived the exponent of the mixing rate for \(1<q\le4\) from the convergence of the loops to the conformal loop ensemble, and without a further assumption for \(q=2\).
\item For \(q=2\) Duminil-Copin and Manolescu had proved that the mixing rate is of order \(1/R\) \cite[Theorem~1.13 of the journal version]{DM}. The exponent of two arms was derived by Wu \cite[Theorem~4]{WuP} from the convergence of the FK-Ising interface.
\item For \(q=4\) both exponents are equal to \(\frac12\). Chen et al.\ \cite{CDHJKMX} proved this with the Gaussian limit of the six-vertex height function, without interfaces. An extension of this method to the exponent of two arms for all \(1\le q\le4\) is announced in \cite{DKLM,CDHJKMX}, and to the mixing rate for \(q\) near \(4\) in \cite{CDHJKMX}.
\end{itemize}
The preprints \cite{OAI223a,OAI223b,OAI223f} have not been refereed. A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI223a} is not established by the proof as written. It reports no gap in \cite{OAI223f}, but notes that it could not check the argument of Section~9 there line by line. We do not agree with the objection to \cite{OAI223a}. The point is disputed, and it is discussed in \cite{PeiMix,PeiArms}. Nothing in the present paper depends on this point.

Our proof of Theorem~\ref{thm:arms} does not use convergence of interfaces or loops, and it uses none of these three preprints. We know of no other proof of Theorem~\ref{thm:arms} for \(1\le q<4\), \(q\ne2\), that does not rest on them. Convergence of the exploration path of critical bond percolation on \(\Z^2\) to \(\mathrm{SLE}_6\) is also claimed by Zhou \cite{Zhou}, who does not state these exponents. Together with known scaling relations and the exponent of one arm from \cite{PeiN}, Theorem~\ref{thm:arms} gives the thermal exponents of the model, for example \(\nu=\frac43\) and \(\beta=\frac5{36}\) for bond percolation on \(\Z^2\). They are not new either (Section~\ref{ssec:thermal}).

\subsection{Electric fields}\label{ssec:fields}

The proof goes through the six-vertex model. An arrow is put on every edge of a square lattice such that two arrows enter and two leave each vertex. The weights are \(a=b=1\) and
\begin{equation}\label{eq:c}
 c^2=2+\sqrt q,\qquad\text{that is}\qquad c\in[\sqrt3,2),\quad \theta=\arccos\Bigl(1-\frac{c^2}2\Bigr).
\end{equation}
The arrows are the gradient of an integer \emph{height} \(h\) on the faces: the face on the left of an arrow is one higher than the face on its right. We colour the faces like a chessboard, primal and dual, and let \(h\) be even on primal faces. Then \(h\) is determined up to a constant in \(2\Z\). At a vertex \(v\) let \(p,p'\) be the two primal faces and \(d,d'\) the two dual faces. The vertex has weight \(c\) if \(h(p)=h(p')\) and \(h(d)=h(d')\). We put
\begin{equation*}
 \Ss_v=\begin{cases}h(d)-h(p)&\text{if \(v\) has weight \(c\)},\\0&\text{otherwise,}\end{cases}\qquad
 \Rs_v=\begin{cases}0&\text{if \(v\) has weight \(c\)},\\1&\text{otherwise, if }h(p)=h(p'),\\-1&\text{otherwise, if }h(d)=h(d').\end{cases}
\end{equation*}
So \(\Ss_v=\pm1\) at a vertex of weight \(c\). The \emph{electric fields} are
\begin{equation}\label{eq:U}
 U_\pm(v)=\Rs_v\pm\ii\eta\,\Ss_v,\qquad \eta=\tan\frac{\pi-\theta}2 .
\end{equation}
They were introduced in \cite{PeiEl,PeiE}. They are functions of the four arrows at \(v\), and \(U_-=\overline{U_+}\). In the plane, their correlations converge to those of the exponentials \(\ee^{\pm\ii\pi H}\) of the Gaussian limit \(H\) of the height. This was proved in \cite{PeiEl,PeiE} with exponents of Theorem~\ref{thm:arms} among the inputs. Here we go in the opposite direction. We first find the correlations on tori.

\paragraph{Tori.} Let \(\TT_{N,M}=(\Z/N\Z)\times(\Z/M\Z)\) with even \(N\) and \(M\), and let \(\EE_{N,M}\) be the expectation for the law in which every arrow configuration has a probability proportional to its weight. For \(\tau>0\) let \(\TT_\tau=\C/(\Z+\ii\tau\Z)\). For distinct points \(w_j=u_j+\ii y_j\) of \(\TT_\tau\) and \(s\in\{1,-1\}^p\) put \(\cE_\tau(w,s)=0\) if \(\sum s_j\ne0\), and otherwise
\begin{equation}\label{eq:cE}
 \cE_\tau(w,s)=\prod_{i<j}\left|\frac{2\pi\,\vartheta_1(w_i-w_j\,|\,\ii\tau)}{\vartheta_1'(0\,|\,\ii\tau)}\right|^{2Ks_is_j}
 \frac{\sum_{j\in\Z}\ee^{-\frac{\pi^2}\theta(\tau j^2+2jY)}}{\sum_{j\in\Z}\ee^{-\frac{\pi^2}\theta\tau j^2}}\;
 \frac{\sum_{k\in\Z}\ee^{-\theta\tau k^2}\cos(2\pi kX)}{\sum_{k\in\Z}\ee^{-\theta\tau k^2}},
\end{equation}
where \(X=\sum_js_ju_j\) and \(Y=\sum_js_jy_j\). Here \(\vartheta_1\) is the odd Jacobi theta function. The right side does not depend on the representatives of the points. These are the correlations of the renormalized exponentials \(\ee^{\pm\ii\pi h}\) of the compactified free field on \(\TT_\tau\), in which the height is defined modulo \(2\) and has the periods of the limit theorem in \cite{PeiT}. Such correlations are given in \cite{DVV} for the compactified field at every radius.

\begin{main}[Electric fields on tori]\label{thm:torus}
Let \(c\in[\sqrt3,2)\) be fixed. There are \(n_N>0\) for large even \(N\) with the following properties.
\begin{enumerate}
\item[\textup{(i)}] If \(N,N'\to\infty\) and \(N'/N\to a\in(0,\infty)\), then \(n_{N'}/n_N\to a^{-K}\).
\item[\textup{(ii)}] Let \(N,M\to\infty\) with \(M/N\to\tau\in(0,\infty)\). Let \(v_1,\dots,v_p\) be vertices such that \(v_j/N\) converge to distinct points \(w_j\) of \(\TT_\tau\). Then for all signs
\begin{equation*}
 n_N^{-p}\,\EE_{N,M}\prod_{j=1}^pU_{s_j}(v_j)\longrightarrow\cE_\tau(w,s).
\end{equation*}
\item[\textup{(iii)}] The correlation of one field with a smooth exponential of the height, \(n_N^{-1}\EE_{N,M}[U_{\pm}(v)\,\ee^{\ii\int\tilde hf}]\), converges to the corresponding correlation of the compactified free field, up to a sign that depends on \(c\) only. The precise statement is Proposition~\ref{prop:to-mixed}.
\end{enumerate}
\end{main}

For the critical Ising model such limits on a torus are due to Bayraktaroglu and Izyurov \cite{BI}, who treat all correlations of spins, together with fermions and energies. We know of no earlier proof for a model without free fermions.

\paragraph{The plane.} Let \(\Ez\) be the expectation in the plane, that is, in the limit of the tori (Section~\ref{sec:setup}). For \(R\ge1\) let
\begin{equation}\label{eq:nR}
 n(R)=\Ez[U_+(0)U_-(w_R)]^{1/2},\qquad w_R=(\lfloor R\rfloor,0).
\end{equation}
The expectation is positive \cite{PeiEl,PeiE}. The next theorem compares the plane with a torus whose sides are larger than \(R\) by a large factor \(B\). The error is measured in units of \(n(R)\), and it is uniform in \(R\).

\begin{main}[The pair, and tori against the plane]\label{thm:compare}
Let \(c\in[\sqrt3,2)\) be fixed.
\begin{enumerate}
\item[\textup{(i)}] For all vertices \(v\ne w\) at distance \(x\)
\begin{equation*}
 \Ez[U_+(v)U_-(w)]\asymp\mx(1,x)\,\AS(1,x),\qquad \AS(1,x)=\pi_2(1,x)+\sum_{m\ge0,\ 2^m\le x}\pi_2(1,2^m)\,\mx(2^m,x).
\end{equation*}
\item[\textup{(ii)}] There is \(\beta>0\), and for all \(L,A\ge1\) and \(\ell\in(0,1]\) there are \(C,B_0\), such that the following holds. Let \(R\ge1\) and \(B\ge B_0\), and let \(\TT\) be a torus with even sides in \([BR,ABR]\). Let \(v_1,\dots,v_k\) be vertices in the box of radius \(LR\) around \(0\) with mutual distances at least \(\ell R\). Put \(0\) on \(\TT\) such that the colours of the faces agree. Then
\begin{equation*}
 \Bigl|\EE_{\TT}\prod_{i=1}^kU_{s_i}(v_i)-\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C^k\,B^{-\beta}\,n(R)^k .
\end{equation*}
\end{enumerate}
\end{main}
The proof of Theorem~\ref{thm:compare} uses box crossings for the random-cluster model and an exact loop representation. It uses no exponent and no scaling limit. In \cite{PeiE} the pair was shown to be of order \(\pi_2(1,x)\,\mx(1,x)\), with the additional input that the mixing rate is smaller than the probability of two arms by a power of the scale. The sum \(\AS\) makes this input unnecessary. That it is of the order of \(\pi_2(1,x)\) is a consequence of Theorem~\ref{thm:arms}.

Let \(H\) be the Gaussian limit of the height in the plane, taken modulo \(2\), and let \(V_\pm\) be the renormalized exponentials of \(\pm\ii\pi H\). The definitions are in Section~\ref{sec:plane}.

\begin{main}[Electric fields in the plane]\label{thm:plane}
Let \(c\in[\sqrt3,2)\) be fixed.
\begin{enumerate}
\item[\textup{(i)}] \(n(aR)/n(R)\to a^{-K}\) as \(R\to\infty\), uniformly for \(a\) in compact subsets of \((0,\infty)\). In particular \(n(R)=R^{-K+o(1)}\).
\item[\textup{(ii)}] If \(v_i/R\to z_i\) with distinct \(z_1,\dots,z_k\in\R^2\), then
\begin{equation*}
 n(R)^{-k}\,\Ez\prod_{i=1}^kU_{s_i}(v_i)\longrightarrow\one_{\{\sum_is_i=0\}}\prod_{i<j}|z_i-z_j|^{2Ks_is_j} .
\end{equation*}
\item[\textup{(iii)}] The averages of \(n(R)^{-1}U_\pm\) against smooth compactly supported functions converge, jointly with the averages of the height, in law and with all moments, to those of \(V_\pm\) and \(H\).
\end{enumerate}
\end{main}
The statements of Theorem~\ref{thm:plane} are known from \cite[Theorem~B]{PeiE} and \cite[Theorem~B]{PeiEl}, except for the locally uniform ratio limit, which follows from them. The proofs there use the convergence of interfaces or loops, through \cite{OAI223a} and, in \cite{PeiE}, also through \cite{OAI223b,PeiMix}. The new point is that these inputs are not needed. For \(q=2\) Chen and Kong \cite{CK} proved the convergence of the Ashkin--Teller polarization, a field of the same type, as a random distribution. They use the FK-Ising interface.

\subsection{The endpoint \texorpdfstring{\(c=2\)}{c=2} and the Heisenberg ring}\label{ssec:ring}

At \(c=2\) we have \(\eta=0\), and the six-vertex model is related to the random-cluster model with \(q=4\) and to the isotropic Heisenberg chain. For even \(N\) let
\begin{equation*}
 \mathcal H_N=\sum_{x\in\Z/N\Z}\Sb_x\cdot\Sb_{x+1},\qquad\Sb_x=(S^x_x,S^y_x,S^z_x),
\end{equation*}
be the antiferromagnetic Heisenberg Hamiltonian with spin \(\frac12\) on a ring, and \(\langle\cdot\rangle_N\) the expectation in its ground state. The staggered spins are \(\widehat{\Sb}_x=(-1)^x\Sb_x\). In \cite{PeiH} we found the limits of the correlations of up to four staggered spins, and of any number if their directions lie in one plane. On rings we can now treat all products.

\begin{main}[Heisenberg rings]\label{thm:rings}
There are numbers \(F_N>0\), \(N\) even, such that the following holds for all \(p\ge1\) and all \(v_1,\dots,v_p\in\C^3\). Let \(x_i\) be sites with \(x_i/N\to u_i\), \(0\le u_1<\dots<u_p<1\). Then, as \(N\to\infty\),
\begin{equation*}
 F_N^{-p}\,\Bigl\langle\prod_{i=1}^pv_i\cdot\widehat{\Sb}_{x_i}\Bigr\rangle_N\longrightarrow
 \begin{cases}2^{-p/2}\,\Pf\Bigl[\dfrac{v_i\cdot v_j}{2\sin\pi(u_j-u_i)}\Bigr]_{1\le i<j\le p}&\text{if \(p\) is even},\\[2mm]0&\text{if \(p\) is odd}.\end{cases}
\end{equation*}
\end{main}
Here \(v\cdot w=\sum_av^aw^a\) without complex conjugation. The form of the limit agrees with bosonization, where the staggered spins are \(\cos\) and \(\sin\) of the field and of its dual, with one common constant \cite{LP,SNT}. We found no earlier proof for more than four spins in general directions. Through \cite{PeiH} the theorem rests on Theorem~16.1 of the \mbox{OpenAI} manuscript \cite{OAI223f}, which concerns the height at \(q=4\) and not interfaces (Section~\ref{ssec:inputs}). For the infinite chain, products of six or more staggered spins in general directions remain open here. Section~\ref{sec:rings} contains also the limits of all products of staggered arrows of the six-vertex model with \(c=2\) on tori.

\subsection{Idea of the proof}\label{ssec:idea}

\paragraph{One field on a cylinder.} Let \(T\) be the row transfer matrix. By \cite{PeiT} the low eigenvalues of \(T\) are asymptotically those of the compactified field: after normalization the energies are \(\frac{\pi^2}\theta j^2\) plus multiples of \(2\pi\), in each sector of the magnetization. A field \(U_\pm(v)\) acts on a row as an operator. If the operator, divided by \(n_N\), has a limit between low states, the limit is a field of the compactified theory. We show that it satisfies the Schwinger--Dyson equation with one charge \(\pm\pi\), and that it has no other part. For this we need that the pair correlation on tori is not too small. A field built from the higher states would have a pair that decays like \(R^{-4}\), and Theorem~\ref{thm:compare} gives a lower bound \(R^{-3+\epsilon}\). The normalization \(n_N\) is the matrix element between the ground state and the states of energy near \(\frac{\pi^2}\theta\). Its index is found by reading one torus in two directions: a torus with sides \(N\) and \(M\) can be cut into rows or into columns. Both readings must give the same correlations, and this forces \(n_M/n_N\to\tau^{-K}\).

\paragraph{From the torus to the plane.} By Theorem~\ref{thm:compare}(ii) the plane at scale \(R\) is close to a torus of side \(BR\), uniformly in \(R\). So the index and the products pass to the plane.

\paragraph{From the pair to the exponents.} The pair is of order \(\mx\,\AS\) and has the exponent \(2K=\frac\kappa4\). This is one equation for two exponents. A second equation comes from the Gaussian limit of the height. Consider an exponential of the height averaged over a disc of radius \(tR\). We compare it with a second one at distance \(R\), and with the point field \(U_\pm\). In the loop representation these correlations are bounded by \(\AS\) and by the mixing rate, times the total weight of the loops that surround the disc. The latter is known from the nesting exponent \cite{PeiN}. This gives \(1-K\) for two arms and hence \(3K-1\) for the mixing rate.

\subsection{Inputs}\label{ssec:inputs}

\paragraph{Preprints that have not been refereed.} The torus theorem of \cite{PeiT} is the starting point. Its proof uses the Gaussian limit of the height in the plane from the \mbox{OpenAI} manuscript \cite{OAI225}, and estimates from \cite{DKLM} (arXiv:2603.06268) and \cite{ADHLM} (arXiv:2610.07454). The exponents of nesting are taken from \cite{PeiN}, whose proof uses \cite{OAI225} too. One statement at \(q=4\) that no theorem uses (Proposition~\ref{prop:c-two}) needs the separation of arms from the preprint \cite{GMM}, which we did not check. We also use the split-edge theorem \cite{PeiS} and the uniqueness theorem \cite{PeiU}, and at \(c=2\) the paper \cite{PeiH} with the preprints named there. One of them is the \mbox{OpenAI} manuscript \cite{OAI223f}, of which only Theorem~16.1 is used: at \(q=4\) the correlations of the height are invariant under all isometries of the plane in the limit. This theorem is not about interfaces, and its proof does not use Section~9.3 there, which contains the counterpart of the disputed estimate. None of these preprints has been refereed. We checked the statements that we use from \cite{OAI225,OAI223f,DKLM,ADHLM} with AI assistance, and the additional arguments that we found necessary are written out in \cite{PeiT,PeiU,PeiH} and the notes cited there. No human referee has checked them, the papers of the author, or this paper. The theorems are stated without conditions on this basis.

A public audit of the \mbox{OpenAI} release \cite{Jardine}, carried out with AI agents, lists the manuscript \cite{OAI225} with the result ``no gap found''. It adds two minor notes. Some analytic steps in Sections~4 and~5 are written as sketches, which a referee would ask to see in full, and at \(c=2\) one identification of limits is not spelled out. The audit also names the parts that it did not check line by line, among them the estimates of Section~3 and the probabilistic argument of Section~7.

\paragraph{Published results.} The estimates for the random-cluster model are those of \cite{DST,DMT,DM}. For \(1<q<4\) we use the increasing couplings of \cite[Theorems~4.1 and~4.8]{DM} for outer and for inner domains. The proof in \cite{DM} is written for inner domains. For outer domains the inner coupling is needed also in a graph with a hole. As the couplings are essential for the lower bound in Theorem~\ref{thm:compare}(i), Appendix~\ref{app:coupling} contains a complete proof of the statements that we need (Theorem~\ref{thm:coupling}). The loop representation is that of Baxter, Kelland and Wu \cite{BKW}, in the form of Lis \cite{Lis}.

\paragraph{What each theorem uses.} Theorem~\ref{thm:compare} uses published results on the random-cluster model, the loop representation, and identities and lemmas of \cite{PeiE,PeiEl,PeiN} whose proofs rest on nothing else. Theorems~\ref{thm:arms}, \ref{thm:torus} and~\ref{thm:plane} use in addition \cite{PeiT}, the Gaussian limit and nesting. Part (i) of Theorem~\ref{thm:torus} and part (i) of Theorem~\ref{thm:plane} do not use the nesting exponent. Theorem~\ref{thm:rings} uses \cite{PeiH,PeiS,PeiT}, and through \cite{PeiH} also \cite[Theorem~16.1]{OAI223f}. It uses nothing about the electric fields for \(c<2\). Corollary~\ref{cor:thermal} on thermal exponents uses in addition the exponent of one arm \cite[Theorem~1.4]{PeiN}, whose proof also uses our preprint \cite{PeiFew}. The papers \cite{PeiE,PeiEl} contain theorems that rest on \cite{OAI223a}. Appendix~\ref{app:trace} lists every statement that we quote from our own papers, with what its proof uses. None of them rests on \cite{OAI223a,OAI223b} or \cite{PeiMix}. None of those for \(c<2\) rests on \cite{OAI223f}. So no theorem in this paper for \(c<2\) uses a disputed result.

\subsection{Outline and conventions}\label{ssec:outline}

Section~\ref{sec:setup} contains definitions and the facts on the random-cluster model. Section~\ref{sec:pair} proves part (i) of Theorem~\ref{thm:compare} and Section~\ref{sec:compare} part (ii). Sections~\ref{sec:transfer} and~\ref{sec:onefield} study one field on a cylinder, and Section~\ref{sec:tori} proves Theorem~\ref{thm:torus}. Section~\ref{sec:plane} proves Theorems~\ref{thm:plane} and~\ref{thm:arms}. Section~\ref{sec:rings} treats \(c=2\). Section~\ref{sec:remarks} collects remarks and open questions. Appendix~\ref{app:coupling} contains the couplings.

The letters \(C,c_0,\beta,\epsilon\) stand for positive constants that may change from line to line. They depend on \(q\), that is on the weight \(c\), and on nothing else unless we say so. No uniformity in \(q\) is claimed. We write \(x\asymp y\) if \(C^{-1}y\le x\le Cy\).

\providecommand{\cw}{\mathsf c}
\providecommand{\Nst}{\mathsf N}
\providecommand{\cost}{\operatorname{cost}}
\providecommand{\PQ}{\widehat{\PP}_{\TT}}
\providecommand{\EQ}{\widehat{\EE}_{\TT}}
\providecommand{\BT}{\BB_{\TT}}
\providecommand{\Pg}{\mathbf P}
\providecommand{\Eg}{\mathbf E}
\providecommand{\GG}{\mathcal G}
\providecommand{\Kf}{\mathcal K}
\section{Definitions and estimates}\label{sec:setup}

This section contains the definitions and all facts that are used in Sections~\ref{sec:pair}, \ref{sec:compare} and~\ref{sec:plane}. Facts from the literature are stated in full, with their sources. From Section~\ref{sec:setup} to Section~\ref{sec:plane} the weight \(c\in[\sqrt3,2)\) is fixed, except where we say that \(c=2\). We put \(\lambda=\pi-\theta\). So
\begin{equation}\label{eq:s-param}
 0<\lambda\le\frac\pi3,\qquad\sqrt q=2\cos\lambda,\qquad c=2\cos\frac\lambda2,\qquad\eta=\tan\frac\lambda2,\qquad p_c=\frac{\sqrt q}{1+\sqrt q}.
\end{equation}
The value \(c=\sqrt3\) corresponds to \(q=1\), that is, to critical bond percolation.

\subsection{Tiles, strands and loops}\label{ssec:s-tiles}

\paragraph{Tiles.} The primal faces are the vertices of a square lattice, the \emph{primal lattice}, whose bonds join the two primal faces at a vertex \(v\in\Z^2\). So the vertices \(v\) are in bijection with the primal bonds, and we identify them. The \emph{tile} of \(v\) is the unit square centred at \(v\). Its corners are the centres of the four faces at \(v\), two primal ones \(p,p'\) and two dual ones \(d,d'\), at opposite corners. The primal bond is the diagonal from \(p\) to \(p'\), the dual bond is the diagonal from \(d\) to \(d'\). The dual bond is open if and only if the primal bond is closed. We put \(\omega_v=1\) if the primal bond is open and \(\omega_v=-1\) if it is closed. Each tile carries two \emph{strands}, which join the midpoints of its sides in pairs. If \(v\) is open the strands cut off the two dual corners. If \(v\) is closed they cut off the two primal corners (Figure~\ref{fig:s-tile}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.5,line width=0.7pt]
\foreach \x in {0,2.6}{
 \draw[gray!70] (\x,0) rectangle ++(1,1);
 \fill[ink] (\x,0) circle (1.6pt) (\x+1,1) circle (1.6pt);
 \draw[dualc,fill=white] (\x+1,0) circle (1.7pt) (\x,1) circle (1.7pt);}
\draw[ink,line width=1.3pt] (0,0)--(1,1);
\draw[dualc,dashed,line width=1.1pt] (3.6,0)--(2.6,1);
\draw[line width=0.9pt] (0.5,1) arc (0:-90:0.5);
\draw[line width=0.9pt] (0.5,0) arc (180:90:0.5);
\draw[line width=0.9pt] (3.1,0) arc (0:90:0.5);
\draw[line width=0.9pt] (3.1,1) arc (180:270:0.5);
\node[font=\small] at (0.5,-0.28) {open, \(\omega_v=1\)};
\node[font=\small] at (3.1,-0.28) {closed, \(\omega_v=-1\)};
\end{tikzpicture}
\caption{The two states of a tile. Full dots are primal corners, circles are dual corners. In the open state the primal bond is present, and the strands cut off the dual corners. In the closed state the dual bond (dashed) is present.}
\label{fig:s-tile}
\end{figure}

\paragraph{The random-cluster measure.} Let \(\PP\) be the critical random-cluster measure with cluster weight \(q\) on the primal lattice and \(\EE\) its expectation. It is unique, and almost surely all open and all dual clusters are finite \cite[Theorems~2 and~3]{DST}. So it is invariant under the symmetries of the primal lattice, and it is self-dual: the dual bonds have the same law. An odd translation of \(\Z^2\), or a quarter turn about a vertex of \(\Z^2\), exchanges the primal and the dual faces. Hence the law of the tiles is invariant under all translations of \(\Z^2\) and all quarter turns about vertices, if the colours of the faces are exchanged where necessary. In particular \(\EE\,\omega_v=0\).

\paragraph{Loops.} The strands of all tiles form disjoint simple closed curves, the \emph{loops}. All loops are finite. Each loop runs between one open cluster and one dual cluster, its two \emph{banks}. A vertex without open bonds counts as an open cluster, and similarly for dual clusters. Let \(\Int\ell\) be the interior of a loop \(\ell\). A face is in \(\Int\ell\) if its centre is. Let \(\kappa_\ell=1\) if the inner bank of \(\ell\) is dual, and \(\kappa_\ell=-1\) if it is primal. A strand \emph{visits} a tile if it has a piece in it. The symmetries that exchange the colours keep the loops and change the sign of all \(\kappa_\ell\).

Let \(Q\) be a finite set of tiles. Given the tiles outside \(Q\), the probability of a configuration in \(Q\) is proportional to
\begin{equation}\label{eq:s-looplaw}
 \sqrt q^{\;\#\{\text{loops that visit }Q\}} .
\end{equation}
Indeed, given all other bonds, the odds of the open against the closed state of a bond \(v\) are \(p_c/(1-p_c)=\sqrt q\) if its ends are joined by other open bonds, and \(p_c/(q(1-p_c))=1/\sqrt q\) otherwise. In the first case opening \(v\) increases the number of loops by one, in the second case it decreases it by one. This is due to \cite{BKW}.

\paragraph{Orientations.} Give each loop an orientation \(\xi_\ell\in\{1,-1\}\), where \(1\) means counterclockwise, with the complex weight
\begin{equation}\label{eq:s-weight}
 \frac{\ee^{\ii\lambda\xi_\ell}}{2\cos\lambda}=\frac{\ee^{\ii\lambda\xi_\ell}}{\sqrt q}.
\end{equation}
The two weights of a loop add up to one, and each of them has modulus \(1/\sqrt q\le1\). Each edge of \(\Z^2\) is crossed by exactly one side of a tile, so it lies on exactly one loop. The orientations of the loops therefore put arrows on all edges, and these arrows satisfy the ice rule. The height increment between two faces is
\begin{equation}\label{eq:s-height}
 h(x)-h(y)=\sum_\ell\xi_\ell\bigl(\one_{\{x\in\Int\ell\}}-\one_{\{y\in\Int\ell\}}\bigr).
\end{equation}
Let \(F\) be a bounded function of the arrows on a finite set of edges. At a fixed tile configuration \(\omega\) let \(\BB(F)\) be the sum of \(F\) over the orientations of the loops through these edges, with the product of their weights. The sum has at most \(2^j\) terms of modulus at most \(\sup|F|\), where \(j\) is the number of edges. If \(F\) depends on \(\xi_\ell\) only through a factor \(\ee^{\ii\alpha\xi_\ell}\), then the loop \(\ell\) contributes the factor
\begin{equation}\label{eq:s-cw}
 \cw(\alpha)=\frac{\ee^{\ii(\lambda+\alpha)}+\ee^{-\ii(\lambda+\alpha)}}{2\cos\lambda}=\frac{\cos(\lambda+\alpha)}{\cos\lambda}.
\end{equation}
So \(\cw(0)=1\), \(\cw(\alpha+\pi)=-\cw(\alpha)\) and \(|\cw|\le1/\cos\lambda\le2\). We also need \(\BB(\xi_\ell)=\ii\tan\lambda\).

Let \(g\) be a bounded function with compact support in \(\R^2\), and let \(g(\Int\ell)\) be the integral of \(g\) over the faces in \(\Int\ell\). The height is constant on faces, so \(\int hg\) is a finite combination of heights. If \(\int g=0\), then \eqref{eq:s-height} and \eqref{eq:s-cw} give
\begin{equation}\label{eq:s-Bexp}
 \BB\bigl(\ee^{\ii\int hg}\bigr)=\prod_\ell\cw\bigl(g(\Int\ell)\bigr).
\end{equation}
Only finitely many factors differ from one, because a loop that surrounds the support of \(g\), or contains no part of it, contributes \(\cw(0)=1\).

\paragraph{Boxes.} \(|\cdot|\) is the Euclidean norm and \(|\cdot|_\infty\) the maximum norm. \(B(w,r)\) is the set of the tiles \(v\) with \(|v-w|_\infty\le r\), and \(A(w;r,r')=B(w,r')\setminus B(w,r)\). We use the same symbols for the unions of these tiles. The quarter turn about \(w\) maps \(B(w,r)\) to itself. An \emph{arc} of a box is a maximal piece of a loop in the box with both ends on its boundary. A strand \emph{crosses} \(A(w;r,r')\) if it is a piece of a loop in \(A(w;r,r')\) with one end on \(\partial B(w,r)\) and one end on \(\partial B(w,r')\). We write \(\Lambda_n(w)\) for the box of radius \(n\) of the primal lattice whose centre is a primal face at \(w\). Its sides are rotated by \(45^\circ\) against those of \(B(w,r)\). Radii that are not integers are rounded down.

An \emph{arm} is an open or a dual path that crosses an annulus. Between two consecutive crossing strands lie arms of one colour, their common banks, and the colours alternate. So the number of crossing strands is even, and if it is \(2j\), then there are \(j\) disjoint open and \(j\) disjoint dual arms. Conversely \(2j\) arms of alternating colours force at least \(2j\) crossing strands. For \(j=1,2\) let \(\pi_{2j}(r,r')\) be the probability that at least \(2j\) strands cross \(A(w;r,r')\). We put \(\pi_{2j}(r,r')=1\) if \(r\ge r'\). In Section~\ref{sec:intro} the arm probabilities are defined with the boxes \(\Lambda_n\). An annulus of one kind contains and is contained in annuli of the other kind whose radii differ by bounded factors. So by \eqref{eq:s-quasi} and \eqref{eq:s-quasim} the two definitions agree up to constant factors, and the exponents are the same.

\subsection{The arrows and the loops}\label{ssec:s-identity}

Let \(N,M\ge4\) be even and \(\TT=\TT_{N,M}\), with the chessboard colouring of its faces. Tiles, strands and loops on \(\TT\) are defined as in the plane. A loop is \emph{contractible} if it bounds a disc on \(\TT\). Let \(\PQ\), with expectation \(\EQ\), be the law on the tile configurations of \(\TT\) with
\begin{equation}\label{eq:s-toruslaw}
 \PQ(\omega)\ \propto\ \sqrt q^{\;\#\{\text{contractible loops}\}}\;2^{\#\{\text{other loops}\}} .
\end{equation}
For a function \(F\) of the arrows on \(j\) edges of \(\TT\) let \(\BT(F)\) be the sum of \(F\) over the orientations of all loops, with the weights \eqref{eq:s-weight} for contractible loops and \(\frac12\) for the other loops. All weights have modulus at most one and the two weights of a loop add up to one, so \(|\BT(F)|\le2^j\sup|F|\).

\begin{proposition}\label{prop:s-identity}
\begin{enumerate}
\item[\textup{(i)}] For distinct vertices \(v_1,\dots,v_k\) of \(\TT\), \(k\ge0\), and every function \(F\) of the arrows,
\begin{equation}\label{eq:c-law}
 \EE_{\TT}\Bigl[F\prod_{i=1}^kU_+(v_i)\Bigr]=\EQ\Bigl[\prod_{i=1}^k\omega_{v_i}\;\BT(F)\Bigr].
\end{equation}
\item[\textup{(ii)}] The laws of the arrows on the square tori \(\TT_{2n,2n}\) converge weakly as \(n\to\infty\). Let \(\Ez\) be the expectation of the limit. For distinct vertices \(v_1,\dots,v_k\in\Z^2\), \(k\ge0\), and every bounded function \(F\) of the arrows on finitely many edges,
\begin{equation}\label{eq:s-identity}
 \Ez\Bigl[F\prod_{i=1}^kU_+(v_i)\Bigr]=\EE\Bigl[\prod_{i=1}^k\omega_{v_i}\;\BB(F)\Bigr].
\end{equation}
\end{enumerate}
\end{proposition}

This is \cite[Proposition~4.1 and (4.2)]{PeiE} for \(q>1\) and \cite[Proposition~4.1]{PeiEl} for \(q=1\). We give the proof because we need it on all tori, and because the law \(\Ez\) is defined in it.

\begin{proof}
(i) Take a tile configuration \(\omega\) and an orientation of each loop. This gives an arrow on every edge, and the arrows satisfy the ice rule. Each strand makes a quarter turn in its tile. Give it the weight \(\ee^{\ii\lambda/4}\) if it turns left and \(\ee^{-\ii\lambda/4}\) if it turns right.

Fix the arrows at a vertex \(v\). Suppose first that \(v\) has weight \(c\). Then both states of the tile are compatible with the arrows. In one of them both strands turn left, with weight \(\ee^{\ii\lambda/2}\), and in the other both turn right, with weight \(\ee^{-\ii\lambda/2}\). A strand that turns left cuts off a corner on its left, and the face on the left is the higher one. So the state with the left turns cuts off the two higher faces. The open state cuts off the two dual faces. Hence the open state has the weight \(\ee^{\ii\lambda\Ss_v/2}\) and the closed one \(\ee^{-\ii\lambda\Ss_v/2}\). Their sum is \(2\cos\frac\lambda2=c\). The sum with the additional factor \(\omega_v\) is
\begin{equation*}
 2\ii\sin\frac{\lambda\Ss_v}2=c\,\ii\tan\frac\lambda2\,\Ss_v=c\,U_+(v),
\end{equation*}
because \(\Rs_v=0\). At any other vertex exactly one state is compatible with the arrows. One strand turns left and the other one right, so the weight is one. The corners that are cut off are the two opposite faces of different heights. If the primal faces have equal heights, then the dual corners are cut off, and \(\omega_v=1=\Rs_v\). Otherwise \(\omega_v=-1=\Rs_v\). So in all cases
\begin{equation*}
 \sum_{\omega_v}\text{weight}(\omega_v)=W_v,\qquad\sum_{\omega_v}\omega_v\,\text{weight}(\omega_v)=W_v\,U_+(v),
\end{equation*}
where \(W_v\) is the weight of the vertex in the six-vertex model, and the sums run over the compatible states.

A contractible loop has four more left than right turns if it is oriented counterclockwise. So its weight is \(\ee^{\ii\lambda\xi}\), and the two weights add up to \(\sqrt q\). Any other loop has as many left as right turns. So its weight is one in both orientations. Sum over arrows, tiles and orientations in the two possible orders. This gives \eqref{eq:c-law}.

(ii) Lis proved for \(\sqrt3\le c\le2\) that the laws of the arrows on \(\TT_{2n,2n}\) converge weakly to a law that is invariant and ergodic under translations \cite[Theorem~1.1]{Lis}, and that the laws \(\PQ\) for \(\TT=\TT_{2n,2n}\) converge weakly to \(\PP\) \cite[Lemma~3.1]{Lis}. Let \(T_m\) be the event that all loops through the edges on which \(F\) depends are contained in \(B(0,m)\). It depends on the tiles in \(B(0,m)\) only, and on it \(\BT(F)=\BB(F)\) for large \(n\). All loops are finite under \(\PP\), so \(\PP(T_m^c)\to0\) as \(m\to\infty\). Let \(n\to\infty\) in \eqref{eq:c-law} and then \(m\to\infty\).
\end{proof}

The laws of the arrows on \(\TT\) and in the plane are real and invariant under the reversal of all arrows, which exchanges \(U_+\) and \(U_-\). They are invariant under translations. An odd translation exchanges the colours of the faces and changes \(U_\pm\) into \(-U_\pm\). By \cite[Theorem~1.2]{PeiU} the law in (ii) is the only Gibbs measure of the six-vertex model with slope zero that is invariant and ergodic under translations. So it is the law for which the Gaussian limit in Section~\ref{ssec:s-gauss} is proved. We use this uniqueness only where we use the Gaussian limit.

\subsection{Crossing estimates}\label{ssec:s-cross}

A \emph{boundary condition} on a finite set of tiles is a partition of its boundary vertices whose blocks are identified. It is \emph{free} if all blocks are single points and \emph{wired} if there is only one block. The conditional law in a finite set of tiles, given the tiles outside, is a random-cluster measure with the boundary condition that is induced by the outside. We write \(\phi_Q^\zeta\) for the critical measure in \(Q\) with boundary condition \(\zeta\). The following facts hold for open and for dual paths, by self-duality.
\begin{itemize}
\item[\inp{F1}] \emph{Crossings} \cite[Theorem~1.2]{DMT}. For each \(m\ge1\) there is \(\eta_0(m)>0\) such that the following holds for every rectangle \(Q\) with sides parallel to the axes of \(\Z^2\) or to those of the primal lattice, with side ratio at most \(m\) and shorter side at least \(10\). For every boundary condition \(\zeta\), an open path in \(Q\) joins the two shorter sides with \(\phi_Q^\zeta\)-probability at least \(\eta_0(m)\), and the same holds for a dual path.
\item[\inp{F2}] \emph{Monotonicity.} Increasing events are positively correlated under each \(\phi_Q^\zeta\) (FKG), and the probability of an increasing event is nondecreasing in \(\zeta\).
\item[\inp{F3}] \emph{Two arms} \cite[Propositions~6.2 and~6.3]{DMT}. For \(1\le r\le r'\le r''\)
\begin{equation}\label{eq:s-quasi}
 C^{-1}\pi_2(r,r'')\le\pi_2(r,r')\,\pi_2(r',r'')\le C\,\pi_2(r,r'').
\end{equation}
Moreover, there are \(\delta,c_0>0\) such that for \(r'\ge Cr\) the following event has probability at least \(c_0\,\pi_2(r,r')\): an open and a dual arm cross \(A(w;r,r')\), their ends at each of the two boundaries have a distance larger than \(2\delta\) times the radius, and each end is joined, by a path of the colour of the arm, inside the box of radius \(\delta r'\) (respectively \(\delta r\)) about it, to a point whose distance from \(A(w;r,r')\) is \(\delta r'\) (respectively \(\delta r\)). Such arms are called \emph{well separated}.
\item[\inp{F4}] \emph{Mixing} \cite[Proposition~2.9, (1.18)]{DM}. There is an integer \(K_0\ge10\) such that for all \(f\ge0\) that depend on the tiles in \(B(w,r)\) and all \(g\ge0\) that depend on those outside \(B(w,K_0r)\)
\begin{equation}\label{eq:s-mix}
 \tfrac12\,\EE f\,\EE g\le\EE[fg]\le\tfrac32\,\EE f\,\EE g .
\end{equation}
For every boundary condition on \(B(w,K_0r)\) the mean of \(f\) lies between \(\frac12\EE f\) and \(\frac32\EE f\). If \(f\) is an integrable function of the tiles in \(B(w,u)\) and \(r\ge K_0u\), then almost surely
\begin{equation}\label{eq:s-relmix}
 \bigl|\EE[f\mid\text{tiles outside }B(w,r)]-\EE f\bigr|\le C\,\mx(u,r)\,\EE|f| .
\end{equation}
\item[\inp{F5}] \emph{The mixing rate} \cite[(4.17), (4.24), Corollary~4.12]{DM} for \(1<q<4\), \cite[Propositions~6.2 and~6.3]{DMT} for \(q=1\). A change of \(r\) or \(R\) by a bounded factor changes \(\mx(r,R)\) by a bounded factor, and for \(1\le r\le r'\le r''\)
\begin{equation}\label{eq:s-quasim}
 C^{-1}\mx(r,r'')\le\mx(r,r')\,\mx(r',r'')\le C\,\mx(r,r'').
\end{equation}
\item[\inp{F6}] \emph{Universal bounds.} There is \(\delta_0>0\) with
\begin{equation}\label{eq:s-univ}
 \pi_2(1,R)\ge\frac{\delta_0}R,\qquad\mx(r,R)\ge\delta_0\Bigl(\frac rR\Bigr)^{2-\delta_0}\qquad(1\le r\le R).
\end{equation}
\end{itemize}
Here \(\mx(r,R)=1\) if \(r\ge R\). For \(q=1\) the bonds are independent. Then \eqref{eq:s-mix} holds with the constant one, the left side of \eqref{eq:s-relmix} is zero, and \(\mx=\pi_4\).

We add some explanations. The theorem behind \inp{F1} concerns discrete domains whose boundary is a simple closed path. A rectangle of tiles parallel to the axes of \(\Z^2\) has this form after the removal of at most four tiles at the corners. The inequalities behind \inp{F4} are stated in \cite{DM} for events. For functions one writes \(f\) and \(g\) as integrals of indicators of level sets and, in \eqref{eq:s-relmix}, applies the bound to the positive and the negative part of \(f\). The boxes in \inp{F4} are rotated against those of \cite{DM}. For \eqref{eq:s-mix} and the statement after it this only makes \(K_0\) larger, because a box of one kind lies between two boxes of the other kind with a bounded ratio of the radii. For \eqref{eq:s-relmix} it costs a constant factor by \inp{F5}. The first bound in \eqref{eq:s-univ} follows from \cite[Proposition~6.6, (6.8)]{DMT}: an open and a dual arm cross the half of the annulus with probability at least \(c_0/R\), and then two strands cross the annulus. The second one is \cite[Proposition~1.8]{DM} for \(1<q<4\) and \cite[Proposition~6.8]{DMT} for \(q=1\). For \(1<q<4\) the characteristic length in \cite{DM} is infinite at \(p=p_c\), so the statements hold at all scales. In \cite{DM} the proofs of \inp{F5}, of \eqref{eq:s-relmix} and of the second bound in \eqref{eq:s-univ} use the couplings that are proved in Appendix~\ref{app:coupling}.

\paragraph{Consequences.} By \inp{F1} and \inp{F2} the annulus \(A(z;s,2s)\) contains an open circuit around \(B(z,s)\) with conditional probability at least \(c_0\), whatever the tiles outside the annulus are, and also a dual one. We use this for disjoint annuli, one after the other. For \(1\le r\le r'\) and every configuration of the tiles outside \(A(z;r,r')\)
\begin{align}
\label{eq:s-onearm}
 &\PP\bigl(\text{an open path crosses }A(z;r,r')\bigm|\text{tiles outside }A(z;r,r')\bigr)\le C(r/r')^{c_0},\\
\label{eq:s-circuit}
 &\PP\bigl(\text{no loop in }A(z;r,r')\text{ surrounds }B(z,r)\bigm|\text{tiles outside }A(z;r,r')\bigr)\le C(r/r')^{c_0}.
\end{align}
For \eqref{eq:s-circuit} note that a loop lies between an open circuit in \(A(z;s,2s)\) and a dual circuit in \(A(z;2s,4s)\). By \eqref{eq:s-quasi} and \inp{F1}, \(\pi_2(r,r')\ge c_0(r/r')^C\), and a change of a radius by a bounded factor changes \(\pi_2\) by a bounded factor. There is \(\beta_0>0\) with
\begin{equation}\label{eq:s-power}
 \mx(r,R)\le C\Bigl(\frac rR\Bigr)^{\beta_0}\qquad(1\le r\le R).
\end{equation}
For \(q>1\) this is \cite[(2.6) and (1.18)]{DM}, and for \(q=1\) it is \eqref{eq:s-onearm}. For \(q=1\) we also have
\begin{equation}\label{eq:s-reimer}
 \mx(r,R)=\pi_4(r,R)\le C\Bigl(\frac rR\Bigr)^{\beta_0}\pi_2(r,R)\qquad(1\le r\le R).
\end{equation}
Indeed four alternating arms are the disjoint occurrence of a pair of arms and of another open arm. By Reimer's inequality \cite{Rei} the probability is at most the product of the two probabilities, and \eqref{eq:s-onearm} applies.

\begin{lemma}[Attachment]\label{lem:s-attach}
Let \(Q\) be a finite set of tiles, \(S\) and \(T\) sets of primal vertices, and suppose that under \(\phi^0_Q\), the critical measure in \(Q\) with the free boundary condition, an open path in \(Q\) joins \(S\) to \(T\) with probability at least \(c_1\). Let \(U\subset Q\), and let \(\Gamma\) be a set of primal vertices such that
\begin{enumerate}
\item[\textup{(i)}] every path in \(Q\) from \(S\) to \(T\) has an initial part that consists of bonds of \(U\) and ends in \(\Gamma\);
\item[\textup{(ii)}] every vertex that belongs to a bond of \(U\) and to a bond of \(Q\setminus U\) is in \(\Gamma\).
\end{enumerate}
Then for every configuration of the tiles outside \(U\) in which all vertices of \(\Gamma\) are joined to each other by open bonds outside \(U\), the conditional probability that an open path in \(U\) joins \(S\) to \(\Gamma\) is at least \(c_1\). The same holds for dual paths.
\end{lemma}

\begin{proof}
Let \(X'\) be the event that an open path in \(U\) joins \(S\) to \(\Gamma\). By (i), \(\phi_Q^0[X']\ge c_1\). Under \(\phi_Q^0\), given the bonds of \(Q\setminus U\), the boundary condition on \(U\) wires only vertices of \(\Gamma\), by (ii). So the conditional law of the bonds in \(U\) is dominated by the measure on \(U\) with \(\Gamma\) wired and all other vertices free. This measure is dominated by the conditional law in the statement. The event \(X'\) is increasing and depends on the bonds in \(U\) only. This gives the claim. The dual statement follows by self-duality.
\end{proof}

\begin{lemma}[Two colours]\label{lem:s-colours}
Let \(\mathcal U^+\) and \(\mathcal U^-\) be disjoint finite sets of tiles, and let \(\phi\) be a critical measure on a set of tiles that contains them, with any boundary condition. Let \(A^+,\widetilde A^+\) be increasing events that do not depend on \(\mathcal U^-\), and \(A^-,\widetilde A^-\) decreasing events that do not depend on \(\mathcal U^+\). Suppose that \(\widetilde A^\pm\) has conditional probability at least \(c_1\) given any configuration of the tiles outside \(\mathcal U^\pm\). Then \(\phi[A^+\cap A^-\cap\widetilde A^+\cap\widetilde A^-]\ge c_1^2\,\phi[A^+\cap A^-]\).
\end{lemma}

\begin{proof}
Given the tiles outside \(\mathcal U^+\), the events \(A^-\) and \(\widetilde A^-\) are determined, and \(A^+,\widetilde A^+\) are increasing events in \(\mathcal U^+\). By \inp{F2}, \(\phi[A^+\cap\widetilde A^+\mid\cdot\,]\ge c_1\phi[A^+\mid\cdot\,]\). So the left side is at least \(c_1\phi[A^+\cap A^-\cap\widetilde A^-]\). Given the tiles outside \(\mathcal U^-\), the same argument for \(A^-,\widetilde A^-\) gives a second factor \(c_1\).
\end{proof}

These two lemmas are \cite[Lemmas~3.3 and~3.4]{PeiE}.

\subsection{Numbers of strands}\label{ssec:s-strands}

Let \(\Nst(y,\sigma)\) be the number of strands that cross \(A(y;\sigma,2\sigma)\), for \(y\in\Z^2\) and an integer \(\sigma\ge1\).

\begin{lemma}\label{lem:s-strands}
\(\Nst(y,\sigma)\le C_0\sigma\) with an absolute constant \(C_0\). For every \(\Lambda\ge1\) the conditional expectation of \(\Lambda^{\Nst(y,\sigma)}\) given the tiles outside \(A(y;\sigma,2\sigma)\) is at most \(C_\Lambda\), and that of \(\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}\) tends to zero as \(k\to\infty\), uniformly in \(y\), \(\sigma\) and the condition.
\end{lemma}

\begin{proof}
The first bound holds because crossing strands have different ends on \(\partial B(y,\sigma)\). By \cite[Lemma~2.2]{PeiN} there are \(s_0,c_1,C\) such that for every Euclidean annulus with radii \(s\ge s_0\) and \(2s\), conditionally on all tiles that do not lie in the annulus, more than \(k\) strands cross it with probability at most \(C\ee^{-c_1k\log k}\). Let \(\sigma\) be large and \(s=\sigma/20\). A strand that crosses \(A(y;\sigma,2\sigma)\) visits a tile at maximum distance \(\lceil3\sigma/2\rceil\) from \(y\), so it crosses the annulus with radii \(s\) and \(2s\) about one of boundedly many points at this distance. These annuli lie in \(A(y;\sigma,2\sigma)\). So \(\Nst(y,\sigma)\) is at most a sum of a bounded number of variables which all have the tail \(C\ee^{-c_1k\log k}\) under the condition. For bounded \(\sigma\) the first bound is enough.
\end{proof}

The next lemma controls the number of strands if the law \(\PP\) is changed by a density that is a product of loop weights, away from the places where the weights are concentrated.

\begin{lemma}[Tilted laws]\label{lem:s-tilt}
Let \(\Delta_1,\dots,\Delta_k\) be discs in the plane, \(0<m_0\le1\), and let \(W=\prod_\ell w(\ell)\) with \(w(\ell)\in[m_0,2]\). Suppose that \(w(\ell)=1\) unless \(\ell\) meets or surrounds one of the discs, and that \(w(\ell)=1\) if \(\ell\) surrounds a certain box \(B_0\supset\bigcup_i\Delta_i\). Then \(0<\EE W<\infty\). Let \(\widetilde\EE F=\EE[FW]/\EE W\) and
\begin{equation*}
 \mathcal S=\bigl\{(y,\sigma):\ y\in\Z^2,\ \sigma\ge1,\ \dist(y,\Delta_i)\ge32\sigma\text{ for all }i\bigr\}.
\end{equation*}
Then \(\widetilde\EE\,\Lambda^{\Nst(y,\sigma)}\le C_{\Lambda,m_0}\) for all \((y,\sigma)\in\mathcal S\) and every \(\Lambda\ge1\). The constant does not depend on the discs or on \(W\).
\end{lemma}

This is contained in \cite[Lemmas~3.6 and~3.7]{PeiE} for \(q>1\) and \cite[Lemmas~3.2 and~3.3]{PeiEl} for \(q=1\).

\begin{proof}
Let \(2B_0\) be the box with the same centre and twice the side. A loop with \(w(\ell)\ne1\) is contained in \(2B_0\) or contains a strand that crosses \(2B_0\setminus B_0\). So the number of these loops is bounded by a constant plus a number of strands, and \(\EE W\) is finite and positive by Lemma~\ref{lem:s-strands}.

\emph{One box.} Let \((y,\sigma)\in\mathcal S\), and let \(\omega,\omega'\) differ only on \(B(y,2\sigma)\). A loop with weight \(\ne1\) that meets \(B(y,2\sigma)\) meets or surrounds a disc \(\Delta_i\), and \(\Delta_i\) lies outside \(B(y,4\sigma)\). So the loop is not contained in \(B(y,4\sigma)\), and it contains two strands that cross \(A(y;2\sigma,4\sigma)\). Let \(\Nst^+\) be the number of these strands. It is the same for \(\omega\) and \(\omega'\). The other loops with weight \(\ne1\) are the same for \(\omega\) and \(\omega'\). Hence \(W(\omega)\le A^{\Nst^+}W(\omega')\) with \(A=2/m_0\).

\emph{A smaller scale.} Let \(\sigma\ge16\) and \(\sigma'=\lceil\sigma/8\rceil\). A strand that crosses \(A(y;2\sigma,4\sigma)\) visits a tile at maximum distance \(3\sigma\) from \(y\). At most \(n_1\) boxes \(B(y_j',\sigma')\) with \(|y_j'-y|_\infty=3\sigma\) cover these tiles, where \(n_1\) is absolute. The strand has an end at distance at least \(\sigma-1\) from the visited tile. So it leaves \(B(y_j',2\sigma')\) and contains a strand that crosses \(A(y_j';\sigma',2\sigma')\). Moreover \((y_j',\sigma')\in\mathcal S\), because \(\dist(y_j',\Delta_i)\ge32\sigma-3\sqrt2\,\sigma\ge27\sigma\ge32\sigma'\). Hence
\begin{equation*}
 \Nst^+\le\sum_{j\le n_1}\Nst(y_j',\sigma'),\qquad(y_j',\sigma')\in\mathcal S .
\end{equation*}

\emph{Iteration.} We may assume \(\Lambda\ge A^{n_1}\). For \(\sigma_0\ge16\) let \(\Psi(\sigma_0)\) be the supremum of \(\widetilde\EE\,\Lambda^{\Nst(y,\sigma)}\) over the pairs in \(\mathcal S\) with \(\sigma\le\sigma_0\). It is finite, since \(\Nst\le C_0\sigma_0\). By Lemma~\ref{lem:s-strands} choose \(k\) such that the conditional expectation of \(\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}\) given the tiles outside \(B(y,2\sigma)\) is at most \(\frac12\) for all \(y,\sigma\). Let \((y,\sigma)\in\mathcal S\) with \(16\le\sigma\le\sigma_0\). The tiles outside \(B(y,2\sigma)\) determine \(\Nst^+\), and given them the largest value of \(W\) is at most \(A^{\Nst^+}\) times the smallest one. So
\begin{equation*}
 \EE\bigl[\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}W\bigr]\le\tfrac12\,\EE\bigl[A^{\Nst^+}W\bigr].
\end{equation*}
With H\"older's inequality this gives
\begin{equation*}
 \widetilde\EE\,\Lambda^{\Nst(y,\sigma)}\le\Lambda^k+\tfrac12\widetilde\EE\,A^{\Nst^+}\le\Lambda^k+\tfrac12\max_j\widetilde\EE\,A^{n_1\Nst(y_j',\sigma')}\le\Lambda^k+\tfrac12\Psi(\sigma_0).
\end{equation*}
For \(\sigma\le16\) the expectation is at most \(\Lambda^{16C_0}\). Hence \(\Psi(\sigma_0)\le\Lambda^{16C_0}+2\Lambda^k\), which does not depend on \(\sigma_0\).
\end{proof}

\subsection{Flower domains and increasing couplings}\label{ssec:s-flower}

This subsection is needed for \(1<q<4\) only. We recall definitions of \cite[Section~3]{DM}.

An \emph{outer flower domain} on \(\Lambda_n\) is the complement \(\mathsf F\) of a simply connected finite domain, with \(\mathsf F\supset\Lambda_n^c\), whose boundary consists of arcs \((a_ja_{j+1})\), \(1\le j\le2k\), between points \(a_j\in\partial\Lambda_n\). The arcs are called \emph{petals}. They are alternately primal and dual. The domain is \emph{\(\delta\)-well-separated} if the points \(a_j\) have mutual distances larger than \(\delta n\). A boundary condition is \emph{coherent} if all vertices of each primal petal are wired and the inner vertices of the dual petals are not wired to any other vertex. Two boundary conditions \(\zeta\le\zeta'\) on \(\mathsf F\) form a \emph{boosting pair} if there are coherent boundary conditions \(\xi<\xi'\) with \(\zeta\le\xi\) and \(\xi'\le\zeta'\), and two primal petals that are wired together in \(\xi'\) and not in \(\xi\). An \emph{inner flower domain} on \(\Lambda_n\) is defined in the same way, as a simply connected finite domain that contains \(\Lambda_n\).

\emph{Explored flower domains.} Follow all pieces of loops in \(\Lambda_{2n}(w)\setminus\Lambda_n(w)\) that have an end on \(\partial\Lambda_n(w)\). If at least one of them ends on \(\partial\Lambda_{2n}(w)\), then the part of the complement of \(\Lambda_n(w)\) and of the visited tiles that contains \(\Lambda_{2n}(w)^c\) is an outer flower domain on \(\Lambda_{2n}(w)\) \cite[p.~24]{DM}. The points \(a_j\) are the ends of the pieces that cross, and the banks of such a piece end on the two petals next to its end. In the same way one gets an inner flower domain on \(\Lambda_n(w)\) from the pieces that have an end on \(\partial\Lambda_{2n}(w)\). The meaning of ``part of the complement'' at single vertices is made precise in Section~\ref{ssec:p-pockets}. By \cite[Lemma~3.2]{DM} there is for every \(\epsilon>0\) a \(\delta>0\), which depends on \(\epsilon\) and \(q\) only, such that for all \(n\) and every configuration of the tiles in \(\Lambda_n(w)\)
\begin{equation}\label{eq:s-flower}
 \PP\bigl(\text{the outer flower domain exists and is not \(\delta\)-well-separated}\bigm|\text{tiles in }\Lambda_n(w)\bigr)\le\epsilon .
\end{equation}
The same holds for the inner flower domain and every configuration of the tiles outside \(\Lambda_{2n}(w)\).

\begin{lemma}[{\cite[Lemma~A.2]{PeiE}}]\label{lem:s-petal}
Let \(\mathsf F\) be a \(\delta\)-well-separated inner flower domain on \(\Lambda_n\), \(n\ge C(\delta)\), let \(P\) be a primal petal and \(a\in\partial\Lambda_n\) one of its ends. Let \(\mathsf D\) be the disc of radius \(\frac\delta4n\) about \(a\), let \(\sigma\) be the segment from \(a\) to \(\partial\mathsf D\) in the direction of the centre of \(\Lambda_n\), and let \(\mathsf D_P\) be the part of \((\Lambda_n\cap\mathsf D)\setminus\sigma\) on the side of \(a\) on which \(P\) starts. There are a set \(S\) of vertices of \(\mathsf D_P\), in a disc of radius \(c_0\delta n\) in \(\mathsf D_P\), and a set \(U\) of bonds of \(\mathsf F\cap\mathsf D\), such that for every boundary condition on \(\mathsf F\) in which \(P\) is wired, and every configuration of the bonds of \(\mathsf F\) outside \(U\), an open path in \(U\) joins \(S\) to \(P\) with conditional probability at least \(c_0\). Here \(c_0>0\) depends on \(q\) only. The same holds for dual petals and dual paths. The two sets \(U\) for the two petals that end at \(a\) are disjoint. For outer flower domains the same is true with the inside and the outside of \(\Lambda_n\) exchanged.
\end{lemma}

The proof in \cite{PeiE} uses \inp{F1}, \inp{F2} and Lemma~\ref{lem:s-attach}. An open path in the annulus of radii \(\frac\delta8n\) and \(\frac\delta4n\) about \(a\) that goes from one side of \(\sigma\) to the other one meets the petal \(P\), and the part of it before \(P\) lies in \(U\).

\paragraph{Double four-petal flower domains.} Let \(z\) be a vertex, \(\eta'\in(0,1]\), \(n\ge1\), \(n''=(1+\eta')n\) and \(n'=\sqrt{nn''}\). A \emph{double four-petal flower domain} around \(z\) between \(\Lambda_n(z)\) and \(\Lambda_{n''}(z)\) \cite[Definition~3.3]{DM} exists if the following holds. The inner flower domain \(\mathsf F^{\mathrm{in}}\supset\Lambda_n(z)\) on \(\Lambda_n(z)\), explored from \(\partial\Lambda_{n'}(z)\) inwards, and the outer flower domain \(\mathsf F^{\mathrm{out}}\supset\Lambda_{n''}(z)^c\) on \(\Lambda_{n''}(z)\), explored from \(\partial\Lambda_{n'}(z)\) outwards, exist, are \(\frac12\)-well-separated and have exactly four petals \(P_1^{\mathrm{in}},\dots,P_4^{\mathrm{in}}\) and \(P_1^{\mathrm{out}},\dots,P_4^{\mathrm{out}}\), and \(P_i^{\mathrm{in}}\) is joined to \(P_i^{\mathrm{out}}\) between the two domains, by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\). Then \(\mathsf F^{\mathrm{in}}\subset\Lambda_{n''}(z)\) and \(\mathsf F^{\mathrm{out}}\subset\Lambda_n(z)^c\).

\begin{lemma}[{\cite[Lemma~3.4]{DM}}]\label{lem:s-double}
For every \(\eta'\in(0,1]\) there are \(c_0>0\) and \(C\), which depend on \(\eta'\) and \(q\) only, such that for \(n\ge C\) a double four-petal flower domain between \(\Lambda_n(z)\) and \(\Lambda_{(1+\eta')n}(z)\) exists with conditional probability at least \(c_0\), whatever the tiles outside \(\Lambda_{(1+2\eta')n}(z)\setminus\Lambda_{(1-\eta')n}(z)\) are. The same lower bound holds for the event that such a domain exists and that the ends of its petals on \(\partial\Lambda_n(z)\) and on \(\partial\Lambda_{(1+\eta')n}(z)\) lie within distance \(\frac n4\) of the half axes that start at \(z\).
\end{lemma}

The journal version of \cite{DM} states the lemma for every \(\eta'>0\). In version~1 of the arXiv preprint, whose numbering we use, the range is printed as \(\eta'>1\), and the proof is a different one. We use the lemma for \(\eta'=1\) and, in Appendix~\ref{app:coupling}, for \(\eta'\in\{\frac16,\frac13\}\). We give a proof, because we also use the position of the ends of the petals. The method is that of the journal version: the two annuli are treated separately, and in each of them two open and two dual paths are placed in the corners. Here these paths end on interfaces that are explored in small boxes. This gives in each annulus a closed curve that at most four strands can cross.

\begin{proof}
Let \(z=0\). We use the coordinates of the primal lattice. Let \(b=\min(\eta',\frac14)n\), \(h=\frac b8\), \(m_1=\frac12(n+n')\) and \(m_2=\frac12(n'+n'')\). Since \(\sqrt{1+\eta'}-1\ge(\sqrt2-1)\eta'\), the differences \(n'-n\) and \(n''-n'\) are at least \(0.4\,b\). So for \(i=1,2\) the box
\begin{equation*}
 \mathsf H_1^i=[m_i-h,m_i+h]\times[-h,h]
\end{equation*}
lies in \(\Lambda_{n'}\setminus\Lambda_n\) for \(i=1\) and in \(\Lambda_{n''}\setminus\Lambda_{n'}\) for \(i=2\). Moreover let
\begin{equation*}
 \mathsf R_1=[n,n'']\times[\tfrac b2,b],\qquad\mathsf R_1'=[n,n'']\times[-b,-\tfrac b2].
\end{equation*}
These rectangles do not meet the boxes \(\mathsf H_1^i\). For \(j=2,3,4\) let \(\mathsf H_j^i,\mathsf R_j,\mathsf R_j'\) be the images under the rotation by \((j-1)\frac\pi2\). The half axes, that is the images of \(\{(x,0):x>0\}\), divide the annulus into four sectors. We call the sectors between the half axes \(1,2\) and between \(3,4\) open, and the other two dual. So \(\mathsf R_1,\mathsf R_2',\mathsf R_3,\mathsf R_4'\) lie in open sectors, and \(\mathsf R_1',\mathsf R_2,\mathsf R_3',\mathsf R_4\) in dual ones. All side ratios below are bounded in terms of \(\eta'\), and \(c_0\) depends on \(\eta'\) and \(q\) only.

\emph{Step 1: eight explorations.} Consider \(\mathsf H=\mathsf H_1^i\). The other boxes are treated in the same way after a rotation, and an exchange of the colours if \(j\) is even. The upper half of \(\mathsf H\) lies in an open sector and the lower half in a dual one. Regard the part of \(\partial\mathsf H\) in the upper half as open and the part in the lower half as dual, and follow the interface \(\gamma\) from the midpoint of the left side of \(\mathsf H\) until it meets another side of \(\mathsf H\). It has open bonds on its left and dual bonds on its right. Only the visited tiles are revealed. Let \(\mathcal G\) be the event that the side that it meets is the right one. This happens if an open path in the upper half and a dual path in the lower half join the left to the right side. So \(\mathcal G\) has conditional probability at least \(c_0\) for every configuration outside \(\mathsf H\), by \inp{F1}.

On \(\mathcal G\) the curve \(\gamma\) separates the upper from the lower side of \(\mathsf H\). Let \(\gamma^*\) be the part of \(\gamma\) after its last visit to the left side. It is a piece of a loop that joins the left to the right side. Let \(\mathsf W^+\) be the set of the primal vertices of visited tiles that lie on the upper side of \(\mathsf H\) or are vertices of an unvisited tile of \(\mathsf H\) above \(\gamma\), that is, on the same side of \(\gamma\) as the upper side of \(\mathsf H\). Define \(\mathsf W^-\) with the dual vertices and the lower side. \emph{All vertices of \(\mathsf W^+\) are joined to each other and to the open bank of \(\gamma^*\) by open bonds of visited tiles, and all vertices of \(\mathsf W^-\) to each other and to the dual bank of \(\gamma^*\) by dual bonds of visited tiles.} Indeed suppose that \(\gamma\) is at a point \(y\) of the upper half of the left side at some time. The left bank of the part of \(\gamma\) before this time and the segment of the left side below \(y\) bound a part of \(\mathsf H\) that \(\gamma\) has separated from the upper side. So no vertex of this left bank is in \(\mathsf W^+\), unless it is also on the left bank of a later part. Hence \(\mathsf W^+\) is contained in the left bank of the part of \(\gamma\) after its last visit to the upper half of the left side. After this time \(\gamma\) meets the left side only in the lower half, which is regarded as dual. At such a visit \(\gamma\) turns around a primal vertex, and its left bank is not interrupted. So this left bank is joined by open bonds of visited tiles, and it contains the one of \(\gamma^*\). The proof for \(\mathsf W^-\) is the same.

Perform the eight explorations one after the other. With conditional probability at least \(c_0\) the event \(\mathcal G\) occurs in all eight boxes. We assume this from now on, and write \(\gamma_j^i,\mathsf W_j^{i,\pm}\) and \(\gamma_j^{i,*}\) for the objects in \(\mathsf H_j^i\).

\emph{Step 2: paths in the sectors.} Consider the open sector between the half axes \(1\) and \(2\), and \(i\in\{1,2\}\). Let
\begin{equation*}
 \mathsf Q_1=[m_i-h,m_i+h]\times[-h,m_i+h],\qquad\mathsf Q_2=[-h,m_i+h]\times[m_i-h,m_i+h].
\end{equation*}
Apply Lemma~\ref{lem:s-attach} to \(Q=\mathsf Q_1\), the upper side \(S\) and the lower side \(T\) of \(\mathsf Q_1\), the set \(U\) of the unvisited tiles of \(\mathsf Q_1\) above \(\gamma_1^i\), and \(\Gamma=\mathsf W_1^{i,+}\). By Step 1 and \inp{F1} the assumptions hold. So for every configuration of the tiles outside \(U\) that is compatible with the explorations, an open path in \(U\) joins the upper side of \(\mathsf Q_1\) to \(\mathsf W_1^{i,+}\) with conditional probability at least \(c_0\). In the same way an open path in \(\mathsf Q_2\) joins the right side of \(\mathsf Q_2\) to \(\mathsf W_2^{i,+}\), where \(+\) refers to the open side. The first path crosses the square \([m_i-h,m_i+h]^2\) from top to bottom and the second one from right to left. So they meet. Also \(\mathsf R_1\) and \(\mathsf R_2'\) are crossed by open paths from \(\partial\Lambda_n\) to \(\partial\Lambda_{n''}\) with conditional probability at least \(c_0\). All these events, for \(i=1,2\), are increasing and depend on unvisited tiles that belong to this sector: tiles of the sector outside the boxes, and tiles on its side of the curves \(\gamma_1^i\) and \(\gamma_2^i\). The parts of \(\mathsf H_j^i\) that \(\gamma_j^i\) separates from the two sides of \(\mathsf H_j^i\) that are parallel to the half axis \(j\) belong to no sector. By \inp{F2} they occur together with conditional probability at least \(c_0\), given all other tiles. The same holds for dual paths in the dual sectors. The sets of tiles for the four sectors are disjoint. So with conditional probability at least \(c_0\) all the events occur in all sectors.

\emph{Step 3: four strands.} Now let all these events occur. In \(\Lambda_{n'}\setminus\Lambda_n\) there is a closed curve that goes once around \(\Lambda_n\) and consists of two open and two dual paths, joined by four short pieces, each of which crosses one of the strands \(\gamma_j^{1,*}\), \(j\le4\), once. This follows from Step 2 for \(i=1\) and from the connections in Step 1. A strand cannot cross an open or a dual path. So every strand that crosses \(\Lambda_{n'}\setminus\Lambda_n\) crosses the closed curve at one of the four short pieces, and at most four strands cross this annulus. The same holds for \(\Lambda_{n''}\setminus\Lambda_{n'}\). On the other hand, the open path in \(\mathsf R_1\) and the dual path in \(\mathsf R_1'\) cross \(\Lambda_{n''}\setminus\Lambda_n\). So a strand \(\Gamma_1\) crosses this annulus between them, and in the same way a strand \(\Gamma_j\) between the paths in \(\mathsf R_j\) and \(\mathsf R_j'\) for \(j=2,3,4\). Each \(\Gamma_j\) contains a piece that crosses \(\Lambda_{n'}\setminus\Lambda_n\) and one that crosses \(\Lambda_{n''}\setminus\Lambda_{n'}\). So exactly four strands cross each of the two annuli, and each of them is a piece of one \(\Gamma_j\). Hence both flower domains exist and have four petals. The rest of \(\Gamma_j\) between the two pieces consists of pieces of loops with ends on \(\partial\Lambda_{n'}\). These have been followed in the explorations that define the two domains. So the banks of \(\Gamma_j\) join the petals as required.

The strand \(\Gamma_j\) ends on \(\partial\Lambda_n\) and on \(\partial\Lambda_{n''}\) between the paths in \(\mathsf R_j\) and \(\mathsf R_j'\), that is, within distance \(b\le\frac n4\) of the half axis \(j\). So two ends on \(\partial\Lambda_n\) have a distance at least \(\frac34n>\frac12n\), and two ends on \(\partial\Lambda_{n''}\) a distance at least \(n''-\frac n4>\frac12n''\). Hence both domains are \(\frac12\)-well-separated.
\end{proof}

\paragraph{The couplings.} Bonds are revealed one after the other, in an order that may depend on what has been revealed. The state of each new bond is decided by one uniform variable for all configurations, with the conditional probabilities given the revealed bonds. By \cite[Proposition~2.6]{DM} this gives for boundary conditions \(\xi_1\le\xi_2\le\dots\) configurations \(\omega_1\le\omega_2\le\dots\), each with its own law. We call this a \emph{procedure}. Theorem~\ref{thm:coupling} in Appendix~\ref{app:coupling} says the following, for \(1<q<4\). There are \(r_*\) and, for \(\delta\in(0,\frac12]\), numbers \(r_*(\delta),c_1(\delta)>0\) with these properties.
\begin{enumerate}
\item[(i)] Let \(r\ge r_*\) and \(R\ge4r\). There is a procedure for the bonds of \(\Lambda_R\setminus\Lambda_r\) such that the configurations for the free and for the wired condition on \(\partial\Lambda_r\) induce different partitions of \(\partial\Lambda_R\) with probability at most \(C\,\mx(r,R)\). Conditions between these two can be carried along, and their partitions lie between those two.
\item[(ii)] Let \(\mathsf G\) be a \(\delta\)-well-separated outer flower domain on \(\Lambda_r\), \(r\ge r_*(\delta)\), \(R\ge4r\), and \((\zeta,\zeta')\) a boosting pair on \(\mathsf G\). There are a procedure for the two conditions and a stopping time \(\tau\) such that \(\PP[\tau<\infty]\ge c_1(\delta)\,\mx(r,R)\), and if \(\tau<\infty\), then the set of the unrevealed bonds of \(\mathsf G\) is a \(\frac12\)-well-separated outer flower domain on \(\Lambda_R\) with four petals, and the revealed bonds induce a boosting pair on it.
\item[(iii)] The statement (ii) holds for inner flower domains on \(\Lambda_R\), with \(\Lambda_r\) and \(\Lambda_R\) exchanged.
\end{enumerate}
This is \cite[Theorems~4.1 and~4.8]{DM} in the form in which we use it.

\subsection{The sum \texorpdfstring{\(\AS\)}{A}}\label{ssec:s-AS}

For \(1\le t\le R\) let
\begin{equation}\label{eq:s-AS}
 \AS(t,R)=\pi_2(t,R)+\sum_{m\ge0,\ 2^mt\le R}\pi_2(t,2^mt)\,\mx(2^mt,R).
\end{equation}
This number replaces the probability of two arms as long as we do not know that \(\mx\) is smaller than \(\pi_2\) by a power of the scale.

\begin{lemma}\label{lem:s-AS}
Let \(1\le t\le r\le R\).
\begin{enumerate}
\item[\textup{(i)}] \(\AS(t,R)\ge\pi_2(t,R)\) and \(\AS(t,R)\ge\mx(t,R)\). A change of \(t\) or \(R\) by a bounded factor changes \(\AS(t,R)\) by a bounded factor.
\item[\textup{(ii)}] \(\AS(t,R)\ge c_0\,\mx(r,R)\,\AS(t,r)\).
\item[\textup{(iii)}] \(\AS(t,R)\le C(1+\log(R/t))\).
\item[\textup{(iv)}] Suppose that there are \(C_1,\beta>0\) with \(\mx(r,R)\le C_1(r/R)^\beta\pi_2(r,R)\) for all \(1\le r\le R\). Then \(\AS\asymp\pi_2\), with constants that depend on \(q\), \(C_1\) and \(\beta\). For \(q=1\) the hypothesis holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The two bounds are the first term and the term \(m=0\). For the second claim compare the terms with the same \(m\) by \inp{F5} and \eqref{eq:s-quasi}. The terms that are present in only one of the two sums are bounded in number, and they are comparable to \(\pi_2(t,R)\).

(ii) By \eqref{eq:s-quasim}, \(\mx(2^mt,R)\ge c_0\,\mx(2^mt,r)\,\mx(r,R)\) for \(2^mt\le r\). The term with \(r/2<2^mt\le r\) is at least \(c_0\,\pi_2(t,r)\,\mx(r,R)\).

(iii) Each term is at most one.

(iv) With \(u=2^mt\) and \eqref{eq:s-quasi}, \(\pi_2(t,u)\,\mx(u,R)\le C_1(u/R)^\beta\pi_2(t,u)\,\pi_2(u,R)\le C(u/R)^\beta\pi_2(t,R)\). The sum over \(m\) is a geometric series. For \(q=1\) see \eqref{eq:s-reimer}.
\end{proof}

For \(1<q<4\) the hypothesis in (iv) is proved in Section~\ref{sec:plane} (Lemma~\ref{lem:pl-gain}). We do not use it before.

\subsection{Letters}\label{ssec:s-letters}

\paragraph{The local letters.} For a vertex \(w\) put
\begin{equation}\label{eq:s-Sprime}
 S'_w=U_-(w)-U_+(w)=-2\ii\eta\,\Ss_w .
\end{equation}
The four pairs of a primal and a dual face at \(w\) correspond to the four sides \(e\) of the tile \(w\). Let \(\ell(e)\) be the loop through \(e\). If its inner bank is dual, then the dual face is higher than the primal one by \(\xi_{\ell(e)}\), and otherwise it is lower by \(\xi_{\ell(e)}\). So the increment from the primal to the dual face is \(\kappa_{\ell(e)}\xi_{\ell(e)}\). The number \(\Ss_w\) is the mean of the four increments. Hence
\begin{equation}\label{eq:s-kappa}
 \BB(\Ss_w)=\ii\tan\lambda\,\kappa(w),\qquad\BB(S'_w)=2\eta\tan\lambda\;\kappa(w),\qquad\kappa(w)=\tfrac14\sum_e\kappa_{\ell(e)} .
\end{equation}

\paragraph{Patches.} \(\mathsf D(x,r)\) is the Euclidean disc. Fix a smooth radial probability density \(b\) with support in \(\mathsf D(0,\frac1{200K_0})\), and let \(b_x^T(y)=T^{-2}b((y-x)/T)\). For a face centre \(x\) and \(T\ge T_0\) the \emph{patch} of \((x,T)\) is the set of the tiles contained in \(\mathsf D(x,T/(10K_0))\). A loop is \emph{in} a patch if all its tiles are. Let
\begin{equation*}
 L_\pm(T)=\EE\,\Pi_\pm(x,T),\qquad\Pi_\pm(x,T)=\prod_{\ell\text{ in the patch of }(x,T)}\cw\bigl(\pm\tfrac\pi8\,b_x^T(\Int\ell)\bigr).
\end{equation*}
Since \(\lambda+\frac\pi8\le\frac{11\pi}{24}<\frac\pi2\), all numbers \(\cw(\alpha)\) with \(|\alpha|\le\frac\pi8\) lie in \([m_0,2]\) with \(m_0=\cos\frac{11\pi}{24}>0\). By translation invariance \(L_\pm(T)\) does not depend on \(x\). Let \(T_0\) be so large that all faces that meet the support of \(b_x^T\) have their centres in \(\mathsf D(x,T/(100K_0))\). Then loops in a patch have weight one unless they meet or surround this disc.

We need a simple way to count the other loops. Let \(x_1,\dots,x_k\) have mutual distances at least \(T/4\), and let \(\mathsf E\) be a bounded set with \(\mathsf E\cap\mathsf D(x_i,T/(20K_0))=\emptyset\) for all \(i\). Put \(\sigma=\lfloor T/(2000K_0)\rfloor\) and cover \(\mathsf E\) by boxes \(B(y,\sigma)\), \(y\in Y\), whose centres are at distance at most one from \(\mathsf E\). If \(\mathsf E\subset B(z,\varrho)\) with \(\varrho\ge T\), we can take \(|Y|\le C(\varrho/T)^2\). Let
\begin{equation}\label{eq:s-VE}
 V_{\mathsf E}=\sum_{y\in Y}\Nst(y,\sigma).
\end{equation}
A loop of diameter at least \(T/(25K_0)\) that meets \(\mathsf E\) meets some \(B(y,\sigma)\) and leaves \(B(y,2\sigma)\). So the number of these loops is at most \(V_{\mathsf E}\). The function \(V_{\mathsf E}\) depends only on tiles at distance at most \(T/(200K_0)\) from \(\mathsf E\), and
\begin{equation}\label{eq:s-VEgood}
 \dist\bigl(y,\mathsf D(x_i,\tfrac T{100K_0})\bigr)\ge\tfrac T{25K_0}-2\ge32\sigma\qquad(y\in Y).
\end{equation}

\paragraph{The smeared letters.} Let \(w\) be a vertex and \(t\ge t_*\), a large constant. Let \(x_1,x_2\) be face centres nearest to \(w+\frac t2\) and \(w+\frac t2\ee^{\ii\pi/4}\), chosen by a rule for \(x_j-w\) that does not depend on \(w\), and let \(x_3,\dots,x_8\) be their images under the quarter turns about \(w\). Put
\begin{equation}\label{eq:s-D}
 \rho_w^t=\frac18\sum_{i=1}^8b_{x_i}^t,\qquad D_\pm^t(w)=\ee^{\pm\ii\pi h(\rho_w^t)},\qquad h(\rho)=\int h\rho .
\end{equation}
This does not depend on the additive constant of the height, which is an even number. If \(p_w\) is a primal face at \(w\), then \(h(p_w)\) is even and \(D_\pm^t(w)=\exp(\pm\ii\pi(h(\rho_w^t)-h(p_w)))\). The density \(\rho_w^t\) is invariant under the quarter turns about \(w\). The centres \(x_i\) have mutual distances at least \(t/4\), since \(\sin\frac\pi8>\frac14\). So the patches of \((x_i,t)\) are disjoint, and the patch of \(x_i\) lies in \(B(x_i,t/(10K_0))\), while the other patches lie outside \(B(x_i,t/10)\). Let
\begin{equation}\label{eq:s-M}
 \Pi_\pm=\prod_{i=1}^8\Pi_\pm(x_i,t),\qquad M_\pm(t)=L_\pm(t)^8 .
\end{equation}
By \eqref{eq:s-mix}, applied seven times, \(c_0\,M_\pm(t)\le\EE\,\Pi_\pm\le C\,M_\pm(t)\). By \eqref{eq:s-Bexp} the weight of any loop in \(\BB(D_\pm^t(w))\) has the modulus \(|\cw(\pm\pi\rho_w^t(\Int\ell))|\), because the term \(h(p_w)\) changes the charge by \(0\) or \(\mp\pi\). For a loop in one of the patches this is the factor in \(\Pi_\pm\). A loop is \emph{relevant} if \(0<\rho_w^t(\Int\ell)<1\). The other loops have weight \(\pm1\).

\begin{lemma}\label{lem:s-relevant}
There is a function \(V\) of the tiles in \(B(w,2t)\) that bounds the number of relevant loops that are not in one of the eight patches, and \(\EE[\Pi_\pm\Lambda^V]\le C_\Lambda M_\pm(t)\) for every \(\Lambda\ge1\).
\end{lemma}

\begin{proof}
Let \(V=V_{\mathsf E}\) with \(T=t\) and \(\mathsf E=B(w,t)\setminus\bigcup_i\mathsf D(x_i,t/(20K_0))\). Let \(\ell\) be relevant and not in a patch. Then \(\ell\) meets \(B(w,t)\), since otherwise it surrounds the whole support of \(\rho_w^t\) or no part of it. It meets or surrounds a disc \(\mathsf D(x_i,t/(100K_0))\) and has a point at distance at least \(t/(10K_0)-2\) from \(x_i\). So its diameter is at least \(t/(25K_0)\). If it did not meet \(\mathsf E\), it would be contained in one disc \(\mathsf D(x_j,t/(20K_0))\), hence in a patch. So \(\ell\) is counted by \(V\). For the moments apply Lemma~\ref{lem:s-tilt} to \(W=\Pi_\pm\) with the discs \(\mathsf D(x_i,t/(100K_0))\), then \eqref{eq:s-VEgood} and H\"older's inequality.
\end{proof}

\paragraph{Words.} The \emph{letters} are \(\omega_v\), \(S'_w\) and \(D_\pm^t(w)\), \(t\ge t_*\). A letter \(X\) has a centre \(w_X\), a scale \(t_X\) (\(1\) for \(\omega_v\) and \(S'_w\), and \(t\) for \(D_\pm^t(w)\)), and a \emph{target} \(\mathcal T_X\), which is the tile \(w_X\) in the first two cases and \(B(w,2t)\) in the third. For a word of letters with disjoint targets let
\begin{equation}\label{eq:s-word}
 \langle X_1\cdots X_k\rangle=\EE\Bigl[\prod_{i:X_i=\omega_{v_i}}\omega_{v_i}\;\BB\Bigl(\prod_{i:X_i\ne\omega_{v_i}}X_i\Bigr)\Bigr].
\end{equation}
By Proposition~\ref{prop:s-identity} this is \(\Ez[\prod_iX_i]\) with \(U_+(v)\) in place of \(\omega_v\). In particular \(\langle\,\cdots\omega_w\cdots\rangle+\langle\,\cdots S'_w\cdots\rangle\) is the expectation with \(U_-(w)\) at \(w\).

The \emph{size} of \(X\) is \(M_X=1\) for \(\omega_v,S'_w\) and \(M_X=M_\pm(t)\) for \(D_\pm^t(w)\). For \(D_\pm^t(w)\) let \(\Pi_X=\Pi_\pm\), and let \(V_X=V\) as in Lemma~\ref{lem:s-relevant}. For \(S'_w\) let \(\Pi_X=1\) and \(V_X=2\). In both cases \(\EE[\Pi_X\Lambda^{V_X}]\le C_\Lambda M_X\).

For a letter \(X=S'_w\) or \(X=D_\pm^t(w)\) and \(u\ge2t_X\) let \(\mathcal N_X^u\) be the event that no arc of \(B(w_X,u)\) visits \(\mathcal T_X\). It increases with \(u\).

\begin{lemma}\label{lem:s-zero}
Let \(X=S'_w\) or \(X=D_\pm^t(w)\), and \(u\ge2t_X\).
\begin{enumerate}
\item[\textup{(i)}] A loop that does not visit \(\mathcal T_X\) gives a factor one in \(\BB(X)\). On \(\mathcal N_X^u\) all loops that visit \(\mathcal T_X\) are contained in \(B(w,u)\), and \(\BB(X)\one_{\mathcal N_X^u}\) is a function of the tiles in \(B(w,u)\).
\item[\textup{(ii)}] \(\EE[\BB(X);\mathcal N_X^u]=0\).
\item[\textup{(iii)}] \(|\BB(X)|\le C\,\Pi_X2^{V_X}\), and
\begin{equation}\label{eq:s-unres}
 \EE\bigl[\Pi_X2^{V_X};(\mathcal N_X^u)^c\bigr]\le C\,M_X\,\pi_2(t_X,u).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For \(S'_w\) the first claim is clear. For \(D_\pm^t(w)\) such a loop surrounds the whole support of \(\rho_w^t\) together with \(p_w\), or no part of it, so its charge is zero. The rest follows from the definition of \(\mathcal N_X^u\).

(ii) The quarter turn about \(w\) preserves \(\mathcal N_X^u\) and the law of the tiles under \(\PP\), and it changes the sign of \(\BB(X)\). For \(S'_w\) this holds by \eqref{eq:s-kappa}, because the quarter turn exchanges the colours. For \(D_\pm^t(w)\) the density \(\rho_w^t\) is invariant, and \(p_w\) is replaced by a dual face \(d\) at \(w\). Since \(h(d)-h(p_w)\) is odd, this gives a factor \(-1\) for every orientation of the loops.

(iii) The factors of the relevant loops in a patch are those in \(\Pi_X\), up to a sign. The factor of any other relevant loop is at most \(2\), and there are at most \(V_X\) of them. For \(S'_w\) the bound is clear. On the complement of \(\mathcal N_X^u\) two strands cross \(A(w;2t_X,u)\). If \(u\ge2K_0t_X\), then two strands cross \(A(w;2K_0t_X,u)\), and \eqref{eq:s-mix} gives \eqref{eq:s-unres}, since \(\Pi_X2^{V_X}\) depends on the tiles in \(B(w,2t_X)\). If \(u<2K_0t_X\), then \(\pi_2(t_X,u)\ge c_0\).
\end{proof}

\subsection{The pair as a covariance}\label{ssec:s-pair}

Let \(v\ne w\). By Proposition~\ref{prop:s-identity} and \eqref{eq:s-kappa},
\begin{equation}\label{eq:s-pairkappa}
 \Ez[U_+(v)U_+(w)]=\EE[\omega_v\omega_w],\qquad\Ez[U_+(v)U_-(w)]=\EE[\omega_v\omega_w]+2\eta\tan\lambda\;\EE[\omega_v\,\kappa(w)].
\end{equation}
Let \(J_w\) be the event that \(p\) and \(p'\) are joined by open bonds other than \(w\). By planar duality either \(J_w\) holds or \(d\) and \(d'\) are joined by dual bonds other than that of \(w\). We shall see that for exactly one of the two states of \(w\) one loop passes the tile \(w\) twice. Let \(k_w=1\) if the dual faces at \(w\) are inside this loop, and \(k_w=-1\) if the primal ones are. Both \(k_w\) and \(\one_{J_w}\) are functions of the bonds other than \(w\).

\begin{lemma}\label{lem:s-kappabar}
\begin{enumerate}
\item[\textup{(i)}] The conditional mean \(\bar\kappa_w\) of \(\kappa(w)\) given the bonds other than \(w\) is
\begin{equation}\label{eq:s-kappabar}
 \bar\kappa_w=\Bigl(1-\frac{p_c}2\Bigr)k_w+p_c\,\one_{J_w}-\frac{p_c}2 .
\end{equation}
So \(\bar\kappa_w\ge1-p_c\) if \(k_w=1\), and \(\bar\kappa_w\le-(1-p_c)\) if \(k_w=-1\).
\item[\textup{(ii)}] \(k_w=1\) if and only if there is a simple circuit of open bonds other than \(w\) that surrounds \(d\) and is contained in the cluster of \(p\) or in the cluster of \(p'\), where the clusters are formed without \(w\).
\item[\textup{(iii)}] \(\bar\kappa_w\) is a nondecreasing function of the bonds other than \(w\).
\end{enumerate}
\end{lemma}

This is \cite[Section~5.2, (5.3) and Section~5.3]{PeiE} for \(q>1\) and \cite[Sections~5.2 and~5.3]{PeiEl} for \(q=1\).

\begin{proof}
Let \(P\) be an open and \(D\) a dual cluster. If a loop runs between \(P\) and \(D\), then there is exactly one, because \(D\) lies in one component of the complement of \(P\), and exactly one loop follows \(P\) in this component. The inner bank of this loop is \(D\) if \(D\) lies in a bounded component of the complement of \(P\), and otherwise it is \(P\). By \eqref{eq:s-looplaw} the bond \(w\) is open with conditional probability \(p_c\) on \(J_w\), and with conditional probability \(1-p_c\) off \(J_w\).

(i) Assume \(J_w\), and let \(w\) be closed. Then \(p,p'\) belong to one open cluster \(P\) and \(d,d'\) to one dual cluster \(D\). Both strands of the tile run between \(P\) and \(D\), so they belong to one loop, which passes \(w\) twice. So \(\kappa(w)=k_w\). Now let \(w\) be open, all other bonds being the same. The bond \(w\) closes a circuit with an open path from \(p\) to \(p'\), and this circuit separates \(d\) from \(d'\). So \(d\) and \(d'\) belong to different dual clusters \(D_1,D_2\), and each of them has one loop with the open cluster \(P\cup\{w\}\), which carries two of the four sides of \(w\). If \(k_w=1\), then \(D\) lies in a bounded component of the complement of \(P\). So \(D_1\) and \(D_2\) lie in bounded components of the complement of \(P\cup\{w\}\), and \(\kappa(w)=1\). If \(k_w=-1\), then \(D\) lies in the unbounded component of the complement of \(P\). The bond \(w\) cuts this component into a bounded and an unbounded part, and \(d,d'\) lie in different parts. So one of the two loops has \(\kappa_\ell=1\), the other one \(\kappa_\ell=-1\), and \(\kappa(w)=0\). Hence on \(J_w\) the mean is \(1\) if \(k_w=1\) and \(-(1-p_c)\) if \(k_w=-1\). Off \(J_w\) exchange the colours. This changes the signs of all \(\kappa_\ell\) and of \(k_w\), and it exchanges the two states of \(w\). So the mean is \(-1\) if \(k_w=-1\) and \(1-p_c\) if \(k_w=1\). These four values are those of \eqref{eq:s-kappabar}.

(ii) Let \(P_1,P_2\) be the clusters of \(p\) and \(p'\) without \(w\). On \(J_w\) they are equal, the single loop appears when \(w\) is closed, and \(k_w=1\) if and only if \(d\) lies in a bounded component of the complement of \(P_1\). This is equivalent to the existence of a circuit in \(P_1\) around \(d\). Off \(J_w\) the single loop appears when \(w\) is open, and \(k_w=1\) if and only if \(P_1\cup P_2\cup\{w\}\) contains a circuit around \(d\). A simple circuit does not use \(w\), because \(p\) and \(p'\) are not joined without \(w\). So it lies in \(P_1\) or in \(P_2\).

(iii) If a circuit as in (ii) exists and a bond \(v\ne w\) is opened, then the circuit remains, and the cluster that contains it can only grow. So \(k_w\) is nondecreasing, and so is \(\one_{J_w}\).
\end{proof}

By \inp{F2} and \(\EE\,\omega_v=0\) it follows that the two expectations in \eqref{eq:s-pairkappa} are nonnegative.

\subsection{The Gaussian limit and nesting}\label{ssec:s-gauss}

The facts of this subsection are used only in Section~\ref{ssec:c-smeared} and in Section~\ref{sec:plane}. For smooth functions \(g,g'\) with compact support in \(\R^2\) let
\begin{equation}\label{eq:s-G}
 \GG(g,g')=-\frac1{\pi\theta}\iint\log|z-z'|\,g(z)\,g'(z')\,\dd z\,\dd z',\qquad h_R(g)=\int_{\R^2}h(Rz)\,g(z)\,\dd z ,
\end{equation}
where \(h(x)\) is the height of the face that contains \(x\).

\begin{theorem}[Gaussian limit]\label{thm:s-gff}
Let \(\sqrt3\le c<2\), and let \(g\) be real and smooth with compact support and \(\int g=0\). Under \(\Ez\), as \(R\to\infty\), \(h_R(g)\) converges in law to a centred Gaussian variable of variance \(\GG(g,g)\).
\end{theorem}

This is \cite[Theorem~1.1(1)]{OAI225}, see also \cite[Proposition~7.3]{OAI225}. The value of the variance is also derived in \cite[Corollary~4]{PeiT}, by a comparison of the two directions of a torus.

\begin{theorem}[Nesting {\cite[Theorem~1.1]{PeiN}}]\label{thm:s-nest}
Let \(1\le q<4\), and let \(N(r,R)\) be the number of loops that surround the Euclidean ball of radius \(r\) about the origin and are contained in the ball of radius \(R\). Let \(0<s\le2/\sqrt q\) and \(u(s)=\arccos(s\cos\lambda)\in[0,\frac\pi2)\). Then, uniformly in \(r\ge1\),
\begin{equation*}
 \EE\bigl[s^{N(r,R)}\bigr]=\Bigl(\frac rR\Bigr)^{\frac{u(s)^2-\lambda^2}{2\pi\theta}+o(1)}\qquad(R/r\to\infty).
\end{equation*}
\end{theorem}

Its proof uses crossing estimates, Proposition~\ref{prop:s-identity}, \cite[Theorem~1.2]{PeiU} and the Gaussian limit \cite[Theorem~1.1(1)]{OAI225}. It uses no convergence of interfaces.

If \(\int g\in\pi\Z\), then \(\ee^{\ii h_R(g)}\) does not depend on the additive constant of the height, which is even. The next lemma allows tests that move with \(R\) and tests with \(\int g\in\pi\Z\).

\begin{lemma}\label{lem:s-tests}
Let \(\mathsf D\subset\R^2\) be a disc.
\begin{enumerate}
\item[\textup{(i)}] \(\Ez\,h_R(\varphi)^2\le C_{\mathsf D}\sup|\varphi|^2\) for \(R\ge1\) and every bounded \(\varphi\) with support in \(\mathsf D\) and \(\int\varphi=0\).
\item[\textup{(ii)}] Let \(g\) be smooth, \(g_R\to g\) uniformly, all with supports in \(\mathsf D\), and \(\int g_R=\int g\in\pi\Z\). Then
\begin{equation*}
 \Ez\,\ee^{\ii h_R(g_R)}\longrightarrow\one_{\{\int g=0\}}\,\ee^{-\frac12\GG(g,g)}\qquad(R\to\infty).
\end{equation*}
\end{enumerate}
\end{lemma}

This is \cite[Lemma~4.2]{PeiE} for \(q>1\) and \cite[Lemma~4.2]{PeiEl} for \(q=1\).

\begin{proof}
(i) Let \(a_\ell=R^{-2}\int_{\Int\ell}\varphi(x/R)\,\dd x\), where the integral runs over the faces in \(\Int\ell\). By \eqref{eq:s-height}, \(h_R(\varphi)=\sum_\ell\xi_\ell a_\ell\) with finitely many nonzero \(a_\ell\). Since \(\BB(\xi_\ell\xi_{\ell'})=(\ii\tan\lambda)^2\) for \(\ell\ne\ell'\),
\begin{equation*}
 \BB\bigl(h_R(\varphi)^2\bigr)=\frac1{\cos^2\lambda}\sum_\ell a_\ell^2-\tan^2\lambda\Bigl(\sum_\ell a_\ell\Bigr)^2\le4\sum_\ell a_\ell^2 .
\end{equation*}
If \(a_\ell\ne0\), then \(\ell\) meets \(R\mathsf D\). Let \(s\ge20\). The set \(R\mathsf D\) is covered by \(C_{\mathsf D}(R/s+1)^2\) boxes of radius \(\lceil s/10\rceil\), and a loop of diameter at least \(s\) that meets such a box contains a strand that crosses the annulus around it. By Lemma~\ref{lem:s-strands} the mean number of loops of diameter at least \(s\) that meet \(R\mathsf D\) is at most \(C_{\mathsf D}(R/s+1)^2\). For \(1\le s<20\) this is clear. If the diameter of \(\ell\) is at most \(2s\), then \(|a_\ell|\le C_{\mathsf D}\min(s/R,1)^2\sup|\varphi|\). Sum over \(s=2^j\le R\), and use the bound for the number of the loops of diameter at least \(R\). This gives \(\EE\sum_\ell a_\ell^2\le C_{\mathsf D}\sup|\varphi|^2\). By \eqref{eq:s-identity} this proves (i).

(ii) Since \(|\ee^{\ii h_R(g_R)}-\ee^{\ii h_R(g)}|\le|h_R(g_R-g)|\), (i) reduces the claim to \(g_R=g\). If \(\int g=0\), it is Theorem~\ref{thm:s-gff}. Let \(\int g=\pi m\ne0\). Fix \(k\ge2\) and \(\Lambda\ge1\), and let \(g^1,\dots,g^k\) be translates of \(g\) by vectors \(e_j\) with mutual distances between \(\Lambda\) and \(k\Lambda\). Choose even vectors \(u_j\in\Z^2\) with \(|u_j-Re_j|\le2\), and let \(g_R^j\) be the translate of \(g\) by \(u_j/R\). By translation invariance under even vectors and the Cauchy--Schwarz inequality
\begin{equation*}
 |\Ez\,\ee^{\ii h_R(g)}|^2=\Bigl|\Ez\,\frac1k\sum_j\ee^{\ii h_R(g_R^j)}\Bigr|^2\le\frac1{k^2}\sum_{j,l}\Ez\,\ee^{\ii h_R(g_R^j-g_R^l)} .
\end{equation*}
For \(j\ne l\) the expectation on the right converges to \(\exp(-\frac12\GG(g^j-g^l,g^j-g^l))\), by the neutral case. Here \(\GG(g^j-g^l,g^j-g^l)=2\GG(g,g)-2\GG(g^j,g^l)\) and \(-2\GG(g^j,g^l)=\frac{2\pi m^2}\theta\log\Lambda+O_{g,k}(1)\). Let \(R\to\infty\), then \(\Lambda\to\infty\). This gives \(\limsup_R|\Ez\,\ee^{\ii h_R(g)}|^2\le1/k\) for every \(k\).
\end{proof}

\paragraph{Two smeared letters.} Let \(\rho\) be the average of the eight densities \(b\) centred at \(\frac12\ee^{\ii\pi k/4}\), \(0\le k<8\), and let \(\rho_z^t\) be its image under \(x\mapsto z+tx\). The support of \(\rho\) lies in the unit disc. Put
\begin{equation}\label{eq:s-Crho}
 C_\rho=\exp\Bigl(K\iint\log|y-y'|\,\rho(y)\rho(y')\,\dd y\,\dd y'\Bigr),
\end{equation}
and for \(x\in\R^2\), \(t,\tau\ge0\),
\begin{equation}\label{eq:s-Kf}
 \Kf_{\tau,t}(x)=\exp\Bigl(-2K\iint\log|x+\tau y-ty'|\,\rho(y)\rho(y')\,\dd y\,\dd y'\Bigr).
\end{equation}
Then \(\Kf_{\tau,t}(x)=|x|^{-2K}(1+O((t+\tau)/|x|))\) if \(|x|\ge2(t+\tau)\). Let \(v,w\) be vertices with \(v-w=Rx+o(R)\), \(x\ne0\), and \(t,\tau>0\). By Lemma~\ref{lem:s-tests}
\begin{equation}\label{eq:s-gausspair}
 \langle D_+^{\tau R}(v)\,D_-^{tR}(w)\rangle\longrightarrow C_\rho^2\,(t\tau)^K\,\Kf_{\tau,t}(x)\qquad(R\to\infty).
\end{equation}
Indeed the test is \(g=\pi(\rho_x^\tau-\rho_0^t)\), and \(-\frac12\GG(g,g)=K\iint\log|z-z'|\,\pi^{-2}g(z)g(z')\,\dd z\,\dd z'\), because \(\pi^2/(2\pi\theta)=K\). The convergence is uniform for \(t\), \(\tau\) and \(x\) in compact sets, because the lemma allows moving tests.

\begin{lemma}[Comparison of charges]\label{lem:s-MM}
Let \(0<\tau\le1\) and \(\epsilon>0\). There is \(C_{\tau,\epsilon}\) such that for \(0<t\le1\) and \(R\ge R_0(t,\tau,\epsilon)\)
\begin{equation}\label{eq:s-MM}
 M_-(tR)\,M_+(\tau R)\le C_{\tau,\epsilon}\,t^{\frac\lambda\theta-\epsilon},\qquad
 M_+(tR)\,M_-(\tau R)\le C_{\tau,\epsilon}\,t^{-\frac\lambda\theta-\epsilon}.
\end{equation}
The function \(R_0\) can be chosen bounded for \(t\) and \(\tau\) in compact subsets of \((0,1]\). Moreover \(M_+(t)M_-(t)\le C\) for all \(t\ge t_*\).
\end{lemma}

The first bound is \cite[Lemma~7.2]{PeiE}, for \(\sqrt3<c<2\). The proof for the second one is the same with the signs exchanged. We give both together, for \(\sqrt3\le c<2\).

\begin{proof}
If we replace \(R\) by \(32R\), \(t\) by \(t/32\) and \(\tau\) by \(\tau/32\), the left sides do not change. So we may assume \(t,\tau\le\frac1{32}\). Let \(s\in\{1,-1\}\). We bound \(M_s(tR)M_{-s}(\tau R)\). Put \(u=\frac\pi8\), \(T=tR\), \(T'=\tau R\). Let \(x_0\) be a primal face next to the origin and \(x_1\) a face centre next to \(x_0+Re_1\), and
\begin{equation*}
 G=su\,b_{x_0}^T-su\,b_{x_1}^{T'},\qquad W=\prod_\ell\cw(G(\Int\ell)) .
\end{equation*}
All charges \(G(\Int\ell)\) are in \([-u,u]\), so the weights are in \([m_0,2]\). By \eqref{eq:s-Bexp} and \eqref{eq:s-identity}, \(\EE\,W=\Ez\exp(\ii\int hG)\).

\emph{Upper bound.} In macroscopic units \(G\) is a density that converges uniformly, as \(R\to\infty\), to \(g=su\,b^t_0-su\,b^\tau_{e_1}\). By Lemma~\ref{lem:s-tests}(ii) \(\EE\,W\to\exp(-\frac12\GG(g,g))\), and
\begin{equation*}
 -\tfrac12\GG(g,g)=\frac{u^2}{2\pi\theta}\,\bigl(\log t+\log\tau+O(1)\bigr).
\end{equation*}
The same is true along sequences \(t_R\to t\) and \(\tau_R\to\tau\), so the convergence is uniform on compact sets. Hence \(\EE\,W\le C\,t^{u^2/(2\pi\theta)}\) for \(R\ge R_0(t,\tau)\).

\emph{Lower bound.} Let \(\Pi=\Pi_s(x_0,T)\,\Pi_{-s}(x_1,T')\). Let \(\mathcal L\) be the set of the loops that surround \(\mathsf D(x_0,T)\) and are contained in \(\mathsf D(x_0,R/8)\), and \(N\) their number. Their weight in \(W\) is \(m=\cw(su)=\cos(\lambda+su)/\cos\lambda\). Put
\begin{equation*}
 \mathsf E_0=B(x_0,2T)\setminus\mathsf D\bigl(x_0,\tfrac T{20K_0}\bigr),\qquad
 \mathsf E_1=B(x_0,2R)\setminus\Bigl(B(x_0,\tfrac R{16})\cup\mathsf D\bigl(x_1,\tfrac{T'}{20K_0}\bigr)\Bigr),
\end{equation*}
where \(B(x_0,\cdot)\) is the box about a vertex next to \(x_0\), and let \(V=V_{\mathsf E_0}+V_{\mathsf E_1}\), at the scales \(T\) and \(T'\). We claim that every loop with weight different from one is in one of the two patches, or in \(\mathcal L\), or is counted by \(V\).

Let \(\ell\) have weight \(\ne1\) and suppose that it is in no patch. It does not surround both charged discs \(\mathsf D(x_0,T/(100K_0))\) and \(\mathsf D(x_1,T'/(100K_0))\), and it meets or surrounds one of them, so it meets \(B(x_0,2R)\). Suppose first that it meets or surrounds the second disc. Its diameter is at least \(T'/(25K_0)\), as in the proof of Lemma~\ref{lem:s-relevant}. It is contained neither in \(B(x_0,R/16)\) nor in \(\mathsf D(x_1,T'/(20K_0))\). As it is connected and meets \(B(x_0,2R)\), it meets \(\mathsf E_1\), and \(V\) counts it. Suppose now that it meets or surrounds only the first disc. If it meets \(\mathsf E_0\), then \(V\) counts it, since its diameter is at least \(T/(25K_0)\). Otherwise it does not meet \(B(x_0,2T)\), since it is not in a patch, and it surrounds this box. Then either \(\ell\in\mathcal L\), or \(\ell\) has a point outside \(\mathsf D(x_0,R/8)\). In the second case it meets \(\mathsf E_1\), because it is connected, meets \(B(x_0,2R)\) and is not contained in \(\mathsf D(x_1,T'/(20K_0))\). Its diameter is at least \(R/8\), and \(V\) counts it. This proves the claim. Consequently
\begin{equation*}
 W\ge\Pi\,m^N\,(m_0/2)^V .
\end{equation*}
The function \(\Pi m^N\) is a product of loop weights as in Lemma~\ref{lem:s-tilt}, with the two charged discs. By this lemma, \eqref{eq:s-VEgood} and since \(V\) has at most \(C_\tau\) terms, the mean \(\widetilde\EE V\) for the law with density \(\Pi m^N/\EE[\Pi m^N]\) is at most \(C_\tau\). By Jensen's inequality
\begin{equation*}
 \EE\,W\ge\EE[\Pi m^N]\;(m_0/2)^{\widetilde\EE V}\ge c_\tau\,\EE[\Pi m^N].
\end{equation*}
The number \(N\) depends only on tiles in \(\mathsf D(x_0,R/8)\setminus\mathsf D(x_0,T-2)\). The two patches lie in boxes of radii \(T/(10K_0)\) and \(T'/(10K_0)\) about \(x_0\) and \(x_1\). So \eqref{eq:s-mix}, applied twice, gives \(\EE[\Pi m^N]\ge\frac14L_s(T)\,L_{-s}(T')\,\EE[m^N]\). Finally \(m\le1/\cos\lambda=2/\sqrt q\), and \(\arccos(m\cos\lambda)=|\lambda+su|\), because \(|\lambda+su|\le\frac{11\pi}{24}\). By Theorem~\ref{thm:s-nest}
\begin{equation*}
 \EE[m^N]\ge c_\epsilon\,t^{\gamma+\epsilon},\qquad\gamma=\frac{(\lambda+su)^2-\lambda^2}{2\pi\theta}=\frac{u^2}{2\pi\theta}+\frac{s\lambda u}{\pi\theta}.
\end{equation*}
The theorem is stated for a lattice with another unit of length and another origin. This does not matter, since the bound is uniform and depends on the ratio of the radii only. For ratios \(t\) that are not small the bound holds with another constant: if \(m\ge1\) the left side is at least one, and if \(m<1\) it does not increase when the outer radius grows.

\emph{Conclusion.} The two bounds give \(L_s(tR)L_{-s}(\tau R)\le C_{\tau,\epsilon}\,t^{-s\lambda u/(\pi\theta)-\epsilon}\), and \(\lambda u/(\pi\theta)=\lambda/(8\theta)\). The eighth power is \eqref{eq:s-MM}, with \(8\epsilon\) in place of \(\epsilon\). The last claim follows with \(t=\tau=\frac1{32}\) for large scales. For bounded scales \(M_\pm\) takes finitely many finite values.
\end{proof}

\section{The size of the pair}\label{sec:pair}

\subsection{Statements}\label{ssec:p-results}

\begin{proposition}\label{prop:p-order}
Let \(1\le q<4\). For all vertices \(v\ne w\), with \(x=|v-w|\),
\begin{equation*}
 \Ez[U_+(v)U_-(w)]\asymp\mx(1,x)\,\AS(1,x),\qquad0\le\Ez[U_+(v)U_+(w)]\le C\,\mx(1,x)^2 .
\end{equation*}
\end{proposition}

The first statement is part (i) of Theorem~\ref{thm:compare}. In particular the pair is positive, \(n(x)^2\asymp\mx(1,x)\,\AS(1,x)\), and \(\Ez[U_+(v)U_-(w)]\asymp n(|v-w|)^2\) for all \(v\ne w\). The proof uses the crossing estimates of Sections~\ref{ssec:s-cross} to~\ref{ssec:s-flower} and the loop representation, and nothing else.

\begin{corollary}\label{cor:p-lower}
There are \(c_0,\epsilon_1>0\) with \(n(R)^2\ge c_0R^{-3+\epsilon_1}\) for all \(R\ge1\).
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:s-AS}(i) and \eqref{eq:s-univ}, \(n(R)^2\ge c_0\,\pi_2(1,R)\,\mx(1,R)\ge c_0R^{-1}R^{-2+\delta_0}\).
\end{proof}

\begin{corollary}\label{cor:p-ratio}
\(n(r)\,\mx(r,R)\le C\,n(R)\) for \(1\le r\le R\). So \(n(R)\) changes by a bounded factor if \(R\) does. For every \(x\in(0,1]\) there is \(c_x>0\) with \(n(R)\ge c_x\,n(xR)\) and \(n(xR)\ge c_x\,n(R)\) for \(xR\ge1\).
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:s-AS}(ii) and \eqref{eq:s-quasim}
\begin{equation*}
 \mx(1,R)\,\AS(1,R)\ge c_0\,\mx(1,r)\,\mx(r,R)\cdot\mx(r,R)\,\AS(1,r).
\end{equation*}
The rest follows from \inp{F5} and Lemma~\ref{lem:s-AS}(i).
\end{proof}

For \(q=1\) the lower bound in Proposition~\ref{prop:p-order} is known: \cite[Lemma~5.1]{PeiEl} says that \(\Ez[U_+(v)U_-(w)]\ge c_0\,\pi_2(1,x)\,\pi_4(1,x)\), and \(\AS\asymp\pi_2\) by Lemma~\ref{lem:s-AS}(iv). The proof there uses box crossings, independence and the separation and the localization of arms \cite[Propositions~6.2, 6.3 and~6.5]{DMT}. For \(q>1\) the bound \(\Ez[U_+(v)U_-(w)]\ge c_0\,\pi_2(1,x)\,\mx(1,x)\) is \cite[Proposition~6.1]{PeiE}. The bound with the whole sum \(\AS\) is new, and it is needed in Section~\ref{sec:compare}. Section~\ref{ssec:p-raw} contains the upper bounds for \(1\le q<4\), and Sections~\ref{ssec:p-tools} to~\ref{ssec:p-lower} the lower bound for \(1<q<4\).

\subsection{A bound for words}\label{ssec:p-raw}

The \emph{cost} of a letter at radius \(r\) is
\begin{equation}\label{eq:p-cost}
 \cost_\omega(r)=\mx(1,r),\qquad\cost_X(r)=M_X\,\AS(t_X,r)\quad\text{for }X=S'_w,\,D_\pm^t(w).
\end{equation}

\paragraph{Laws.} We state the bound for a class of laws which contains \(\PP\), conditional laws of \(\PP\) and the laws of the tiles on tori. Let \(\Pg\), with expectation \(\Eg\), be a law on the tile configurations of the plane or of a torus, together with a rule \(\BB\) for the average over the orientations of the loops, in which the contractible loops have the weights \eqref{eq:s-weight} and are independent of all others. (For the other loops of a torus see Section~\ref{ssec:c-law}.) Boxes \(B_i=B(w_i,R_i)\), \(i\le k\), are \emph{admissible} if the boxes \(B(w_i,K_0R_i)\) are contractible and \(B(w_i,K_0R_i)\cap B_j=\emptyset\) for \(i\ne j\). For a tile configuration let \(\varpi_i\) be the pairing of the ends on \(\partial B_i\) of the strands outside \(B_i\) that is induced by the arcs in \(B_i\). Let \(\nu_i\) be the law of the tiles in \(B_i\) under \(\PP\). We suppose:
\begin{enumerate}
\item[\inp{P1}] Given the tiles \(o\) outside \(B_i\), the law of the tiles in \(B_i\) under \(\Pg\) is \(\mathsf d_{i,o}(\varpi_i)\,\nu_i\). The density depends on the tiles in \(B_i\) only through \(\varpi_i\). It depends on the tiles in another box \(B_j\) only through \(\varpi_j\).
\item[\inp{P2}] There is a number \(Q_i\ge1\), a function of the tiles outside \(\bigcup_jB_j\), such that the conditional \(\nu_i\)-mean of \(\mathsf d_{i,o}\) given the tiles in \(B(w_i,R_i/K_0)\) is at most \(Q_i\).
\end{enumerate}
For example, let \(\Pg=\PP\), or let \(\Pg\) be \(\PP\) conditioned on the tiles outside a set that contains \(\bigcup_iB(w_i,K_0R_i)\). By \eqref{eq:s-looplaw} the conditional probability of a configuration in \(B_i\) is \(\sqrt q\) to the number of loops inside \(B_i\), times a function of \(\varpi_i\) and \(o\). The average over \(o\) has the same form. This gives \inp{P1}. And \inp{P2} holds with \(Q_i=\frac32\), by \inp{F4} for arbitrary boundary conditions.

\begin{lemma}[Influence through a box]\label{lem:p-influence}
Let \(B=B(w,R_1)\) be one of the boxes, and \(1\le u\le R_1/K_0\). Let \(f\) be a function of the tiles in \(B(w,u)\) with \(\EE|f|<\infty\) and \(\EE f=0\). Let \(\Phi\) be a bounded function of the tiles \(o\) outside \(B\) and of the pairing \(\varpi\) on \(\partial B\). Then almost surely
\begin{equation*}
 \bigl|\Eg[f\Phi\mid o]\bigr|\le C\,Q\,\mx(u,R_1)\,\EE|f|\,\sup_\varpi|\Phi(o,\varpi)| .
\end{equation*}
\end{lemma}

\begin{proof}
Let \(\nu\) be the law of the tiles in \(B\) under \(\PP\), let \(\Phi'(\sigma)=\Phi(o,\varpi(\sigma))\,\mathsf d_o(\varpi(\sigma))\), and let \(\sigma_u\) be the restriction of a configuration \(\sigma\) of \(B\) to \(B(w,u)\). Since \(\int f\,\dd\nu=0\), for every constant \(g\)
\begin{equation*}
 \Eg[f\Phi\mid o]=\int f(\sigma_u)\bigl(G(\sigma_u)-g\bigr)\,\nu(\dd\sigma),\qquad G(\sigma_u)=\EE_\nu[\Phi'\mid\sigma_u].
\end{equation*}
So it is enough to bound the oscillation of \(G\) by \(CQ\,\mx(u,R_1)\sup|\Phi|\). By \inp{P2}, \(|G|\le Q\sup|\Phi|\). So we may assume that \(R_1/u\) is large.

\emph{The case \(q>1\).} Let \(\sigma_1,\sigma_2\) be two configurations of \(B(w,u)\). Let \(\Lambda_n\) be a box of the primal lattice with centre next to \(w\) and \(B(w,u)\subset\Lambda_n\), where \(r_*\le n\le2u+10+r_*\) with the constant \(r_*\) of Theorem~\ref{thm:coupling}. Let \(\Lambda_N\subset B(w,R_1/K_0)\) be a box with the same centre, with \(N\asymp R_1\) and \(N\ge4n\). Sample the tiles of \(\Lambda_n\) given \(\sigma_1\) and given \(\sigma_2\) in any way. Then sample the tiles of \(\Lambda_N\setminus\Lambda_n\) by the procedure of Theorem~\ref{thm:coupling}(i) for the free and the wired boundary condition on \(\partial\Lambda_n\), and use the same variables for the two boundary conditions that are induced by the two configurations in \(\Lambda_n\). These two lie between free and wired. The partitions of \(\partial\Lambda_N\) that are induced for the free and for the wired condition differ with probability at most \(C\,\mx(n,N)\le C'\,\mx(u,R_1)\). If they agree, then the two configurations between them induce the same partition of \(\partial\Lambda_N\). In this case take the same tiles outside \(\Lambda_N\) for both. The partition of \(\partial\Lambda_N\) determines the pairing by the arcs in \(\Lambda_N\), by planar duality. So both configurations have the same \(\varpi\) on \(\partial B\) and the same \(\Phi'\). If the partitions differ, complete the two configurations independently. By \inp{P2} the mean of \(\mathsf d_o\) given the tiles in \(\Lambda_N\) is at most \(Q\). So this case contributes at most \(2Q\sup|\Phi|\cdot C'\,\mx(u,R_1)\).

\emph{The case \(q=1\).} Under \(\nu\) the tiles are independent. Suppose that at most two strands cross \(A(w;u,R_1/K_0)\). Then at most two strands cross \(A(w;u,R_1)\), because each crossing strand of the larger annulus contains one of the smaller. The arcs in \(B(w,u)\) then join these two strands to each other, whatever the tiles in \(B(w,u)\) are, and \(\varpi\) is determined by the tiles in \(A(w;u,R_1)\). So \(G(\sigma_1)-G(\sigma_2)\) is a mean over the event that at least four strands cross \(A(w;u,R_1/K_0)\). This event depends on the tiles in this annulus only and has probability \(\pi_4(u,R_1/K_0)\le C\,\mx(u,R_1)\). By \inp{P2} the contribution of the event is at most \(2Q\sup|\Phi|\) times its probability.
\end{proof}

\begin{lemma}[Bound for words]\label{lem:c-words}
Let \(X_1,\dots,X_k\) be letters with centres \(w_i=w_{X_i}\), let the boxes \(B_i=B(w_i,R_i)\) be admissible with \(R_i\ge2K_0t_{X_i}\), and let \inp{P1}, \inp{P2} hold. Let \(F_0\) be a bounded function of the arrows on \(j\) edges outside \(\bigcup_iB_i\). Let \(\mathcal C\) be the information of all tiles outside \(\bigcup_iB_i\). Then almost surely
\begin{equation}\label{eq:p-words}
 \Bigl|\Eg\Bigl[\prod_{X_i=\omega_{v_i}}\omega_{v_i}\;\BB\Bigl(F_0\prod_{X_i\ne\omega_{v_i}}X_i\Bigr)\Bigm|\mathcal C\Bigr]\Bigr|\le2^j\sup|F_0|\prod_{i\le k}C\,Q_i\cost_{X_i}(R_i).
\end{equation}
The same holds with an additional factor \(F_1\) in the expectation, if \(F_1\) is a function of \(\mathcal C\) with \(|F_1|\le1\).
\end{lemma}

\begin{proof}
The factor \(F_1\) can be taken out of the conditional expectation, so let \(F_1=1\). Let \(X\) be a letter \(S'_w\) or \(D_\pm^t(w)\) with the box \(B(w,R_1)\). Let \(u_m=2^mt_X\) for \(1\le m\le m_X\), where \(m_X\) is the largest number with \(u_{m_X}\le R_1/K_0\), and put \(\mathcal N_X^{u_0}=\emptyset\). Decompose
\begin{equation}\label{eq:p-decomp}
 1=\one_{(\mathcal N_X^{u_{m_X}})^c}+\sum_{m=1}^{m_X}\one_{\mathcal N_X^{u_m}\setminus\mathcal N_X^{u_{m-1}}} .
\end{equation}
In the first case \(X\) is \emph{unresolved}, in the others it is \emph{resolved at \(u_m\)}. We use three facts, which follow from Lemma~\ref{lem:s-zero}.
\begin{enumerate}
\item[(a)] On \(\mathcal N_X^u\) all loops that visit \(\mathcal T_X\) are contained in \(B(w,u)\), and the other loops do not contribute to \(X\). So the average over the orientations of the loops that visit \(\mathcal T_X\) gives the number \(\BB(X)\), a function of the tiles in \(B(w,u)\). These loops do not occur in any other letter or in \(F_0\).
\item[(b)] Put \(f_m=\BB(X)\one_{\mathcal N_X^{u_m}\setminus\mathcal N_X^{u_{m-1}}}\). Then \(\EE f_m=0\) and \(\EE|f_m|\le CM_X\,\pi_2(t_X,u_m)\). The first claim is Lemma~\ref{lem:s-zero}(ii) for \(u_m\) and \(u_{m-1}\). The second one is \eqref{eq:s-unres} with \(u=u_{m-1}\), and for \(m=1\) the bound \(\EE[\Pi_X2^{V_X}]\le CM_X\).
\item[(c)] For an unresolved letter put \(\hat h=C\,\Pi_X2^{V_X}\one_{(\mathcal N_X^{u_{m_X}})^c}\). This is a function of the tiles in \(B(w,R_1/K_0)\), and \(\EE\,\hat h\le CM_X\,\pi_2(t_X,R_1)\), again by \eqref{eq:s-unres}.
\end{enumerate}

Insert \eqref{eq:p-decomp} for each letter \(S'\), \(D_\pm\) and expand. Fix one term. Let \(\psi_1,\dots,\psi_l\) be the factors \(\omega_v\) and the functions \(f_m\) of the resolved letters, with boxes \(B_1,\dots,B_l\) after renumbering, and let \(u^{(i)}\) be their scales. For \(\omega_v\) this is \(u^{(i)}=1\), and \(\EE\,\omega_v=0\). By (a) the term is
\begin{equation*}
 \Eg[\psi_1\cdots\psi_l\,\Psi\mid\mathcal C],\qquad\Psi=\BB\Bigl(F_0\prod_{\text{unresolved}}X_i\Bigr)\prod_{\text{unresolved}}\one_{(\mathcal N_{X_i})^c},
\end{equation*}
where \(\mathcal N_{X_i}\) stands for the last event in \eqref{eq:p-decomp}.

\emph{The function \(\Psi\) depends on the tiles in \(B_i\), \(i\le l\), only through \(\varpi_i\).} A loop that visits an edge of \(F_0\) or an unresolved target runs through \(B_i\) along arcs. If the arcs are changed and \(\varpi_i\) is not, then the loops change by a homotopy with fixed ends inside \(B_i\). So their homotopy classes, the positions of the points outside \(B_i\) relative to them, and the colours of their inner banks do not change. Loops inside \(B_i\) do not matter.

\emph{The size of \(\Psi\).} The moduli of the two weights of a contractible loop add up to \(1/\cos\lambda\le2\). A loop in a patch of a letter \(D_\pm\) has the factor in \(\Pi_X\), and there are at most \(V_X\) other relevant loops at the letter \(X\). So
\begin{equation*}
 |\Psi|\le\widehat\Psi:=2^j\sup|F_0|\prod_{\text{unresolved}}\hat h_i .
\end{equation*}
The function \(\widehat\Psi\) does not depend on the tiles in \(B_1,\dots,B_l\).

\emph{Iteration.} Put \(\Psi_0=\Psi\) and \(\Psi_i=\Eg[\psi_i\Psi_{i-1}\mid\text{tiles outside }B_i]\). By \inp{P1} and induction \(\Psi_i\) is a function of the tiles outside \(B_i\) that depends on the tiles in the boxes \(B_m\), \(m\le l\), \(m\ne i\), only through \(\varpi_m\). For \(m<i\) the dependence comes from the density \(\mathsf d_{i,o}\). Suppose that \(|\Psi_{i-1}|\le\widehat\Psi\prod_{m<i}\varepsilon_m\). By Lemma~\ref{lem:p-influence}
\begin{equation*}
 |\Psi_i|\le\widehat\Psi\prod_{m\le i}\varepsilon_m,\qquad\varepsilon_i=C\,Q_i\,\mx(u^{(i)},R_i)\,\EE|\psi_i| .
\end{equation*}
As \(\psi_m\) for \(m>i\) does not depend on the tiles in \(B_i\), we have \(\Eg[\psi_1\cdots\psi_l\Psi\mid\mathcal C]=\Eg[\psi_{i+1}\cdots\psi_l\Psi_i\mid\mathcal C]\) for all \(i\). So the term is at most \(\prod_{i\le l}\varepsilon_i\cdot\Eg[\widehat\Psi\mid\mathcal C]\). By \inp{P1}, \inp{P2} and (c), applied to the unresolved boxes one after the other,
\begin{equation*}
 \Eg[\widehat\Psi\mid\mathcal C]\le2^j\sup|F_0|\prod_{\text{unresolved}}C\,Q_i\,M_{X_i}\,\pi_2(t_{X_i},R_i).
\end{equation*}

\emph{Sum.} The sum over all terms is a product over the letters. A letter \(\omega\) gives \(CQ_i\,\mx(1,R_i)\). A letter \(X=S'_w\) or \(D_\pm^t(w)\) gives
\begin{equation*}
 C\,Q_i\,M_X\Bigl(\sum_m\pi_2(t_X,u_m)\,\mx(u_m,R_i)+\pi_2(t_X,R_i)\Bigr)\le C\,Q_i\,M_X\,\AS(t_X,R_i). \qedhere
\end{equation*}
\end{proof}

\begin{remark}\label{rem:p-near}
Let \(R_i<2K_0\) for a letter \(\omega_v\) or \(S'_w\). Then we use no box for this letter. A letter \(S'_w\) is put into \(F_0\), since it is a bounded function of four arrows. A letter \(\omega_v\) is kept as a factor in \(F_1\): it has modulus one, and it is a function of \(\mathcal C\), because \(v\) lies outside the boxes of the other letters. This costs a constant factor per letter, because \(\cost_X(R_i)\ge c_0\) then. We call such letters \emph{near}.
\end{remark}

\begin{proof}[Proof of the upper bounds in Proposition~\ref{prop:p-order}]
For bounded \(x\) both sides are of order one. Let \(x\) be large, and take \(k=2\), \(\Pg=\PP\) and boxes of radius \(\lfloor x/(4K_0)\rfloor\) in Lemma~\ref{lem:c-words}. This gives
\begin{equation*}
 |\EE[\omega_v\,\BB(S'_w)]|\le C\,\mx(1,x)\,\AS(1,x),\qquad|\EE[\omega_v\omega_w]|\le C\,\mx(1,x)^2\le C\,\mx(1,x)\,\AS(1,x).
\end{equation*}
By \eqref{eq:s-pairkappa} the sum of the two expectations is \(\Ez[U_+(v)U_-(w)]\), and the second one is \(\Ez[U_+(v)U_+(w)]\). It is nonnegative by Lemma~\ref{lem:s-kappabar} and the sentence after its proof.
\end{proof}

\subsection{Covariances and the switch}\label{ssec:p-tools}

From here to the end of Section~\ref{ssec:p-lower} let \(1<q<4\).

\begin{lemma}[Covariances along an exploration]\label{lem:p-cov}
Let \(\phi\) be a random-cluster law and \(X,Y\) bounded nondecreasing functions. Reveal bonds one after the other, in an order that may depend on what has been revealed. Let \(\mathcal U_0\subset\mathcal U_1\subset\mathcal U_2\) be the information at three stopping times of this exploration, and \(X_j=\phi[X\mid\mathcal U_j]\), \(Y_j=\phi[Y\mid\mathcal U_j]\). Then
\begin{equation}\label{eq:p-cov}
 \Cov(X_2,Y_2\mid\mathcal U_0)=\Cov(X_1,Y_1\mid\mathcal U_0)+\phi\bigl[\Cov(X_2,Y_2\mid\mathcal U_1)\bigm|\mathcal U_0\bigr],
\end{equation}
and both terms on the right are nonnegative. This includes the case that \(\mathcal U_2\) is the full information, \(X_2=X\) and \(Y_2=Y\).
\end{lemma}

\begin{proof}
The equation is the law of total covariance. If one bond is revealed between two times, the covariance of the two increments is the covariance of two functions of the state of this bond, given the past. Both are nondecreasing, by \inp{F2} for the conditional law, so it is nonnegative. The covariance over several steps is the sum of the mean covariances of the single steps. If \(\mathcal U_2\) is the full information, the last term is nonnegative by \inp{F2} directly.
\end{proof}

So the conditional covariance of \(X\) and \(Y\), and also that of the two martingales at a later time, is at least the mean of its value given more information.

\begin{lemma}[Boosts as covariances]\label{lem:p-boost}
Let \(\mathsf F\) be a flower domain, \(\xi\) a coherent boundary condition, \(P,P'\) two primal petals that are not wired together in \(\xi\), and \(\xi^+\) the condition \(\xi\) with \(P\) and \(P'\) wired together. Let \(\mathcal Q\) be the event that \(P\) and \(P'\) are joined in \(\mathsf F\) by open bonds and the wirings of \(\xi\). Then for bounded nondecreasing \(X\)
\begin{equation}\label{eq:p-boost}
 \Bigl(1-\frac1q\Bigr)\Cov_\xi(X,\one_{\mathcal Q})\le\phi_{\mathsf F}^{\xi^+}[X]-\phi_{\mathsf F}^\xi[X]\le(q-1)\Cov_\xi(X,\one_{\mathcal Q}),
\end{equation}
where \(\Cov_\xi\) is the covariance under \(\phi_{\mathsf F}^\xi\).
\end{lemma}

\begin{proof}
The number of clusters for \(\xi^+\) is that for \(\xi\), minus one on \(\mathcal Q^c\). So the density of \(\phi^{\xi^+}_{\mathsf F}\) with respect to \(\phi^\xi_{\mathsf F}\) is \(q^{\one_{\mathcal Q}}/\phi_{\mathsf F}^\xi[q^{\one_{\mathcal Q}}]\), and the difference in \eqref{eq:p-boost} is \((q-1)\Cov_\xi(X,\one_{\mathcal Q})/\phi_{\mathsf F}^\xi[q^{\one_{\mathcal Q}}]\). The denominator lies in \([1,q]\), and the covariance is nonnegative by \inp{F2}.
\end{proof}

\paragraph{The switch.} We use the double four-petal flower domains of Section~\ref{ssec:s-flower} with \(\eta'=1\), that is, around a vertex \(z\) between \(\Lambda_\varrho(z)\) and \(\Lambda_{2\varrho}(z)\). By Lemma~\ref{lem:s-double}, for \(\varrho\ge C\) such a domain \((\mathsf F^{\mathrm{in}},\mathsf F^{\mathrm{out}})\) exists with conditional probability at least \(c_0\), whatever the tiles outside \(\Lambda_{3\varrho}(z)\) are. It is found by following the strands that start on an intermediate square, inwards and outwards. So the tiles in \(\mathsf F^{\mathrm{in}}\) and in \(\mathsf F^{\mathrm{out}}\) are not revealed when it is found. Put
\begin{equation}\label{eq:p-switch}
 \mathcal J=\bigl\{P_1^{\mathrm{in}}\text{ and }P_3^{\mathrm{in}}\text{ are joined by open bonds in }\mathsf F^{\mathrm{in}}\bigr\}.
\end{equation}
By planar duality \(\mathcal J^c\) is the event that \(P_2^{\mathrm{in}}\) and \(P_4^{\mathrm{in}}\) are joined by dual bonds in \(\mathsf F^{\mathrm{in}}\). Whatever the bonds outside \(\mathsf F^{\mathrm{in}}\) are, both \(\mathcal J\) and \(\mathcal J^c\) have conditional probability at least \(c_0\). This follows from \inp{F1}, \inp{F2} and Lemmas~\ref{lem:s-attach} and~\ref{lem:s-petal}, for open paths between the two primal petals and for dual paths between the two dual petals. We call \(\mathsf F^{\mathrm{in}}\) a \emph{switch}.

\begin{lemma}\label{lem:p-three}
Let \(1<q<4\) and \(\delta>0\). There are \(c_1,\delta'>0\) and \(C\), which depend on \(q\) and \(\delta\), such that the following holds.
\begin{enumerate}
\item[\textup{(a)}] Let \(\mathsf F\) be a \(\delta\)-well-separated inner flower domain on \(\Lambda_n(v)\) and \(z=v\), or a \(\delta\)-well-separated outer flower domain on \(\Lambda_n(w)\) and \(z\) a vertex with \(10n\le|z-w|\le100K_0n\). Let \(n\ge C\), \(\varrho=\lfloor\delta'n\rfloor\), let \(\xi\) be coherent and \(P,P'\) primal petals that are not wired in \(\xi\), and let \(\mathcal Q\) be as in Lemma~\ref{lem:p-boost}. With \(\phi_{\mathsf F}^\xi\)-probability at least \(c_1\) the switch \(\mathsf F^{\mathrm{in}}\) between \(\Lambda_\varrho(z)\) and \(\Lambda_{2\varrho}(z)\) exists, \(P_1^{\mathrm{in}}\) is joined to \(P\) and \(P_3^{\mathrm{in}}\) to \(P'\) outside \(\mathsf F^{\mathrm{in}}\), and, given the bonds outside \(\mathsf F^{\mathrm{in}}\), \(\one_{\mathcal Q}=\one_{\mathcal J}\). In this case \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are not joined outside \(\mathsf F^{\mathrm{in}}\), also not through the wirings of \(\xi\).
\item[\textup{(b)}] Let \((\zeta,\zeta')\) be a boosting pair on a \(\delta\)-well-separated inner flower domain \(\mathsf F\) on \(\Lambda_n(v)\), \(n\ge C\). Then
\begin{equation*}
 \phi_{\mathsf F}^{\zeta'}[\omega_v=1]-\phi_{\mathsf F}^\zeta[\omega_v=1]\ge c_1\,\mx(1,n).
\end{equation*}
\item[\textup{(c)}] Let \((\zeta,\zeta')\) be a boosting pair on a \(\delta\)-well-separated outer flower domain \(\mathsf F\) on \(\Lambda_s(w)\), \(s\ge C\), and \(|v-w|=R\ge10s\). Then
\begin{equation*}
 \phi_{\mathsf F}^{\zeta'}[\omega_v=1]-\phi_{\mathsf F}^\zeta[\omega_v=1]\ge c_1\,\mx(s,R)\,\mx(1,R).
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let first \(\mathsf F\) be an outer flower domain. Let \(\Gamma_0,\Gamma_2\) be the two dual petals next to \(P\) in the cyclic order. Explore the switch. It exists with probability at least \(c_0\), and the tiles in \(\mathsf F^{\mathrm{out}}\cap\mathsf F\) are not yet revealed. Outside \(\Lambda_n(w)\) and \(\Lambda_{2\varrho}(z)\) draw disjoint curves: from \(P\) to \(P_1^{\mathrm{out}}\), from \(\Gamma_2\) to \(P_2^{\mathrm{out}}\), from \(P'\) to \(P_3^{\mathrm{out}}\), and from \(\Gamma_0\) to \(P_4^{\mathrm{out}}\). This is possible after a change of the numbering of the petals of the switch, because the cyclic orders of the ends on the two boundary curves agree. In addition, for each primal petal \(Q\ne P,P'\) draw a curve from the dual petal before \(Q\) to the dual petal after \(Q\), close to the part of \(\partial\Lambda_n(w)\) that belongs to \(Q\). The curves of different colours are disjoint. There is a bounded number of petals, and after rounding there are finitely many pictures up to scaling. Thicken the curves to tubes of rectangles as in \inp{F1}, and use the sets of Lemma~\ref{lem:s-petal} at the petals. By \inp{F1}, \inp{F2}, Lemma~\ref{lem:s-petal} and Lemma~\ref{lem:s-colours} the following happens with conditional probability at least \(c_1\): open paths along the first and the third curve join \(P\) to \(P_1^{\mathrm{out}}\) and \(P'\) to \(P_3^{\mathrm{out}}\), and dual paths along all other curves reach the petals at their ends.

Suppose that these paths exist. If \(\mathcal J\) occurs, then \(P\) and \(P'\) are joined, through \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\). Suppose that \(\mathcal J\) does not occur. Then a dual path in \(\mathsf F\) joins \(\Gamma_2\) to \(\Gamma_0\) through the switch. For every primal petal \(Q\ne P'\) there is now a dual path in \(\mathsf F\) between the two dual petals next to \(Q\), and it cuts off a part \(\mathsf F_Q\) of \(\mathsf F\) that has \(Q\) on its boundary and no other primal petal. An open path that starts at \(P\) stays in \(\mathsf F_P\). By the wirings of \(\xi\) it can continue at petals \(Q\) that are wired to \(P\) in \(\xi\). Then \(Q\ne P'\), and it stays in \(\mathsf F_Q\). The inner vertices of dual petals are not wired. So \(P'\) is not reached, and \(\mathcal Q\) does not occur. Hence \(\one_{\mathcal Q}=\one_{\mathcal J}\). If \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) were joined outside \(\mathsf F^{\mathrm{in}}\), then \(\mathcal Q\) would occur whatever the bonds in \(\mathsf F^{\mathrm{in}}\) are, but \(\mathcal J^c\) has positive probability. For inner flower domains and \(z=v\) the same construction is made inside \(\Lambda_n(v)\setminus\Lambda_{2\varrho}(v)\).

(b) Let \(r_0\) be a large constant, which depends on \(q\) and \(\min(\delta,\frac12)\). By the definition of a boosting pair and \inp{F2} we may assume that \(\zeta=\xi\) is coherent and \(\zeta'=\xi^+\) as in Lemma~\ref{lem:p-boost}.

\emph{Bounded \(n\)}, that is \(r_0\le n\le4r_0\). By \eqref{eq:p-boost}, Lemma~\ref{lem:p-cov} and (a) it is enough to show that
\begin{equation*}
 \Cov\bigl(\one_{\{\omega_v=1\}},\one_{\mathcal J}\bigm|\text{bonds outside }\mathsf F^{\mathrm{in}}\bigr)\ge c_1
\end{equation*}
on the event of (a). The domain \(\mathsf F^{\mathrm{in}}\) contains \(v\) and has a bounded number of bonds. Both functions are nondecreasing. So by Lemma~\ref{lem:p-cov} this covariance is at least the mean of the conditional covariance given all bonds of \(\mathsf F^{\mathrm{in}}\) except \(v\). There are two disjoint simple paths in \(\mathsf F^{\mathrm{in}}\) from the two ends of \(v\) to \(P_1^{\mathrm{in}}\) and to \(P_3^{\mathrm{in}}\). If their bonds are open and all other bonds of \(\mathsf F^{\mathrm{in}}\) except \(v\) are closed, then \(\one_{\mathcal J}=\one_{\{\omega_v=1\}}\), and the conditional covariance is \(p_v(1-p_v)\), where \(p_v\) is a conditional probability of a single bond. This configuration has a conditional probability that is bounded below.

\emph{Large \(n\).} Apply Theorem~\ref{thm:coupling}(iii) inwards from \(\Lambda_n(v)\) to \(\Lambda_{r_0}(v)\). With probability at least \(c_1\,\mx(r_0,n)\ge c_1'\,\mx(1,n)\) the procedure stops with a boosting pair on a \(\frac12\)-well-separated inner flower domain on \(\Lambda_{r_0}(v)\). Then the first case applies. The coupling is increasing, so the other cases contribute at least zero.

(c) \emph{First case}, \(10s\le R\le100K_0s\). Again let \(\zeta=\xi\) and \(\zeta'=\xi^+\). By \eqref{eq:p-boost}, Lemma~\ref{lem:p-cov} and (a) with \(z=v\) and \(n=s\), the difference is at least \(c_1\) times the mean of \(\Cov(\one_{\{\omega_v=1\}},\one_{\mathcal J}\mid\text{bonds outside }\mathsf F^{\mathrm{in}})\) on the event of (a). Given the bonds outside \(\mathsf F^{\mathrm{in}}\), the law in \(\mathsf F^{\mathrm{in}}\) has a coherent boundary condition in which \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are not wired. By the upper bound in \eqref{eq:p-boost} and by (b) with \(n=\varrho\) the covariance is at least \(c_1\,\mx(1,\varrho)\ge c_1'\,\mx(1,R)\).

\emph{Second case}, \(R>100K_0s\). Apply Theorem~\ref{thm:coupling}(ii) outwards from \(\Lambda_s(w)\) to \(\Lambda_N(w)\), \(N=\lfloor R/20\rfloor\). With probability at least \(c_1\,\mx(s,N)\) the procedure stops with a boosting pair on a \(\frac12\)-well-separated outer flower domain on \(\Lambda_N(w)\), and \(v\) is not yet revealed. Then the first case applies with \(N\) in place of \(s\).
\end{proof}

\subsection{Pockets}\label{ssec:p-pockets}

In this subsection we follow strands and describe what they leave unvisited. The result is used in Section~\ref{ssec:p-lower} and in Appendix~\ref{app:coupling}. So it is stated in a general form. It holds for every configuration and does not depend on \(q\).

A \emph{side} \([x,f]\) of a tile joins a primal corner \(x\) of the tile to a dual corner \(f\). Each side is crossed by exactly one strand of a configuration, in its middle. For a set \(O\) of tiles and a set \(X\) of vertices of the primal lattice let the \emph{region} \(|O|\) relative to \(X\) be the interior of the union of the tiles of \(O\), together with small open discs about the primal corners of these tiles that are not in \(X\). So two tiles of \(O\) are connected in \(|O|\) if they have a common side or a common primal corner outside \(X\).

\paragraph{Setting.} Let \(\omega\) be a configuration, \(\Lambda\) a box, \(\mathsf F_0\) a set of tiles that contains all tiles outside \(\Lambda\), and \(X_0\) a finite nonempty set of vertices. Let \(|\mathsf F_0|\) be the region relative to \(X_0\) and \(\mathsf K\) its complement. We suppose that
\begin{enumerate}
\item[\inp{Z1}] \(|\mathsf F_0|\) and \(\mathsf K\) are connected, and \(X_0\subset\mathsf K\subset\Lambda\);
\item[\inp{Z2}] every tile outside \(\mathsf F_0\) that has a common primal corner \(y\notin X_0\) with a tile of \(\mathsf F_0\) is closed in \(\omega\).
\end{enumerate}
If \(x\in X_0\) and the side \([x,f]\) lies between a tile of \(\mathsf F_0\) and a tile outside \(\mathsf F_0\), then a strand of \(\omega\) starts at this side into \(\mathsf F_0\). Follow all these strands in \(\Lambda\) until they arrive at another side of this kind (\emph{returning} strands) or leave \(\Lambda\) (\emph{crossing} strands). At a vertex \(y\notin X_0\) on the boundary of \(\mathsf K\) a strand that has \(y\) on its primal bank turns around \(y\): it passes the tiles outside \(\mathsf F_0\) at \(y\) on the side of \(y\), because they are closed, and we draw it there inside the small disc about \(y\). So all followed strands run in \(|\mathsf F_0|\).

Let \(\cX\) consist of \(X_0\) and of the vertices on the primal banks of the followed strands. Let \(\cY\) consist of the faces on their dual banks and of all dual faces that are corners of tiles outside \(\mathsf F_0\). The visited open bonds join all vertices of \(\cX\) to \(X_0\subset\mathsf K\), and the visited dual bonds join all faces of \(\cY\) to faces in \(\mathsf K\). Call two tiles of \(\mathsf F_0\) that are not visited \emph{neighbours} if they have a common primal corner that is not in \(\cX\). This divides them into classes. The tiles outside \(\Lambda\) lie in one class, because each of them has a corner outside \(\Lambda\), and \(\cX\subset\Lambda\). This class is called \(\mathsf F\), and the other classes are called \emph{pockets}. From now on the regions \(|O|\) are taken relative to \(\cX\).

\begin{lemma}[Pockets]\label{lem:p-pockets}
Let \(O\) be \(\mathsf F\) or a pocket.
\begin{enumerate}
\item[\textup{(a)}] \(|O|\) and its complement are connected.
\item[\textup{(b)}] Let \([x,f]\) be a side on the boundary of \(|O|\) that is not the end of a crossing strand. Then either \(x\in\cX\) and \(f\notin\cY\) (a \emph{primal} side), or \(x\notin\cX\) and \(f\in\cY\) (a \emph{dual} side). So the boundary of a pocket has one colour, and the boundary of \(|\mathsf F|\) changes its colour exactly at the ends of the crossing strands.
\item[\textup{(c)}] All vertices of \(\cX\) on one primal piece of the boundary of \(|O|\) are joined to each other by visited open bonds.
\item[\textup{(c\('\))}] All faces on one dual piece of the boundary of \(|O|\) are joined to each other by dual bonds of tiles that are visited or outside \(\mathsf F_0\).
\item[\textup{(d)}] If \(y\notin\cX\) is a corner of a tile of \(O\), then all tiles at \(y\) that are not in \(O\) are visited or outside \(\mathsf F_0\), and they are closed in \(\omega\).
\end{enumerate}
\end{lemma}

\begin{proof}
(d) A tile at \(y\) that is unvisited and in \(\mathsf F_0\) is in \(O\). A tile outside \(\mathsf F_0\) is closed by \inp{Z2}, since \(y\notin X_0\). If a visited tile is open, both its primal corners lie on the primal bank of the strand that visits it, so \(y\) is not one of them.

(a) \(|O|\) is connected by the definition of a class. Each visited tile has a corner in \(\cX\), and the visited open bonds join the vertices of \(\cX\) to \(X_0\subset\mathsf K\). So the union \(\mathsf V\) of \(\mathsf K\) and of the visited tiles, without the small discs about vertices outside \(\cX\), is connected. It does not meet \(|O|\). Let \(\mathsf Z\) be a component of the complement of \(|O|\). On the boundary of \(\mathsf Z\) lies a part of a side \([x,f]\) of a tile of \(O\). If \(x\in\cX\), then \(x\) lies in \(\mathsf Z\) and in \(\mathsf V\). If \(x\notin\cX\), then by (d) the tile on the other side of \([x,f]\) belongs to \(\mathsf V\), up to small discs. In both cases \(\mathsf Z\) meets \(\mathsf V\), so \(\mathsf Z\) contains \(\mathsf V\). Hence there is only one component.

(b) Let \(t\in O\) and \(t'\notin O\) be the tiles at the side, and \(\sigma\) the strand of \(\omega\) that crosses it. The strand \(\sigma\) is not followed there, since otherwise \(t\) would be visited. If \(x\notin\cX\), then by (d) \(t'\) is outside \(\mathsf F_0\), or it is visited and closed. Both dual corners of a visited closed tile lie on the dual bank of the strand that visits it. So \(f\in\cY\) in both cases.

Let \(x\in\cX\), and suppose that \(f\in\cY\). Follow \(\sigma\) from the side in both directions, in \(\Lambda\) and with the same rule at the vertices \(y\notin X_0\). It does not arrive at a side where a followed strand starts. So we get a curve \(\gamma\) in \(|\mathsf F_0|\) that is closed or has both ends on the boundary of \(\Lambda\), and \(\mathsf K\) lies on one side of \(\gamma\) in \(\Lambda\). A strand crosses neither open bonds nor open dual bonds. So \(x\) and \(f\), which are joined to \(\mathsf K\) by such bonds or lie in \(\mathsf K\), lie on the same side of \(\gamma\) as \(\mathsf K\). But \(\gamma\) crosses the segment \([x,f]\) exactly once, or ends on it if this side is on the boundary of \(\Lambda\). So \(x\) and \(f\) lie on different sides of \(\gamma\). This is a contradiction.

Two consecutive sides on the boundary have a common corner \(x\) or \(f\), and if they are separated by an arc of a small circle about \(y\), then \(y\) is a corner of both, and both are dual. So they have the same colour, unless one of them is the end of a crossing strand. There \(x\in\cX\) and \(f\in\cY\), and the next side with the corner \(x\) is primal, the next one with the corner \(f\) is dual. By (a) the boundary is one closed curve.

(c) Let \([x,f]\) and \([x',f]\) be consecutive primal sides with the common face \(f\). (If the common corner is a vertex, there is nothing to show.) Since \(f\notin\cY\), no followed strand crosses these two sides. There are paths \(\gamma,\gamma'\) of visited open bonds from \(x\) and \(x'\) to vertices \(x_0,x_0'\in X_0\), and we may assume that they meet \(X_0\) only at their ends. If \(\gamma\) and \(\gamma'\) have a common vertex, then \(x\) and \(x'\) are joined. Otherwise \(\gamma,\gamma'\), the two sides and a curve in \(\mathsf K\) from \(x_0\) to \(x_0'\) form a simple closed curve \(\mathsf c\) in \(\Lambda\). No followed strand crosses \(\mathsf c\). Let \(\mathsf B\) be the side of \(\mathsf c\) that does not contain the tiles outside \(\Lambda\). The strand that starts next to \(x_0\) in \(\mathsf B\) stays in \(\mathsf B\), so it is returning. When it starts it has its primal bank on one side, and when it comes back to the boundary of \(\mathsf K\) it has it on the other side. So it ends next to a vertex \(x_1\ne x_0\) that lies further on along the part of the boundary of \(\mathsf K\) that leads in \(\mathsf B\) from \(x_0\) to \(x_0'\), and \(x_0\) is joined to \(x_1\) by visited open bonds. If \(x_1\ne x_0'\), we do the same with the strand that starts on the other side of \(x_1\). It cannot cross the first one, so it ends again further on. After finitely many steps we arrive at \(x_0'\). So \(x\) and \(x'\) are joined.

(c\('\)) Two consecutive dual sides have a common face, or they are \([y,f]\) and \([y,f']\) with \(y\notin\cX\). In the second case the tiles between them at \(y\) are not in \(O\). By (d) they are visited or outside \(\mathsf F_0\), and closed. So their dual bonds join \(f\) to \(f'\).
\end{proof}

\paragraph{Explored flower domains.} We apply this to the exploration of Section~\ref{ssec:s-flower}. Let \(\Lambda=\Lambda_{2n}(w)\), let \(\mathsf F_0\) be the set of the tiles outside \(\Lambda_n(w)\), \(X_0=\partial\Lambda_n(w)\) the set of the vertices on the boundary of \(\Lambda_n(w)\), and \(\mathsf K\) the union of the tiles in \(\Lambda_n(w)\). Every common primal corner of a tile in \(\mathsf F_0\) and a tile outside \(\mathsf F_0\) is in \(X_0\), so \inp{Z1} and \inp{Z2} hold. Let \(\mathcal R\) be the set of the tiles in \(\Lambda_n(w)\) and of all visited tiles. If there is a crossing strand, then the class \(\mathsf F\) is the outer flower domain on \(\Lambda_{2n}(w)\) explored from \(\Lambda_n(w)\), its petals are the pieces of one colour in Lemma~\ref{lem:p-pockets}(b), and all other tiles that are not in \(\mathcal R\) belong to pockets. So two parts of the unvisited set that touch each other only in a vertex of a primal petal are counted as different parts.

\begin{lemma}[What is not revealed]\label{lem:p-unrevealed}
Given the states of the tiles in \(\mathcal R\), the bonds in \(\mathsf F\) and in the different pockets are independent. The law in \(\mathsf F\) is \(\phi_{\mathsf F}^\zeta\), with the condition \(\zeta\) that is induced by the revealed bonds. This condition is coherent. The law in a pocket with a dual boundary has the free boundary condition, and the law in a pocket with a primal boundary has the wired one. So the laws in the pockets do not change if tiles in \(\Lambda_n(w)\) are changed.
\end{lemma}

\begin{proof}
Let \(O\) be a pocket.

Suppose that the boundary of \(O\) is dual. Then no corner \(x\) of a tile of \(O\) is in \(\cX\). Otherwise \(x\) would be a corner of a tile of \(\mathcal R\) too, and there would be a primal side at \(x\). So by Lemma~\ref{lem:p-pockets}(d) all bonds of \(\mathcal R\) at the vertices of \(O\) are closed, and all other bonds at these vertices belong to \(O\). So the law of the bonds in \(O\) has the free boundary condition.

Suppose that the boundary of \(O\) is primal. Then all vertices that belong to a tile of \(O\) and to a tile outside \(O\) are in \(\cX\), by (d) and (b). By (c) they are joined to each other by visited open bonds. So the law of the bonds in \(O\) has the wired boundary condition.

In both cases the bonds in \(O\) are independent of all others, given the revealed ones. The class \(\mathsf F\) remains. By (c) the vertices of a primal petal are wired, and by (d) an inner vertex of a dual petal is not wired to another vertex.
\end{proof}

\subsection{The lower bound}\label{ssec:p-lower}

Let \(1<q<4\) and \(|v-w|=R\). Write \(f=\bar\kappa_w\), see Lemma~\ref{lem:s-kappabar}. By \eqref{eq:s-pairkappa}
\begin{equation}\label{eq:p-f}
 \Ez[U_+(v)U_-(w)]=\EE[\omega_v\omega_w]+2\eta\tan\lambda\;\EE[\omega_vf].
\end{equation}
Both terms are nonnegative, and \(\EE\,\omega_v=0\). So it is enough to prove
\begin{equation}\label{eq:p-goal}
 \Cov(\omega_v,f)\ge c_0\,\mx(1,R)\,\AS(1,R).
\end{equation}

\paragraph{Bounded \(R\).} We show that \(\EE[\omega_vf]>0\) for each pair \(v\ne w\). This is enough, because there are finitely many pairs up to translation. In the primal lattice without the bond \(w\) choose disjoint simple paths, one from \(\{p,p'\}\) to one end of \(v\) and one from the other end of \(v\) to a large circuit around \(v\) and \(w\), such that neither path uses \(v\) and the second one avoids \(p\) and \(p'\). Suppose that the bonds on the two paths and on the circuit are open, and that all other bonds inside the circuit, except \(v\) and \(w\), are closed. This has positive probability. If \(v\) is closed, then the clusters of \(p\) and of \(p'\) contain no circuit around \(d\). If \(v\) is open, one of them does. So \(k_w=\pm1\) according to the state of \(v\), whatever the other bonds are. By Lemma~\ref{lem:p-cov} the covariance of \(\omega_v\) and \(f\) is at least the mean of their conditional covariance given all bonds except \(v\) and \(w\), and this is positive on the event above.

\paragraph{Scales.} Let \(R\) be large, \(s_0\) a large constant and \(s_i=100^is_0\). Let \(\mathcal R_i\) be the set of the tiles in \(\Lambda_{s_i}(w)\) and of all tiles that are visited by those pieces of loops in \(\Lambda_{2s_i}(w)\setminus\Lambda_{s_i}(w)\) that have an end on \(\partial\Lambda_{s_i}(w)\). We also write \(\mathcal R_i\) for the information that is given by the states of these tiles. It is obtained by an exploration, \(\mathcal R_i\subset\Lambda_{2s_i}(w)\), and \(\mathcal R_i\subset\mathcal R_{i+1}\). Let \(I\) be the largest number with \(20s_I\le R\). Let \(f_i=\EE[f\mid\mathcal R_i]\) and \(g_i=\EE[\omega_v\mid\mathcal R_i]\). By Lemma~\ref{lem:p-cov}, applied to an exploration that passes through \(\mathcal R_0,\mathcal R_1,\dots,\mathcal R_I\),
\begin{equation}\label{eq:p-sum}
 \Cov(\omega_v,f)\ge\sum_{0\le i<I}T_i,\qquad T_i=\EE\bigl[\Cov(g_{i+1},f_{i+1}\mid\mathcal R_i)\bigr]\ge0 .
\end{equation}
Indeed the total covariance is the sum of the mean covariances of the increments and of the covariances before the first and after the last time, and all of them are nonnegative. We show
\begin{equation}\label{eq:p-Ti}
 T_i\ge c_0\,\pi_2(1,s_i)\,\mx(s_i,R)\,\mx(1,R)\qquad(0\le i<I),
\end{equation}
with \(c_0\) independent of \(i\) and \(R\). Each term of \eqref{eq:s-AS} with \(t=1\) is comparable to one of the numbers \(\pi_2(1,s_i)\,\mx(s_i,R)\), \(0\le i<I\), and each \(i\) belongs to a bounded number of terms. So \eqref{eq:p-sum} and \eqref{eq:p-Ti} give \eqref{eq:p-goal}.

\paragraph{The good event at scale \(s_i\).} Write \(s=s_i\). Let \(\mathcal A\) be the event that a strand that leaves the tile \(w\) through one of its sides reaches \(\partial\Lambda_{2s}(w)\) before it returns to this tile. Its banks are then an open path that starts at \(p\) or \(p'\) and a dual path that starts at \(d\) or \(d'\), and neither uses \(w\). We call them the open and the dual arm of \(w\). By \inp{F3} with a fixed inner radius and a change of finitely many bonds near \(w\), with probability at least \(c_0\,\pi_2(1,s)\) an open path from \(p\) or \(p'\) and a dual path from \(d\) or \(d'\) reach \(\partial\Lambda_{2s}(w)\) and do not use \(w\). Then \(\mathcal A\) occurs, because the strand that leaves \(w\) through the side between the two starting points cannot cross these paths. So \(\PP(\mathcal A)\ge c_0\,\pi_2(1,s)\).

On \(\mathcal A\) a strand that leaves \(w\) reaches \(\partial\Lambda_s(w)\). This event depends on the tiles in \(\Lambda_s(w)\) only, and its probability is at most \(C\pi_2(1,s)\le C'\,\PP(\mathcal A)\). Moreover, on \(\mathcal A\) the outer flower domain \(\mathsf F_i\) on \(\Lambda_{2s}(w)\), explored from \(\Lambda_s(w)\), exists. So by \eqref{eq:s-flower} with \(\epsilon=1/(2C')\) there is \(\delta_1>0\), which depends on \(q\) only, such that the event \(\mathcal G_i\) that \(\mathcal A\) occurs and \(\mathsf F_i\) is \(\delta_1\)-well-separated has probability at least \(\frac12\PP(\mathcal A)\). Hence
\begin{equation}\label{eq:p-Gi}
 \PP(\mathcal G_i)\ge c_0\,\pi_2(1,s_i),\qquad\mathcal G_i\text{ is determined by }\mathcal R_i .
\end{equation}
On \(\mathcal G_i\) the two arms of \(w\) end on two neighbouring petals of \(\mathsf F_i\), a primal petal \(\Gamma_+\) and a dual petal \(\Gamma_-\).

\paragraph{The next scale.} Fix \(\mathcal R_i\) with \(\mathcal G_i\). Write \(s=s_i\) and \(s'=s_{i+1}=100s\). Let \(z_0\) be the vertex at distance \(10s\), in the maximum norm of the primal lattice, from the centre of the boxes \(\Lambda_r(w)\) on an axis of the primal lattice. Then \(\Lambda_{3s}(z_0)\) lies in \(\Lambda_{s'}(w)\) and does not meet \(\Lambda_{2s}(w)\). Consider the switch \(\mathsf F^{\mathrm{in}}\) between \(\Lambda_s(z_0)\) and \(\Lambda_{2s}(z_0)\). Let \(\mathcal S\) be the event that (Figure~\ref{fig:p-scale})
\begin{enumerate}
\item[(i)] the switch exists;
\item[(ii)] in \(\mathsf F_i\cap\mathsf F^{\mathrm{out}}\cap\Lambda_{s'}(w)\) an open path joins \(P_1^{\mathrm{out}}\) to \(\Gamma_+\), and a dual path joins \(P_2^{\mathrm{out}}\) to \(\Gamma_-\);
\item[(iii)] \(P_1^{\mathrm{out}},P_3^{\mathrm{out}}\) are joined to \(\partial\Lambda_{2s'}(w)\) by open paths and \(P_2^{\mathrm{out}},P_4^{\mathrm{out}}\) by dual paths, in \(\mathsf F^{\mathrm{out}}\cap\Lambda_{2s'}(w)\) and outside \(\Lambda_{2s}(w)\), such that these four paths cross \(\Lambda_{2s'}(w)\setminus\Lambda_{s'/2}(w)\) in four fixed disjoint sectors;
\item[(iv)] the outer flower domain \(\mathsf F_{i+1}\) on \(\Lambda_{2s'}(w)\), explored from \(\Lambda_{s'}(w)\), is \(\delta_2\)-well-separated.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.5,line width=0.8pt]
\draw[gray!80,line width=0.6pt] (-6.4,-5.2) rectangle (8.4,5.2);
\node[font=\footnotesize,gray!60!black] at (-4.7,-4.7) {\(\partial\Lambda_{2s'}(w)\)};
\draw[gray!80,line width=0.6pt] (-3.6,-1.2) rectangle (-1.2,1.2);
\fill (-2.4,0) circle (2.2pt) node[left=1pt,font=\small] {\(w\)};
\draw[ink] (-2.4,0) -- (-1.2,0.45);
\draw[dualc,dashed] (-2.4,0) -- (-1.2,-0.45);
\node[ink,font=\footnotesize] at (-0.75,0.95) {\(\Gamma_+\)};
\node[dualc,font=\footnotesize] at (-0.75,-0.95) {\(\Gamma_-\)};
\draw[gray!80,line width=0.6pt] (2.6,-1) rectangle (4.6,1);
\node[font=\small] at (3.6,0) {\(\mathsf F^{\mathrm{in}}\)};
\draw[ink] (3.6,1) -- (3.6,5.2);
\draw[ink] (3.6,-1) -- (3.6,-5.2);
\draw[dualc,dashed] (4.6,0) -- (8.4,0);
\draw[ink] (3.6,2.2) .. controls (1.2,2.4) and (0,1.4) .. (-1.2,0.45);
\draw[dualc,dashed] (2.6,0) .. controls (1.2,0) and (0.6,-0.4) .. (-0.2,-0.5) -- (-1.2,-0.45);
\draw[dualc,dashed] (0.6,-0.35) .. controls (0,-2.6) and (-3,-2.4) .. (-4.6,-1.8) -- (-6.4,-1.4);
\node[ink,font=\footnotesize] at (4.15,4.6) {\(Q_1\)};
\node[ink,font=\footnotesize] at (4.15,-4.6) {\(Q_3\)};
\node[dualc,font=\footnotesize] at (7.7,0.5) {\(Q_4\)};
\node[dualc,font=\footnotesize] at (-5.7,-0.95) {\(Q_2\)};
\end{tikzpicture}
\caption{The event \(\mathcal S\). Open paths are solid, dual paths are dashed. The bonds in the switch \(\mathsf F^{\mathrm{in}}\) decide whether the two open paths that end at \(Q_1\) and \(Q_3\) are joined.}
\label{fig:p-scale}
\end{figure}

\emph{The conditional probability of \(\mathcal S\) given \(\mathcal R_i\) is at least \(c_0\), for a suitable \(\delta_2>0\) that depends on \(q\) only.} The switch exists with probability at least \(c_0\). Given the switch, use tubes for (ii) and (iii), and at the petals the sets of Lemma~\ref{lem:s-petal}. The four curves from the petals \(P_j^{\mathrm{out}}\) to the outside are disjoint, and \(\Lambda_{2s}(w)\) lies in the sector between the first and the second one. In this sector, and inside \(\Lambda_{s'}(w)\), two disjoint curves join \(\Gamma_+\) to the first and \(\Gamma_-\) to the second curve, whatever the position of the two petals on \(\partial\Lambda_{2s}(w)\) is, since one can go around \(\Lambda_{2s}(w)\) on both sides. By \inp{F1}, \inp{F2} and Lemma~\ref{lem:s-colours}, (ii) and (iii) hold with probability at least \(c_0\). Then \(\mathsf F_{i+1}\) exists. By \eqref{eq:s-flower}, given all tiles in \(\Lambda_{s'}(w)\), it exists and is not \(\delta_2\)-well-separated with probability at most \(\epsilon(\delta_2)\). This is less than half of the bound for (i) to (iii) if \(\delta_2\) is small.

\paragraph{The intermediate information.} Let \(\mathcal U\) be the information that is given by the tiles in \(\mathcal R_{i+1}\setminus\mathsf F^{\mathrm{in}}\) if the switch exists, and by \(\mathcal R_{i+1}\) otherwise. It is obtained by an exploration that starts with \(\mathcal R_i\): reveal the tiles of \(\Lambda_{s'}(w)\) outside \(\Lambda_{2s}(z_0)\) and those visited by the pieces of loops in \(\Lambda_{2s'}(w)\setminus\Lambda_{s'}(w)\) with an end on \(\partial\Lambda_{s'}(w)\), then the switch from its intermediate square inwards and outwards, and then all other tiles of \(\Lambda_{2s}(z_0)\setminus\mathsf F^{\mathrm{in}}\). If the tiles of \(\mathsf F^{\mathrm{in}}\) are revealed afterwards, one obtains \(\mathcal R_{i+1}\). The set \(\mathcal R_{i+1}\) does not depend on the states of the tiles in \(\Lambda_{s'}(w)\).

The event \(\mathcal S\) is not determined by \(\mathcal U\), because the paths in (iii) may use tiles of the annulus that are not in \(\mathcal R_{i+1}\). We replace it by a larger event that is. Let \(\mathcal S'\) be the event that
\begin{enumerate}
\item[(a)] the switch exists, \(\mathsf F_{i+1}\) exists and is \(\delta_2\)-well-separated;
\item[(b)] \(P_1^{\mathrm{out}}\) is joined to \(\Gamma_+\) by open bonds, and \(P_2^{\mathrm{out}}\) to \(\Gamma_-\) by dual bonds, of tiles in \(\mathcal R_{i+1}\setminus(\mathcal R_i\cup\mathsf F^{\mathrm{in}})\);
\item[(c)] for \(j=1,\dots,4\) the petal \(P_j^{\mathrm{out}}\) is joined to a petal \(Q_j\) of \(\mathsf F_{i+1}\) by bonds of tiles in \(\mathcal R_{i+1}\setminus(\Lambda_{2s}(w)\cup\mathsf F^{\mathrm{in}})\), open bonds for \(j\) odd and dual bonds for \(j\) even;
\item[(d)] \(Q_1,Q_2,Q_3,Q_4\) are different and in this cyclic order.
\end{enumerate}
All tiles that occur here are revealed in \(\mathcal U\): \(\mathsf F_{i+1}\) depends only on tiles outside \(\Lambda_{s'}(w)\supset\mathsf F^{\mathrm{in}}\), and the existence of the switch and the set \(\mathsf F^{\mathrm{in}}\) are found from outside of \(\mathsf F^{\mathrm{in}}\). So \(\mathcal S'\) is determined by \(\mathcal U\).

\begin{lemma}\label{lem:p-follow}
Let \(\mathsf A=\Lambda_{2s'}(w)\setminus\Lambda_{s'}(w)\) be the set of the tiles between the two squares.
\begin{enumerate}
\item[\textup{(i)}] If two vertices on the inner boundary curve of \(\mathsf A\) are joined by an open path in \(\mathsf A\), then they are joined by open bonds of \(\mathcal R_{i+1}\) in \(\mathsf A\).
\item[\textup{(ii)}] Suppose that \(\mathsf F_{i+1}\) exists. If a vertex \(y\) on the inner curve is joined to \(\partial\Lambda_{2s'}(w)\) by an open path in \(\mathsf A\), then \(y\) is joined to a primal petal of \(\mathsf F_{i+1}\) by open bonds of \(\mathcal R_{i+1}\) in \(\mathsf A\).
\end{enumerate}
The same holds for dual paths, with faces in place of vertices and dual petals.
\end{lemma}

\begin{proof}
On the inner curve primal vertices and dual faces alternate, and between each two neighbours \(x,f\) one strand of \(\mathsf A\) starts. These are the strands that are followed for \(\mathcal R_{i+1}\). A strand that starts between \(x\) and \(f\) has \(x\) and \(f\) on its two banks. It is \emph{returning} if it ends on the inner curve, and \emph{crossing} if it ends on \(\partial\Lambda_{2s'}(w)\). The open bonds of the tiles that it visits join all vertices on its primal bank, and the dual ones all faces on its dual bank. So if a returning strand starts next to the vertex \(x\) and ends next to the vertex \(x'\), then \(x\) and \(x'\) are joined by open bonds of \(\mathcal R_{i+1}\) in \(\mathsf A\). If the strand is crossing, then \(x\) is joined in this way to a primal petal of \(\mathsf F_{i+1}\), the one that has the end of the strand as an end point. The domain \(\mathsf F_{i+1}\) exists if and only if there is a crossing strand.

(i) Let \(x\ne y\) be vertices on the inner curve that are joined by an open path \(\gamma\) in \(\mathsf A\). We may assume that \(\gamma\) visits the inner curve only at \(x\) and \(y\). Then \(\gamma\) and one of the two arcs of the inner curve between \(x\) and \(y\) surround a region of \(\mathsf A\). Let this be the arc that follows \(x\) in clockwise order. (Otherwise exchange the two orientations.) The strand that starts next to \(x\) on this arc runs in the region, because it does not cross \(\gamma\). So it ends on the arc. When it leaves the inner curve it has its primal bank on the counterclockwise side, and when it comes back it has it on the clockwise side. So it ends next to a vertex \(x_1\) of the arc that is different from \(x\) and lies further on in clockwise order, and \(x\) is joined to \(x_1\) by open bonds of \(\mathcal R_{i+1}\). If \(x_1\ne y\), we do the same with \(x_1\). The next strand cannot cross the first one, so it ends again further on. After finitely many steps we arrive at \(y\).

(ii) Let \(\gamma\) be the open path. Cut \(\mathsf A\) along \(\gamma\). We may assume that \(\gamma\) visits the inner curve only at \(y\), since by (i) we may replace \(y\) by the last point of \(\gamma\) on this curve. Start at \(x_0=y\) and follow, as in (i), the strand that starts next to \(x_0\) on the clockwise side. If it is crossing, we are done. If it is returning, it ends next to a vertex \(x_1\) further on in clockwise order, since it does not cross \(\gamma\), and we continue with \(x_1\). If no crossing strand is found, the sequence \(x_0,x_1,\dots\) arrives at \(y\) again after one turn. But then all strands that start on the inner curve lie under the returning strands of this sequence, so there is no crossing strand. This is a contradiction.
\end{proof}

\paragraph{Claim: \(\mathcal S\subset\mathcal S'\).} So \(\PP(\mathcal S'\mid\mathcal R_i)\ge c_0\) on \(\mathcal G_i\). Suppose \(\mathcal S\). Then (a) holds. (b) follows from (ii) in the definition of \(\mathcal S\), because all tiles of \(\Lambda_{s'}(w)\) belong to \(\mathcal R_{i+1}\). Let \(\gamma_j\) be the path in (iii) that starts at \(P_j^{\mathrm{out}}\), and let \(y_j\) be its last point on the inner curve of \(\mathsf A\). The parts of \(\gamma_j\) in \(\Lambda_{s'}(w)\) consist of bonds of \(\mathcal R_{i+1}\), and the excursions into \(\mathsf A\) between two points of the inner curve can be replaced by Lemma~\ref{lem:p-follow}(i). So \(P_j^{\mathrm{out}}\) is joined to \(y_j\) by bonds of \(\mathcal R_{i+1}\setminus(\Lambda_{2s}(w)\cup\mathsf F^{\mathrm{in}})\) of the right colour. The last part \(\gamma_j'\) of \(\gamma_j\) joins \(y_j\) to \(\partial\Lambda_{2s'}(w)\) in \(\mathsf A\). By Lemma~\ref{lem:p-follow}(ii) \(y_j\) is joined in \(\mathcal R_{i+1}\cap\mathsf A\) to a petal \(Q_j\) of the same colour. This is (c). The vertex \(y_j\) need not lie on \(Q_j\).

Let \(\mathsf K_j\subset\mathsf A\) be the union of \(\gamma_j'\), of the connection from \(y_j\) to \(Q_j\), and of the bonds in \(\mathsf A\) that join the points of \(Q_j\). It is connected by bonds of one colour. \(\mathsf K_1\) and \(\mathsf K_3\) do not meet \(\mathsf K_2\) or \(\mathsf K_4\), because the colours are different. \(\mathsf K_1\) and \(\mathsf K_3\) are disjoint, because \(\gamma_2'\) and \(\gamma_4'\) separate \(\gamma_1'\) from \(\gamma_3'\) in \(\mathsf A\), by the fixed sectors in (iii). In the same way \(\mathsf K_2\) and \(\mathsf K_4\) are disjoint. So \(\mathsf K_1,\dots,\mathsf K_4\) are disjoint connected sets that cross \(\mathsf A\), and they have the same cyclic order at \(\partial\Lambda_{2s'}(w)\) as at the inner curve. This is (d), and the claim is proved.

From now on we use \(\mathcal S'\) only. By Lemma~\ref{lem:p-cov}, applied to the martingales \(g_i,f_i\) with \(\mathcal U_0=\mathcal R_i\), \(\mathcal U_1=\mathcal U\), \(\mathcal U_2=\mathcal R_{i+1}\),
\begin{equation}\label{eq:p-reduce}
 \Cov(g_{i+1},f_{i+1}\mid\mathcal R_i)\ge\EE\bigl[\one_{\mathcal S'}\Cov(g_{i+1},f_{i+1}\mid\mathcal U)\bigm|\mathcal R_i\bigr].
\end{equation}

\paragraph{The influence of the switch.} Suppose \(\mathcal S'\). By Lemma~\ref{lem:p-unrevealed} with \(n=s'\), given \(\mathcal R_{i+1}\) the law of the unrevealed bonds is the product of the law \(\phi^\zeta\) on \(\mathsf F_{i+1}\), with the condition \(\zeta\) that is induced by the revealed bonds, and of the laws in the pockets. The laws in the pockets do not depend on the tiles in \(\mathsf F^{\mathrm{in}}\).

The dual paths \(P_2^{\mathrm{in}}\)--\(P_2^{\mathrm{out}}\)--\(Q_2\) and \(P_4^{\mathrm{in}}\)--\(P_4^{\mathrm{out}}\)--\(Q_4\) of tiles in \(\mathcal R_{i+1}\setminus\mathsf F^{\mathrm{in}}\) divide the complement of \(\mathsf F_{i+1}\cup\mathsf F^{\mathrm{in}}\) into two parts, one with \(P_1^{\mathrm{in}}\) and \(Q_1\), the other one with \(P_3^{\mathrm{in}}\) and \(Q_3\) on its boundary, by (d). So \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are not joined by revealed bonds.

Given \(\mathcal U\), the functions \(g_{i+1},f_{i+1}\) are nondecreasing functions \(G(\varsigma),F(\varsigma)\) of the configuration \(\varsigma\) in \(\mathsf F^{\mathrm{in}}\), and the law of \(\varsigma\) is the marginal of a random-cluster law on \(\mathsf F^{\mathrm{in}}\cup\mathsf F_{i+1}\) and the pockets. We claim that there are constants \(c_1,c_2>0\) such that for \(\varsigma'\le\varsigma\), \(\varsigma\in\mathcal J\), \(\varsigma'\notin\mathcal J\)
\begin{equation}\label{eq:p-FG}
 F(\varsigma)-F(\varsigma')\ge c_1,\qquad G(\varsigma)-G(\varsigma')\ge c_2\,\Delta_i,\qquad\Delta_i:=\mx(s_i,R)\,\mx(1,R).
\end{equation}
Suppose that this holds. Then \(F-c_1\one_{\mathcal J}\) and \(G-c_2\Delta_i\one_{\mathcal J}\) are nondecreasing: compare \(\varsigma'\le\varsigma\), both in \(\mathcal J\), both not in \(\mathcal J\), or \(\varsigma'\notin\mathcal J\), \(\varsigma\in\mathcal J\). So by \inp{F2} for the law of \(\varsigma\) given \(\mathcal U\)
\begin{equation*}
 \Cov(G,F\mid\mathcal U)\ge c_1\Cov(G,\one_{\mathcal J}\mid\mathcal U)\ge c_1c_2\,\Delta_i\operatorname{Var}(\one_{\mathcal J}\mid\mathcal U)\ge c_0c_1c_2\,\Delta_i,
\end{equation*}
because \(\mathcal J\) and \(\mathcal J^c\) have conditional probability at least \(c_0\). With \eqref{eq:p-reduce}, \(\PP(\mathcal S'\mid\mathcal R_i)\ge c_0\) on \(\mathcal G_i\), and \eqref{eq:p-Gi} this proves \eqref{eq:p-Ti}.

\begin{proof}[Proof of \eqref{eq:p-FG} for \(F\)]
Given \(\mathcal R_{i+1}\) with the configuration \(\varsigma\) in \(\mathsf F^{\mathrm{in}}\), the law of the other bonds is \(\phi^{\zeta(\varsigma)}\otimes\nu'\), where \(\zeta(\varsigma)\) is the condition on \(\mathsf F_{i+1}\) that is induced by the revealed bonds, and \(\nu'\) is the law in the pockets. We have \(\zeta(\varsigma')\le\zeta(\varsigma)\). Write \(f(\varsigma,\cdot)\) for \(f\) as a function of the bonds in \(\mathsf F_{i+1}\) and in the pockets. By \inp{F2}
\begin{equation*}
 F(\varsigma)-F(\varsigma')=(\phi^{\zeta(\varsigma)}\otimes\nu')[f(\varsigma,\cdot)]-(\phi^{\zeta(\varsigma')}\otimes\nu')[f(\varsigma',\cdot)]\ge(\phi^{\zeta(\varsigma')}\otimes\nu')\bigl[f(\varsigma,\cdot)-f(\varsigma',\cdot)\bigr],
\end{equation*}
and the integrand is nonnegative. Let \(\mathcal H\) be the event that in \(\mathsf F_{i+1}\) there are an open circuit \(\mathsf L\) around \(\Lambda_{4s'}(w)\), an open path from \(Q_3\) to \(\mathsf L\), and a dual path from \(Q_2\) to \(Q_4\) that passes on the side of \(Q_1\). The last condition means the following: together with a curve in the complement of \(\mathsf F_{i+1}\) from \(Q_4\) to \(Q_2\) that separates \(Q_1\) from \(Q_3\) the dual path surrounds \(Q_1\) and not \(Q_3\). By \inp{F1}, \inp{F2}, Lemma~\ref{lem:s-petal} and Lemma~\ref{lem:s-colours}, \(\phi^{\zeta(\varsigma')}[\mathcal H]\ge c_0\). We show that on \(\mathcal H\) we have \(k_w=1\) for \(\varsigma\) and \(k_w=-1\) for \(\varsigma'\), whatever the bonds in the pockets are.

\emph{The case \(\varsigma\in\mathcal J\).} The open arm of \(w\), \(\Gamma_+\), \(P_1^{\mathrm{out}}\), \(P_1^{\mathrm{in}}\), \(P_3^{\mathrm{in}}\), \(P_3^{\mathrm{out}}\), \(Q_3\) and \(\mathsf L\) are joined by open bonds other than \(w\), by (b), (c) and \(\mathcal H\). So the circuit \(\mathsf L\), which surrounds \(d\), lies in the cluster of \(p\) or \(p'\) formed without \(w\). By Lemma~\ref{lem:s-kappabar}(ii), \(k_w=1\).

\emph{The case \(\varsigma'\notin\mathcal J\).} \(P_2^{\mathrm{in}}\) and \(P_4^{\mathrm{in}}\) are joined by dual bonds in \(\mathsf F^{\mathrm{in}}\). So, by (c), a dual path \(\mathsf M\) in the complement of \(\mathsf F_{i+1}\) joins \(Q_2\) to \(Q_4\) through \(P_2^{\mathrm{out}}\), the switch and \(P_4^{\mathrm{out}}\). By (d) it separates \(Q_1\) from \(Q_3\) in this complement. By (b) it is joined by dual bonds to \(\Gamma_-\) and to the dual arm of \(w\). The open connections from \(P_1^{\mathrm{out}}\) to \(Q_1\) and to \(\Gamma_+\) and the open arm of \(w\) do not cross it. Together with the dual path from \(Q_2\) to \(Q_4\) in \(\mathcal H\), \(\mathsf M\) contains a dual circuit \(\mathsf C^*\) that has \(Q_1\) on its inner side and \(\mathsf L\) on its outer side. So the open arm of \(w\) lies inside \(\mathsf C^*\), and \(p\) or \(p'\) is inside. The circuit \(\mathsf C^*\) does not use the dual bond of \(w\), because the bonds in (b), (c), those of the switch and those of \(\mathcal H\) belong to tiles outside \(\mathcal R_i\), and \(w\in\mathcal R_i\). The segment from \(p\) to \(p'\) crosses only the dual bond of \(w\), so \(p\) and \(p'\) are both inside \(\mathsf C^*\), and so are their clusters without \(w\).

Suppose that \(k_w=1\). Then a circuit \(\mathsf C\) of open bonds other than \(w\) that surrounds \(d\) lies in one of these clusters, hence inside \(\mathsf C^*\). As \(\mathsf C\) does not use \(w\), it surrounds \(d'\) too. The dual arm of \(w\) starts at \(d\) or \(d'\) and is joined to \(\mathsf C^*\) by dual bonds other than that of \(w\). These do not cross \(\mathsf C\). So a point of \(\mathsf C^*\), and hence \(\mathsf C^*\), lies inside \(\mathsf C\). This contradicts that \(\mathsf C\) lies inside \(\mathsf C^*\). So \(k_w=-1\).

By Lemma~\ref{lem:s-kappabar}(i), \(f(\varsigma,\cdot)-f(\varsigma',\cdot)\ge2(1-p_c)\) on \(\mathcal H\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:p-FG} for \(G\)]
The vertex \(v\) lies in \(\mathsf F_{i+1}\), so the pockets play no role. The conditions \(\zeta(\varsigma')\le\zeta(\varsigma)\) on \(\mathsf F_{i+1}\) are coherent. In \(\zeta(\varsigma)\) the petals \(Q_1\) and \(Q_3\) are wired together, through the switch, by (c). In \(\zeta(\varsigma')\) they are not, because \(\mathsf M\) separates them in the complement of \(\mathsf F_{i+1}\). So \((\zeta(\varsigma'),\zeta(\varsigma))\) is a boosting pair on the \(\delta_2\)-well-separated outer flower domain \(\mathsf F_{i+1}\) on \(\Lambda_{2s'}(w)\), and \(R\ge20s_I\ge10\cdot2s'\). By Lemma~\ref{lem:p-three}(c)
\begin{equation*}
 G(\varsigma)-G(\varsigma')=2\bigl(\phi^{\zeta(\varsigma)}[\omega_v=1]-\phi^{\zeta(\varsigma')}[\omega_v=1]\bigr)\ge c_0\,\mx(2s',R)\,\mx(1,R)\ge c_2\,\mx(s_i,R)\,\mx(1,R). \qedhere
\end{equation*}
\end{proof}

This proves \eqref{eq:p-Ti}, hence \eqref{eq:p-goal} and Proposition~\ref{prop:p-order}. The sum over the scales is not lost, because the increments of the two martingales \(f_i\) and \(g_i\) are positively correlated at every scale, and the covariance is the sum of these contributions, with one constant for all scales.

\begin{proof}[Proof of Theorem~\ref{thm:compare}\textup{(i)}]
This is the first statement of Proposition~\ref{prop:p-order}.
\end{proof}

\subsection{All products in the plane}\label{ssec:p-products}

\begin{corollary}\label{cor:p-products}
Let \(k\ge2\), let \(v_1,\dots,v_k\) be vertices, not necessarily distinct, \(s_i\in\{1,-1\}\), and \(d_i=\min_{j\ne i}|v_i-v_j|\). Then
\begin{equation*}
 \Bigl|\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C^k\prod_{i=1}^kn(\max(d_i,1)).
\end{equation*}
For every \(R\ge1\) the same holds with \(\min(R,d_i)\) in place of \(d_i\).
\end{corollary}

\begin{proof}
Call \(i\) near if \(d_i<16K_0^2\), otherwise far, and let \(R_i=\lfloor d_i/(4K_0)\rfloor\) for the far points. Their boxes are admissible, because \(K_0R_i+R_j\le\frac14(d_i+d_j)\le\frac12|v_i-v_j|<|v_i-v_j|_\infty\). Put the fields at the near points into \(F_0\); they satisfy \(|U_\pm|\le1\), since \(\eta<1\). At the far points write \(U_-=U_++S'\) and use Proposition~\ref{prop:s-identity}. Lemma~\ref{lem:c-words} gives, for each of the at most \(2^k\) words, the bound \(C^k\prod_{\text{far}}\cost\). As \(\mx(1,r)\le\AS(1,r)\), the sum is at most
\begin{equation*}
 C^k\prod_{\text{far},\,s_i=+}\mx(1,d_i)\prod_{\text{far},\,s_i=-}\AS(1,d_i).
\end{equation*}
The complex conjugate product has the same modulus and the opposite signs. The geometric mean of the two bounds is \(C^k\prod_{\text{far}}(\mx(1,d_i)\,\AS(1,d_i))^{1/2}\), and Proposition~\ref{prop:p-order} applies. For near points \(n(\max(d_i,1))\ge c_0\). For the last statement one uses smaller boxes.
\end{proof}

\section{A large torus against the plane}\label{sec:compare}

In Sections~\ref{ssec:c-law} to~\ref{ssec:c-lower} let \(1\le q<4\). Let \(\TT=(\Z/N_1\Z)\times(\Z/N_2\Z)\) with even \(N_1,N_2\), \(N=\min(N_1,N_2)\) and \(\max(N_1,N_2)\le AN\). In this section constants may depend on \(q\) and \(A\), and \(\EE_{\TT}\) is the expectation for the six-vertex model on all arrow configurations of \(\TT\). For two vertices of \(\TT\) let \(|v-w|\) be their distance on \(\TT\). A box in \(\TT\) is \emph{contractible} if its side is smaller than \(N\).

\subsection{The law of the tiles on a torus}\label{ssec:c-law}

Recall the law \(\PQ\) in \eqref{eq:s-toruslaw}, the average \(\BT\) and the identity \eqref{eq:c-law}. Let \(J\) be the number of non-contractible loops. They are disjoint, so all of them have the same homotopy class up to sign. We compare \(\PQ\) with a random-cluster law on \(\TT\).

Let \(\psi\) be the law on the tile configurations of \(\TT\) that is proportional to \(q^{k}\sqrt q^{\,o}\), where \(o\) is the number of open bonds and \(k\) the number of open clusters on \(\TT\), and let \(\EE_\psi\) be its expectation. Let \(G=1\) if some open cluster contains two non-contractible circuits of independent homotopy classes, and \(G=0\) otherwise. Let \(V\) be the number of primal faces. Then the number of all loops is
\begin{equation}\label{eq:c-euler}
 2k+o-V-2G .
\end{equation}
Indeed a thickened cluster with \(v'\) vertices and \(e'\) open bonds has the Euler characteristic \(v'-e'\). It is a surface of genus zero with \(2-v'+e'\) boundary curves, or of genus one with \(e'-v'\) boundary curves, and the second case occurs for at most one cluster, exactly if \(G=1\). Every loop is a boundary curve of exactly one cluster. This gives \eqref{eq:c-euler}. So \(q^k\sqrt q^{\,o}\) is a constant times \(\sqrt q^{\,\#\text{loops}}\,q^G\), and
\begin{equation}\label{eq:c-density}
 \PQ=\frac{r\,\psi}{\EE_\psi[r]},\qquad r=q^{-G}\Bigl(\frac2{\sqrt q}\Bigr)^J,\qquad\frac1q\le r\le2^J .
\end{equation}

\(\psi\) is a random-cluster measure. In a contractible box its conditional law, given the tiles outside, is a critical random-cluster law with some boundary condition, which may be a non-planar partition. \inp{F1}, \inp{F2}, the statement after \eqref{eq:s-mix} and \eqref{eq:s-circuit} hold for all boundary conditions, by comparison with the free and the wired one. So they hold for \(\psi\) in contractible boxes and annuli. The same is true for Lemma~\ref{lem:s-strands}. In \cite[Appendix~A.1]{PeiN} the clusters that cross an annulus are explored one after the other, and each further one exists with conditional probability at most \(1-c_0\), by comparison with the wired condition \cite[Lemma~A.1]{PeiN}. This gives a geometric tail for the number of strands. It is the only probabilistic input. The tail \(C\ee^{-c_1k\log k}\) in \cite[Lemma~2.2]{PeiN} follows from it by a deterministic subdivision of the annulus into about \(\log k\) levels of smaller annuli, to which the geometric tail is applied one after the other. So this tail holds for \(\psi\) in contractible annuli, conditionally on all tiles outside.

\begin{lemma}\label{lem:c-moments}
\begin{enumerate}
\item[\textup{(a)}] \(\EE_\psi[\Lambda^J]\le C_\Lambda\) for all \(\Lambda\ge1\).
\item[\textup{(b)}] Let \(A(y_i;\sigma_i,2\sigma_i)\), \(i\le m\), be disjoint annuli in contractible boxes, \(\Nst_i\) the numbers of strands that cross them, and \(\mathcal E\) an event. Then \(\EQ\bigl[\Lambda^{\sum_i\Nst_i}\one_{\mathcal E}\bigr]\le C_\Lambda^{m+1}\,\psi(\mathcal E)^{1/2}\) for all \(\Lambda\ge1\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For bounded \(N\) this is trivial. A non-contractible loop has diameter at least \(N/2\). Cover \(\TT\) by a number \(C(A)\) of boxes \(B(y,\sigma)\) with \(\sigma=\lceil N/32\rceil\). Each non-contractible loop meets one of them and leaves \(B(y,2\sigma)\). So \(J\) is at most the sum of the numbers of strands that cross the annuli \(A(y;\sigma,2\sigma)\). Lemma~\ref{lem:s-strands} for \(\psi\) and H\"older's inequality give the claim.

(b) By \eqref{eq:c-density}, H\"older's inequality and (a), the left side is at most
\begin{equation*}
 q\,\bigl(\EE_\psi r^4\bigr)^{1/4}\Bigl(\EE_\psi\Lambda^{4\sum_i\Nst_i}\Bigr)^{1/4}\psi(\mathcal E)^{1/2},\qquad\EE_\psi r^4\le C .
\end{equation*}
By Lemma~\ref{lem:s-strands} for \(\psi\), given the tiles outside one annulus the mean of \(\Lambda^{4\Nst_i}\) is at most \(C_\Lambda\). Condition on one annulus after the other.
\end{proof}

\subsection{The bound for words on a torus}\label{ssec:c-raw}

Words on \(\TT\) are defined as in \eqref{eq:s-word}, with \(\EQ\) and \(\BT\). The letter \(D_\pm^t(w)\) is defined on \(\TT\) by \(\exp(\pm\ii\pi(h(\rho_w^t)-h(p_w)))\), where the height differences are computed in a contractible box that contains \(B(w,2t)\).

\begin{lemma}\label{lem:c-boxes}
Let \(B_i=B(w_i,R_i)\), \(i\le k\), be admissible boxes on \(\TT\) with \(2K_0R_i\le N/8\). Let \(k_i\) be the number of strands that cross \(A(w_i;R_i,2R_i)\). Then \inp{P1} and \inp{P2} of Section~\ref{ssec:p-raw} hold for \(\Pg=\PQ\) and \(\BB=\BT\), with \(Q_i=C^{1+k_i}\). So Lemma~\ref{lem:c-words} holds: if \(R_i\ge2K_0t_{X_i}\), then, with \(F_0\), \(j\) and \(\mathcal C\) as there,
\begin{equation}\label{eq:c-loop}
 \Bigl|\EQ\Bigl[\prod_{X_i=\omega_{v_i}}\omega_{v_i}\;\BT\Bigl(F_0\prod_{X_i\ne\omega_{v_i}}X_i\Bigr)\Bigm|\mathcal C\Bigr]\Bigr|\le2^j\sup|F_0|\prod_{i\le k}C^{1+k_i}\cost_{X_i}(R_i).
\end{equation}
\end{lemma}

\begin{proof}
\inp{P1}: By \eqref{eq:s-toruslaw} the weight of a configuration is \(\sqrt q\) to the number of the loops inside \(B_i\), times a function of the tiles \(o\) outside \(B_i\) and of \(\varpi_i\). The numbers of the other contractible and of the non-contractible loops depend on the tiles in another box \(B_l\) only through \(\varpi_l\), because a change of the arcs with the same pairing is a homotopy.

\inp{P2}: Fix \(o\). A non-contractible loop that visits \(B_i\) leaves \(B(w_i,2R_i)\), so it contains at least two of the \(k_i\) strands. So as a function of the tiles in \(B_i\) the number \(J\) lies between \(J_0\) and \(J_0+k_i/2\), where \(J_0\) is the number of the non-contractible loops that do not visit \(B_i\). By \eqref{eq:c-density}, \(r\) varies at most by a factor \(C^{1+k_i}\). So the conditional law of the tiles in \(B_i\) under \(\PQ\) has a density at most \(C^{1+k_i}\) with respect to the one under \(\psi\). By \inp{F4} for all boundary conditions, the conditional law under \(\psi\) of the tiles in \(B(w_i,R_i/K_0)\) has a density at most \(\frac32\) with respect to \(\nu_i\). This is \inp{P2}. The number \(k_i\) depends on the tiles in \(A(w_i;R_i,2R_i)\), and they are outside of all \(B_l\), since \(K_0\ge10\).

In the proof of Lemma~\ref{lem:c-words} the averages over the orientations are used in two ways. Resolved letters see only loops that are contained in \(B(w_i,u)\). These are contractible, and their orientations are independent of all others. For unresolved letters only the bound \(|\Psi|\le\widehat\Psi\) is used. A non-contractible loop is not contained in a patch, and its two weights are \(\frac12\), so it contributes a factor of modulus at most one.
\end{proof}

\begin{proposition}[All products on a torus]\label{prop:c-raw}
For all vertices \(v_1,\dots,v_k\) of \(\TT\), \(k\ge2\), not necessarily distinct, all signs \(s_i\), and \(d_i=\min(N,\min_{j\ne i}|v_i-v_j|)\),
\begin{equation*}
 \Bigl|\EE_{\TT}\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C^k\prod_{i=1}^kn(\max(d_i,1)).
\end{equation*}
In particular the product is at most \(C_\ell^k\,n(N)^k\) if all mutual distances are at least \(\ell N\).
\end{proposition}

\begin{proof}
We argue as for Corollary~\ref{cor:p-products}. Call \(i\) near if \(d_i<32K_0^2\), otherwise far, and use boxes of radius \(R_i=\lfloor d_i/(16K_0)\rfloor\) at the far points. They are admissible and satisfy \(2K_0R_i\le N/8\). The fields at the near points are put into \(F_0\). At the far points write \(U_-=U_++S'\) and use \eqref{eq:c-law}. By \eqref{eq:c-loop} each of the at most \(2^k\) words is bounded by \(\EQ[\prod_{\text{far}}C^{1+k_i}]\,C^k\prod_{\text{far}}\cost\), and the mean is at most \(C^k\) by Lemma~\ref{lem:c-moments}(b). As \(\mx(1,r)\le\AS(1,r)\), the sum is at most
\begin{equation*}
 C^k\prod_{\text{far},\,s_i=+}\mx(1,d_i)\prod_{\text{far},\,s_i=-}\AS(1,d_i).
\end{equation*}
The law of the arrows is real, so the complex conjugate product is the one with the opposite signs, and it has the same modulus. The geometric mean of the two bounds and Proposition~\ref{prop:p-order} give the claim. For near points \(n(\max(d_i,1))\ge c_0\). The last statement follows from Corollary~\ref{cor:p-ratio}.
\end{proof}

\begin{remark}\label{rem:c-blocks}
The same is true for the six-vertex measure on \(\TT\) restricted to the configurations with equal numbers of up and down arrows in every row of vertical edges, or with the same condition for the columns of horizontal edges, or with both. The local identity in the proof of Proposition~\ref{prop:s-identity} holds for each arrow configuration, so \eqref{eq:c-law} holds with \(2^J\) in \eqref{eq:s-toruslaw} replaced by the number \(g\) of the orientations of the non-contractible loops that satisfy the conditions, and with the uniform mean over these orientations in \(\BT\). Contractible loops do not change the numbers in the conditions. \(J\) is even, because the colours alternate along a closed curve that crosses each non-contractible loop once. All these loops have, up to sign, the same flux through a row. So either all orientations are allowed or those with \(\sum\xi=0\), and \(1\le g\le2^J\). Since \(2^{-J}\binom J{J/2}\) changes at most by a factor \(C^{1+k_i}\) if \(J\) changes by at most \(k_i/2\), Lemma~\ref{lem:c-boxes} holds. A lower bound \(\EE_\psi[r]\ge c_0\) holds because with probability at least \(c_0\) there are open non-contractible circuits in both directions, by \inp{F1} and \inp{F2} for two closed chains of rectangles. Then \(J=0\). The set of the allowed orientations is invariant under the reversal of all arrows. So all results of Sections~\ref{ssec:c-raw} to~\ref{ssec:c-lower} hold for these measures. We do not use this.
\end{remark}

\subsection{The comparison}\label{ssec:c-theorem}

\begin{proposition}\label{prop:c-compare}
Let \(1\le q<4\), \(L\ge1\), \(0<\ell\le1\) and \(A\ge1\). There are \(\beta>0\), which depends on \(q\) only, and \(C,B_0\) such that the following holds for all \(R\ge1\), \(B\ge B_0\) and all tori \(\TT\) with even sides in \([BR,ABR]\). Let \(k\ge1\), let \(v_1,\dots,v_k\) be vertices in \(B(0,LR)\) with mutual distances at least \(\ell R\), and \(s_i\in\{1,-1\}\). Place \(0\) on \(\TT\) such that the colours of the faces agree. Then
\begin{equation}\label{eq:c-main}
 \Bigl|\EE_{\TT}\prod_{i=1}^kU_{s_i}(v_i)-\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C^k\,B^{-\beta}\,n(R)^k .
\end{equation}
If \(k\) is even, then \(0\) can be placed anywhere. In particular, for \(|v-w|=R\),
\begin{equation}\label{eq:c-ratio}
 \biggl|\frac{\EE_{\TT}[U_+(v)U_-(w)]}{\Ez[U_+(v)U_-(w)]}-1\biggr|\le C\,B^{-\beta}.
\end{equation}
\end{proposition}

The statement about even \(k\) holds because a translation of \(\TT\) by an odd vector exchanges the primal and the dual faces, preserves the law of the arrows and changes \(U_\pm\) into \(-U_\pm\), so the product is multiplied by \((-1)^k\). For odd \(k\) the condition on the colours is needed. The means of odd products on a torus are not zero in general, and one of the two placements has the wrong sign. \eqref{eq:c-ratio} follows from \eqref{eq:c-main} and Proposition~\ref{prop:p-order}.

\begin{proof}
Take \(B\ge(4L+4)^8\), and let \(B\) be larger than a constant that depends on \(q\). Put
\begin{equation*}
 a=B^{1/4}R,\qquad a'=B^{3/8}R,\qquad b=B^{1/2}R,\qquad b'=\tfrac18BR,\qquad R_i=\Bigl\lfloor\frac{\ell R}{8K_0}\Bigr\rfloor .
\end{equation*}
The boxes \(B_i=B(v_i,R_i)\) are admissible, the boxes \(B(v_i,K_0R_i)\) lie in \(B(0,a)\), \(K_0a'\le b\), and \(B(0,2b')\) is a contractible box in \(\TT\). If \(\ell R<16K_0^2\), then all letters are near letters and we use no boxes, see Remark~\ref{rem:p-near}. In this case \(R\) is bounded in terms of \(q\) and \(\ell\).

\emph{Step 0: words.} Let \(\mathcal W\) be a word of letters \(\omega_{v_i}\), \(i\in I_\omega\), and \(S'_{v_i}\), \(i\in I_S\), where \(I_\omega\cup I_S=\{1,\dots,k\}\) is a disjoint union. Let \(\langle\mathcal W\rangle\) be its value \eqref{eq:s-word} in the plane and \(\langle\mathcal W\rangle_{\TT}\) the value on \(\TT\). Put \(c(\mathcal W)=\mx(1,R)^{|I_\omega|}\,\AS(1,R)^{|I_S|}\). We prove
\begin{equation}\label{eq:c-wordbound}
 \bigl|\langle\mathcal W\rangle_{\TT}-\langle\mathcal W\rangle\bigr|\le C^k\,B^{-\beta}\,c(\mathcal W).
\end{equation}
Let \(\mathcal C\) be the information of the tiles outside \(\bigcup_iB_i\), and \(Y=\EE[\prod\omega\,\BB(\prod S')\mid\mathcal C]\). By Lemma~\ref{lem:c-words} for \(\Pg=\PP\), \(|Y|\le C^kc(\mathcal W)\) almost surely. The costs at \(R_i\) and at \(R\) differ by constants that depend on \(\ell\), by \inp{F5} and Lemma~\ref{lem:s-AS}(i).

\emph{Step 1: a loop that separates.} Let \(\mathcal E\) be the event that a loop contained in \(A(0;b,b')\) surrounds \(B(0,b)\). On \(\mathcal E\) let \(\gamma\) be the outermost loop of this kind. The event \(\{\gamma=\gamma_0\}\) depends only on the tiles visited by \(\gamma_0\) and on those outside \(\gamma_0\). Given this event and these tiles, the law of the remaining tiles, which are inside \(\gamma_0\), is proportional to \(\sqrt q\) to the number of the loops inside \(\gamma_0\). This holds in the plane and on \(\TT\), because loops inside \(\gamma_0\) are contractible and the other loops are fixed. All loops that visit the points \(v_i\) are inside \(\gamma_0\). So the conditional mean \(W_{\gamma_0}\) of \(\prod\omega\,\BB(\prod S')\) given \(\gamma=\gamma_0\) is the same number for the plane and for the torus, and
\begin{equation}\label{eq:c-separate}
 \langle\mathcal W\rangle_{\TT}=\sum_{\gamma_0}\PQ(\gamma=\gamma_0)\,W_{\gamma_0}+\EQ\Bigl[\prod\omega\;\BT\Bigl(\prod S'\Bigr);\mathcal E^c\Bigr].
\end{equation}

\emph{Step 2: \(W_{\gamma_0}\) is close to \(\langle\mathcal W\rangle\).} Let \(\mathcal E'\) be the event that a loop in \(A(0;a,a')\) surrounds \(B(0,a)\), let \(\gamma'\) be the outermost one, and let \(W'_{\gamma'}\) be the corresponding conditional means. They do not depend on the tiles outside \(\gamma'\), so they are the same under \(\PP\) and under \(\PP(\,\cdot\mid\gamma=\gamma_0)\). \(|W'_{\gamma'}|\) and \(|W_{\gamma_0}|\) are at most \(C^kc(\mathcal W)\), because they are means of \(Y\). So
\begin{equation*}
 W_{\gamma_0}-\langle\mathcal W\rangle=\sum_{\gamma'_0}\bigl[\PP(\gamma'=\gamma'_0\mid\gamma=\gamma_0)-\PP(\gamma'=\gamma'_0)\bigr]W'_{\gamma'_0}+\EE[Y;\mathcal E'^c\mid\gamma=\gamma_0]-\EE[Y;\mathcal E'^c].
\end{equation*}
The event \(\{\gamma'=\gamma'_0\}\) depends on the tiles in \(B(0,a')\), and \(\{\gamma=\gamma_0\}\) is an event for the tiles outside \(B(0,b)\). By \eqref{eq:s-relmix} and \eqref{eq:s-power}
\begin{equation*}
 \bigl|\PP(\gamma'=\gamma'_0\mid\gamma=\gamma_0)-\PP(\gamma'=\gamma'_0)\bigr|\le C\,\mx(a',b)\,\PP(\gamma'=\gamma'_0)\le C\,B^{-\beta}\,\PP(\gamma'=\gamma'_0).
\end{equation*}
For \(q=1\) the difference is zero. \(\mathcal E'^c\) is an event for the tiles in \(A(0;a,a')\). By \eqref{eq:s-circuit}, whatever the tiles outside this annulus are, its conditional probability is at most \(C(a/a')^{c_0}=CB^{-c_0/8}\). Hence
\begin{equation}\label{eq:c-Wclose}
 \bigl|W_{\gamma_0}-\langle\mathcal W\rangle\bigr|\le C^k\,B^{-\beta}\,c(\mathcal W)\qquad\text{for every }\gamma_0 .
\end{equation}

\emph{Step 3: no separating loop on the torus.} \(\mathcal E^c\) is determined by the tiles outside \(\bigcup_iB_i\). By \eqref{eq:c-loop}, with the factor \(F_1=\one_{\mathcal E^c}\), and Lemma~\ref{lem:c-moments}(b)
\begin{equation*}
 \Bigl|\EQ\Bigl[\prod\omega\;\BT\Bigl(\prod S'\Bigr);\mathcal E^c\Bigr]\Bigr|\le C^kc(\mathcal W)\,\EQ\Bigl[\prod_iC^{1+k_i};\mathcal E^c\Bigr]\le C^kc(\mathcal W)\,\psi(\mathcal E^c)^{1/2}\le C^kc(\mathcal W)\,B^{-\beta},
\end{equation*}
because \(\psi(\mathcal E^c)\le C(b/b')^{c_0}\) by \eqref{eq:s-circuit} for \(\psi\), and \(b/b'=8B^{-1/2}\). In the same way \(\PQ(\mathcal E^c)\le CB^{-\beta}\). With \(|\langle\mathcal W\rangle|\le C^kc(\mathcal W)\), \eqref{eq:c-separate} and \eqref{eq:c-Wclose} this proves \eqref{eq:c-wordbound}.

\emph{Step 4: from words to fields.} By \eqref{eq:s-identity} and \eqref{eq:c-law} with \(U_-=U_++S'\), each of the two products in \eqref{eq:c-main} is the sum of the words with \(\omega\) at the points with \(s_i=1\) and \(\omega\) or \(S'\) at the others, with coefficient one. As \(\mx(1,R)\le\AS(1,R)\), \eqref{eq:c-wordbound} shows that the left side of \eqref{eq:c-main} is at most
\begin{equation*}
 C^k\,B^{-\beta}\,\mx(1,R)^{k_+}\,\AS(1,R)^{k_-},
\end{equation*}
where \(k_\pm\) are the numbers of the two signs. Both laws are real, so the left side does not change if all signs are reversed. Hence \(k_+\) and \(k_-\) may be exchanged in the bound. The geometric mean of the two bounds is \(C^kB^{-\beta}(\mx(1,R)\AS(1,R))^{k/2}\le C^kB^{-\beta}n(R)^k\), by Proposition~\ref{prop:p-order}.
\end{proof}

The error \(B^{-\beta}\) of the comparison of the two laws multiplies the bound for the word given the environment. This bound is of the order of the product of the \(n(R)\), by the two-sided estimate in Proposition~\ref{prop:p-order}. With the largest term of \(\AS\) in place of the sum in the lower bound, the same proof would give \eqref{eq:c-ratio} only with an additional factor \(1+\log R\).

\begin{proof}[Proof of Theorem~\ref{thm:compare}\textup{(ii)}]
This is Proposition~\ref{prop:c-compare}.
\end{proof}

\subsection{The lower bound on tori}\label{ssec:c-lower}

\begin{corollary}\label{cor:c-torus-lower}
There are \(B_1=B_1(q,A)\) and \(c_0,\epsilon_1>0\) with
\begin{equation*}
 \EE_{\TT}[U_+(v)U_-(w)]\ge\tfrac12\,\Ez[U_+(v)U_-(w)]\ge c_0\,R^{-3+\epsilon_1}
\end{equation*}
for all \(v,w\in\TT\) with \(1\le R=|v-w|\le N/B_1\). In the middle, \(v\) and \(w\) stand for two vertices of \(\Z^2\) with the same difference.
\end{corollary}

\begin{proof}
The pair on \(\TT\) is a real number: the reversal of all arrows preserves the law and exchanges \(U_+\) and \(U_-\), so \(\EE_{\TT}[U_+(v)U_-(w)]=\EE_{\TT}[U_-(v)U_+(w)]\), and the right side is the complex conjugate of the left side. In the plane the pair is positive by Proposition~\ref{prop:p-order}. So the claim follows from \eqref{eq:c-ratio} and Corollary~\ref{cor:p-lower}.
\end{proof}

The distance in Corollary~\ref{cor:c-torus-lower} is of the order of the side of the torus, with a small factor \(1/B_1\). For the proof of Theorem~\ref{thm:torus} one macroscopic distance is enough.

\subsection{The case \texorpdfstring{\(c=2\)}{c=2}}\label{ssec:c-two}

Here \(\lambda=\eta=0\) and \(q=4\), and the field is \(\Ss_v\) alone. For \(q=4\) crossings are uniform only at a macroscopic distance from the boundary. \inp{F4}, \eqref{eq:s-power}, \eqref{eq:s-circuit} and Lemma~\ref{lem:s-strands} hold for \(q=4\) \cite[Theorem~2.1, Proposition~2.9]{DM}, \cite[Lemma~2.2]{PeiN}, because they need crossings in the interior only. So Lemma~\ref{lem:c-moments} and \inp{P1}, \inp{P2} with \(Q_i=C^{1+k_i}\) hold too. By \cite[Theorem~8]{GMM} two arms can be separated and \(\pi_2\) is quasi-multiplicative for \(q=4\). Let \(\Ez\) be the limit law in \cite[Theorem~1.1]{Lis} for \(c=2\).

\begin{proposition}\label{prop:c-two}
Let \(c=2\), and let \(\TT\), \(R\), \(B\) and \(v_1,\dots,v_k\) be as in Proposition~\ref{prop:c-compare}. Then
\begin{equation*}
 \Bigl|\EE_{\TT}\prod_{i=1}^k\Ss_{v_i}-\Ez\prod_{i=1}^k\Ss_{v_i}\Bigr|\le C^k\,B^{-\beta}\,\pi_2(1,R)^k .
\end{equation*}
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:s-identity} for functions \(F\) without factors \(U_+\) holds at \(\lambda=0\). All weights of quarter turns are one. At a vertex of weight \(c\) both states of the tile are compatible with the arrows, and the sum of the weights is \(2=c\). At the other vertices one state is compatible. Each contractible loop has the weight \(\frac12\) for each orientation, after division by \(\sqrt q=2\). The limits in \cite[Theorem~1.1, Lemma~3.1]{Lis} include \(c=2\). So \(\Ez F=\EE\,\BB(F)\) and \(\EE_{\TT}F=\EQ\,\BT(F)\).

For bounded \(R\) the claim is trivial, since \(\pi_2(1,R)\ge c_0\) then. For \(k=1\) both means are zero, by the reversal of all arrows. Let \(k\ge2\) and \(R\) large. By Section~\ref{ssec:s-letters} \(\Ss_v\) is half the sum of \(\kappa_\ell\xi_\ell\) over the two strands in the tile \(v\), because each strand joins two sides of the tile. The orientations of all loops are independent and uniform. So \(\BB(\prod_i\Ss_{v_i})\) is a mean of products of the numbers \(\kappa_\ell\) over the choices of one strand at each \(v_i\), and a choice in which some loop carries an odd number of the chosen strands contributes zero. So there is a contribution only if every \(v_i\) lies on a loop that visits another \(v_j\) or is non-contractible. Such a loop leaves the box of \(v_i\). Hence
\begin{equation*}
 \Bigl|\BB\Bigl(\prod_i\Ss_{v_i}\Bigr)\Bigr|\le\prod_i\one\bigl\{\text{two strands cross }A(v_i;1,R_i/K_0)\bigr\},
\end{equation*}
and the same holds on \(\TT\). By \inp{F4}, box by box, \(|\EE[\BB(\prod\Ss)\mid\mathcal C]|\le C^k\pi_2(1,R)^k\), and on \(\TT\) the same holds with the factor \(\prod_iC^{1+k_i}\), by \inp{P2}. Steps 1 to 3 of the proof of Proposition~\ref{prop:c-compare} apply with \(\pi_2(1,R)^k\) in place of \(c(\mathcal W)\).
\end{proof}

Let \(n_S(R)^2=|\Ez[\Ss_0\Ss_{w_R}]|\) with \(w_R=(\lfloor R\rfloor,0)\). If \(n_S(R)^2\ge c_0\,\pi_2(1,R)^2\), then the right side in Proposition~\ref{prop:c-two} is at most \(C^kB^{-\beta}n_S(R)^k\). We do not use this, and we do not prove the condition here.

\subsection{Words with smeared fields}\label{ssec:c-smeared}

This is the only place in this section where the Gaussian limit and nesting are used, through Lemma~\ref{lem:s-MM}.

\begin{proposition}\label{prop:c-smeared}
Let \(1\le q<4\), let \(L,\ell,A,\TT,R,B\) and \(v_1,\dots,v_k\), \(k\ge0\), be as in Proposition~\ref{prop:c-compare}, and \(0<\tau\le\ell/(32K_0^2)\). Let \(y_1,\dots,y_m\) be vertices in \(B(0,LR)\) such that all mutual distances of the \(k+m\) points are at least \(\ell R\), let \(\tau R\le t_j\le\ell R/(32K_0^2)\) and \(s'_j\in\{1,-1\}\). Place \(0\) on \(\TT\) such that the colours of the faces agree. Then for \(R\ge R_0(\tau)\)
\begin{equation}\label{eq:c-smeared}
 \Bigl|\EE_{\TT}\Bigl[\prod_{i=1}^kU_{s_i}(v_i)\prod_{j=1}^mD^{t_j}_{s'_j}(y_j)\Bigr]-\Ez\Bigl[\prod_{i=1}^kU_{s_i}(v_i)\prod_{j=1}^mD^{t_j}_{s'_j}(y_j)\Bigr]\Bigr|\le C_\tau^{k+m}\,B^{-\beta}\,n(R)^k .
\end{equation}
If \(k+m\) is even, then \(0\) can be placed anywhere.
\end{proposition}

\begin{proof}
The last statement holds because an odd translation also changes \(D_\pm^t\) into \(-D_\pm^t\). For large \(R\) we have \(t_j\ge t_*\). Use boxes of radius \(\lfloor\ell R/(8K_0)\rfloor\) at all points. For large \(R\) they satisfy the condition \(R_i\ge2K_0t_X\) of Lemma~\ref{lem:c-words} for the letters \(D^{t_j}_{s'_j}(y_j)\), because \(2K_0t_j\le\ell R/(16K_0)\). The targets \(B(y_j,2t_j)\) lie in \(B(0,a)\). A loop that does not visit a target gives a factor one there, by Lemma~\ref{lem:s-zero}(i), and the same holds for non-contractible loops. So the proof of \eqref{eq:c-wordbound} applies to the words with the additional letters, with
\begin{equation*}
 c(\mathcal W)=\mx(1,R)^{|I_\omega|}\,\AS(1,R)^{|I_S|}\prod_{j=1}^mM_{s'_j}(t_j)\,\AS(t_j,R),\qquad\AS(t_j,R)\le C_\tau,
\end{equation*}
by Lemma~\ref{lem:s-AS}(iii). As in Step 4 the left side of \eqref{eq:c-smeared} is at most
\begin{equation*}
 C_\tau^{k+m}\,B^{-\beta}\,\mx(1,R)^{k_+}\,\AS(1,R)^{k_-}\prod_jM_{s'_j}(t_j).
\end{equation*}
Complex conjugation reverses all signs \(s_i\) and \(s'_j\). So the geometric mean of the two bounds contains the factors \((M_+(t_j)M_-(t_j))^{1/2}\), which are at most \(C\) by Lemma~\ref{lem:s-MM}.
\end{proof}

\providecommand{\Cyl}{\mathbb S}
\providecommand{\Gc}{\mathsf G}
\providecommand{\LL}{\mathsf L}
\providecommand{\hs}{\hat s}
\providecommand{\Mm}{\mathsf M}
\providecommand{\cF}{\mathfrak F}
\providecommand{\cV}{\mathcal V}
\providecommand{\cH}{\mathcal H}
\providecommand{\cJ}{\mathcal J}
\providecommand{\wN}{\mathsf w}
\providecommand{\Zp}{\mathcal Z}
\providecommand{\bl}{\mathbf l}
\providecommand{\Hf}{\mathsf H}
\providecommand{\Yp}{\mathsf Y}
\providecommand{\nst}[1]{|\!|\!|#1|\!|\!|}
\providecommand{\wick}[1]{\mathopen{:}#1\mathclose{:}}
\section{The transfer matrix and fields on tori}\label{sec:transfer}

In this section and in Sections~\ref{sec:onefield} and~\ref{sec:tori} \(N\) and \(M\) are even. The weight \(c\in[\sqrt3,2]\) is fixed, and we allow \(c=2\), because Section~\ref{sec:rings} needs it. We put \(\theta=\arccos(1-\frac{c^2}2)\) and \(K=\frac\pi{2\theta}\), so \(\theta=\pi\), \(K=\frac12\) and \(\eta=0\) at \(c=2\). Constants depend on \(c\).

\subsection{The fields and their symmetries}\label{ssec:t-fields}

Vertices are the points of \(\Z^2\) or of \(\TT_{N,M}\), and faces are identified with their centres, which have half-integer coordinates. The height \(h\) is even on primal and odd on dual faces. It is determined up to a constant in \(2\Z\). On \(\TT_{N,M}\) it has two periods,
\begin{equation}\label{eq:t-periods}
 h(\cdot+(N,0))-h=2k,\qquad h(\cdot+(0,M))-h=2m,\qquad k,m\in\Z .
\end{equation}
Here \(\frac N2-k\) is the number of up arrows in a row of vertical edges. The colouring of the faces is well defined on \(\TT_{N,M}\), because \(N\) and \(M\) are even.

Let \(e\) be an edge between a primal face \(p\) and a dual face \(d\). The \emph{staggered arrow} at \(e\) is \(\hs_e=h(d)-h(p)=\pm1\). If \(e,e'\) are the two vertical edges at a vertex \(v\), or the two horizontal ones, then
\begin{equation}\label{eq:t-mean}
 \Ss_v=\tfrac12(\hs_e+\hs_{e'}).
\end{equation}
Indeed opposite edges at \(v\) separate different pairs of faces, so \(\hs_e+\hs_{e'}=h(d)+h(d')-h(p)-h(p')\). If \(v\) has weight \(c\), this is \(2(h(d)-h(p))\). If \(h(p)=h(p')\) and \(h(d)\ne h(d')\), then \(h(d)+h(d')=2h(p)\), and the sum is zero. The case \(h(d)=h(d')\), \(h(p)\ne h(p')\) is the same.

\paragraph{Symmetries.} Let \(g\) be an isometry of the lattice, of a torus or of a cylinder. Let \(\varepsilon(g)=0\) if \(g\) preserves the colours of the faces, and \(\varepsilon(g)=1\) if it exchanges them. The map \(h\mapsto h'=h\circ g^{-1}+\varepsilon(g)\) maps heights to heights and preserves the weights. For \(A\in\{\Rs,\Ss,\hs\}\)
\begin{equation}\label{eq:t-sym}
 A_{g\,\cdot}(h')=(-1)^{\varepsilon(g)}A_{\,\cdot}(h).
\end{equation}
For \(\varepsilon(g)=0\) this is clear. Let \(\varepsilon(g)=1\). Then \(g(p)\) is dual and \(g(d)\) is primal, and \(h'(g(p))-h'(g(d))=h(p)-h(d)\). So \(\hs\) and \(\Ss\) change sign. The two cases in the definition of \(\Rs\) are exchanged. This proves \eqref{eq:t-sym}. The reversal \(h\mapsto-h\) of all arrows preserves the weights too. It changes the sign of \(\Ss\) and \(\hs\) and does not change \(\Rs\).

The following maps preserve the colours: a translation by a vector with even coordinate sum, the reflection in a horizontal or vertical line through centres of faces, the half turn about a vertex, and the quarter turn about the centre of a face. The following maps exchange the colours: a translation by a vector with odd coordinate sum, the reflection in a horizontal or vertical line through vertices, the quarter turn about a vertex, and the half turn about the midpoint of an edge.

If \(g\) is a reflection, then the arrows that belong to \(h\circ g^{-1}\) are the images of the arrows under \(g\), with all arrows reversed.

\paragraph{Row matrices.} Let \(T\) be the row-to-row transfer matrix on rows of \(N\) vertical arrows. A product of matrices is read from the right to the left as going upwards. \(T\) is real and symmetric with nonnegative entries. Let \(T_k\) be its block on the rows with \(\frac N2-k\) up arrows, \(\Lambda_k\) the largest eigenvalue of \(T_k\), and \(v_k\) its positive unit eigenvector. We put
\begin{equation}\label{eq:t-UP}
 U=T/\Lambda_0,\qquad P_k=T_k/\Lambda_k .
\end{equation}
For \(A\in\{\Rs,\Ss\}\) let \(\Mm_A\) be the matrix of one row of vertices, divided by \(\Lambda_0\), in which each configuration gets the additional factor \(A_v\), where \(v\) is the vertex in column \(0\). For \(\hs_e\) with a horizontal edge \(e\) of the row the definition is the same. For \(\hs_e\) with a vertical edge \(e\) in column \(0\) let \(\Mm\) be the diagonal matrix with the entries \(\hs_e\). Let \(h_A\) be the number of rows of vertices in \(\Mm_A\), so \(h_A=0\) for vertical edges and \(h_A=1\) otherwise. These matrices are real and preserve the blocks. They change sign if the colours of the faces are exchanged.

If \(h_A=1\), then \(\Mm_A\) is antisymmetric. For the proof take the reflection \(g\) in the horizontal line through the vertices of the row. It exchanges the colours. The heights are pulled back, so the vertical arrows are not changed, and the lower and the upper end of the row are exchanged. By \eqref{eq:t-sym} \(A\) changes its sign. In particular
\begin{equation}\label{eq:t-anti}
 \langle v_k,\Mm_Av_k\rangle=0\quad(h_A=1),\qquad|\langle v_k,\Mm_Av_k\rangle|=\frac{2|k|}N\quad(h_A=0).
\end{equation}
For the second statement note that \(v_k\) is invariant under the translations of the row, because \(\Lambda_k\) is simple. So the mean of each arrow, counted as \(1\) for an up arrow and as \(-1\) for a down arrow, is \(-2k/N\), and \(\hs_e\) is this number up to a sign.

\paragraph{Reflection positivity.} Consider a vertical line through centres of faces. The reflection \(\varrho\) of \(\TT_{N,M}\) in this line also fixes the line at distance \(\frac N2\), and the two lines cut the torus into two halves. The horizontal edges that are cut belong to both halves. For a function \(G\) of the height let \(\vartheta G(h)=G(h\circ\varrho)\). The arrows on the edges that are cut by the two lines are the same for \(h\) and for \(h\circ\varrho\). Let \(G_1,G_2\) be complex functions of the arrows in the two halves. Then
\begin{equation}\label{eq:t-refl}
 \bigl|\EE_{N,M}[G_1G_2]\bigr|^2\le\EE_{N,M}\bigl[G_1\,\overline{\vartheta G_1}\bigr]\;\EE_{N,M}\bigl[G_2\,\overline{\vartheta G_2}\bigr].
\end{equation}
Indeed let \(\mathcal K_i(\xi)\) be the sum over the configurations in the \(i\)-th half with given arrows \(\xi\) on the edges that are cut, with their weights and with the factor \(G_i\). The left side is \(Z^{-2}|\sum_\xi\mathcal K_1\mathcal K_2|^2\), where \(Z\) is the partition function, and \(\sum_\xi|\mathcal K_i|^2=Z\,\EE_{N,M}[G_i\,\overline{\vartheta G_i}]\). The same holds for horizontal lines. Since \(\varrho\) preserves the colours, \eqref{eq:t-sym} gives \(\vartheta A_v=A_{\varrho v}\) for the fields \(A\), with the sign \(+\).

Let \(X\) be the matrix of a strip of \(l\) rows of vertices on the ring of width \(N\), divided by \(\Lambda_0^l\), with a complex factor \(Y\) that depends on the arrows in the strip. The matrix \(X^*\) is that of the reflected strip with the factor \(\overline{\vartheta Y}\). So
\begin{equation}\label{eq:t-HS}
 \|X\|_\HS^2=\Tr X^*X=\Tr U^{2l}\;\EE_{N,2l}\bigl[Y\,\overline{\vartheta Y}\bigr].
\end{equation}

\subsection{Facts from the papers on the torus and on split edges}\label{ssec:t-facts}

We state the results of \cite{PeiT} and \cite{PeiS} that we use. They are proved there for \(\sqrt3\le c<2\). For \(c=2\) the same statements, with \(\theta=\pi\), are in \cite{PeiH}. Theorem~7 there contains \inp{T1}, \inp{T2}, \inp{T3} and \inp{T5}, and its Tables~1 and~2 treat the other statements one by one. Let \(q_r(t)=\ee^{-2\pi rt}\).

\begin{itemize}
\item[\inp{T1}] \emph{Traces} \cite[Theorem~1]{PeiT}, \cite[(2.8)]{PeiS}. If \(M/N\to\tau\in(0,\infty)\), then
\begin{equation}\label{eq:t-trace}
 \Tr U^M\longrightarrow\Zp_\tau=\prod_{r\ge1}(1-q_r(\tau))^{-2}\sum_{j\in\Z}\ee^{-\pi^2\tau j^2/\theta}\sum_{k\in\Z}\ee^{-\theta\tau k^2}.
\end{equation}
\item[\inp{T2}] \emph{Blocks} \cite[Theorems~3 and~5]{PeiT}. For each fixed \(k\), \(N\log(\Lambda_0/\Lambda_k)\to\theta k^2\). If \(M/N\to\tau\), then the numbers \(\Lambda_0^{-M}\Tr T_k^M\) converge in \(\ell^1(\Z)\) as functions of \(k\). So \(\sum_{|k|>k_0}\Lambda_0^{-M}\Tr T_k^M\) tends to zero as \(k_0\to\infty\), uniformly in \(N\ge N_0\).
\item[\inp{T3}] \emph{Low spectrum} \cite[Theorem~3]{PeiT}. A label \(\bl=(j,\mathbf n)\) consists of \(j\in\Z\) and of numbers \(n_r^\pm\in\Z_{\ge0}\), \(r\ge1\), of which finitely many are not zero. Let
\begin{equation}\label{eq:t-list}
 E_{\bl}=\frac{\pi^2j^2}\theta+2\pi\sum_{r\ge1}r(n_r^++n_r^-).
\end{equation}
For each \(k\), as \(N\to\infty\), the numbers \(-N\log(|\lambda|/\Lambda_k)\), over the eigenvalues \(\lambda\ne0\) of \(T_k\), converge with multiplicity in every bounded interval to the list of the \(E_{\bl}\). On the span of the eigenvectors that belong to one value of the list, the translation of the row by one site has the eigenvalues \((-1)^j\ee^{2\pi\ii(jk+\ell)/N}\) with \(\ell=\sum_rr(n_r^+-n_r^-)\), over the labels with this value of \(E_{\bl}\).
\item[\inp{T4}] \emph{One vacuum} \cite[Proposition~6.1]{PeiT}. For large \(N\) all eigenvalues of \(T\) other than \(\Lambda_0\) are smaller than \(\Lambda_0\) in absolute value. So \(\|U\|\le1\).
\item[\inp{T5}] \emph{The height on the torus} \cite[Theorem~2]{PeiT}. Let \(M/N\to\tau\). Extend \(h\) to a function on the plane that is constant on faces, divide lengths by \(N\), and multiply the second coordinate by \(\tau N/M\to1\). Then
\begin{equation}\label{eq:t-field}
 h(x+\ii y)=2kx+\frac{2my}\tau+V+X(x+\ii y),
\end{equation}
where \(X\) is a function on \(\TT_\tau\) with \(\int X=0\) and \(V\) is constant. As \(N\to\infty\) the pair \((k,m)\), the number \(V\in\R/2\Z\) and the field \(X\) converge jointly in law to independent variables, \(X\) as a random distribution. In the limit \((k,m)\) has the law
\begin{equation}\label{eq:t-Pkm}
 P(k,m)=\frac{\exp\bigl[-\theta(\tau k^2+m^2/\tau)\bigr]}{\sum_{a,b\in\Z}\exp\bigl[-\theta(\tau a^2+b^2/\tau)\bigr]},
\end{equation}
\(V\) is uniform, and \(X\) is the centred Gaussian field with covariance \(\Gc_\tau\), where \(-\Delta\Gc_\tau(\cdot,z')=\frac2\theta(\delta_{z'}-\frac1\tau)\) and \(\int\Gc_\tau(z,z')\,\dd z=0\). We write \(\EE_\tau\) for the expectation in the limit.
\item[\inp{T6}] \emph{Moments} \cite[Corollary~4.5, Proposition~4.6]{PeiT}, \cite[Lemma~2.2(a)]{PeiS}. There is an absolute constant \(s_0\in(0,\frac1{16})\). A box is \emph{small} if its side is at most \(s_0\min(N,M)\). For \(M/N\) in a compact subset of \((0,\infty)\) and \(q<\infty\) there is \(C_q\) with
\begin{equation}\label{eq:t-moments}
 \Bigl\|\int hu\Bigr\|_{L^q(\EE_{N,M})}\le C_q\,s^2\|u\|_\infty
\end{equation}
for every \(s\ge1\) and every bounded \(u\) with \(\int u=0\) and support in a box of side \(s\), if boxes of side \(16s\) are small. Here lengths are in lattice units. For a face \(x\) and \(R\ge1\) let \(D_Rh(x)\) be the difference of \(h(x)\) and the mean of \(h\) over the circle of radius \(R\) about \(x\). Let \(\Psi_x\) be the conditional expectation of \(D_Rh(x)\) given the differences of the heights outside the box of side \(8R\) about \(x\). If the box of side \(16R\) about \(x\) is small, then \(\|\Psi_x\|_{L^q(\EE_{N,M})}\le C_q\).
\item[\inp{T7}] \emph{Comparison with the plane} \cite[Proposition~4.7]{PeiT}, \cite[Lemma~2.2(b)]{PeiS}. Let \(M/N\) stay in a compact subset of \((0,\infty)\), let \(R_N\to\infty\), and let \(E_N\) be events that are determined by the differences of the heights in boxes \(B_N\) of side \(2R_N\). Suppose that the boxes of side \(16R_N\) with the same centres are small. If \(\Pz(E_N)\to0\), then \(\PP_{N,M}(E_N)\to0\). Here \(\Pz\) is the plane law of the arrows and \(\PP_{N,M}\) the law on \(\TT_{N,M}\).
\item[\inp{T8}] \emph{The height in the plane.} Let \(\delta\to0\), and let \(g_1,\dots,g_n\) be smooth functions on \(\R^2\) with compact support and \(\int g_i=0\). Under \(\Pz\) the variables \(\int h(z/\delta)g_i(z)\,\dd z\) converge jointly in law to centred Gaussian variables with the covariances
\begin{equation}\label{eq:t-planecov}
 -\frac1{\pi\theta}\iint\log|z-z'|\,g_i(z)g_j(z')\,\dd z\,\dd z' .
\end{equation}
Moreover \(\Psi_x\to0\) in probability under \(\Pz\) as \(R\to\infty\). For \(c<2\) the first statement is Theorem~\ref{thm:s-gff}, applied to linear combinations, and the second one is \cite[Theorem~2.5]{ADHLM}, in the form \cite[(2.8) and Appendix~C]{PeiT}. For \(c=2\) they are \cite[Propositions~5.3, 5.4 and~5.6]{PeiH}.
\end{itemize}

The last two facts concern the cylinder. Divide lengths by \(N\). Then \((\Z/N\Z)\times\Z\) becomes \(\Cyl=\R/\Z\times\R\) with the points \(z=x+\ii y\). We write \(|z|\) for the distance of \(z\) from \(0\) in the maximum norm. Let \(\mu_{k,N}\) be the law of the arrows on the cylinder that is given on every strip by the weights of the rows, normalized as in \(P_k\), with \(v_k\) at both ends. We also write \(\mu_{k,N}[Y]\) for the expectation. The function \(H=h-2kx\) is defined on \(\Cyl\) up to a constant in \(2\Z\). Let
\begin{equation}\label{eq:t-Gc}
 \Gc(z,z')=-\frac1{\pi\theta}\log|2\sin\pi(z-z')|=-\frac{|y-y'|}\theta+\frac1{\pi\theta}\sum_{r\ge1}\frac{q_r(|y-y'|)}r\cos2\pi r(x-x').
\end{equation}
So \(-\Delta\Gc(\cdot,z')=\frac2\theta\delta_{z'}\). For functions or measures \(f,g\) let \(\Gc(f,g)=\iint\Gc(z,z')f(z)g(z')\), and \(\Gc(f,z')=\int\Gc(z,z')f(z)\,\dd z\). The \emph{stationary field} \(\Hf\) is the Gaussian field on \(\Cyl\) with an independent uniform additive constant in \(\R/2\Z\). That is, for real \(f\in C_c^\infty(\Cyl)\) with \(\int f=\pi q\), \(q\in\Z\),
\begin{equation}\label{eq:t-Hf}
 \EE\,\ee^{\ii\Hf(f)}=\one_{\{q=0\}}\,\ee^{-\Gc(f,f)/2}.
\end{equation}
For \(y\in\R\) let \(\beta(y)\in\R/\Z\) be the mean of \(\frac12\Hf\) over the circle at height \(y\), and let \(Z_r(y)=\sqrt{8\pi\theta r}\int_0^1\frac12\Hf(x+\ii y)\,\ee^{-2\pi\ii rx}\,\dd x\) for \(r\ge1\). By \eqref{eq:t-Gc} the process \(\Yp(y)=(\beta(y),Z_1(y),Z_2(y),\dots)\) is stationary with independent coordinates. \(\beta\) is a Brownian motion on \(\R/\Z\) with variance \(\frac1{2\theta}\) per unit of length and with uniform law. The \(Z_r\) are complex Gaussian processes with \(\EE Z_r(y)Z_r(y')=0\) and \(\EE Z_r(y)\overline{Z_r(y')}=q_r(|y-y'|)\). Let \(\nu\) be the law of \(\Yp(0)\). For a label \(\bl=(j,\mathbf n)\) let
\begin{equation}\label{eq:t-Phi}
 \Phi_{\bl}=\ee^{2\pi\ii j\beta}\prod_{r\ge1}\mathsf H_{n_r^+,n_r^-}(Z_r),\qquad\sum_{a,b\ge0}\frac{\alpha_1^a\alpha_2^b}{\sqrt{a!\,b!}}\,\mathsf H_{a,b}(Z)=\exp(\alpha_1Z+\alpha_2\overline Z-\alpha_1\alpha_2).
\end{equation}
These functions are an orthonormal basis of \(L^2(\nu)\) \cite[(9.8)]{PeiT}.

\begin{itemize}
\item[\inp{T9}] \emph{The cylinder} \cite[Lemma~5.3]{PeiS}. Let \(f\in C_c^\infty(\Cyl)\) be real with \(\int f\in\pi\Z\). Then \(\mu_{k,N}[\ee^{\ii\int Hf}]\to\EE\,\ee^{\ii\Hf(f)}\) as \(N\to\infty\).
\item[\inp{T10}] \emph{Test vectors} \cite[Section~9.4]{PeiT}, \cite[Section~5.6]{PeiS}. Let \(F\) be a bounded continuous function of \(\beta\) and finitely many \(Z_r\), and let \(\delta\in(0,1)\). Fix a smooth probability density \(\rho_\delta\) with support in \((0,\delta)\). In the block \(k\) let \(B_{F,\delta}\) be the matrix of a cylinder of \(N\) rows, divided by \(\Lambda_k^N\), with the factor \(F\). The arguments of \(F\) are the averages, with respect to \(\rho_\delta\) in the distance from one end of the cylinder, of the mean of \(\frac12h-kx\) over \(x\), taken modulo one, and of its Fourier coefficients, normalized as \(Z_r\). The height is even at a fixed face in the row of faces at this end. Put \(b_{F,\delta}=B_{F,\delta}v_k\). Then \(|b_{F,\delta}|\le\|F\|_\infty v_k\) entrywise, and
\begin{equation}\label{eq:t-gram}
 \lim_{\delta\to0}\lim_{N\to\infty}\langle b_{F,\delta},b_{G,\delta}\rangle=\langle F,G\rangle_{L^2(\nu)} .
\end{equation}
This is \cite[Lemma~9.2]{PeiT}. By \cite[Lemma~6.2]{PeiS} there are for all \(k\) and \(\bl\) vectors \(e_{\bl}(k)=e_{\bl}^N(k)\) in the block \(k\) as follows. For every \(D>0\) that is not in the list \eqref{eq:t-list}, and for all large \(N\), the vectors \(e_{\bl}(k)\) with \(E_{\bl}<D\) are an orthonormal basis of the span of the eigenvectors of \(T_k\) with \(-N\log(|\lambda|/\Lambda_k)<D\). For every \(\epsilon>0\) there are \(F\) as above with \(\|F-\Phi_{\bl}\|_{L^2(\nu)}\le\epsilon\) and \(\delta_0>0\) such that \(\limsup_N\|e_{\bl}(k)-b_{F,\delta}\|\le\epsilon\) for all \(\delta\le\delta_0\).
\end{itemize}

We add three remarks. First, the comparison \inp{T7} holds uniformly in the following sense. For every \(\epsilon>0\) there are \(\epsilon'>0\) and \(N_1\) such that \(\Pz(E)\le\epsilon'\) implies \(\PP_{N,M}(E)\le\epsilon\) for all \(N\ge N_1\), for \(M/N\) in the compact set and for all events \(E\) that are determined by the differences of the heights in a box of side \(2R\), where \(R\ge N_1\) and the box of side \(16R\) with the same centre is small. Otherwise there would be events with \(\Pz(E_N)\to0\) that contradict \inp{T7}. Secondly, by \inp{T2} \((\Lambda_0/\Lambda_k)^l\le2\ee^{\theta k^2l/N}\) for fixed \(k\), \(l\le N\) and large \(N\). Thirdly, a change of the heights in a finite set of faces does not change the periods and the blocks. So the conditional law of the heights in a finite set, given all other heights, is the same function of these heights under \(\Pz\), under \(\PP_{N,M}\) and under \(\mu_{k,N}\), as long as the set is contained in a small box. In particular this holds for \(\Psi_x\).

\subsection{Bounds for products of fields}\label{ssec:t-bounds}

\begin{definition}\label{def:t-bounded}
Let \(\cA\) be a set of fields and \(\gamma\in(0,2)\). Let \(\phi_N>0\), \(N\) even, be numbers such that \(\phi_{N'}/\phi_N\) is bounded if \(N'/N\) stays in a compact subset of \((0,\infty)\). We say that \(\cA\) is \emph{\(\gamma\)-bounded with the normalization \(\phi_N\)}, if for every \(p\ge2\) and every compact set of aspect ratios \(M/N\) there is \(C\) such that for all \(d\in(0,1)\), all \(N\ge N(d)\) and all fields \(A_1,\dots,A_p\in\cA\) at mutual distances at least \(dN\)
\begin{equation}\label{eq:t-bounded}
 \bigl|\EE_{N,M}[A_1\cdots A_p]\bigr|\le C\,d^{-\gamma p}\,\phi_N^p .
\end{equation}
\end{definition}

\begin{lemma}\label{lem:t-bounded}
Let \(\sqrt3\le c<2\). The set of all \(\Rs_v\) and \(\Ss_v\) is \(\gamma\)-bounded for some \(\gamma<2\), with \(\phi_N=n(N)\) from \eqref{eq:nR}.
\end{lemma}

\begin{proof}
We have \(\Rs=\frac12(U_++U_-)\) and \(\Ss=\frac1{2\ii\eta}(U_+-U_-)\). By Proposition~\ref{prop:c-raw} the left side of \eqref{eq:t-bounded} is at most \(C\prod_in(\max(d_i,1))\) with \(dN\le d_i\le N\). By Corollary~\ref{cor:p-ratio} \(n(d_i)\,\mx(d_i,N)\le C\,n(N)\), and \(\mx(d_i,N)\ge\delta_0d^{2-\delta_0}\) by \eqref{eq:s-univ}. So \eqref{eq:t-bounded} holds with \(\gamma=2-\delta_0\). By the same corollary \(n(N')/n(N)\) is bounded if \(N'/N\) is bounded above and below.
\end{proof}

At \(c=2\) we use the staggered arrows. They are \(\gamma\)-bounded for every \(\gamma>\frac12\), with another normalization (Lemma~\ref{lem:r-bounded}).

\begin{lemma}[Strips]\label{lem:t-strips}
Let \(\cA\) be \(\gamma\)-bounded with the normalization \(\phi_N\), and let \(A\in\cA\) be a field in column \(0\). Let \(j/N\to a>0\) and \(l/N\to b>0\) with \(a+b\) in a compact subset of \((0,\infty)\). Let \(X\) be the matrix \(U^j\Mm_AU^l\), with additional factors of modulus one that depend on single arrows on edges with \(|x-\frac12|\le\frac14-\epsilon_0\), where \(x\) is the first coordinate of the midpoint divided by \(N\) and \(\epsilon_0>0\) is fixed. Then for \(N\ge N(a,b)\)
\begin{equation}\label{eq:t-strips}
 \|X\|_\HS\le C\min(a,b)^{-\gamma}\,\phi_N .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:t-HS} \(\|X\|_\HS^2=\Tr U^L\;\EE_{N,L}[A\,A'\,\Psi]\) with \(L=2(j+l+h_A)\), where \(A'\) is the reflected field and \(\Psi\) is a product of factors of modulus one. The trace is bounded by \eqref{eq:t-trace}. The fields \(A\) and \(A'\) are in column \(0\), and their vertical distance is at least \(2\min(j,l)\) on both sides. Choose two vertical lines through centres of faces at distance \(\frac N2\) that are close to \(x=\pm\frac14\). By \eqref{eq:t-refl}
\begin{equation*}
 \bigl|\EE_{N,L}[AA'\Psi]\bigr|\le\EE_{N,L}\bigl[AA'\,\vartheta(AA')\bigr]^{1/2}.
\end{equation*}
The four fields on the right have mutual distances of at least \(c_0\min(a,b)N\). So \eqref{eq:t-bounded} with \(p=4\) gives the claim.
\end{proof}

By the second remark in Section~\ref{ssec:t-facts}, the same factors and \(P_k^j\Mm_AP_k^l\) in place of \(U^j\Mm_AU^l\) give for \(a+b\le1\) and large \(N\)
\begin{equation}\label{eq:t-block}
 \|X\|_\HS\le C\,\ee^{2\theta k^2(a+b)}\min(a,b)^{-\gamma}\,\phi_N ,
\end{equation}
where \(C\) does not depend on \(k\).

\section{One field on a cylinder}\label{sec:onefield}

\subsection{The setting}\label{ssec:o-setting}

Let \(\cA\) be a set of fields that is \(\gamma\)-bounded with the normalization \(\phi_N\), and let \(A\in\cA\). Lengths are divided by \(N\). We put the cylinder \(\Cyl\) such that the position of the field, a vertex or the midpoint of an edge, is \(z=0\). We write \(A_0\) for the field at this place and
\begin{equation}\label{eq:o-w}
 \wN_N[Y]=\phi_N^{-1}\,\mu_{k,N}[A_0Y]
\end{equation}
for a function \(Y\) of the arrows on the cylinder. The integer \(k\) is fixed until Proposition~\ref{prop:o-all}. This functional is not positive. But \(A_0\) is a function of the heights at faces next to \(0\). So if \(Q\) is a finite set of faces that are not next to \(0\), then a conditional expectation given the heights outside \(Q\) may be taken inside \(\wN_N\), and it is the usual one.

For \(q\in\Z\) let \(\cF_q\) be the set of all real \(f\in C_c^\infty(\Cyl)\) with \(\int f=\pi q\) whose support does not meet the line \(y=0\). For real \(f\in C_c^\infty(\Cyl\setminus\{0\})\) with \(\int f\in\pi\Z\) let
\begin{equation*}
 H(f)=\int_{\Cyl}H(z)f(z)\,\dd z,\qquad E_f=\ee^{\ii H(f)},\qquad H=h-2kx .
\end{equation*}
\(E_f\) is well defined. If \(\int f=0\), then \(H(f)\) is well defined, and we call \(f\) \emph{neutral}. We also use bounded functions \(f\) in place of smooth ones. Let
\begin{equation}\label{eq:o-L}
 \LL(f)=\int_{\Cyl}f(z)\,\pi\cot(\pi z)\,\dd z .
\end{equation}

\paragraph{Phases.} A \emph{phase of level} \(y_1>0\) is a product of factors of modulus one that depend on single arrows on edges with \(|y|\ge y_1\) or with \(|x-\frac12|\le\frac1N\). If \(f\in\cF_q\) has its support in \(\{|y|>y_1\}\), then for large \(N\) \(E_f\) is a constant times a phase of level \(y_1\). To see this, let \(x_0\) be a face next to the point \(z=\frac12\). Join it to a face \(x\) in the support by a path that first runs in the column of \(x_0\) and then in the row of \(x\), without meeting the line \(x=0\) of the cylinder. If \(f_x\) is the integral of \(f\) over the face \(x\), then \(\int hf=\pi q\,h(x_0)+\sum_xf_x(h(x)-h(x_0))\). The parity of \(h(x_0)\) is known, and \(h(x)-h(x_0)\) is a sum of arrows on the edges that the path crosses, with signs.

\subsection{Comparison with tori}\label{ssec:o-compare}

Fix \(y_*\in(0,\frac1{16}]\). All levels are in \([y_*,\frac18]\), and constants may depend on \(y_*\) and \(k\). Let \(Y\) be a function of the differences of the heights in a small box. We translate the box into \(\TT_{N,L}\) and put
\begin{equation*}
 \nst Y=\max\bigl\{\EE_{N,L}\bigl[|Y|^4\bigr]^{1/4}:\ L\text{ even},\ y_*N\le L\le2N\bigr\}.
\end{equation*}

\begin{lemma}\label{lem:o-compare}
There are \(\eta_0>0\), \(d_0\in(0,\frac18]\) and \(C\), and for \(d>0\) there is \(N(d)\), with the following properties for \(N\ge N(d)\).
\begin{enumerate}
\item[\textup{(a)}] Let \(\Psi\) be a phase of level \(y_1\), let \(z\ne0\) and \(d=\min(d_0,|z|,y_1)\), and let \(Y\) be a function of the differences of the heights in the box with centre \(z\) and side \(\eta_0d\). Then \(|\wN_N[Y\Psi]|\le C\,d^{-\gamma}\,\nst Y\).
\item[\textup{(b)}] Let \(0<d\le\frac18\), and let \(Y\) and \(\Psi\) depend only on the arrows above the level \(d\), with \(|\Psi|\le1\). Then \(|\wN_N[Y\Psi]|\le C\,d^{-\gamma}\,\mu_{k,N}[|Y|^2]^{1/2}\). The same holds below the level \(-d\).
\item[\textup{(c)}] Let \(Y_+\) depend on the arrows above \(y_1\) and \(Y_-\) on those below \(-y_1\), and let \(\Psi\) be a phase of level \(y_1\). Then \(|\wN_N[Y_+Y_-\Psi]|\le C\,\mu_{k,N}[|Y_+|^2]^{1/2}\,\mu_{k,N}[|Y_-|^2]^{1/2}\).
\item[\textup{(d)}] Let \(Y\) be a function of the differences of the heights in the set \(\{|x-\frac12|<\frac18,\ |y|<\frac{y_1}2\}\), and let \(\Psi\) be a phase of level \(y_1\). Then \(|\wN_N[Y\Psi]|\le C\,\EE_{N,L}[|Y|^4]^{1/4}\) with an even \(L=2y_1N+O(1)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(a,b\in(0,\frac14]\). We cut the cylinder along two rows of faces near \(y=a\) and \(y=-b\). Let \(X_0\) be the matrix of the strip between the two cuts, which contains the field \(A_0\), let \(X_2\) be the matrix of a long strip above it and \(X_1\) that of a long strip below it. All of them are normalized as in \(P_k\) and contain the factors \(Y\) and \(\Psi\) that belong to them. A factor of \(\Psi\) that belongs to an arrow on a cut is put on one side. Then
\begin{equation}\label{eq:o-cut}
 \wN_N[\,\cdot\,]=\phi_N^{-1}\,\langle X_2^*v_k,\,X_0X_1v_k\rangle .
\end{equation}
Let \(Y_1\) be the factor in \(X_1\) that is not a phase. The entry of \(X_1v_k\) at the row \(\xi\) of arrows on the cut is at most \(v_k(\xi)\,\mu_{k,N}[|Y_1|\mid\xi]\) in absolute value, and \(\mu_{k,N}\) gives the row \(\xi\) the probability \(v_k(\xi)^2\). So \(\|X_1v_k\|\le\mu_{k,N}[|Y_1|^2]^{1/2}\), and this norm is at most one if \(X_1\) contains only phases. The same holds for \(X_2^*v_k\).

(b) Let \(a=\frac d2\) and \(b=\frac14\). Then \(X_0\) contains no other factor than \(A_0\), and \eqref{eq:t-block} gives the claim.

(c) Let \(a=b=\frac{y_1}2\). The only factors of \(\Psi\) in \(X_0\) belong to edges with \(|x-\frac12|\le\frac1N\). So \eqref{eq:t-block} applies.

(a) Let \(z=x+\ii y\) with \(x\in(-\frac12,\frac12]\), and let \(\eta_0\) be small. By symmetry we may assume \(x,y\ge0\).

\emph{The case \(y\ge\frac d4\).} Take \(a=\frac d{16}\) and \(b=\frac{y_1}2\). Then \(Y\) belongs to \(X_2\), and the factors of \(\Psi\) in \(X_0\) belong to edges with \(|x-\frac12|\le\frac1N\). By \eqref{eq:t-block} \(|\wN_N[Y\Psi]|\le C\,d^{-\gamma}\mu_{k,N}[|Y|^2]^{1/2}\). Let \(X\) be the matrix of a strip of \(\frac N2\) or \(\frac N2+1\) rows with the factor \(|Y|^2\), normalized as in \(P_k\), with the box near its middle. Then \(\mu_{k,N}[|Y|^2]=\langle v_k,Xv_k\rangle\le\|X\|_\HS\). By \eqref{eq:t-HS}, \eqref{eq:t-trace}, \inp{T2} and the Cauchy--Schwarz inequality
\begin{equation}\label{eq:o-mu}
 \mu_{k,N}\bigl[|Y|^2\bigr]\le C\,\EE_{N,L}\bigl[|Y|^2\,\vartheta|Y|^2\bigr]^{1/2}\le C\,\EE_{N,L}\bigl[|Y|^4\bigr]^{1/2}\le C\,\nst Y^2,\qquad L\in\{N,N+2\}.
\end{equation}

\emph{The case \(y<\frac d4\).} Then \(x\ge d\). Take \(a=b=\frac{y_1}2\). Since \(\frac d4+\eta_0d<\frac{y_1}2\), the function \(Y\) belongs to \(X_0\). By \eqref{eq:t-HS}, \eqref{eq:t-trace} and \inp{T2}
\begin{equation*}
 \|X_0\|_\HS^2\le C\,\bigl|\EE_{N,L}\bigl[AA'\;Y\,\overline{\vartheta Y}\;\Psi'\bigr]\bigr|,\qquad L=2y_1N+O(1),
\end{equation*}
where \(A'\) is the reflected field, in the same column as \(A\), and \(\Psi'\) is a product of factors of modulus one that depend on single arrows with \(|x-\frac12|\le\frac1N\). Now we apply \eqref{eq:t-refl} with two vertical lines through centres of faces near \(x=\frac d4\) and \(x=\frac d4+\frac12\). The box of \(Y\), its image under \(\vartheta\) and the edges with \(|x-\frac12|\le\frac1N\) lie in the half \((\frac d4,\frac d4+\frac12)\). The fields \(A,A'\) lie in the other half, at distance at least \(\frac d4N-1\) from the lines. So
\begin{equation*}
 \|X_0\|_\HS^2\le C\,\EE_{N,L}[A_1A_2A_3A_4]^{1/2}\;\EE_{N,L}\bigl[|Y_1Y_2Y_3Y_4|\bigr]^{1/2}
\end{equation*}
with four fields at mutual distances of at least \(c_0dN\), where \(Y_1,\dots,Y_4\) are the images of \(Y\) under four symmetries of the torus. By \eqref{eq:t-bounded} and H\"older's inequality the right side is at most \(C\,d^{-2\gamma}\phi_N^2\,\nst Y^2\). Together with \eqref{eq:o-cut} this proves (a).

(d) This is the second case of (a) with \(a=b=\frac{y_1}2\) and vertical lines near \(x=\pm\frac14\).
\end{proof}

\paragraph{Moments.} Let \(u\) be bounded and neutral with support in a square with centre \(z\) and side \(s\le\eta_0d/16\), with \(d\) as in Lemma~\ref{lem:o-compare}(a). By \eqref{eq:t-moments} all norms of \(H(u)\) in \(L^q(\EE_{N,L})\), \(q<\infty\), are at most \(C_qs^2\|u\|_\infty\). For \(sN<1\) this holds because then the support meets a bounded number of faces, whose heights differ by a bounded amount. The function \(2kx\) contributes at most \(C|k|s^3\|u\|_\infty\). So for every phase \(\Psi\) of level \(y_1\)
\begin{equation}\label{eq:o-moment}
 \bigl|\wN_N[H(u)\Psi]\bigr|\le C\,d^{-\gamma}s^2\|u\|_\infty .
\end{equation}
Let \(\mathsf D_0\) be a compact subset of \(\Cyl\setminus\{0\}\). Every bounded neutral \(u\) with support in \(\mathsf D_0\) is a finite sum of bounded neutral functions with supports in small squares of this kind. For this we cover \(\mathsf D_0\) and a connected neighbourhood of it in \(\Cyl\setminus\{0\}\) by small squares, use a partition of unity, and move the masses along a spanning tree of the cover by smooth densities in the overlaps. So
\begin{equation}\label{eq:o-momentK}
 \bigl|\wN_N[H(u)\Psi]\bigr|\le C(\mathsf D_0)\,\|u\|_\infty
\end{equation}
uniformly over the phases of level \(y_1\). By \eqref{eq:o-mu} and \eqref{eq:t-moments} also all moments of \(H(u)\) under \(\mu_{k,N}\) are bounded, for smooth neutral \(u\) with compact support. So by \inp{T9} \(H(u)\) converges under \(\mu_{k,N}\) to \(\Hf(u)\) in law and with all moments, jointly for finitely many \(u\).

\subsection{The Schwinger--Dyson equation}\label{ssec:o-SD}

\begin{lemma}\label{lem:o-SD}
Let \(F\in\cF_q\) and let \(\varphi\in C_c^\infty(\Cyl\setminus\{0\})\) be real. Then
\begin{equation}\label{eq:o-SD}
 \wN_N\bigl[H(-\Delta\varphi)E_F\bigr]-\ii\,\frac2\theta\int\varphi F\;\,\wN_N[E_F]\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
Let the support of \(F\) be in \(\{|y|>y_1\}\) with \(2y_*\le y_1\le\frac18\). By a partition of unity we may assume that the support of \(\varphi\) lies in a disc that is so small that all boxes below lie in one box as in Lemma~\ref{lem:o-compare}(a), with \(\frac{y_1}2\) in place of \(y_1\). Put \(\delta=\frac1N\).

\emph{Step 1.} Let \(\Psi\) be a phase of level \(\frac{y_1}2\) that is determined by the differences of the heights outside a fixed neighbourhood of the support of \(\varphi\). We show that \(\wN_N[H(-\Delta\varphi)\Psi]\to0\).

Let \(R=\varrho N\) with a small \(\varrho>0\), and let \(\Psi_x\) be as in \inp{T6}. By the third remark in Section~\ref{ssec:t-facts}, \(\Psi_x\) is the same function of the heights near the boundary of the box of side \(8R\) for \(\Pz\), for \(\EE_{N,L}\) and for \(\mu_{k,N}\). If \(\varrho\) is small, then for all faces \(x\) near the support of \(\varphi\)
\begin{equation*}
 \wN_N[D_Rh(x)\,\Psi]=\wN_N[\Psi_x\Psi].
\end{equation*}
By \inp{T8} \(\Psi_x\to0\) in probability under \(\Pz\). The event \(\{|\Psi_x|>\lambda\}\) is determined by the differences of the heights in the box of side \(10R\) about \(x\). So by \inp{T7} \(\Psi_x\to0\) in probability under \(\EE_{N,L}\), uniformly for \(y_*N\le L\le2N\), if \(\varrho\) is small compared with \(y_*\). By \inp{T6} its moments are bounded. Hence \(\nst{\Psi_x}\to0\). By Lemma~\ref{lem:o-compare}(a) \(\wN_N[D_Rh(x)\Psi]\to0\), uniformly in the faces \(x\) near the support of \(\varphi\).

Let \(\mathsf S_\varrho=\sum_x\frac{4\delta^2}{\varrho^2}\varphi(\delta x)D_Rh(x)\), with the sum over all faces. Then \(\wN_N[\mathsf S_\varrho\Psi]\to0\) for each fixed \(\varrho\). After a shift of the summation variable \(\mathsf S_\varrho=H(\tilde g)\), where \(\tilde g\) is constant on faces and neutral. It differs by at most \(C_\varphi\delta\varrho^{-2}\) from
\begin{equation*}
 g_\varrho(z)=\frac4{\varrho^2}\Bigl(\varphi(z)-\frac1{2\pi}\int_0^{2\pi}\varphi(z-\varrho\ee^{\ii\omega})\,\dd\omega\Bigr),\qquad\|g_\varrho+\Delta\varphi\|_\infty\le C_\varphi\varrho^2 .
\end{equation*}
Here we used that the linear function \(2kx\) has the same mean over a circle as at its centre. So \(\mathsf S_\varrho-H(-\Delta\varphi)=H(u)\) with a neutral \(u\), \(|u|\le C_\varphi(\delta\varrho^{-2}+\varrho^2)\), with support in a fixed small square. By \eqref{eq:o-moment}
\begin{equation*}
 \limsup_{N\to\infty}\bigl|\wN_N[H(-\Delta\varphi)\Psi]\bigr|\le C_\varphi\varrho^2 .
\end{equation*}
Let \(\varrho\to0\).

\emph{Step 2.} Let \(\epsilon>0\) be small. Take a smooth partition of unity \((\chi_i)\) near the support of \(\varphi\), where \(\chi_i\) is supported in the disc of radius \(\epsilon\) about a point \(z_i\), has derivatives of order \(m\) bounded by \(C_m\epsilon^{-m}\), and each point is in at most \(C\) of the discs of radius \(4\epsilon\). Let \(\eta_i\) be a smooth function with \(0\le\eta_i\le1\) that is one within distance \(2\epsilon\) of \(z_i\) and zero beyond \(3\epsilon\). Let \(\rho_i\le C\epsilon^{-2}\) be a smooth probability density with support between the distances \(3\epsilon\) and \(4\epsilon\) from \(z_i\). Put
\begin{equation*}
 \varphi_i=\chi_i\varphi,\qquad g_i=\eta_iF-\Bigl(\int\eta_iF\Bigr)\rho_i,\qquad A_i=H(-\Delta\varphi_i),\qquad B_i=H(g_i).
\end{equation*}
Then \(\|A_i\|_{L^q}\le C_q\) and \(\|B_i\|_{L^q}\le C_q\epsilon^2\) for all \(L^q(\EE_{N,L})\), by \eqref{eq:t-moments}, and the number of indices is \(O(\epsilon^{-2})\).

The function \(F-g_i\) has integral \(\pi q\). It vanishes within distance \(2\epsilon\) of \(z_i\). If \(\eta_iF\ne0\), then the disc of radius \(3\epsilon\) about \(z_i\) meets \(\{|y|>y_1\}\), so the support of \(F-g_i\) is in \(\{|y|>y_1-7\epsilon\}\). So for small \(\epsilon\) \(E_{F-g_i}\) is a constant times a phase of level \(\frac{y_1}2\). It is determined by the differences of the heights outside the disc of radius \(\frac32\epsilon\) about \(z_i\), because the parity of the height at each face is known and the complement of the disc is connected. By Step~1 \(\wN_N[A_iE_{F-g_i}]\to0\) for each \(i\) and \(\epsilon\). Since \(E_F=E_{F-g_i}\ee^{\ii B_i}\), we get
\begin{align}
 \wN_N[H(-\Delta\varphi)E_F]&=\sum_i\wN_N\bigl[A_iE_F(1-\ee^{-\ii B_i})\bigr]+o(1)\notag\\
 &=\ii\,\wN_N\Bigl[E_F\sum_iA_iB_i\Bigr]+O\Bigl(\sum_i\nst{A_iB_i^2}\Bigr)+o(1).\label{eq:o-step2}
\end{align}
In the second line we used \(|1-\ee^{-\ii t}-\ii t|\le\frac{t^2}2\) and Lemma~\ref{lem:o-compare}(a) with the phase \(E_F\). The error term is \(O(\epsilon^{-2}\epsilon^4)=O(\epsilon^2)\).

\emph{Step 3.} Let \(\mathsf S_\epsilon=\sum_iA_iB_i-\frac2\theta\int\varphi F\). We show that \(\nst{\mathsf S_\epsilon}\to0\) if first \(N\to\infty\) and then \(\epsilon\to0\). Then Lemma~\ref{lem:o-compare}(a) gives \(\wN_N[E_F\mathsf S_\epsilon]\to0\) in this order of limits, and \eqref{eq:o-step2} proves the lemma.

In \(A_i\) and \(B_i\) we may replace \(H\) by \(h\). This does not change \(A_i\). It changes \(B_i\) by \(O(\epsilon^3)\), and so the sum by \(O(\epsilon)\) in every \(L^q\). By \inp{T8} the variables \(\int h(-\Delta\varphi_i)\) and \(\int hg_i\) converge under \(\Pz\) jointly in law to centred Gaussian variables \(A_i^0,B_i^0\) with
\begin{equation*}
 \EE A_i^0B_j^0=\frac2\theta\int\varphi_ig_j,\qquad\EE A_i^0A_j^0=\frac2\theta\int\nabla\varphi_i\cdot\nabla\varphi_j,\qquad|\EE B_i^0B_j^0|\le C\epsilon^4 .
\end{equation*}
Here one uses that \(-\frac1{\pi\theta}\log|z-z'|\) is \(\frac2\theta\) times the fundamental solution of \(-\Delta\). Since \(g_i=F\) on the support of \(\varphi_i\), \(\EE A_i^0B_i^0=\frac2\theta\int\varphi_iF\). By Wick's formula the covariance of \(A_i^0B_i^0\) and \(A_j^0B_j^0\) is \(O(\epsilon^4)\), and it vanishes if the discs of radius \(4\epsilon\) about \(z_i\) and \(z_j\) are disjoint. So the variance of \(\sum_iA_i^0B_i^0\) is \(O(\epsilon^2)\), and for \(\lambda>0\)
\begin{equation*}
 \limsup_{N\to\infty}\Pz\bigl(|\mathsf S_\epsilon|\ge\lambda\bigr)\le C\epsilon^2\lambda^{-2}
\end{equation*}
for small \(\epsilon\), depending on \(\lambda\). By the first remark in Section~\ref{ssec:t-facts} the probability of this event under \(\EE_{N,L}\) tends to zero, uniformly for \(y_*N\le L\le2N\), if first \(N\to\infty\) and then \(\epsilon\to0\). Moreover \(\|\mathsf S_\epsilon\|_{L^8(\EE_{N,L})}\le C\) uniformly in \(\epsilon\) and \(N\ge N(\epsilon)\), because the sum has \(O(\epsilon^{-2})\) terms with norms \(O(\epsilon^2)\). So \(\EE_{N,L}[|\mathsf S_\epsilon|^4]\) is at most \(\lambda^4\) plus a quantity that tends to zero. Let \(\lambda\to0\) at the end.
\end{proof}

\subsection{The order of the pole}\label{ssec:o-pole}

\begin{proposition}\label{prop:o-pole}
Let \(F\in\cF_q\), and let \(u\in C_c^\infty(\Cyl\setminus\{0\})\) be real and neutral with \(\LL(u)=0\). Then
\begin{equation*}
 \wN_N[H(u)E_F]-\ii\bigl(\Gc(u,F)-\pi q\,\Gc(u,0)\bigr)\wN_N[E_F]\longrightarrow0 .
\end{equation*}
\end{proposition}

\begin{proof}
By \eqref{eq:o-momentK} every subsequence has a further one along which \(\wN_N[E_F]\) converges to a number \(\chi\) and for all real neutral \(u\in C_c^\infty(\Cyl\setminus\{0\})\)
\begin{equation}\label{eq:o-T}
 \wN_N[H(u)E_F]-\ii\,\Gc(u,F)\,\wN_N[E_F]\longrightarrow\mathsf T(u).
\end{equation}
The numbers \(\wN_N[E_F]\) are bounded by Lemma~\ref{lem:o-compare}(c). Since \(\Gc(-\Delta\varphi,F)=\frac2\theta\int\varphi F\), Lemma~\ref{lem:o-SD} gives \(\mathsf T(-\Delta\varphi)=0\) for \(\varphi\in C_c^\infty(\Cyl\setminus\{0\})\). We extend \(\mathsf T\) to all test functions by \(u\mapsto\mathsf T(u-(\int u)\psi)\) with a fixed probability density \(\psi\). By \eqref{eq:o-momentK} this is a distribution on \(\Cyl\setminus\{0\}\), and it is harmonic. So there is a harmonic function \(\mathsf t\) on \(\Cyl\setminus\{0\}\), single valued and with complex values, with \(\mathsf T(u)=\int\mathsf tu\) for all neutral \(u\).

\emph{Near \(0\).} Let \(|z|\) be small, and let \(\psi_z\) be a smooth radial probability density about \(z\) with radius \(r=\frac{\eta_0}{64}|z|\) and \(|\nabla\psi_z|\le Cr^{-3}\). By the mean value property \(\nabla\mathsf t(z)=-\int\mathsf t\,\nabla\psi_z\). The components of \(\nabla\psi_z\) are neutral. By \eqref{eq:o-moment} with \(s=2r\) and \(d=|z|\), and since \(\Gc(\cdot,F)\) is smooth near \(0\),
\begin{equation}\label{eq:o-near}
 |\nabla\mathsf t(z)|\le C|z|^{-\gamma}r^2r^{-3}+C\le C|z|^{-1-\gamma}.
\end{equation}

\emph{At the ends.} Let \(\psi\) be a smooth radial probability density of small radius about \(0\), and \(\psi_z=\psi(\cdot-z)\). For \(\pm y\ge1\) Lemma~\ref{lem:o-compare}(c), with a level \(y_1\) such that the support of \(F\) is in \(\{|y|>y_1\}\), and the convergence of the moments under \(\mu_{k,N}\) give
\begin{equation*}
 \limsup_{N\to\infty}\bigl|\wN_N[H(\psi_z-\psi_{\pm\ii})E_F]\bigr|\le C\,\Gc(\psi_z-\psi_{\pm\ii},\psi_z-\psi_{\pm\ii})^{1/2}\le C(1+|y|)^{1/2}.
\end{equation*}
By \eqref{eq:t-Gc} \(\Gc(\psi_z-\psi_{\pm\ii},F)=-\frac{\pi q}\theta|y|+O(1)\). By the mean value property \(\mathsf T(\psi_z-\psi_{\pm\ii})=\mathsf t(z)-\mathsf t(\pm\ii)\). So
\begin{equation}\label{eq:o-ends}
 \mathsf t(z)=\ii\chi\,\frac{\pi q}\theta\,|y|+O(|y|^{1/2})\qquad(y\to\pm\infty).
\end{equation}

\emph{Conclusion.} The function \(\mathsf t_0=-\ii\pi q\chi\,\Gc(\cdot,0)\) is harmonic on \(\Cyl\setminus\{0\}\), \(|\nabla\mathsf t_0|\le C/|z|\) near \(0\), and \(\mathsf t_0=\ii\chi\frac{\pi q}\theta|y|+O(1)\) at the ends. So \(\mathsf t'=\mathsf t-\mathsf t_0\) is harmonic on \(\Cyl\setminus\{0\}\), \(|\mathsf t'|\le C|y|^{1/2}\) for \(|y|\ge1\), and \(|\nabla\mathsf t'|\le C|z|^{-1-\gamma}\) near \(0\). Consider the Fourier expansion of \(\mathsf t'\) in \(x\), for \(y>0\) and for \(y<0\). The coefficient of order zero is an affine function of \(y\), and it is constant because of the bound at the ends. The other coefficients are combinations of \(\ee^{\pm2\pi ry}\) and decay. So \(\partial_z\mathsf t'\) and \(\bar\partial_z\mathsf t'\) tend to zero at both ends. The function \(\partial_z\mathsf t'\) is holomorphic on \(\Cyl\setminus\{0\}\). Since \(1+\gamma<3\), it has a pole of order at most two at \(0\). So
\begin{equation*}
 \partial_z\mathsf t'=a\,\frac{\pi^2}{\sin^2\pi z}+b\,\pi\cot\pi z+b' .
\end{equation*}
Indeed the difference of \(\partial_z\mathsf t'\) and the first two terms with suitable \(a,b\) is holomorphic and bounded on \(\Cyl\), hence constant. The limits \(b'\mp\ii\pi b\) at \(y\to\pm\infty\) vanish, so \(b=b'=0\). In the same way \(\bar\partial_z\mathsf t'\) is a multiple \(a'\) of the complex conjugate of \(\pi^2/\sin^2\pi z\). Hence \(\mathsf t'=\mathrm{const}-a\,\pi\cot\pi z-a'\,\overline{\pi\cot\pi z}\), and for all real neutral \(u\)
\begin{equation}\label{eq:o-T2}
 \mathsf T(u)=-\ii\pi q\chi\,\Gc(u,0)-a\,\LL(u)-a'\,\overline{\LL(u)} .
\end{equation}
If \(\LL(u)=0\), then \eqref{eq:o-T} and \eqref{eq:o-T2} give the claim along the subsequence. As every subsequence has such a further subsequence, the proposition follows.
\end{proof}

A pole of order two would come from fields with the exponent of the first derivative of a primary field. We exclude them in Section~\ref{sec:tori}. A pole of order three is excluded here, because \(\gamma<2\).

\subsection{The limit of all smeared exponentials}\label{ssec:o-all}

\begin{proposition}\label{prop:o-all}
Every sequence of even \(N\to\infty\) has a subsequence along which the limits
\begin{equation*}
 \chi^{(k)}(f)=\lim\wN_N[E_f]
\end{equation*}
exist for all \(k,q\in\Z\) and all \(f\in\cF_q\). There are complex constants \(c_i^{(k)}(q)\) with
\begin{equation}\label{eq:o-all}
 \chi^{(k)}(f)=\ee^{-\frac12\Gc(f,f)+\pi q\Gc(f,0)}\Bigl(c_0^{(k)}(q)+c_1^{(k)}(q)\,\LL(f)+c_2^{(k)}(q)\,\overline{\LL(f)}\Bigr),
\end{equation}
and \(c_i^{(k)}(q)=0\) for \(|q|\ge2\). If \(\gamma<1\), then \(c_1^{(k)}(q)=c_2^{(k)}(q)=0\) for all \(k,q\). For every \(\epsilon>0\) there is \(C_\epsilon\) with \(|c_i^{(k)}(q)|\le C_\epsilon\ee^{\epsilon k^2}\) for all \(k,q,i\).

Moreover, let \(f_N\) be real bounded functions with supports in a fixed compact subset of \(\{y\ne0\}\) and \(\int f_N=\pi q\), and let \(f_N\to f\) uniformly with a continuous \(f\). Then along the subsequence \(\wN_N[E_{f_N}]\) converges to the right side of \eqref{eq:o-all}.
\end{proposition}

\begin{proof}
\emph{Existence.} Let \(f,f'\) be bounded functions with \(\int f=\int f'=\pi q\) and with supports in a compact subset \(\mathsf D_0\) of \(\{y\ne0\}\). Then
\begin{equation*}
 \wN_N[E_{f'}]-\wN_N[E_f]=\ii\int_0^1\wN_N\bigl[H(f'-f)E_{f+s(f'-f)}\bigr]\dd s,
\end{equation*}
and by \eqref{eq:o-momentK} this is at most \(C(\mathsf D_0)\|f'-f\|_\infty\) in absolute value. So the convergence for a countable dense set of functions \(f\), for all \(k\) and \(q\), implies the convergence for all \(f\in\cF_q\). A diagonal argument gives the subsequence. In the last claim, \(f\) is a uniform limit of functions \(f^\varepsilon\in\cF_q\) with supports in a fixed compact subset of \(\{y\ne0\}\). Both \(\limsup_N|\wN_N[E_{f_N}]-\wN_N[E_{f^\varepsilon}]|\) and the change of the right side of \eqref{eq:o-all} tend to zero as \(f^\varepsilon\to f\). So the last claim follows from \eqref{eq:o-all}. We fix \(k\) and write \(\chi\) for \(\chi^{(k)}\).

\emph{The limit depends on \(\LL(f)\) only.} For \(f\in\cF_q\) put
\begin{equation*}
 \widehat X(f)=\chi(f)\,\ee^{\frac12\Gc(f,f)-\pi q\Gc(f,0)} .
\end{equation*}
Let the support of \(f\) be in \(\{|y|>y_1\}\), and let \(u\) be real, smooth and neutral with \(\LL(u)=0\), of one of the following two types:
\begin{enumerate}
\item[\textup{(i)}] the support of \(u\) does not meet \(\{y=0\}\), and \(\int_{y>0}u=\int_{y<0}u=0\);
\item[\textup{(ii)}] the support of \(u\) is in \(\{|x-\frac12|<\frac18,\ 0<|y|<\frac{y_1}2\}\).
\end{enumerate}
We claim that \(\wN_N[H(u)^2E_{f+su}]\) is bounded, uniformly in \(N\) and in \(s\) in a compact interval. For the type (i) write \(H(u)=H(u_+)+H(u_-)\) with the parts of \(u\) above and below the line \(y=0\), and use Lemma~\ref{lem:o-compare}(c). For the type (ii) use Lemma~\ref{lem:o-compare}(d) with \(\Psi=E_f\), up to a constant, and \(Y=H(u)^2\ee^{\ii sH(u)}\). So the functions \(s\mapsto\wN_N[E_{f+su}]\) have bounded second derivatives, and their first derivatives converge to the derivative of the limit. By Proposition~\ref{prop:o-pole}
\begin{equation*}
 \frac{\dd}{\dd s}\chi(f+su)=-\bigl(\Gc(u,f+su)-\pi q\,\Gc(u,0)\bigr)\chi(f+su),\qquad\text{that is}\qquad\frac{\dd}{\dd s}\widehat X(f+su)=0 .
\end{equation*}
Now let \(f,f'\in\cF_q\) with \(\LL(f)=\LL(f')\), both with supports in \(\{|y|>y_1\}\). The functions \(1\), \(\operatorname{Re}\cot\pi z\) and \(\operatorname{Im}\cot\pi z\) are linearly independent on every open set. So there is \(u_*\) of type (ii) with \(\int_{y>0}u_*=1\), \(\int_{y<0}u_*=-1\) and \(\LL(u_*)=0\). Let \(m=\int_{y>0}(f'-f)\). Then \(f'-f-mu_*\) is of type (i). So \(\widehat X(f)=\widehat X(f+mu_*)=\widehat X(f')\). Hence there is a function \(x_q\) on \(\C\) with \(\widehat X(f)=x_q(\LL(f))\) for \(f\in\cF_q\). Note that \(\LL\) maps \(\cF_q\) onto \(\C\).

\emph{\(x_q\) is a polynomial.} Fix real neutral smooth functions \(G_1,G_2\) and a smooth probability density \(\rho\) on the plane, all with supports in the unit disc about \(2\ii\), with \(\int G_1(w)w^{-1}\dd w=1\) and \(\int G_2(w)w^{-1}\dd w=\ii\). For small \(d>0\) let \(G_i^d(z)=d^{-1}G_i(z/d)\) and \(\rho^d(z)=d^{-2}\rho(z/d)\). Since \(\pi\cot\pi z=\frac1z+O(|z|)\), \(\LL(G_1^d)=1+O(d^2)\) and \(\LL(G_2^d)=\ii+O(d^2)\). After a small linear change of \(G_1^d,G_2^d\) we may assume \(\LL(G_1^d)=1\) and \(\LL(G_2^d)=\ii\). For \(s\in\R^2\) let
\begin{equation*}
 f_d(s)=\pi q\rho^d+s_1G_1^d+s_2G_2^d\in\cF_q .
\end{equation*}
Its support is in \(\{d\le y\le3d\}\), and \(\LL(f_d(s))=\pi q\LL(\rho^d)+s_1+\ii s_2\) with \(|\LL(\rho^d)|\le C/d\). By scaling
\begin{equation*}
 \Gc(G_i^d,G_j^d)=O(d^2),\qquad\Gc(G_i^d,\rho^d)=O(d),\qquad\Gc(G_i^d,0)=O(d),
\end{equation*}
and \(\Gc(\rho^d,\rho^d)\) and \(\Gc(\rho^d,0)\) are both equal to \(-\frac1{\pi\theta}\log d+O(1)\). So for \(s\in\C^2\) with \(|s|\le C/d\)
\begin{equation}\label{eq:o-scale}
 \tfrac12\Gc(f_d(s),f_d(s))-\pi q\,\Gc(f_d(s),0)=\frac{\pi q^2}{2\theta}\log d+O(1)=Kq^2\log d+O(1),
\end{equation}
where the left side is extended to \(\C^2\) as a quadratic polynomial in \(s\).

Let \(m=m_1+m_2\). By Lemma~\ref{lem:o-compare}(b), whose \(\Psi=E_{f_d(s)}\) depends on the arrows above the level \(d\) only, up to a constant, and by the convergence of the moments under \(\mu_{k,N}\),
\begin{align*}
 \limsup_{N\to\infty}\bigl|\wN_N\bigl[H(G_1^d)^{m_1}H(G_2^d)^{m_2}E_{f_d(s)}\bigr]\bigr|&\le C\,d^{-\gamma}\,\EE\bigl[\Hf(G_1^d)^{2m_1}\Hf(G_2^d)^{2m_2}\bigr]^{1/2}\\
 &\le C\,d^{-\gamma}(C'd)^m\sqrt{m!}
\end{align*}
for \(s\in\R^2\), with constants that do not depend on \(d,m_1,m_2\). Here we used that \(\Hf(G_i^d)\) is Gaussian with variance \(O(d^2)\). So \(s\mapsto\chi(f_d(s))\) is smooth, its Taylor series converges everywhere, and it extends to an entire function on \(\C^2\) with
\begin{equation*}
 |\chi(f_d(s))|\le C\,d^{-\gamma}\sum_{m\ge0}\frac{(C''d|s|)^m}{\sqrt{m!}}\le C\,d^{-\gamma}\qquad(|s|\le C/d).
\end{equation*}
Therefore \((\ell_1,\ell_2)\mapsto x_q(\ell_1+\ii\ell_2)\) extends to an entire function on \(\C^2\). It is the same function for all \(d\), and by \eqref{eq:o-scale} it is at most \(C\,d^{Kq^2-\gamma}\) for \(|\ell|\le1/d\). So it is at most \(C(1+|\ell|)^{\gamma-Kq^2}\) on \(\C^2\). By Liouville's theorem \(x_q\) is a polynomial in \((\ell_1,\ell_2)\) of degree at most \(\gamma-Kq^2\), and it is zero if this number is negative. Since \(\gamma<2\) and \(K\ge\frac12\), the degree is at most one for \(q=0\) and \(q=\pm1\), and \(x_q=0\) for \(|q|\ge2\). If \(\gamma<1\), the degree is zero. This is \eqref{eq:o-all}.

\emph{Growth in \(k\).} The number \(c_i^{(k)}(q)\) is a linear combination of \(\chi^{(k)}(f_l)\) for finitely many fixed functions \(f_l\in\cF_q\), with coefficients that do not depend on \(k\). Let the supports of the \(f_l\) be in \(\{|y|>y_1\}\), and use \eqref{eq:o-cut} with small \(a,b<y_1\). By \eqref{eq:t-block} \(|\chi^{(k)}(f_l)|\le C_{a,b}\,\ee^{2\theta k^2(a+b)}\), where \(C_{a,b}\) does not depend on \(k\).
\end{proof}

\subsection{Symmetries of the constants}\label{ssec:o-sym}

\begin{lemma}\label{lem:o-sym}
Take a subsequence as in Proposition~\textup{\ref{prop:o-all}}.
\begin{enumerate}
\item[\textup{(i)}] For \(A\in\{\Rs,\Ss\}\): \(c_0^{(k)}(0)=0\), \(c_0^{(-k)}(q)=c_0^{(k)}(q)\), and \(c_i^{(-k)}(q)=-c_i^{(k)}(q)\) for \(i=1,2\).
\item[\textup{(ii)}] For \(A=\hs_e\), if \(N\phi_N\to\infty\): \(c_0^{(k)}(0)=0\) and \(c_0^{(-k)}(\pm1)=c_0^{(k)}(\pm1)\).
\item[\textup{(iii)}] There are real numbers \(c_A^{(k)}=c_A^{(-k)}\) with
\begin{equation}\label{eq:o-real}
 c_0^{(k)}(1)=c_0^{(k)}(-1)=\tfrac12c_{\Rs}^{(k)}\ \text{ for }A=\Rs,\qquad c_0^{(k)}(\pm1)=\mp\frac{c_A^{(k)}}{2\ii}\ \text{ for }A\in\{\Ss,\hs_e\}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(g\) be a symmetry of the cylinder that fixes the position of the field, and \(h'=h\circ g^{-1}+\varepsilon(g)\). It maps \(\mu_{k,N}\) to \(\mu_{k',N}\) with \(k'=\pm k\), and \(A_0(h')=(-1)^{\varepsilon(g)}A_0(h)\) by \eqref{eq:t-sym}.

\emph{Reflection in the horizontal line through \(0\).} If \(A\in\{\Rs,\Ss\}\), or if \(e\) is a horizontal edge, this map exchanges the colours, and \(k'=k\). Here \(H'(z)=H(\bar z)+1\), so \(E_f(h')=(-1)^qE_{f(\bar\cdot)}(h)\) and \(\chi^{(k)}(f)=-(-1)^q\chi^{(k)}(f(\bar\cdot))\). For \(f=0\) this gives \(c_0^{(k)}(0)=0\). For a vertical edge \(e\), \(|c_0^{(k)}(0)|=\lim\phi_N^{-1}|\mu_{k,N}[\hs_e]|\le\lim\frac{2|k|}{N\phi_N}=0\) by \eqref{eq:t-anti}.

\emph{Half turn about \(0\).} It turns up arrows into down arrows, so \(k'=-k\), and \(H'(z)=H(-z)+\varepsilon(g)\). If \(A\in\{\Rs,\Ss\}\), then \(\varepsilon(g)=0\), and \(\chi^{(-k)}(f)=\chi^{(k)}(f(-\,\cdot))\). As \(\LL(f(-\,\cdot))=-\LL(f)\), the other claims of (i) follow. If \(A=\hs_e\), then \(\varepsilon(g)=1\), and \(\chi^{(-k)}(f)=-(-1)^q\chi^{(k)}(f(-\,\cdot))\). This gives (ii).

\emph{Reversal \(h'=-h\).} It maps \(\mu_{k,N}\) to \(\mu_{-k,N}\), and \(E_f(h')=E_{-f}(h)\). So \(c_0^{(-k)}(q)=\pm c_0^{(k)}(-q)\), with the sign \(+\) for \(\Rs\) and \(-\) for \(\Ss\) and \(\hs_e\). Moreover \(\wN_N\) is real, so \(\overline{\chi^{(k)}(f)}=\chi^{(k)}(-f)\) and \(\overline{c_0^{(k)}(q)}=c_0^{(k)}(-q)\). Together with \(c_0^{(-k)}(\pm1)=c_0^{(k)}(\pm1)\) this gives (iii).
\end{proof}

In \eqref{eq:o-all} a function \(E_f\) with \(\int f=\pi q\) is paired with a field that behaves like \(\ee^{-\ii\pi qh}\). So, if \(c_1^{(k)}\) and \(c_2^{(k)}\) vanish, \eqref{eq:o-real} says that \(\Rs\) becomes \(c_{\Rs}\cos\pi h\), and \(\Ss\) and \(\hs_e\) become \(c_{\Ss}\sin\pi h\) and \(c_{\hs}\sin\pi h\). The precise statement is \eqref{eq:to-rep} below.

\section{Electric fields on tori}\label{sec:tori}

We prove Theorem~\ref{thm:torus}. Sections~\ref{ssec:to-E} to~\ref{ssec:to-fields} hold for \(\sqrt3\le c\le2\) and for every set \(\cA\) of fields that is \(\gamma\)-bounded, with the normalization \(\phi_N\). From Section~\ref{ssec:to-readings} on let \(\sqrt3\le c<2\), \(\phi_N=n(N)\) and \(\gamma<2\) as in Lemma~\ref{lem:t-bounded}.

\subsection{The compactified field}\label{ssec:to-E}

Let \(\EE_\tau\) be the limit law in \inp{T5}, let \(P(k,m)\) be the law \eqref{eq:t-Pkm} of the periods, and \(\Gc_\tau\) the covariance of \(X\). Let
\begin{equation}\label{eq:to-g}
 g_\tau=\lim_{z\to0}\bigl(\Gc_\tau(z,0)-\Gc(z,0)\bigr).
\end{equation}
For \(z_0=u_0+\ii y_0\), a radial smooth probability density \(\rho^\varepsilon\) with support in the disc of radius \(\varepsilon\) about \(0\), and \(s\in\{1,-1\}\) let
\begin{equation}\label{eq:to-wick}
 \wick{\ee^{\ii s\pi h(z_0)}}=\ee^{\frac{\pi^2}2\Gc(\rho^\varepsilon,\rho^\varepsilon)}\,\exp\Bigl(\ii s\pi\int h(z)\,\rho^\varepsilon(z-z_0)\,\dd z\Bigr).
\end{equation}

\begin{lemma}\label{lem:to-E}
Let \(w_1,\dots,w_p\) be distinct points of \(\TT_\tau\), \(s\in\{1,-1\}^p\), and let \(\varepsilon\) be so small that the discs of radius \(\varepsilon\) about these points are disjoint. Then
\begin{equation}\label{eq:to-boson}
 \EE_\tau\Bigl[\prod_{j=1}^p\wick{\ee^{\ii s_j\pi h(w_j)}}\Bigr]=\cE_\tau(w,s).
\end{equation}
If \(\sum_js_j=0\), then the following holds.
\begin{enumerate}
\item[\textup{(a)}] \(\cE_\tau(w,s)\) is positive and continuous on distinct points of \(\TT_\tau\).
\item[\textup{(b)}] If \(w_j'=-\ii w_j/\tau\), then \(\cE_{1/\tau}(w',s)=\tau^{pK}\cE_\tau(w,s)\).
\item[\textup{(c)}] For distinct \(z_1,\dots,z_p\in\C\), \(\cE_\tau(xz,s)=(1+o(1))\prod_{i<j}(2\pi x|z_i-z_j|)^{2Ks_is_j}\) as \(x\downarrow0\).
\end{enumerate}
\end{lemma}

\begin{proof}
If \(\sum s_j\ne0\), then the left side of \eqref{eq:to-boson} vanishes, because \(V\) is uniform. Let \(\sum s_j=0\). Then \(\sum_{i<j}s_is_j=-\frac p2\), and for all numbers \(x_i\)
\begin{equation}\label{eq:to-squares}
 \sum_{i<j}s_is_j(x_i-x_j)^2=-\Bigl(\sum_is_ix_i\Bigr)^2 .
\end{equation}
We first show
\begin{equation}\label{eq:to-theta}
 \Gc_\tau(z,0)=g_\tau-\frac1{\pi\theta}\log\left|\frac{2\pi\,\vartheta_1(z|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|+\frac{y^2}{\theta\tau}\qquad(z=x+\ii y).
\end{equation}
The right side has the same Laplacian and the same singularity as \(\Gc_\tau(\cdot,0)\). It has the period \(1\), and it has the period \(\ii\tau\), because \(|\vartheta_1(z+\ii\tau|\ii\tau)|=\ee^{\pi\tau+2\pi y}|\vartheta_1(z|\ii\tau)|\). So the two sides differ by a constant. By \eqref{eq:to-g} it is zero.

A function \(\Gc_\tau(z,\cdot)\) has the constant Laplacian \(\frac2{\theta\tau}\) away from \(z\), and so has \(\Gc_\tau(\cdot,0)-\Gc(\cdot,0)\) near \(0\). With \(m_2=\int|z|^2\rho^\varepsilon(z)\,\dd z\) and \(\rho_j=\rho^\varepsilon(\cdot-w_j)\) the averages over the discs are
\begin{equation}\label{eq:to-average}
 \Gc_\tau(\rho_i,\rho_j)=\Gc_\tau(w_i,w_j)+\frac{m_2}{\theta\tau}\quad(i\ne j),\qquad\Gc_\tau(\rho_j,\rho_j)=\Gc(\rho^\varepsilon,\rho^\varepsilon)+g_\tau+\frac{m_2}{\theta\tau}.
\end{equation}
The terms with \(m_2\) cancel in \(\sum_{i,j}s_is_j\Gc_\tau(\rho_i,\rho_j)\), because \(\sum s_j=0\). By \eqref{eq:t-field} the left side of \eqref{eq:to-boson} is
\begin{equation}\label{eq:to-E2}
 \exp\Bigl(-\frac{\pi^2p}2g_\tau-\pi^2\sum_{i<j}s_is_j\Gc_\tau(w_i,w_j)\Bigr)\sum_{k,m\in\Z}P(k,m)\,\ee^{2\pi\ii(kX+mY/\tau)},
\end{equation}
with \(X=\sum s_ju_j\) and \(Y=\sum s_jy_j\). By \eqref{eq:to-theta}, \eqref{eq:to-squares} and \(\pi^2/(\pi\theta)=2K\) the first factor is
\begin{equation*}
 \prod_{i<j}\left|\frac{2\pi\vartheta_1(w_i-w_j|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|^{2Ks_is_j}\ee^{\pi^2Y^2/(\theta\tau)} .
\end{equation*}
By Poisson summation
\begin{equation*}
 \frac{\sum_m\ee^{-\theta m^2/\tau+2\pi\ii mY/\tau}}{\sum_m\ee^{-\theta m^2/\tau}}=\frac{\sum_j\ee^{-\pi^2\tau(j-Y/\tau)^2/\theta}}{\sum_j\ee^{-\pi^2\tau j^2/\theta}}=\ee^{-\pi^2Y^2/(\theta\tau)}\,\frac{\sum_j\ee^{-\frac{\pi^2}\theta(\tau j^2+2jY)}}{\sum_j\ee^{-\frac{\pi^2}\theta\tau j^2}} .
\end{equation*}
The product is \eqref{eq:cE}. This proves \eqref{eq:to-boson}, and \(\cE_\tau(w,s)\) is equal to \eqref{eq:to-E2}.

(a) The expression \eqref{eq:to-E2} does not depend on the representatives of the points and is continuous. The sums over \(k\) and over \(m\) are positive by Poisson summation.

(b) The map \(z\mapsto z'=-\ii z/\tau\) maps \(\TT_\tau\) to \(\TT_{1/\tau}\). So \(\Gc_{1/\tau}(z',w')=\Gc_\tau(z,w)\). Since \(\Gc(z,0)=-\frac1{\pi\theta}\log(2\pi|z|)+o(1)\) as \(z\to0\), \eqref{eq:to-g} gives
\begin{equation}\label{eq:to-grot}
 g_{1/\tau}=g_\tau-\frac1{\pi\theta}\log\tau .
\end{equation}
So the first factor in \eqref{eq:to-E2} is multiplied by \(\tau^{pK}\). For the rotated points \(X'=Y/\tau\) and \(Y'=-X/\tau\). The substitution \(k'=m\), \(m'=-k\) shows that the sum does not change.

(c) Here \(X\) and \(Y\) are \(O(x)\), so the two quotients of sums in \eqref{eq:cE} tend to one, and \(\vartheta_1(v|\ii\tau)/\vartheta_1'(0|\ii\tau)=v(1+o(1))\) as \(v\to0\).
\end{proof}

\subsection{Limits of traces}\label{ssec:to-traces}

A \emph{cut} is made through a row of vertical edges. We only use cuts for which the face to the right of column \(0\) is primal. So the number of rows of vertices between two cuts is even. In the test vectors of \inp{T10} we take this face as the fixed face. Then the height in the test vectors is the height with the colours of the torus or of the cylinder.

Let \(\cV\) be the space of the finite linear combinations of the functions
\begin{equation*}
 \ee^{2\pi\ii j\beta}\exp\Bigl(\ii\operatorname{Re}\sum_{r=1}^Ja_rZ_r\Bigr),\qquad j\in\Z,\ J\ge1,\ a_r\in\C .
\end{equation*}
They are bounded and continuous, and \(\cV\) is dense in \(L^2(\nu)\). By \eqref{eq:t-gram} \(\lim_{\delta\to0}\lim_N\|b_{F,\delta}-b_{F',\delta}\|=\|F-F'\|\). So in the last statement of \inp{T10} the functions \(F\) can be chosen in \(\cV\).

\begin{definition}\label{def:to-strip}
A \emph{strip operator} is a sequence \(X=X^{(N)}\) of matrices on the rows of \(N\) arrows that preserve the blocks and have the following two properties.
\begin{enumerate}
\item[\textup{(i)}] \(X=U^jX'U^j\) with \(j/N\to s>0\) and \(\|X'\|_\HS\le C\).
\item[\textup{(ii)}] For all \(k\in\Z\) and \(F,G\in\cV\) the limit \(\cJ_k(G,F)=\lim_{\delta\to0}\lim_{N\to\infty}\langle b_{G,\delta},Xb_{F,\delta}\rangle\) exists, with test vectors in the block \(k\).
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:to-trace}
Let \(X_1,\dots,X_p\), \(p\ge1\), be strip operators. Then the trace of \(X_p\cdots X_1\), the traces of its blocks and the number \(\langle v_0,X_p\cdots X_1v_0\rangle\) converge as \(N\to\infty\). The limits depend only on the forms \(\cJ_k\) of the \(X_i\). The limit of the trace is the sum over \(k\) of the limits for the blocks. More precisely, the sum of the traces over the blocks with \(|k|>k_0\) tends to zero as \(k_0\to\infty\), uniformly in \(N\ge N(k_0)\). Moreover, for all \(k\) and all labels, \(\langle e_{\bl'}(k),X_ie_{\bl}(k)\rangle\) converges to a number that depends only on \(\cJ_k\).
\end{lemma}

\begin{proof}
By \inp{T4} \(\|X\|\le\|X'\|_\HS\le C\) for a strip operator \(X\). So \(|\cJ_k(G,F)|\le C\|G\|\|F\|\) by \eqref{eq:t-gram}, and \(\cJ_k\) extends to a bounded form on \(L^2(\nu)\). By \inp{T10}, with functions in \(\cV\), \(\langle e_{\bl'}(k),Xe_{\bl}(k)\rangle\to\cJ_k(\Phi_{\bl'},\Phi_{\bl})\). This is the last claim.

For \(D>0\) let \(\Pi_D\) be the orthogonal projection on the span of the eigenvectors of \(U\) with eigenvalues of absolute value at least \(\ee^{-D/N}\). Its rank is bounded as \(N\to\infty\), because \(\Tr U^{M'}\) is bounded for even \(M'\) with \(M'/N\to1\), and each eigenvalue in the range of \(\Pi_D\) contributes at least \(\ee^{-2D}\). For the same reason and by \inp{T2} there is \(k(D)\) such that for large \(N\) only the blocks with \(|k|\le k(D)\) contribute to \(\Pi_D\). By \inp{T2}, \inp{T3} and \inp{T10}, for all but countably many \(D\), the range of \(\Pi_D\) is spanned for large \(N\) by the vectors \(e_{\bl}(k)\) with \(\theta k^2+E_{\bl}<D\).

Let \(X_i=U^{j_i}X_i'U^{j_i}\) and \(s>0\) smaller than all limits of \(j_i/N\). Then \(\|(1-\Pi_D)U^{j_i}\|\le\ee^{-sD}\) for large \(N\). If \(p\ge2\), then \(\|X_i-\Pi_DX_i\Pi_D\|_\HS\le C\ee^{-sD}\), and the trace of the product changes by at most \(C\ee^{-sD}\) if each \(X_i\) is replaced by \(\Pi_DX_i\Pi_D\). If \(p=1\), then
\begin{equation*}
 \bigl|\Tr\bigl((1-\Pi_D)X_1\bigr)\bigr|=\bigl|\Tr\bigl((1-\Pi_D)U^{2j_1}X_1'\bigr)\bigr|\le\ee^{-sD}\,\|U^{j_1}\|_\HS\,\|X_1'\|_\HS\le C\ee^{-sD}.
\end{equation*}
The same bounds hold for the sum over any set of blocks. The trace with the operators \(\Pi_DX_i\Pi_D\) is a finite sum of products of matrix elements between the vectors \(e_{\bl}(k)\), and these converge. It has no contribution from the blocks with \(|k|>k(D)\). Let first \(N\to\infty\) and then \(D\to\infty\). This proves the statements on traces.

For the last number note that \(\Pi_Dv_0=v_0\), and that \(\|e_{\mathbf0}(0)-v_0\|\to0\) for the label \(\mathbf0\) with \(E_{\mathbf0}=0\), because \(\Phi_{\mathbf0}=1\) and \(b_{1,\delta}=v_0\). The same argument applies.
\end{proof}

\paragraph{Smooth strips.} Fix a block \(k\) and a strip between two cuts at the heights \(y_-<y_+\), up to \(o(1)\), with \(l_N\) rows of vertices, \(l_N/N\to l=y_+-y_-\). Let \(H=h-2kx\), a function on the cylinder. Let \(Y\) be a polynomial in variables \(H(u_1),\dots,H(u_n)\) with smooth neutral functions \(u_i\), multiplied by \(\ee^{\ii H(f)}\) with a real continuous \(f\) and \(\int f\in\pi\Z\). All these functions have compact supports in the interior of the strip. We also allow \(\ee^{\ii H(f_N)}\) in place of \(\ee^{\ii H(f)}\) with bounded \(f_N\to f\) uniformly, with supports in a fixed compact set and \(\int f_N=\int f\). Let \(X_Y\) be the matrix of the strip with the factor \(Y\), divided by \(\Lambda_0^{l_N}\), in the block \(k\), and zero in the other blocks. Then \(X_Y\) is a strip operator with
\begin{equation}\label{eq:to-smoothform}
 \cJ_k(G,F)=\ee^{-\theta k^2l}\;\EE\bigl[\,\overline{G(\Yp(y_+))}\;Y\;F(\Yp(y_-))\bigr],
\end{equation}
where on the right side \(Y\) is evaluated at \(H=\Hf\) and \(\Yp\) is the process that belongs to \(\Hf\). To see this, note first that a neutral bounded function on the cylinder is a sum of neutral functions with supports in small squares, as before \eqref{eq:o-momentK}. For a law on a torus let \([\,\cdot\,;k]\) mean that the expectation is restricted to the event that the horizontal period is \(2k\). By \eqref{eq:t-HS}, \eqref{eq:t-trace} and \eqref{eq:t-moments}
\begin{equation*}
 \|X_Y'\|_\HS^2\le\Tr U^L\;\EE_{N,L}\bigl[|Y\,\vartheta Y|;\,k\bigr]\le C_k ,
\end{equation*}
which is (i). For \(F\in\cV\) the factor \(F\) in the definition of \(b_{F,\delta}\) is a linear combination of functions \(\ee^{\ii H(f')}\) with \(\int f'\in\pi\Z\), because the average of \(\beta\) is \(\frac12H(\rho_\delta)\) and the averages of the \(Z_r\) are linear functions of \(H\) with neutral densities. The densities converge uniformly to smooth functions with supports in \(\{y_--\delta<y<y_-\}\), and for \(G\) in \(\{y_+<y<y_++\delta\}\). So \(\langle b_{G,\delta},X_Yb_{F,\delta}\rangle\) is \((\Lambda_k/\Lambda_0)^{l_N}\) times the expectation under \(\mu_{k,N}\) of a combination of such exponentials with the factor \(Y\). By \inp{T9}, \inp{T2} and the bounds for the moments after \eqref{eq:o-momentK} it converges to the same expression for the averages of \(\Yp\) over \(\rho_\delta\). For continuous \(f\) and for \(f_N\to f\) we use that \(|\ee^{\ii H(f_N)}-\ee^{\ii H(f^\varepsilon)}|\le|H(f_N-f^\varepsilon)|\) for smooth \(f^\varepsilon\to f\). As \(\Yp\) has continuous paths, \(\delta\to0\) gives \eqref{eq:to-smoothform}.

Now divide \(\TT_{N,M}\), \(M/N\to\tau\), by cuts into \(p\ge1\) strips, and let \(Y_i\) be functions as above for these strips, in the same block \(k\). By \eqref{eq:t-field}, \inp{T5} and \eqref{eq:t-moments}
\begin{equation}\label{eq:to-smoothtrace}
 \Tr\bigl(X_{Y_p}\cdots X_{Y_1}\bigr)=\Tr U^M\;\EE_{N,M}\bigl[Y_1\cdots Y_p;\ k\bigr]\longrightarrow\Zp_\tau\;\EE_\tau\bigl[Y_1\cdots Y_p;\ k\bigr].
\end{equation}
On the right side \(H=h-2kx\) with \(h\) from \eqref{eq:t-field}. Each \(Y_i\) is well defined, because \(H\) is a function on each strip up to a constant in \(2\Z\).

\subsection{The field as a smooth strip}\label{ssec:to-fields}

Let \(A\in\cA\) be a field in column \(0\), \(j/N\to a>0\), \(l/N\to b>0\), such that the matrix
\begin{equation}\label{eq:to-XA}
 X_A=\phi_N^{-1}\,U^j\Mm_AU^l
\end{equation}
is that of a strip between two cuts. Take a subsequence as in Proposition~\ref{prop:o-all}. Then \(X_A\) is a strip operator. Indeed (i) is Lemma~\ref{lem:t-strips}. For \(F,G\in\cV\) in the block \(k\)
\begin{equation*}
 \langle b_{G,\delta},X_Ab_{F,\delta}\rangle=\Bigl(\frac{\Lambda_k}{\Lambda_0}\Bigr)^{j+l+h_A}\wN_N\bigl[\,\overline GF\,\bigr],
\end{equation*}
and \(\overline GF\) is a combination of functions \(E_{f_N}\) with \(\int f_N\in\pi\Z\) and supports near \(y=a\) and \(y=-b\), as for smooth strips. So Proposition~\ref{prop:o-all} gives (ii).

We now write the limit form as that of a smooth strip. Let \(\rho^\varepsilon\) be as in \eqref{eq:to-wick}, and \(\partial=\frac12(\partial_x-\ii\partial_y)\). In the block \(k\) let
\begin{equation}\label{eq:to-O}
 O^{(k)}=\sum_{q\in\{-1,0,1\}}\Bigl(c_0^{(k)}(q)+2\pi\ii\theta\,c_1^{(k)}(q)\,H(\partial\rho^\varepsilon)+2\pi\ii\theta\,c_2^{(k)}(q)\,H(\bar\partial\rho^\varepsilon)\Bigr)\,\ee^{\frac{\pi^2q^2}2\Gc(\rho^\varepsilon,\rho^\varepsilon)-\ii\pi qH(\rho^\varepsilon)} .
\end{equation}

\begin{lemma}\label{lem:to-rep}
Let \(f\) be real and continuous with compact support in \(\{|y|>\varepsilon\}\) and \(\int f=\pi q\), \(q\in\Z\). Then \(\EE[\ee^{\ii\Hf(f)}O^{(k)}]\), with \(O^{(k)}\) evaluated at \(H=\Hf\), is the right side of \eqref{eq:o-all}. So for \(\varepsilon<\min(a,b)\) the form \(\cJ_k\) of \(X_A\) is that of the smooth strip between the same cuts with the factor \(O^{(k)}\) in the block \(k\).
\end{lemma}

\begin{proof}
The terms in \eqref{eq:to-O} with another \(q\) give zero, because the constant in \(\Hf\) is uniform. Let \(|q|\le1\) and \(\mathsf q=f-\pi q\rho^\varepsilon\), a neutral function. For \(z\) in the support of \(f\) the function \(\Gc(z,\cdot)\) is harmonic in the disc of radius \(\varepsilon\) about \(0\), and \(\rho^\varepsilon\) is radial. So
\begin{equation*}
 \Gc(f,\rho^\varepsilon)=\Gc(f,0),\qquad-\Gc(f,\partial\rho^\varepsilon)=\int f(z)\,\partial_{z_0}\Gc(z,z_0)\Big|_{z_0=0}\dd z=\frac{\LL(f)}{2\pi\theta},
\end{equation*}
because \(\partial_{z_0}\log|2\sin\pi(z-z_0)|=-\frac\pi2\cot\pi(z-z_0)\). By the symmetry \(z\mapsto-z\) also \(\Gc(\partial\rho^\varepsilon,\rho^\varepsilon)=0\). So
\begin{align*}
 \ee^{\frac{\pi^2q^2}2\Gc(\rho^\varepsilon,\rho^\varepsilon)}\,\EE\,\ee^{\ii\Hf(\mathsf q)}&=\ee^{\frac{\pi^2q^2}2\Gc(\rho^\varepsilon,\rho^\varepsilon)-\frac12\Gc(\mathsf q,\mathsf q)}=\ee^{-\frac12\Gc(f,f)+\pi q\Gc(f,0)},\\
 2\pi\ii\theta\;\EE\bigl[\Hf(\partial\rho^\varepsilon)\ee^{\ii\Hf(\mathsf q)}\bigr]&=2\pi\ii\theta\cdot\ii\,\Gc(\partial\rho^\varepsilon,\mathsf q)\;\EE\,\ee^{\ii\Hf(\mathsf q)}=\LL(f)\;\EE\,\ee^{\ii\Hf(\mathsf q)} .
\end{align*}
The term with \(\bar\partial\rho^\varepsilon\) gives the complex conjugate \(\overline{\LL(f)}\), because \(f\) is real. The first claim follows. By \eqref{eq:to-smoothform} the two forms agree on \(\cV\), and by \inp{T2} also the factors \(\ee^{-\theta k^2(a+b)}\) agree.
\end{proof}

\paragraph{Other positions.} Let \(A_v\) be a field at another place \(v\), with \(v/N\to z_0=u_0+\ii y_0\), in a strip whose cuts have a distance of order \(N\) from \(v\). Suppose that \(c_1^{(k)}(q)=c_2^{(k)}(q)=0\) for all \(k,q\) and \(c_0^{(k)}(0)=0\). Then the form of \(\phi_N^{-1}\) times the matrix of this strip with the factor \(A_v\) is, in each block \(k\), that of the smooth strip with the factor
\begin{equation}\label{eq:to-rep}
 O_{z_0}=c_0^{(k)}(1)\,\wick{\ee^{-\ii\pi h(z_0)}}+c_0^{(k)}(-1)\,\wick{\ee^{\ii\pi h(z_0)}} .
\end{equation}
For the proof let \(g\) be the translation by \(v\), and \(h'=h\circ g^{-1}+\varepsilon(g)\). It preserves \(\mu_{k,N}\), and \(A_v(h')=(-1)^{\varepsilon(g)}A_0(h)\). Moreover \(\int h'(z)f(z)\,\dd z=\int h(z)f(z+v/N)\,\dd z+\varepsilon(g)\pi q\). For odd \(q\) the two signs cancel. For even \(q\) all limits are zero. Since \(\rho^\varepsilon\) is radial, \(\int h\rho^\varepsilon(\cdot-z_0)=\int H\rho^\varepsilon(\cdot-z_0)+2ku_0\), which is the change of \(H\) under the translation. So \eqref{eq:to-rep} follows from \eqref{eq:to-O}.

\subsection{Two readings of one torus}\label{ssec:to-readings}

Now let \(\sqrt3\le c<2\) and \(A\in\{\Rs,\Ss\}\). Let \(M/N\to\tau\in(0,\infty)\). We pass to a subsequence such that Proposition~\ref{prop:o-all} holds for the width \(N\), with constants \(c_i^{(k)}(q)\), and also for the width \(M\), with constants \(c_i'^{(k)}(q)\), both for the normalization \(\phi_N\). This is possible, because \(\phi_M/\phi_N\) is bounded above and below.

\begin{proposition}\label{prop:to-const}
\(c_1^{(k)}(q)=c_2^{(k)}(q)=0\) for all \(k,q\). The numbers \(c_A^{(k)}\) in \eqref{eq:o-real} do not depend on \(k\). We write \(c_A\) for them, and \(c_A'\) for the width \(M\). Then \(c_A=\tau^Kc_A'\).
\end{proposition}

\begin{proof}
Let the field \(A_0\) be at the origin of \(\TT_{N,M}\). Let \(f\) be real and smooth with compact support in \((0,1)\times(0,\tau)\) and \(\int f=\pi q\), \(|q|\le1\). Let \(h(f)=\int hf\) with the height on this fundamental domain. Put \(C_\tau(q)=\ee^{-\pi^2q^2g_\tau/2}\) and
\begin{equation*}
 \alpha_f=\int xf,\qquad\beta_f=\frac1\tau\int yf,\qquad\LL_\tau(f)=2\pi\theta\int f(z)\,\partial_{z_0}\Gc_\tau(z,z_0)\Big|_{z_0=0}\,\dd z .
\end{equation*}

\emph{First reading.} Cut the torus into a strip that contains \(A_0\) and a strip that contains the support of \(f\). The second one, with the factor \(\ee^{\ii h(f)}\) of modulus one in all blocks, is a strip operator, and in the block \(k\) it is a smooth strip with \(h(f)=H(f)+2k\alpha_f\). By Lemma~\ref{lem:to-trace}, Lemma~\ref{lem:to-rep} and \eqref{eq:to-smoothtrace}
\begin{equation*}
 \lim\phi_N^{-1}\,\EE_{N,M}\bigl[A_0\ee^{\ii h(f)}\bigr]=\sum_{k\in\Z}\EE_\tau\bigl[O^{(k)}\ee^{\ii h(f)};\ k\bigr].
\end{equation*}
We compute the right side with \eqref{eq:t-field}. Only the terms of \(O^{(k)}\) with the given \(q\) contribute. Let \(\mathsf q=f-\pi q\rho^\varepsilon\). As in \eqref{eq:to-average}
\begin{equation*}
 \Gc_\tau(f,\rho^\varepsilon)=\Gc_\tau(f,0)+\frac{\pi q\,m_2}{2\theta\tau},\qquad\Gc_\tau(\rho^\varepsilon,\rho^\varepsilon)=\Gc(\rho^\varepsilon,\rho^\varepsilon)+g_\tau+\frac{m_2}{\theta\tau},
\end{equation*}
so the terms with \(m_2\) cancel and
\begin{equation*}
 \tfrac{\pi^2q^2}2\,\Gc(\rho^\varepsilon,\rho^\varepsilon)-\tfrac12\Gc_\tau(\mathsf q,\mathsf q)=-\tfrac12\Gc_\tau(f,f)+\pi q\,\Gc_\tau(f,0)-\tfrac{\pi^2q^2}2g_\tau .
\end{equation*}
The function \(\partial_{z_0}\Gc_\tau(z,z_0)\) is harmonic in \(z_0\) near \(0\). So \(-\Gc_\tau(f,\partial\rho^\varepsilon)=\LL_\tau(f)/(2\pi\theta)\), and \(\Gc_\tau(\rho^\varepsilon,\partial\rho^\varepsilon)=0\) by symmetry. The periods contribute \(\frac{2m}\tau\int y\,\partial\rho^\varepsilon=-\frac{2m}\tau\,\partial y=\frac{\ii m}\tau\) to \(H(\partial\rho^\varepsilon)\), and \(-\frac{\ii m}\tau\) to \(H(\bar\partial\rho^\varepsilon)\). Moreover \(\int x\rho^\varepsilon=\int y\rho^\varepsilon=0\). Hence
\begin{align}\label{eq:to-first}
 \lim\phi_N^{-1}\,\EE_{N,M}\bigl[A_0\ee^{\ii h(f)}\bigr]={}&C_\tau(q)\,\ee^{-\frac12\Gc_\tau(f,f)+\pi q\Gc_\tau(f,0)}\sum_{k,m\in\Z}P(k,m)\,\ee^{2\ii(k\alpha_f+m\beta_f)}\\
 &\times\Bigl[c_0^{(k)}(q)+c_1^{(k)}(q)\Bigl(\LL_\tau(f)-\frac{2\pi\theta m}\tau\Bigr)+c_2^{(k)}(q)\Bigl(\overline{\LL_\tau(f)}+\frac{2\pi\theta m}\tau\Bigr)\Bigr].\notag
\end{align}
The sum converges absolutely by the bound for the constants in Proposition~\ref{prop:o-all}.

\emph{Second reading.} Rotate the torus by \(-\frac\pi2\) about the origin, and divide lengths by \(M\). The point \(z\) becomes \(z'=-\ii z/\tau\). The rotation exchanges the colours, so \(h'=h\circ g^{-1}+1\) has the law of the height on \(\TT_{M,N}\), \(A_0(h')=-A_0(h)\), and \(\ee^{\ii h'(f')}=(-1)^q\ee^{\ii h(f)}\), where \(f'\) is the image of the density \(f\). So
\begin{equation*}
 \EE_{N,M}\bigl[A_0\ee^{\ii h(f)}\bigr]=s_q\,\EE_{M,N}\bigl[A_0\ee^{\ii h(f')}\bigr],\qquad s_q=-(-1)^q .
\end{equation*}
We apply \eqref{eq:to-first} to the right side, with the width \(M\) and \(1/\tau\) in place of \(\tau\). The support of \(f'\) lies in \((0,1)\times(-\frac1\tau,0)\). A translation by the period \(\ii/\tau\) changes nothing, because the periods are even and \(\int f'=\pi q\). We have \(\alpha_{f'}=\beta_f\) and \(\beta_{f'}=-\alpha_f\), so we substitute \(k'=m\) and \(m'=-k\). The weights \(P\) are the same in the new variables. By conformal invariance \(\Gc_{1/\tau}(z',w')=\Gc_\tau(z,w)\), and \(\LL_{1/\tau}(f')=\ii\tau\LL_\tau(f)\), because \(\partial_{z_0'}=\ii\tau\,\partial_{z_0}\). By \eqref{eq:to-grot} \(C_{1/\tau}(q)=\tau^{Kq^2}C_\tau(q)\). So the limit in \eqref{eq:to-first} is also equal to
\begin{align}\label{eq:to-second}
 &C_\tau(q)\,\ee^{-\frac12\Gc_\tau(f,f)+\pi q\Gc_\tau(f,0)}\sum_{k,m\in\Z}P(k,m)\,\ee^{2\ii(k\alpha_f+m\beta_f)}\;s_q\tau^{Kq^2}\\
 &\qquad\times\Bigl[c_0'^{(m)}(q)+c_1'^{(m)}(q)\bigl(\ii\tau\LL_\tau(f)+2\pi\theta k\tau\bigr)+c_2'^{(m)}(q)\bigl(-\ii\tau\overline{\LL_\tau(f)}-2\pi\theta k\tau\bigr)\Bigr].\notag
\end{align}

\emph{Comparison.} By \eqref{eq:to-theta} the kernel of \(\LL_\tau\) is \(\vartheta_1'(z|\ii\tau)/\vartheta_1(z|\ii\tau)+2\pi\ii y/\tau\). The real linear functionals \(\int f\), \(\int xf\), \(\int yf\), \(\operatorname{Re}\LL_\tau(f)\) and \(\operatorname{Im}\LL_\tau(f)\) of \(f\) are linearly independent. Otherwise there would be \(d\in\C\setminus\{0\}\) such that the real part of \(d\,\vartheta_1'/\vartheta_1\) is an affine function of \((x,y)\) on an open set. Then \(\vartheta_1'/\vartheta_1\) would be an affine function of \(z\), but it has a pole at \(0\). So for given \(\int f=\pi q\) the numbers \(\alpha_f,\beta_f\in\R\) and \(\LL_\tau(f)\in\C\) take all values independently. Both \eqref{eq:to-first} and \eqref{eq:to-second} are, up to the same factor, polynomials of degree one in \(\LL_\tau(f)\) and \(\overline{\LL_\tau(f)}\) whose coefficients are absolutely convergent Fourier series in \((\alpha_f,\beta_f)\). So all coefficients agree. The coefficient of \(\LL_\tau(f)\) gives
\begin{equation*}
 c_1^{(k)}(q)=\ii\tau\,s_q\,\tau^{Kq^2}\,c_1'^{(m)}(q)\qquad\text{for all }k,m\in\Z .
\end{equation*}
So \(c_1^{(k)}(q)\) does not depend on \(k\). By Lemma~\ref{lem:o-sym}(i) \(c_1^{(-k)}(q)=-c_1^{(k)}(q)\). Hence \(c_1^{(k)}(q)=0\) for all \(k\), and \(c_1'^{(m)}(q)=0\) for all \(m\). In the same way \(c_2^{(k)}(q)=c_2'^{(m)}(q)=0\). Now the remaining terms give \(c_0^{(k)}(q)=s_q\tau^{Kq^2}c_0'^{(m)}(q)\) for all \(k,m\). For \(q=\pm1\) we have \(s_q=1\), and \eqref{eq:o-real} gives the claim.
\end{proof}

By Proposition~\ref{prop:to-const}, Lemma~\ref{lem:o-sym} and \eqref{eq:to-rep}, \(\Rs\) and \(\Ss\) at a place \(z_0\) are represented by the factors \(\frac12c_{\Rs}\sum_{s'}\wick{\ee^{\ii s'\pi h(z_0)}}\) and \(\frac1{2\ii}c_{\Ss}\sum_{s'}s'\wick{\ee^{\ii s'\pi h(z_0)}}\), with \(s'\in\{1,-1\}\). So \(U_s=\Rs+\ii s\eta\,\Ss\) is represented by
\begin{equation}\label{eq:to-Urep}
 \sum_{s'\in\{1,-1\}}\tfrac12\bigl(c_{\Rs}+ss'\eta\,c_{\Ss}\bigr)\,\wick{\ee^{\ii s'\pi h(z_0)}} .
\end{equation}

\subsection{The index and the two-point function}\label{ssec:to-index}

Since \(K<1\), the value \(\pi^2/\theta=2\pi K\) in the list \eqref{eq:t-list} belongs to the two labels \((\pm1,\mathbf0)\) only. For large \(N\) let \(\Pi_1\) be the orthogonal projection on the span of the two eigenvectors of \(T_0\) with \(-N\log(|\lambda|/\Lambda_0)\) next to \(\pi^2/\theta\). Put
\begin{equation}\label{eq:to-n}
 n_N=\bigl(\|\Pi_1\Mm_{\Rs}v_0\|^2+\eta^2\,\|\Pi_1\Mm_{\Ss}v_0\|^2\bigr)^{1/2}.
\end{equation}

\begin{proposition}\label{prop:to-index}
Let \(\sqrt3\le c<2\).
\begin{enumerate}
\item[\textup{(i)}] \(n_N>0\) for large even \(N\). If \(N,N'\to\infty\) and \(N'/N\to\lambda\in(0,\infty)\), then \(n_{N'}/n_N\to\lambda^{-K}\).
\item[\textup{(ii)}] Let \(M/N\to\tau\in(0,\infty)\), and let \(v,w\) be vertices such that \((v-w)/N\) converges to a point \(z\ne0\) of \(\TT_\tau\). Then
\begin{equation*}
 n_N^{-2}\,\EE_{N,M}[U_+(v)U_-(w)]\longrightarrow\cE_\tau\bigl((z,0),(1,-1)\bigr)\in(0,\infty).
\end{equation*}
In particular, for every \(x\in(0,1)\) the limit of \(n_N^{-2}\EE_{N,N}[U_+(0)U_-((\lfloor xN\rfloor,0))]\) exists and is in \((0,\infty)\).
\end{enumerate}
\end{proposition}

\begin{proof}
Take a subsequence as in Section~\ref{ssec:to-readings}. Let first \(z\notin\R+\ii\tau\Z\). Cut the torus into two strips, one for each field. By Lemma~\ref{lem:to-trace}, \eqref{eq:to-Urep}, \eqref{eq:to-smoothtrace} and Lemma~\ref{lem:to-E}
\begin{equation}\label{eq:to-pair}
 \phi_N^{-2}\,\EE_{N,M}[U_+(v)U_-(w)]\longrightarrow\sum_{s'}\tfrac14\bigl(c_{\Rs}+s'\eta c_{\Ss}\bigr)^2\,\cE_\tau\bigl((z,0),(s',-s')\bigr)=\tfrac12\bigl(c_{\Rs}^2+\eta^2c_{\Ss}^2\bigr)\,\cE_\tau\bigl((z,0),(1,-1)\bigr).
\end{equation}

\emph{The constants are not both zero.} Let \(M=N\), let \(B_1=B_1(q,1)\) be as in Corollary~\ref{cor:c-torus-lower} and \(v-w=(0,\lfloor N/B_1\rfloor)\). By this corollary and Proposition~\ref{prop:p-order}
\begin{equation*}
 \EE_{N,N}[U_+(v)U_-(w)]\ge\tfrac12\,\Ez[U_+(v)U_-(w)]\ge c_0\,n(N/B_1)^2\ge c_0'\,n(N)^2 .
\end{equation*}
The last step is Corollary~\ref{cor:p-ratio}. So \eqref{eq:to-pair} with \(\tau=1\) gives \(c_{\Rs}^2+\eta^2c_{\Ss}^2>0\).

\emph{The normalization.} Let \(X_A\) be as in \eqref{eq:to-XA}. As \(Uv_0=v_0\), we have \(\phi_N^{-1}U^j\Mm_Av_0=X_Av_0\). By Lemma~\ref{lem:to-trace} \(\langle e_{(r,\mathbf0)}(0),X_Av_0\rangle\) converges for \(r=\pm1\) to \(\cJ_0(\ee^{2\pi\ii r\beta},1)\). Up to the limit \(\delta\to0\) this is the limit of \(\wN_N[E_f]\), where \(f\) has the mass \(-\pi r\) and is uniform on the circle \(y=a\). For this \(f\) we have \(\Gc(f,f)=0\) and \(\Gc(f,0)=\pi ra/\theta\). So by \eqref{eq:o-all} with \(q=-r\)
\begin{equation*}
 \langle e_{(r,\mathbf0)}(0),X_Av_0\rangle\longrightarrow\ee^{-\pi^2a/\theta}\,c_0^{(0)}(-r).
\end{equation*} On the range of \(\Pi_1\) the eigenvalues of \(U^j\) have the absolute value \(\ee^{-\pi^2a/\theta}(1+o(1))\). So by \eqref{eq:o-real}
\begin{equation*}
 \phi_N^{-2}\,\|\Pi_1\Mm_Av_0\|^2\longrightarrow|c_0^{(0)}(1)|^2+|c_0^{(0)}(-1)|^2=\tfrac12c_A^2,\qquad\phi_N^{-2}\,n_N^2\longrightarrow\tfrac12\bigl(c_{\Rs}^2+\eta^2c_{\Ss}^2\bigr)>0 .
\end{equation*}
This gives \(n_N>0\) for large \(N\), and with \eqref{eq:to-pair} it gives (ii) for \(z\notin\R+\ii\tau\Z\). For the width \(M\) with \(M/N\to\lambda\), Proposition~\ref{prop:to-const} gives \(c_A'=\lambda^{-K}c_A\), so \(n_M/n_N\to\lambda^{-K}\). These limits do not depend on the subsequence, so they hold without passing to a subsequence.

\emph{The case \(z\in\R+\ii\tau\Z\).} Rotate the torus by \(-\frac\pi2\) about a vertex. By \eqref{eq:t-sym} both fields change the sign. The rotated point \(z'=-\ii z/\tau\) is not in \(\R+\frac\ii\tau\Z\). So by (i), the case that has been proved, and Lemma~\ref{lem:to-E}(b)
\begin{equation*}
 n_N^{-2}\,\EE_{N,M}[U_+(v)U_-(w)]\longrightarrow\tau^{-2K}\,\cE_{1/\tau}\bigl((z',0),(1,-1)\bigr)=\cE_\tau\bigl((z,0),(1,-1)\bigr).\qedhere
\end{equation*}
\end{proof}

This proves part (i) of Theorem~\ref{thm:torus}. The proof of Proposition~\ref{prop:to-index} does not use the nesting exponent.

\subsection{The two fields do not mix}\label{ssec:to-mix}

\begin{lemma}\label{lem:to-mix}
Let \(\sqrt3\le c<2\). Then \(c_{\Rs}=\eta\,c_{\Ss}\ne0\). So \(U_{\pm}\) at the place \(z_0\) is represented by \(c_{\Rs}\wick{\ee^{\pm\ii\pi h(z_0)}}\), and \(n_N/\phi_N\to|c_{\Rs}|\).
\end{lemma}

\begin{proof}
Let \(\tau_0=1/(100K_0^2)\), \(t=\tau_0N\), and let \(D_+^t\) be the smeared letter \eqref{eq:s-D}. Since \(h\) is even at primal faces, \(D_+^t(w)=\ee^{\ii\pi h(\rho_w^t)}\). On \(\TT_{N,N}\) let \(w=v+(0,2\lfloor N/8\rfloor)\).

\emph{The limit.} Place \(v\) at the origin. The density \(\pi\rho_w^t\), in units of \(N\), converges uniformly to the smooth density \(f=\pi\rho^{\tau_0}_{\ii/4}\). So the strip with the factor \(D_+^t(w)\) is a smooth strip, and by Lemma~\ref{lem:to-trace}, \eqref{eq:to-Urep} and \eqref{eq:to-smoothtrace}
\begin{equation}\label{eq:to-mixlimit}
 \phi_N^{-1}\,\EE_{N,N}[U_s(v)D_+^t(w)]\longrightarrow\tfrac12\bigl(c_{\Rs}-s\eta c_{\Ss}\bigr)\,\kappa_0,\qquad\kappa_0=\EE_1\bigl[\wick{\ee^{-\ii\pi h(0)}}\,\ee^{\ii h(f)}\bigr]
\end{equation}
for \(s=\pm1\). The term with \(\wick{\ee^{\ii\pi h(0)}}\) vanishes, because its total charge is not zero. As in the computation before \eqref{eq:to-first}, \(\kappa_0\) is a positive factor times \(\sum_{k,m}P(k,m)\ee^{2\ii(k\alpha_f+m\beta_f)}\). By the symmetry of \(\rho\) we have \(\alpha_f=0\), and the sum over \(m\) is positive by Poisson summation. So \(\kappa_0>0\).

\emph{The bound.} By \eqref{eq:c-law} \(\EE_{N,N}[U_+(v)D_+^t(w)]=\EQ[\omega_v\,\BT(D_+^t(w))]\). We apply Lemma~\ref{lem:c-boxes} to the letters \(\omega_v\) and \(D_+^t(w)\) with boxes of radius \(\lfloor N/(16K_0)\rfloor\). They are admissible, and the radius is at least \(2K_0t\) for large \(N\). By \eqref{eq:c-loop}, Lemma~\ref{lem:c-moments}(b), \inp{F5} and Lemma~\ref{lem:s-AS}(i), (iii)
\begin{equation*}
 \bigl|\EE_{N,N}[U_+(v)D_+^t(w)]\bigr|\le C\,\mx(1,N)\,M_+(t)\,\AS(t,N)\le C\,\mx(1,N)\,M_+(t).
\end{equation*}
By Proposition~\ref{prop:p-order} and Lemma~\ref{lem:s-AS}(i) \(n(N)^2\ge c_0\,\mx(1,N)\AS(1,N)\ge c_0'\,\mx(1,N)^2\). So the left side of \eqref{eq:to-mixlimit} with \(s=1\) is at most \(C\,M_+(\tau_0N)\) in absolute value. It remains to show that \(M_+(t)\to0\) as \(t\to\infty\).

\emph{The size \(M_+\).} We have \(\lambda>0\), because \(c<2\). Let \(m\ge2\) be an integer. By \eqref{eq:s-MM}, with \(R=t\), \(\tau=1\), with \(\frac1m\) in place of \(t\) and with \(\epsilon=\frac\lambda{2\theta}\),
\begin{equation*}
 M_-(t/m)\,M_+(t)\le C_1\,m^{-\lambda/(2\theta)}\qquad(t\ge t_0(m)),
\end{equation*}
where \(C_1\) does not depend on \(m\). Next we show \(M_+(t)M_-(t)\ge c_1>0\) for large \(t\). Let \(R=t/\tau_0\), and let \(w,w'\) be vertices with \(w-w'=(\lfloor R\rfloor,0)\). By \eqref{eq:s-gausspair} \(\langle D_+^t(w)D_-^t(w')\rangle\) converges to a positive number as \(t\to\infty\). By Lemma~\ref{lem:c-words}, with boxes of radius \(\lfloor R/(4K_0)\rfloor\), and Lemma~\ref{lem:s-AS}(iii) its absolute value is at most \(C\,M_+(t)M_-(t)\,\AS(t,R)^2\le C'M_+(t)M_-(t)\). This proves the lower bound. Together
\begin{equation*}
 M_+(t)\le\frac{C_1}{c_1}\,m^{-\lambda/(2\theta)}\,M_+(t/m)\qquad(t\ge t_1(m)).
\end{equation*}
We fix \(m\) such that the factor in front of \(M_+(t/m)\) is at most \(\frac12\). Since \(M_+\) is bounded on bounded sets of scales, \(M_+(t)\to0\).

So \(c_{\Rs}=\eta c_{\Ss}\). By the proof of Proposition~\ref{prop:to-index} the two numbers are not both zero, and \(\phi_N^{-2}n_N^2\to\frac12(c_{\Rs}^2+\eta^2c_{\Ss}^2)=c_{\Rs}^2\). The representation of \(U_\pm\) is \eqref{eq:to-Urep}.
\end{proof}

This proof uses the nesting exponent (Theorem~\ref{thm:s-nest}) through \eqref{eq:s-MM}, and the Gaussian limit in the plane through \eqref{eq:s-gausspair}.

\subsection{All products}\label{ssec:to-products}

\begin{proposition}\label{prop:to-products}
Let \(\sqrt3\le c<2\) and \(M/N\to\tau\in(0,\infty)\). Let \(p\ge1\), and let \(v_1,\dots,v_p\) be vertices such that \(v_j/N\) converge to distinct points \(w_j\) of \(\TT_\tau\). Then for all \(s\in\{1,-1\}^p\)
\begin{equation}\label{eq:to-products}
 n_N^{-p}\,\EE_{N,M}\prod_{j=1}^pU_{s_j}(v_j)\longrightarrow\cE_\tau(w,s).
\end{equation}
In particular let \(M=N\), \(p\ge2\) and \(C_0=(2\pi)^{-2K}\), and let \(z_1,\dots,z_p\in\C\) be distinct. If \(\sum_js_j=0\), then
\begin{equation}\label{eq:to-short}
 x^{pK}\,\cE_1(xz,s)\longrightarrow C_0^{p/2}\prod_{i<j}|z_i-z_j|^{2Ks_is_j}\qquad(x\downarrow0).
\end{equation}
\end{proposition}

\begin{proof}
Since \(\sum_{i<j}s_is_j=-\frac p2\), \eqref{eq:to-short} is Lemma~\ref{lem:to-E}(c). We prove \eqref{eq:to-products}.

\emph{Distinct second coordinates.} Suppose that the points \(w_j\) have distinct second coordinates modulo \(\tau\). Take a subsequence as in Section~\ref{ssec:to-readings}, and cut the torus into \(p\) strips with one field each. By Lemma~\ref{lem:to-trace}, Lemma~\ref{lem:to-mix}, \eqref{eq:to-smoothtrace} and Lemma~\ref{lem:to-E}
\begin{equation*}
 \phi_N^{-p}\,\EE_{N,M}\prod_jU_{s_j}(v_j)\longrightarrow c_{\Rs}^p\,\cE_\tau(w,s).
\end{equation*}
If \(\sum s_j\ne0\), the limit is zero. If \(\sum s_j=0\), then \(p\) is even and \(c_{\Rs}^p=|c_{\Rs}|^p=\lim(n_N/\phi_N)^p\). In both cases \eqref{eq:to-products} follows, and the limit does not depend on the subsequence.

\emph{Distinct first coordinates.} Suppose that the points \(w_j\) have distinct first coordinates modulo one. Rotate the torus by \(-\frac\pi2\). By \eqref{eq:t-sym} the product gets the factor \((-1)^p\). The rotated points \(w_j'=-\ii w_j/\tau\) have distinct second coordinates. If \(\sum s_j\ne0\), the limit is zero. Otherwise \(p\) is even, and by Proposition~\ref{prop:to-index}(i) and Lemma~\ref{lem:to-E}(b) the limit is \(\tau^{-pK}\cE_{1/\tau}(w',s)=\cE_\tau(w,s)\).

\emph{The general case.} We divide the points into groups with equal second coordinates. Around each group we choose a strip between two cuts that contains the group in its interior, at a distance of order \(N\) from its ends, such that the strips are disjoint and the gaps between them have heights of order \(N\). Let \(\mathsf X\) be the matrix of a strip that contains a group of \(r\) fields, divided by \(\Lambda_0\) for each row of vertices and by \(n_N\) for each field. Let \(d_1,\dots,d_r\) be distinct fixed numbers. For \(\varepsilon\in[0,\varepsilon_0]\) let \(\mathsf X_\varepsilon\) be the same matrix after the \(i\)-th field of the group was moved upwards by \(2\lfloor\varepsilon d_iN/2\rfloor\) rows. Here \(\varepsilon_0>0\) is small. By \eqref{eq:t-HS}, \eqref{eq:t-trace} and \eqref{eq:t-bounded}
\begin{equation}\label{eq:to-HS}
 \|\mathsf X_\varepsilon\|_\HS\le C\qquad(0\le\varepsilon\le\varepsilon_0,\ N\ge N_0),
\end{equation}
because the \(2r\) fields on the doubled torus have mutual distances of order \(N\), and \(n_N\) is comparable with \(\phi_N\). The same holds for the matrix \(\mathsf X_\varepsilon'\) that arises if \(l\) rows are removed at each end of the strip, where \(l/N\to s_0\) with a small \(s_0>0\).

\emph{Small horizontal shifts.} Let \(R_N\) be the translation of the row by one site. For even \(m\) let \(\mathsf T_m\mathsf X=R_N^m\mathsf XR_N^{-m}\). This is the matrix of the strip with the fields shifted by \(m\) columns, because \(m\) is even. We claim that
\begin{equation}\label{eq:to-horizontal}
 \lim_{\varkappa\to0}\ \limsup_{N\to\infty}\ \sup_{0\le\varepsilon\le\varepsilon_0}\ \sup_{m\text{ even},\,|m|\le\varkappa N}\|\mathsf T_m\mathsf X_\varepsilon-\mathsf X_\varepsilon\|_\HS=0 .
\end{equation}
We have \(\mathsf X_\varepsilon=U^l\mathsf X_\varepsilon'U^l\). With the projection \(\Pi_D\) from the proof of Lemma~\ref{lem:to-trace} we may replace \(\mathsf X_\varepsilon\) by \(\Pi_D\mathsf X_\varepsilon\Pi_D\), up to \(C\ee^{-s_0D/2}\) in the Hilbert--Schmidt norm. The translation commutes with \(\Pi_D\). By \inp{T3} its eigenvalues on the range of \(\Pi_D\) are \((-1)^j\ee^{2\pi\ii(jk+\ell)/N}\) with bounded \(j,k,\ell\). As \(m\) is even, \(\|(R_N^m-1)\Pi_D\|\le C_D|m|/N\). So the limit superior in \eqref{eq:to-horizontal} is at most \(C_D\varkappa+C\ee^{-s_0D/2}\). Let first \(\varkappa\to0\) and then \(D\to\infty\).

\emph{Small vertical shifts.} Let \(\mathsf D_\varepsilon=\mathsf X_\varepsilon-\mathsf X_0\). We claim that
\begin{equation}\label{eq:to-vertical}
 \lim_{\varepsilon\to0}\ \limsup_{N\to\infty}\|\mathsf D_\varepsilon\|_\HS=0 .
\end{equation}
The limits \(u_1,\dots,u_r\) of the first coordinates in the group are distinct. Fix a small \(\varkappa>0\) such that the \(2r\) numbers \(u_i\) and \(u_i+\varkappa\) are distinct modulo one, and let \(m\) be even with \(m/N\to\varkappa\). The number \(\Tr(\mathsf D_\varepsilon^*\,\mathsf T_m\mathsf D_\varepsilon)\) is a combination, with the signs \(+,-,-,+\), of the four numbers \(\Tr(\mathsf X_{\varepsilon'}^*\,\mathsf T_m\mathsf X_{\varepsilon''})\) with \(\varepsilon',\varepsilon''\in\{0,\varepsilon\}\). Each of them is a trace \(\Tr U^L\) times
\begin{equation*}
 n_N^{-2r}\,\EE_{N,L}\Bigl[\prod_iU_{-s_i}(\varrho v_i^{\varepsilon'})\prod_iU_{s_i}(v_i^{\varepsilon''}+(m,0))\Bigr],
\end{equation*}
where \(L\) is twice the height of the strip, \(v_i^\varepsilon\) are the shifted vertices, and \(\varrho\) is the reflection in a horizontal line through centres of faces. We used \(\overline{U_s}=U_{-s}\) and \(\vartheta U_s(v)=U_s(\varrho v)\). The first coordinates of these \(2r\) vertices have distinct limits. So by the case that has been proved each of the four numbers converges as \(N\to\infty\), and the limit is a continuous function of \(\varepsilon',\varepsilon''\) near \(0\) by Lemma~\ref{lem:to-E}(a). So the limit of the combination tends to zero as \(\varepsilon\to0\). On the other hand
\begin{equation*}
 \bigl|\Tr(\mathsf D_\varepsilon^*\,\mathsf T_m\mathsf D_\varepsilon)-\|\mathsf D_\varepsilon\|_\HS^2\bigr|\le\|\mathsf D_\varepsilon\|_\HS\,\|\mathsf T_m\mathsf D_\varepsilon-\mathsf D_\varepsilon\|_\HS .
\end{equation*}
By \eqref{eq:to-HS} and \eqref{eq:to-horizontal} the limit superior of the right side as \(N\to\infty\) tends to zero as \(\varkappa\to0\), uniformly in \(\varepsilon\). So \eqref{eq:to-vertical} follows if first \(N\to\infty\), then \(\varepsilon\to0\), and then \(\varkappa\to0\).

\emph{Conclusion.} The left side of \eqref{eq:to-products}, multiplied by \(\Tr U^M\), is the trace of the cyclic product of the matrices \(\mathsf X_0\) of the groups and of the powers of \(U\) for the gaps. Replace \(\mathsf X_0\) by \(\mathsf X_\varepsilon\) in one group after the other. By \eqref{eq:to-HS}, \eqref{eq:to-vertical}, \(\|U\|\le1\) and the bound for the Hilbert--Schmidt norm of the power of \(U\) for one gap, the trace changes by an amount whose limit superior tends to zero as \(\varepsilon\to0\). For fixed small \(\varepsilon>0\) all fields have distinct limiting second coordinates, and we get the limit \(\cE_\tau(w^\varepsilon,s)\) for the shifted points \(w^\varepsilon\). If \(\sum s_j=0\), it tends to \(\cE_\tau(w,s)\) as \(\varepsilon\to0\), by Lemma~\ref{lem:to-E}(a). Otherwise it is zero.
\end{proof}

This is part (ii) of Theorem~\ref{thm:torus}.

\subsection{One field and a smooth exponential}\label{ssec:to-mixed}

Let \(\tilde h\) be the lift of the height to the cover \(\R^2\) of the torus, in units of \(N\). It is defined up to one constant in \(2\Z\). For \(w_0=u_0+\ii y_0\in\C\), \(s\in\{1,-1\}\) and a real continuous \(f\) with compact support in \(\R^2\) and \(\int f=s\pi\) let
\begin{align}\label{eq:to-Y}
 \cY_\tau(f;w_0,s)={}&\exp\Bigl(-\frac{\pi^2}2g_\tau-\frac12\Gc_\tau(f,f)+\pi s\,\Gc_\tau(f,w_0)\Bigr)\\
 &\times\sum_{k,m\in\Z}P(k,m)\exp\Bigl(2\ii k\int(x-u_0)f+\frac{2\ii m}\tau\int(y-y_0)f\Bigr).\notag
\end{align}
The integrals \(\int(x-u_0)f\) and \(\int(y-y_0)f\) are taken on \(\R^2\), and \(\Gc_\tau\) is extended periodically. Another choice of the representative \(w_0\) changes the exponents by integer multiples of \(2\pi\ii\). As in Section~\ref{ssec:to-readings} one sees that
\begin{equation}\label{eq:to-Yboson}
 \cY_\tau(f;w_0,s)=\EE_\tau\bigl[\wick{\ee^{-\ii s\pi h(w_0)}}\;\ee^{\ii\int\tilde hf}\bigr],
\end{equation}
if the support of \(f\) and \(w_0\) are in one fundamental domain and \(w_0\) is not in the support. So \(\cY_\tau\) is the correlation of the compactified free field.

\begin{proposition}\label{prop:to-mixed}
Let \(\sqrt3\le c<2\). There is a sign \(\varsigma\in\{1,-1\}\), which depends on \(c\) only, with the following properties.
\begin{enumerate}
\item[\textup{(i)}] Let \(M/N\to\tau\in(0,\infty)\). Let \(\mathsf Q=(x_0,x_0+1)\times(y_0',y_0'+\tau)\), let \(\mathsf Q_0\subset\mathsf Q\) be compact and \(w_0=u_0+\ii y_0\in\C\), such that \(\mathsf Q_0\) does not meet the lines \(\{y\in y_0+\tau\Z\}\), or does not meet the lines \(\{x\in u_0+\Z\}\). Let \(f\) be real and continuous, let \(f_N\) be real and bounded, all with supports in \(\mathsf Q_0\), \(f_N\to f\) uniformly and \(\int f_N=\int f=s\pi\) with \(s\in\{1,-1\}\). Let \(v\) be vertices with \(v/N\to w_0\) in \(\TT_\tau\). Then
\begin{equation*}
 n_N^{-1}\,\EE_{N,M}\bigl[U_{-s}(v)\,\ee^{\ii\int\tilde hf_N}\bigr]\longrightarrow\varsigma\;\cY_\tau(f;w_0,s),\qquad
 n_N^{-1}\,\EE_{N,M}\bigl[U_s(v)\,\ee^{\ii\int\tilde hf_N}\bigr]\longrightarrow0 .
\end{equation*}
\item[\textup{(ii)}] Let \(C_0=(2\pi)^{-2K}\) and \(K_4=100K_0^2\). For \(t>0\), \(|z|\ge K_4t\) and small \(x>0\), depending on \((z,t)\), let \(v,w\) be vertices of \(\TT_{N,N}\) with \(v-w=xzN+o(N)\). Then the limit
\begin{equation*}
 \mathcal M(x;z,t)=\lim_{N\to\infty}n_N^{-1}\,\EE_{N,N}\bigl[U_-(v)\,D_+^{xtN}(w)\bigr]
\end{equation*}
exists, locally uniformly in \((z,t)\) for fixed \(x\). For each \((z,t)\)
\begin{equation*}
 C_0^{-1/2}\,x^K\,\mathcal M(x;z,t)\longrightarrow\varsigma\,C_\rho\,t^K\,\Kf_{t,0}(z)\qquad(x\downarrow0).
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The first case of (i).} Suppose that \(\mathsf Q_0\) does not meet the lines \(\{y\in y_0+\tau\Z\}\). Since \(\mathsf Q_0\) is compact in the open set \(\mathsf Q\), we may lower \(y_0'\) a little if necessary, and choose the representative \(w_0\) such that \(y_0'<y_0<y_0'+\tau\). Take a subsequence as in Section~\ref{ssec:to-readings}. We cut the torus along one row near \(y=y_0'\). In the block \(k\) the lifted height in the slab is \(\tilde h=H+2kx\), where \(H\) is a function on the cylinder. So \(\ee^{\ii\int\tilde hf_N}=\ee^{2\ii k\int xf_N}E_{f_N}\), where in \(E_{f_N}\) the density is considered on the cylinder. Its support does not meet the row of \(v\), but it can lie on both sides of it.

We show that \(\phi_N^{-1}\) times the matrix of the slab with the factor \(U_{\pm s}(v)\ee^{\ii\int\tilde hf_N}\) is a strip operator. By Section~\ref{ssec:o-setting}, applied around the place \(w_0\), \(E_{f_N}\) is a constant times a product of factors of modulus one that depend on single arrows on edges with \(|y-y_0|\ge y_1\) or \(|x-u_0-\frac12|\le\frac1N\), for some \(y_1>0\). The rows with \(|y-y_0|<\frac{y_1}2\) form a strip as in Lemma~\ref{lem:t-strips}. The matrix of the other rows, without a small number of rows at the two ends, has a norm of at most one, because the entries of \(U^l\) are not negative and the additional factors have modulus one. This gives the property (i) in Definition~\ref{def:to-strip}. The property (ii) follows from the last claim of Proposition~\ref{prop:o-all}, translated to \(w_0\) as before \eqref{eq:to-rep}. By Lemma~\ref{lem:to-rep} the form of this strip operator in the block \(k\) is that of the smooth strip with the factor \(O_{w_0}\ee^{\ii\int\tilde hf}\). So Lemma~\ref{lem:to-trace} with \(p=1\), Lemma~\ref{lem:to-mix} and \eqref{eq:to-smoothtrace} give
\begin{equation*}
 \phi_N^{-1}\,\EE_{N,M}\bigl[U_{\pm s}(v)\,\ee^{\ii\int\tilde hf_N}\bigr]\longrightarrow c_{\Rs}\,\EE_\tau\bigl[\wick{\ee^{\pm\ii s\pi h(w_0)}}\;\ee^{\ii\int\tilde hf}\bigr].
\end{equation*}
For the upper sign this is zero, because the total charge is \(2\pi s\). For the lower sign it is \(c_{\Rs}\cY_\tau(f;w_0,s)\).

\emph{The second case of (i).} Suppose that \(\mathsf Q_0\) does not meet the lines \(\{x\in u_0+\Z\}\). Rotate the torus and its cover by \(-\frac\pi2\) about a vertex. Both \(U_{\pm s}(v)\) and \(\ee^{\ii\int\tilde hf_N}\) change the sign, because \(\int f_N=\pm\pi\). The rotated data, in units of \(M\), are as in the first case, for the torus \(\TT_{M,N}\). So the limit is \(c_{\Rs}'\,\cY_{1/\tau}(f';w_0',s)\) with \(c_{\Rs}'=\tau^{-K}c_{\Rs}\), by Proposition~\ref{prop:to-const}, or zero. By \eqref{eq:to-grot}, \(\Gc_{1/\tau}(z',w')=\Gc_\tau(z,w)\) and the substitution \(k'=m\), \(m'=-k\)
\begin{equation*}
 \cY_{1/\tau}(f';w_0',s)=\tau^K\,\cY_\tau(f;w_0,s).
\end{equation*}
So the limit is \(c_{\Rs}\cY_\tau(f;w_0,s)\) in this case too.

\emph{The sign.} By Lemma~\ref{lem:to-mix} \(n_N/\phi_N\to|c_{\Rs}|\ne0\) along the subsequence. Let \(v,w,t\) be as in the proof of Lemma~\ref{lem:to-mix}, and let \(r_N=\phi_N^{-1}\EE_{N,N}[U_-(v)D_+^t(w)]\). By \eqref{eq:to-mixlimit} with \(s=-1\) the limit of \(r_N\) along the subsequence is \(c_{\Rs}\kappa_0\), with the number \(\kappa_0>0\) that does not depend on the subsequence. So for large \(N\) the sign \(\varsigma_N\) of \(\operatorname{Re}r_N\) is defined, and it is the sign of \(c_{\Rs}\) along every subsequence as above. By Proposition~\ref{prop:to-const} \(c_{\Rs}\) and \(c_{\Rs}'\) have the same sign. Hence \(\varsigma_{N'}=\varsigma_N\) for all even \(N'\in[N,2N]\) if \(N\) is large. Otherwise there would be sequences \(N\) and \(N'\) with \(N'/N\) convergent that contradict this. So \(\varsigma_N\) is constant for large \(N\). We call this constant \(\varsigma\). Then \(\frac{\phi_N}{n_N}c_{\Rs}\to\varsigma\), and (i) follows. The limits do not depend on the subsequence.

(ii) Let \(f_N\) be the density of \(\pi h(\rho_w^{xtN})\) in units of \(N\). Let \(w_0\) be the limit of \(v/N\). The function \(f_N\) converges uniformly to \(f=\pi\rho^{xt}_{w_0-xz}\), a function with support in a disc of radius \(xt\) about \(w_0-xz\). We take the copy of this disc next to \(w_0\). Since \(|z|\ge2t\), one of the coordinates of \(xz\) is at least \(\sqrt2\,xt\) in absolute value. So for small \(x\) the disc does not meet the horizontal lines, or it does not meet the vertical lines in (i), and (i) gives \(\mathcal M(x;z,t)=\varsigma\,\cY_1(f;w_0,1)\). The statement also holds if \((z,t)\) depends on \(N\) and converges. So the convergence is locally uniform.

As \(x\downarrow0\), at distances \(|z_1-z_2|=O(x)\)
\begin{equation*}
 \Gc_1(z_1,z_2)=g_1-\frac1{\pi\theta}\log(2\pi|z_1-z_2|)+o(1),
\end{equation*}
and the sum over \(k,m\) in \eqref{eq:to-Y} tends to one. Since \(\pi^2/(\pi\theta)=2K\) and \(\rho(-y)=\rho(y)\), the exponent in \eqref{eq:to-Y} is
\begin{equation*}
 K\Bigl(\log(2\pi xt)+\iint\log|y-y'|\,\rho(y)\rho(y')\,\dd y\,\dd y'\Bigr)-2K\Bigl(\log(2\pi x)+\int\log|z+ty|\,\rho(y)\,\dd y\Bigr)+o(1).
\end{equation*}
The terms with \(g_1\) cancel. By \eqref{eq:s-Crho} and \eqref{eq:s-Kf} this says that
\begin{equation*}
 \cY_1(f;w_0,1)=(1+o(1))\,(2\pi x)^{-K}\,C_\rho\,t^K\,\Kf_{t,0}(z).\qedhere
\end{equation*}
\end{proof}

\begin{remark}\label{rem:to-lift}
The periods of \(\tilde h\) are even and \(\int f\in\pi\Z\). So \(\ee^{\ii\int\tilde hf}\) does not change if \(f\) is translated as a whole by a period of the torus. If only a part \(f_1\) of \(f\) is translated by the period \((1,0)\), then it is multiplied by \(\exp(2\ii k\int f_1)\). So the function \(f\) on the cover, and not only its image on the torus, belongs to the data. If the support of \(f\) is contained in a small disc, all lifts give the same result.
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:torus}}]
Part (i) is Proposition~\ref{prop:to-index}(i), part (ii) is Proposition~\ref{prop:to-products}, and part (iii) is Proposition~\ref{prop:to-mixed}(i), with the numbers \(n_N\) in \eqref{eq:to-n}.
\end{proof}

\section{The plane}\label{sec:plane}

In this section \(\sqrt3\le c<2\). We pass from the tori to the plane by means of Section~\ref{sec:compare}. We prove Theorem~\ref{thm:plane}(i), (ii), then Theorem~\ref{thm:arms}, and then Theorem~\ref{thm:plane}(iii).

\subsection{What is used from the tori}\label{ssec:pl-input}

Let \(N\) be even, \(\EE_{N,N}\) the expectation on the square torus \(\TT_{N,N}\) and \(n_N\) as in Theorem~\ref{thm:torus}. We write \(e_1=(1,0)\) and use complex notation for points of the plane. We use the following three statements.

\emph{Index} (Proposition~\ref{prop:to-index}). If \(N,N'\to\infty\) and \(N'/N\to a>0\), then \(n_{N'}/n_N\to a^{-K}\). If \((v-w)/N\to x\in(0,1)\), then
\begin{equation}\label{eq:pl-T}
 n_N^{-2}\,\EE_{N,N}[U_+(v)U_-(w)]\longrightarrow\cE_1\bigl((x,0),(1,-1)\bigr)\in(0,\infty).
\end{equation}

\emph{Products} (Proposition~\ref{prop:to-products}). For distinct points \(z_1,\dots,z_k\) of \(\TT_1\), signs \(s_i\) and vertices \(v_i=Nz_i+o(N)\),
\begin{equation}\label{eq:pl-A}
 n_N^{-k}\,\EE_{N,N}\prod_{i=1}^kU_{s_i}(v_i)\longrightarrow\cE_1(z,s).
\end{equation}
Since \(\vartheta_1(z\,|\,\ii)=\vartheta_1'(0\,|\,\ii)\,z\,(1+O(|z|^2))\), the definition \eqref{eq:cE} gives for distinct \(z_1,\dots,z_k\in\R^2\)
\begin{equation}\label{eq:pl-short}
 x^{kK}\,\cE_1(xz,s)\longrightarrow C_0^{k/2}\,\one_{\{\sum_is_i=0\}}\prod_{i<l}|z_i-z_l|^{2Ks_is_l}\quad(x\downarrow0),\qquad C_0=(2\pi)^{-2K}.
\end{equation}
Indeed, if \(\sum_is_i=0\) then \(2\sum_{i<l}s_is_l=-k\), and the two quotients of sums in \eqref{eq:cE} tend to one.

\emph{One field and one smeared letter} (Proposition~\ref{prop:to-mixed}(ii)). Put \(K_4=100K_0^2\). Let \(t>0\), \(|z|\ge K_4t\), let \(x>0\) be small, depending on \((z,t)\), and let \(v,w\) be vertices of \(\TT_{N,N}\) with \(v-w=xzN+o(N)\). Then the limit
\begin{equation}\label{eq:pl-M}
 \mathcal M(x;z,t)=\lim_{N\to\infty}n_N^{-1}\,\EE_{N,N}\bigl[U_-(v)\,D_+^{xtN}(w)\bigr]
\end{equation}
exists, locally uniformly in \((z,t)\) for fixed \(x\). There is a sign \(\varsigma\in\{1,-1\}\) that depends on \(c\) only, such that for each \((z,t)\)
\begin{equation}\label{eq:pl-Mshort}
 C_0^{-1/2}\,x^K\,\mathcal M(x;z,t)\longrightarrow\varsigma\,C_\rho\,t^K\,\Kf_{t,0}(z)\qquad(x\downarrow0),
\end{equation}
with \(C_\rho\) and \(\Kf\) from \eqref{eq:s-Crho} and \eqref{eq:s-Kf}.

\subsection{Regular variation}\label{ssec:pl-index}

\begin{proposition}\label{prop:pl-index}
\(n(aR)/n(R)\to a^{-K}\) as \(R\to\infty\), uniformly for \(a\) in compact subsets of \((0,\infty)\). For every \(\epsilon>0\) there is \(C_\epsilon\) with
\begin{equation}\label{eq:pl-potter}
 C_\epsilon^{-1}\Bigl(\frac Rd\Bigr)^{K-\epsilon}\le\frac{n(d)}{n(R)}\le C_\epsilon\Bigl(\frac Rd\Bigr)^{K+\epsilon}\qquad(1\le d\le R).
\end{equation}
\end{proposition}

\begin{proof}
Since \(n(R)\) depends on \(\lfloor R\rfloor\) only, let \(R\) be an integer. Let \(x\in(0,\frac12)\) be small, and choose an even \(N\) with \(\lfloor xN\rfloor=R\). Then \(R/x\le N\le2R/x\). Proposition~\ref{prop:c-compare} with \(B=1/x\), \(A=2\) and the vertices \(0,Re_1\), and \eqref{eq:pl-T} give
\begin{equation}\label{eq:pl-nR}
 n(R)^2\bigl(1+O(x^\beta)\bigr)=n_N^2\Bigl(\cE_1\bigl((x,0),(1,-1)\bigr)+o(1)\Bigr),\qquad N=\frac Rx+O\Bigl(\frac1x\Bigr),\quad R\to\infty.
\end{equation}
The constant in \(O(x^\beta)\) depends on \(q\) only. If \(R'/R\to a\), then \(N'/N\to a\). So \eqref{eq:pl-nR} for \(R\) and for \(R'\) shows that all limit points of \(n(R')^2/n(R)^2\) lie in the interval \([a^{-2K}(1-Cx^\beta),\,a^{-2K}(1+Cx^\beta)]\). Let \(x\downarrow0\). So \(n\) varies regularly with index \(-K\). The convergence is locally uniform by the uniform convergence theorem \cite[Theorem~1.2.1]{BGT}. The bounds \eqref{eq:pl-potter} are Potter's bounds \cite[Theorem~1.5.6]{BGT}, since \(n\) is bounded above and away from zero on bounded sets.
\end{proof}

In particular \(n(R)=R^{-K+o(1)}\). This proves Theorem~\ref{thm:plane}(i). The proof uses \eqref{eq:pl-T}, Theorem~\ref{thm:compare} and nothing else. In particular it does not use nesting.

\subsection{Products}\label{ssec:pl-products}

\begin{proposition}\label{prop:pl-products}
Let \(z_1,\dots,z_k\in\R^2\) be distinct, \(k\ge1\), and \(v_i=Rz_i+o(R)\). Then
\begin{equation*}
 n(R)^{-k}\,\Ez\prod_{i=1}^kU_{s_i}(v_i)\longrightarrow\one_{\{\sum_is_i=0\}}\prod_{i<l}|z_i-z_l|^{2Ks_is_l}\qquad(R\to\infty).
\end{equation*}
\end{proposition}

\begin{proof}
If \(k=1\), then \(\Ez U_+(v)=\EE\,\omega_v=0\), and \(\Ez U_-(v)\) is the complex conjugate. Let \(k\ge2\). Let \(x>0\) be small and \(N\) even with \(|N-R/x|\le2\). Then \(v_i=N(xz_i)+o(N)\) as \(R\to\infty\). We use Proposition~\ref{prop:c-compare} with \(B=1/(2x)\), \(A=4\), \(L=1+2\max_i|z_i|\) and \(\ell=\frac12\min(1,\min_{i\ne l}|z_i-z_l|)\). With \eqref{eq:pl-A} it gives
\begin{equation}\label{eq:pl-prodcomp}
 \Ez\prod_iU_{s_i}(v_i)=n_N^k\bigl(\cE_1(xz,s)+o(1)\bigr)+O\bigl(C^kx^\beta n(R)^k\bigr),
\end{equation}
where \(C\) depends on \(q\) and the \(z_i\). The vertex \(0\) is placed on the torus such that the colours of the faces agree. Here \(N\) differs from the number in \eqref{eq:pl-nR} by \(O(1/x)\). So by the first statement of Section~\ref{ssec:pl-input}, \eqref{eq:pl-nR} holds for the present \(N\) too. Divide \eqref{eq:pl-prodcomp} by \(n(R)^k\) and use \eqref{eq:pl-nR}. As \(R\to\infty\) all limit points of \(n(R)^{-k}\Ez\prod_iU_{s_i}(v_i)\) have a distance at most \(C^kx^\beta\) from
\begin{equation*}
 \frac{\cE_1(xz,s)}{\cE_1((x,0),(1,-1))^{k/2}}\,\bigl(1+O(x^\beta)\bigr).
\end{equation*}
By \eqref{eq:pl-short} the quotient tends to \(\prod_{i<l}|z_i-z_l|^{2Ks_is_l}\) as \(x\downarrow0\) if \(\sum_is_i=0\), and it is zero otherwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane}\textup{(i), (ii)}]
These are Propositions~\ref{prop:pl-index} and~\ref{prop:pl-products}.
\end{proof}

\subsection{One field and one smeared letter in the plane}\label{ssec:pl-mixed}

\begin{lemma}\label{lem:pl-mixed}
Let \(0<t\le1/K_4\).
\begin{enumerate}
\item[\textup{(i)}] If \(|z|\ge K_4t\) and \(v-w=Rz+o(R)\), then
\begin{equation*}
 n(R)^{-1}\,\Ez\bigl[U_-(v)\,D_+^{tR}(w)\bigr]\longrightarrow\varsigma\,C_\rho\,t^K\,\Kf_{t,0}(z)\qquad(R\to\infty).
\end{equation*}
\item[\textup{(ii)}] For every \(A_0\ge1\) there are \(C_{t,A_0}\) and \(R_0(t)\) with \(|\Ez[U_-(v)D_+^{tR}(w)]|\le C_{t,A_0}\,n(R)\) if \(R\ge R_0(t)\) and \(\frac12K_4tR\le|v-w|\le A_0R\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let \(x>0\) be small and \(N\) even with \(|N-R/x|\le2\). We use Proposition~\ref{prop:c-smeared} with \(k=m=1\), \(B=1/(2x)\), \(A=4\), \(L=1+2|z|\) and \(\ell=\min(1,|z|/2)\). The condition \(t\le\ell/(32K_0^2)\) holds: if \(|z|\le2\), then \(t\le|z|/(100K_0^2)\le\ell/(32K_0^2)\), and if \(|z|>2\) it follows from \(t\le1/K_4\). So the expectations of \(U_-(v)D_+^{tR}(w)\) in the plane and on \(\TT_{N,N}\) differ at most by \(C_tx^\beta n(R)\) for \(R\ge R_0(t)\). By \eqref{eq:pl-M} the expectation on the torus is \(n_N(\mathcal M(x;z,t)+o(1))\). The change of the scale from \(xtN\) to \(tR=xtN+O(1)\) is covered by the uniformity in \(t\) of the limit \(N\to\infty\). By \eqref{eq:pl-nR} and \eqref{eq:pl-short}
\begin{equation*}
 n(R)=n_N\,C_0^{1/2}\,x^{-K}\bigl(1+o_x(1)\bigr)+o(n_N),
\end{equation*}
where \(o_x(1)\) is a number that tends to zero as \(x\downarrow0\), uniformly in \(R\). So by \eqref{eq:pl-Mshort} all limit points of \(n(R)^{-1}\Ez[U_-(v)D_+^{tR}(w)]\) as \(R\to\infty\) have a distance at most \(o_x(1)+C_tx^\beta\) from \(\varsigma C_\rho t^K\Kf_{t,0}(z)\). Let \(x\downarrow0\).

(ii) Use Lemma~\ref{lem:c-words} for \(\Pg=\PP\) and boxes of radius \(\lfloor|v-w|/(4K_0)\rfloor\ge2K_0tR\). Since \(\AS(tR,R)\le C_t\) and \(U_-=U_++S'\),
\begin{equation*}
 \bigl|\Ez[U_-(v)D_+^{tR}(w)]\bigr|\le C_{t,A_0}\,\AS(1,R)\,M_+(tR),\qquad
 \bigl|\Ez[U_+(v)D_-^{tR}(w)]\bigr|\le C_{t,A_0}\,\mx(1,R)\,M_-(tR).
\end{equation*}
The two expectations are complex conjugates of each other. So the geometric mean of the two bounds applies. It is at most \(C_{t,A_0}n(R)\), by Proposition~\ref{prop:p-order} and since \(M_+(tR)M_-(tR)\le C\) by Lemma~\ref{lem:s-MM}.
\end{proof}

The limit in (i) is not zero. With \(|z|=1\) and \(\tau_0=1/K_4\) we get, after complex conjugation, numbers \(c_1>0\) and \(R_1\) such that
\begin{equation}\label{eq:pl-overlap}
 \bigl|\Ez\bigl[D_-^{\tau_0R}(v)\,U_+(w)\bigr]\bigr|\ge c_1\,n(R)\qquad(R\ge R_1)
\end{equation}
for vertices \(v=v_R\), \(w=w_R\) with \(|v-w|=R+O(1)\).

\subsection{Bounds for products and moments}\label{ssec:pl-moments}

\begin{lemma}\label{lem:pl-E2}
For every \(\epsilon>0\) there is \(C_\epsilon\) such that for all \(R\ge1\), \(k\ge2\), signs \(s_i\) and vertices \(v_1,\dots,v_k\), not necessarily distinct,
\begin{equation*}
 \Bigl|\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C_\epsilon^k\,n(R)^k\prod_{i=1}^k\Bigl(\frac R{\max(d_i,1)}\Bigr)^{K+\epsilon},\qquad d_i=\min\bigl(R,\min_{j\ne i}|v_i-v_j|\bigr).
\end{equation*}
\end{lemma}

\begin{proof}
This follows from Corollary~\ref{cor:p-products} and \eqref{eq:pl-potter}.
\end{proof}

For \(x\in\R^2\) let \(\lfloor x\rceil\) be a vertex next to \(x\), chosen by a fixed rule. For bounded \(f\) with compact support and \(s\in\{1,-1\}\) let
\begin{equation}\label{eq:pl-avg}
 \mathsf U_s^R(f)=n(R)^{-1}\int_{\R^2}f(z)\,U_s(\lfloor Rz\rceil)\,\dd z .
\end{equation}

\begin{lemma}\label{lem:pl-moments}
Let \(|f|\le1\) with support in a disc of radius one. Then \(\Ez|\mathsf U_s^R(f)|^{2j}\le(Cj)^{2j}\) for all \(j\ge1\) and \(R\ge1\).
\end{lemma}

\begin{proof}
Let \(p=\frac12(1+K)\), so \(K<p<1\). The moment is an integral over \(z_1,\dots,z_{2j}\) of a product of \(2j\) fields. Use Lemma~\ref{lem:pl-E2} with \(\epsilon=p-K\) and \(v_i=\lfloor Rz_i\rceil\). Since \(R|z_i-z_l|\le|v_i-v_l|+2\le3\max(|v_i-v_l|,1)\) and \(|z_i-z_l|\le2\), the integrand is at most \(C^{2j}\prod_i(\min_{l\ne i}|z_i-z_l|)^{-p}\). For almost every configuration let \(l(i)\) be the index of the point nearest to \(z_i\). There are at most \((2j)^{2j}\) maps \(i\mapsto l(i)\). For a map of this kind the graph with the edges \(\{i,l(i)\}\) is a forest in which each component contains exactly one pair with \(l(l(i))=i\). Remove the leaves outside of these pairs, one after the other. Each gives an integral \(\int|z|^{-p}\,\dd z\) over a disc of radius two. There remain the pairs with \(l(l(i))=i\), and each gives \(\iint|z-z'|^{-2p}\,\dd z\,\dd z'\). Both integrals are finite, since \(2p<2\).
\end{proof}

\subsection{The power gain}\label{ssec:pl-gain}

Here we show that for \(1<q<4\) the mixing rate is smaller than the probability of two arms by a power of the scale. For \(q=1\) this is Reimer's inequality \eqref{eq:s-reimer}.

\begin{lemma}\label{lem:pl-Alower}
For every \(\epsilon>0\) there is \(c_\epsilon>0\) with \(\AS(tR,R)\ge c_\epsilon\,t^{1-K+\epsilon}\) for \(0<t\le\tau_0\) and \(R\ge R_0(t,\epsilon)\), where \(\tau_0=1/K_4\).
\end{lemma}

\begin{proof}
Let \(|v-w|=R+O(1)\). By \eqref{eq:s-gausspair}, for a unit vector \(e\),
\begin{equation*}
 \langle D_+^{\tau_0R}(v)\,D_-^{tR}(w)\rangle\longrightarrow C_\rho^2\,(t\tau_0)^K\,\Kf_{\tau_0,t}(e)\ge c_0\,t^K .
\end{equation*}
By Lemma~\ref{lem:c-words} for \(\Pg=\PP\), with boxes of radius \(\lfloor R/(5K_0)\rfloor\), the left side is at most
\begin{equation*}
 C\,M_+(\tau_0R)\,\AS(\tau_0R,R)\,M_-(tR)\,\AS(tR,R)\le C'\,M_+(\tau_0R)\,M_-(tR)\,\AS(tR,R),
\end{equation*}
where we used Lemma~\ref{lem:s-AS}(iii) for the first \(\AS\). By \eqref{eq:s-MM}, \(M_+(\tau_0R)M_-(tR)\le C_\epsilon t^{\lambda/\theta-\epsilon}\), and \(\lambda/\theta=\pi/\theta-1=2K-1\). So \(\AS(tR,R)\ge c_\epsilon t^{K-(2K-1)+\epsilon}\).
\end{proof}

\begin{lemma}[Power gain]\label{lem:pl-gain}
Let \(1<q<4\). There are \(C,\epsilon_0>0\) with
\begin{equation*}
 \mx(r,R)\le C\Bigl(\frac rR\Bigr)^{\epsilon_0}\pi_2(r,R)\qquad(1\le r\le R).
\end{equation*}
So for \(1\le q<4\)
\begin{equation}\label{eq:pl-Api}
 \AS(r,R)\asymp\pi_2(r,R),\qquad n(R)^2\asymp\pi_2(1,R)\,\mx(1,R).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} By Corollary~\ref{cor:p-ratio}, \(\mx(r,R)\le C_1\,n(R)/n(r)\) for \(r\le R\). So by Proposition~\ref{prop:pl-index} for each \(M\ge2\) there is \(r_1(M)\) with
\begin{equation*}
 \mx(r,u)\le2C_1\Bigl(\frac ru\Bigr)^K\qquad(r_1(M)\le r\le u\le Mr),
\end{equation*}
where \(C_1\) does not depend on \(M\).

\emph{Step 2.} \emph{For each \(C_*\) there are \(M\) and \(r_2\) such that for every \(r\ge r_2\) there is \(u\in[2r,Mr]\) with \(\mx(r,u)\le C_*^{-1}\,\pi_2(r,u)\).} Let \(M=2^j\). By \eqref{eq:s-AS} and \(\mx(u,Mr)\le C\,\mx(r,Mr)/\mx(r,u)\), which is \eqref{eq:s-quasim},
\begin{equation*}
 \AS(r,Mr)\le\pi_2(r,Mr)+C\,\mx(r,Mr)\sum_{0\le i\le j}\frac{\pi_2(r,2^ir)}{\mx(r,2^ir)}\le C'(j+2)\,\mx(r,Mr)\,\max_{0\le i\le j}\frac{\pi_2(r,2^ir)}{\mx(r,2^ir)} .
\end{equation*}
The first term was included in the term \(i=j\) of the sum. For \(r\ge r_2(M)\), Lemma~\ref{lem:pl-Alower} with \(t=1/M\) gives \(\AS(r,Mr)\ge c_\epsilon M^{-(1-K)-\epsilon}\), and Step 1 gives \(\mx(r,Mr)\le2C_1M^{-K}\). So
\begin{equation*}
 \max_{0\le i\le j}\frac{\pi_2(r,2^ir)}{\mx(r,2^ir)}\ge\frac{c_\epsilon'\,M^{2K-1-\epsilon}}{j+2} .
\end{equation*}
Since \(K>\frac12\), we can take \(\epsilon=K-\frac12\) and then \(M\) so large that the right side exceeds \(\max(C_*,2)\). The maximum is then not attained at \(i=0\), where the quotient is one.

\emph{Step 3.} Let \(C_2\) be a constant for which both \eqref{eq:s-quasi} and \eqref{eq:s-quasim} hold, and \(C_*=2C_2^2\). Given \(r_2\le r\le R\), put \(r_0=r\), and choose \(r_{i+1}\in[2r_i,Mr_i]\) by Step 2 as long as \(Mr_i\le R\). Let \(m\) be the number of steps. Then \(R<Mr_m\le M^{m+1}r\), so \(m\ge\log(R/r)/\log M-1\), and
\begin{equation*}
 \mx(r,R)\le C_2^m\prod_{i<m}\mx(r_i,r_{i+1})\le C_2^m\,(2C_2^2)^{-m}\prod_{i<m}\pi_2(r_i,r_{i+1})\le2^{-m}\,\pi_2(r,r_m)\le C_M\,2^{-m}\,\pi_2(r,R).
\end{equation*}
This is the first claim with \(\epsilon_0=\log2/\log M\). For \(r<r_2\) one changes the constant.

\eqref{eq:pl-Api} follows from Lemma~\ref{lem:s-AS}(iv) and Proposition~\ref{prop:p-order}. For \(q=1\) the hypothesis of Lemma~\ref{lem:s-AS}(iv) is \eqref{eq:s-reimer}.
\end{proof}

At \(c=2\) we have \(K=\frac12\), and Step 2 fails. This must be so, since the two exponents in Theorem~\ref{thm:arms} agree at \(\kappa=4\).

\subsection{The exponents of two arms and of the mixing rate}\label{ssec:pl-arms}

\begin{proposition}\label{prop:pl-twoarm}
For every \(\epsilon>0\) there is \(C_\epsilon\) such that for \(1\le r\le R\)
\begin{equation*}
 C_\epsilon^{-1}\Bigl(\frac rR\Bigr)^{1-K+\epsilon}\le\pi_2(r,R)\le C_\epsilon\Bigl(\frac rR\Bigr)^{1-K-\epsilon} .
\end{equation*}
\end{proposition}

\begin{proof}
\emph{From one ratio to all scales.} Suppose that for every \(\epsilon>0\) there is \(C'_\epsilon\) with \(\pi_2(tR,R)\le C'_\epsilon t^{1-K-\epsilon}\) for all \(0<t\le\tau_0\) and \(R\ge R_0(t,\epsilon)\). Let \(C_2\) be the constant in \eqref{eq:s-quasi}. Take one \(t=1/M\) with \(C_2C'_\epsilon\le M^\epsilon\) and multiply over the scales \(r,Mr,M^2r,\dots\) by \eqref{eq:s-quasi}. This gives \(\pi_2(r,R)\le C''_\epsilon(r/R)^{1-K-2\epsilon}\) for all \(1\le r\le R\), where the constant takes care of the bounded scales and of the last factor. In the same way a lower bound for \(\pi_2(tR,R)\) gives a lower bound for all scales.

\emph{Lower bound.} By \eqref{eq:pl-Api} and Lemma~\ref{lem:pl-Alower}, \(\pi_2(tR,R)\ge c_\epsilon t^{1-K+\epsilon}\) for \(R\ge R_0(t,\epsilon)\).

\emph{Upper bound.} Let \(v,w\) be as in \eqref{eq:pl-overlap}. We use Lemma~\ref{lem:c-words} for \(\Pg=\PP\), with boxes of radius \(\lfloor R/(5K_0)\rfloor\), and \(\AS(\tau_0R,R)\le C\). First,
\begin{equation}\label{eq:pl-up1}
 c_1\,n(R)\le\bigl|\langle D_-^{\tau_0R}(v)\,\omega_w\rangle\bigr|\le C\,M_-(\tau_0R)\,\mx(1,R).
\end{equation}
The complex conjugate of the same expectation is \(\Ez[D_+^{\tau_0R}(v)U_-(w)]=\langle D_+^{\tau_0R}(v)\,\omega_w\rangle+\langle D_+^{\tau_0R}(v)\,S'_w\rangle\). So by \eqref{eq:pl-Api}
\begin{equation}\label{eq:pl-up2}
 c_1\,n(R)\le C\,M_+(\tau_0R)\bigl(\mx(1,R)+\AS(1,R)\bigr)\le C'\,M_+(\tau_0R)\,\pi_2(1,R).
\end{equation}
By \eqref{eq:pl-Api} and \eqref{eq:pl-up1}, \(\pi_2(1,R)\le C\,n(R)^2/\mx(1,R)\le C'\,n(R)\,M_-(\tau_0R)\). By \eqref{eq:pl-up2} at the scale \(tR\), \(\pi_2(1,tR)\ge c_0\,n(tR)/M_+(\tau_0tR)\). With \eqref{eq:s-quasi}, Proposition~\ref{prop:pl-index} and the second bound in \eqref{eq:s-MM},
\begin{equation*}
 \pi_2(tR,R)\le C\,\frac{\pi_2(1,R)}{\pi_2(1,tR)}\le C\,\frac{n(R)}{n(tR)}\,M_-(\tau_0R)\,M_+(\tau_0tR)\le C_\epsilon\,t^K\,t^{-(2K-1)-\epsilon}=C_\epsilon\,t^{1-K-\epsilon}
\end{equation*}
for \(R\ge R_0(t,\epsilon)\). The constant \(C_\epsilon\) does not depend on \(t\), because \(\tau_0\) is fixed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arms}]
Since \(K=\kappa/8\), Proposition~\ref{prop:pl-twoarm} is the statement on \(\pi_2\). For the mixing rate we use \(n(R)^2\asymp\pi_2(1,R)\,\mx(1,R)\), which is \eqref{eq:pl-Api}. For \(q>1\) it rests on the power gain, Lemma~\ref{lem:pl-gain}. For \(q=1\) it says that \(n(R)^2\asymp\pi_2(1,R)\,\pi_4(1,R)\): the lower bound is \cite[Lemma~5.1]{PeiEl}, which is a statement on the same expectation of loop weights (Proposition~\ref{prop:s-identity}), and the upper bound follows from Proposition~\ref{prop:p-order} and Reimer's inequality \eqref{eq:s-reimer}. Divide the relation at \(R\) by the one at \(r\). By \eqref{eq:s-quasi} and \eqref{eq:s-quasim}
\begin{equation*}
 \mx(r,R)\asymp\frac{\mx(1,R)}{\mx(1,r)}\asymp\frac{n(R)^2}{n(r)^2}\cdot\frac{\pi_2(1,r)}{\pi_2(1,R)}\asymp\frac{n(R)^2}{n(r)^2\,\pi_2(r,R)}\qquad(1\le r\le R).
\end{equation*}
By \eqref{eq:pl-potter} and Proposition~\ref{prop:pl-twoarm}, for every \(\epsilon>0\) the right side lies between \(C_\epsilon^{-1}(r/R)^{2K-(1-K)+3\epsilon}\) and \(C_\epsilon(r/R)^{2K-(1-K)-3\epsilon}\). So \(\mx(r,R)=(r/R)^{3K-1+o(1)}\) as \(R/r\to\infty\), uniformly in \(r\ge1\), and \(3K-1=\frac{3\kappa}8-1\).

For \(q=1\) we have \(\theta=\frac{2\pi}3\) and \(K=\frac34\). Then \(1-K=\frac14\), \(3K-1=\frac54\) and \(\mx=\pi_4\). At least \(2j\) strands cross an annulus if and only if it is crossed by \(2j\) arms of alternating colours, see Section~\ref{ssec:s-tiles}. This is the last statement.
\end{proof}

\subsection{The fields in the continuum}\label{ssec:pl-fields}

Let \(\Eg\) be the expectation for the objects of this subsection.

\paragraph{The height modulo 2.} Let \(H_0\) be the centred Gaussian field with covariance \(\GG\) from \eqref{eq:s-G}, defined on bounded functions \(g\) with compact support and \(\int g=0\). Let \(\rho_*\) be a smooth probability density with compact support, and \(\chi\) an independent variable that is uniform on the unit circle. Put \(H(g)=H_0(g)\) if \(\int g=0\), and
\begin{equation}\label{eq:pl-H}
 \ee^{\ii H(g)}=\chi^m\,\ee^{\ii H_0(g-\pi m\rho_*)}\qquad\text{if }\int g=\pi m,\ m\in\Z .
\end{equation}
This is multiplicative in \(g\), and
\begin{equation}\label{eq:pl-Hchar}
 \Eg\,\ee^{\ii H(g)}=\one_{\{\int g=0\}}\,\ee^{-\frac12\GG(g,g)}\qquad\Bigl(\int g\in\pi\Z\Bigr).
\end{equation}
The formula \eqref{eq:pl-Hchar} determines all joint laws of these variables, so they do not depend on \(\rho_*\). \(H\) is the Gaussian free field together with an independent uniform constant modulo \(2\).

\paragraph{The renormalized exponentials.} Let \(\varrho\) be a bounded probability density with compact support, \(\varrho_z^t\) its image under \(x\mapsto z+tx\), and \(C_\varrho\) as in \eqref{eq:s-Crho} with \(\varrho\) in place of \(\rho\). For bounded \(f\) with compact support and \(s\in\{1,-1\}\) let
\begin{equation*}
 \Theta_s^t(f)[\varrho]=C_\varrho^{-1}\,t^{-K}\int f(z)\,\ee^{\ii s\pi H(\varrho_z^t)}\,\dd z .
\end{equation*}
By \eqref{eq:pl-Hchar} and \(\pi^2/(\pi\theta)=2K\), for two such densities and functions
\begin{multline*}
 \Eg\Bigl[\Theta_s^t(f)[\varrho]\;\overline{\Theta_s^{t'}(f')[\varrho']}\Bigr]\\
 =\iint f(z)\overline{f'(z')}\exp\Bigl(-2K\iint\log|z-z'+ty-t'y'|\,\varrho(y)\varrho'(y')\,\dd y\,\dd y'\Bigr)\dd z\,\dd z' .
\end{multline*}
The exponential is at most \(C(|z-z'|+t+t')^{-2K}\) on bounded sets, and it tends to \(|z-z'|^{-2K}\) as \(t,t'\downarrow0\), \(z\ne z'\). As \(2K<2\), the right side tends to \(\iint f(z)\overline{f'(z')}|z-z'|^{-2K}\,\dd z\,\dd z'\), for all choices of \(\varrho,\varrho'\). So \(\Theta_s^t(f)[\varrho]\) converges in \(L^2\), and the limit
\begin{equation}\label{eq:pl-V}
 V_s(f)=\lim_{t\downarrow0}\Theta_s^t(f)[\varrho]
\end{equation}
does not depend on \(\varrho\). We write \(V_\pm=V_{\pm1}\). These are the fields \(H\) and \(V_\pm\) in Theorem~\ref{thm:plane}.

\subsection{The joint limit}\label{ssec:pl-joint}

\begin{proposition}\label{prop:pl-joint}
Let \(f_1,\dots,f_k\) be smooth functions with compact support, \(s_i\in\{1,-1\}\), and \(g_1,\dots,g_m\) real smooth functions with compact support and \(\int g_j=0\). Under \(\Ez\) the vector
\begin{equation*}
 \bigl(\mathsf U^R_{s_1}(f_1),\dots,\mathsf U^R_{s_k}(f_k),\,h_R(g_1),\dots,h_R(g_m)\bigr)
\end{equation*}
converges, as \(R\to\infty\), in law and with all moments to \(\bigl(V_{s_1}(f_1),\dots,V_{s_k}(f_k),\,H(g_1),\dots,H(g_m)\bigr)\).
\end{proposition}

The main step compares the averages of the field with averages of a smooth exponential of the same height function. Let \(\rho\) be as in Section~\ref{ssec:s-gauss}, let \(D_s^{tR}\) be \(D_\pm^{tR}\) for \(s=\pm1\), and
\begin{equation*}
 \Theta_s^{R,t}(f)=C_\rho^{-1}\,t^{-K}\int f(z)\,D_s^{tR}(\lfloor Rz\rceil)\,\dd z .
\end{equation*}

\begin{lemma}\label{lem:pl-L2}
Let \(f\) be bounded with compact support and \(s\in\{1,-1\}\). Then
\begin{equation*}
 \lim_{t\downarrow0}\ \limsup_{R\to\infty}\ \Ez\bigl|\varsigma\,\mathsf U_s^R(f)-\Theta_s^{R,t}(f)\bigr|^2=0 .
\end{equation*}
\end{lemma}

\begin{proof}
By complex conjugation we may take \(s=-1\). Expand the square, and put \(I(f)=\iint f(z)\overline{f(z')}\,|z-z'|^{-2K}\,\dd z\,\dd z'\). The integral converges, since \(K<1\). We show that each of the four terms tends to \(\pm I(f)\).

\emph{The term \(\Ez|\mathsf U^R_-(f)|^2\)} is the integral of \(f(z)\overline{f(z')}\,n(R)^{-2}\,\Ez[U_-(\lfloor Rz\rceil)U_+(\lfloor Rz'\rceil)]\). By Proposition~\ref{prop:pl-products} for \(k=2\) the integrand converges to \(f(z)\overline{f(z')}|z-z'|^{-2K}\) for \(z\ne z'\), and by Lemma~\ref{lem:pl-E2} it is at most \(C_{f,\epsilon}|z-z'|^{-2K-2\epsilon}\). So the term tends to \(I(f)\).

\emph{The term \(\Ez|\Theta^{R,t}_-(f)|^2\).} At fixed \(t\) the integrand is bounded, and by Lemma~\ref{lem:s-tests}(ii), as in \eqref{eq:s-gausspair}, the term tends to \(\iint f(z)\overline{f(z')}\,\Kf_{t,t}(z-z')\,\dd z\,\dd z'\) as \(R\to\infty\). Since \(\rho\) is bounded, \(\Kf_{t,t}(x)\le C(|x|+t)^{-2K}\) for all \(x\). So the integral tends to \(I(f)\) as \(t\downarrow0\).

\emph{The mixed terms.} They are complex conjugates of each other. So we consider the integral of \(f(z)\overline{f(z')}\,k_R(z,z')\) with
\begin{equation*}
 k_R(z,z')=\varsigma\,n(R)^{-1}\,C_\rho^{-1}\,t^{-K}\,\Ez\bigl[U_-(\lfloor Rz\rceil)\,D_+^{tR}(\lfloor Rz'\rceil)\bigr].
\end{equation*}
Let \(t\le1/K_4\). By Lemma~\ref{lem:pl-mixed}(i), \(k_R(z,z')\to\Kf_{t,0}(z-z')\) for \(|z-z'|\ge K_4t\), and \(\Kf_{t,0}(x)\le C|x|^{-2K}\) there. By Lemma~\ref{lem:pl-mixed}(ii), for \(R\ge R_0(t)\) the function \(|k_R|\) is bounded by \(C_{t,f}\) on the pairs of points of the support of \(f\) with \(|z-z'|\ge K_4t\).

Cut the plane into squares \(\Sigma\) of side \(t\), and let \(\mathcal P_t\) be the set of the ordered pairs \((\Sigma,\Sigma')\) of squares that meet the support of \(f\) and have a distance less than \(K_4t\). There are at most \(C_ft^{-2}\) of them. For one pair the Cauchy--Schwarz inequality gives
\begin{equation*}
 \Bigl|\iint_{\Sigma\times\Sigma'}f(z)\overline{f(z')}\,k_R(z,z')\,\dd z\,\dd z'\Bigr|\le\bigl(\Ez|\mathsf U^R_-(f\one_\Sigma)|^2\bigr)^{1/2}\bigl(\Ez|\Theta^{R,t}_-(f\one_{\Sigma'})|^2\bigr)^{1/2}.
\end{equation*}
By the bounds for the first two terms the first expectation is at most \(C_{f,\epsilon}\,t^{4-2K-2\epsilon}\), and for large \(R\) the second one is at most \(C_f\,t^{4-2K}\). So all pairs in \(\mathcal P_t\) together contribute at most \(C_{f,\epsilon}\,t^{2-2K-\epsilon}\), and \(2-2K\ge\frac12\). For the other pairs of squares \(|z-z'|\ge K_4t\). By dominated convergence their contribution tends to the integral of \(f(z)\overline{f(z')}\,\Kf_{t,0}(z-z')\) over these pairs as \(R\to\infty\). As \(t\downarrow0\) this tends to \(I(f)\), again by dominated convergence.

So the four terms cancel in the limit \(R\to\infty\), then \(t\downarrow0\).
\end{proof}

For the convergence of the moments we need a bound for the height.

\begin{lemma}\label{lem:pl-expmoments}
Let \(g\) be real and bounded with compact support and \(\int g=0\). For every \(\mu\in\R\) the expectations \(\Ez\,\ee^{\mu h_R(g)}\), \(R\ge1\), are bounded.
\end{lemma}

\begin{proof}
Let \(a_\ell=R^{-2}\int_{\Int\ell}g(x/R)\,\dd x\), as in the proof of Lemma~\ref{lem:s-tests}. By \eqref{eq:s-identity}
\begin{equation*}
 \Ez\,\ee^{\mu h_R(g)}=\EE\prod_\ell\bigl(\cosh\mu a_\ell+\ii\tan\lambda\,\sinh\mu a_\ell\bigr).
\end{equation*}
The modulus of a factor is \((1+\cos^{-2}\!\lambda\,\sinh^2\mu a_\ell)^{1/2}\le\exp(C_{\mu,g}a_\ell^2)\), since \(|a_\ell|\le C_g\). The loops \(\ell\) with \(a_\ell\ne0\) and diameter between \(2^{-i}R\) and \(2^{1-i}R\), \(i\ge1\), have \(a_\ell^2\le C_g4^{-2i}\). As in the proof of Lemma~\ref{lem:s-tests}(i) their number is at most a sum \(\sum_{y\in Y_i}\Nst(y,\sigma_i)\) with \(|Y_i|\le C_g4^i\), as long as \(2^{-i}R\ge20\). The number of the loops of diameter at least \(R\) with \(a_\ell\ne0\) is bounded by a sum of the same kind with \(|Y_0|\le C_g\), and \(a_\ell^2\le C_g\). The loops of diameter at most \(40\) contribute at most \(C_gR^2R^{-4}\) to \(\sum_\ell a_\ell^2\). So
\begin{equation*}
 \sum_\ell a_\ell^2\le C_g+C_g\sum_{i\ge0}4^{-2i}\sum_{y\in Y_i}\Nst(y,\sigma_i).
\end{equation*}
By H\"older's inequality with the exponents \(2^{i+1}\), and again for the at most \(C_g4^i\) terms at each \(i\), \(\EE\exp(C\sum_\ell a_\ell^2)\) is at most
\begin{equation*}
 \ee^{C'}\prod_{i\ge0}\ \sup_y\Bigl(\EE\exp\bigl(C'2^{i+1}4^{-2i}4^i\,\Nst(y,\sigma_i)\bigr)\Bigr)^{2^{-i-1}} .
\end{equation*}
The numbers \(2^{i+1}4^{-i}\) are bounded. So the product is finite by Lemma~\ref{lem:s-strands}, uniformly in \(R\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pl-joint}]
\emph{Smooth exponentials.} Fix \(t>0\). We claim that
\begin{equation}\label{eq:pl-jointTheta}
 \bigl(\Theta^{R,t}_{s_i}(f_i)\bigr)_i,\ \bigl(h_R(g_j)\bigr)_j\ \longrightarrow\ \bigl(\Theta^t_{s_i}(f_i)[\rho]\bigr)_i,\ \bigl(H(g_j)\bigr)_j\qquad(R\to\infty)
\end{equation}
in law. The variables \(\Theta^{R,t}\) are bounded, and the \(h_R(g_j)\) are tight by Lemma~\ref{lem:s-tests}(i). So it is enough that the expectation of every product of variables \(\Theta^{R,t}_{s_i}(f_i)\), their complex conjugates and a character \(\exp(\ii\sum_j\mu_jh_R(g_j))\), \(\mu_j\in\R\), converges. This expectation is an integral over the points \(z\) of bounded expectations \(\Ez\,\ee^{\ii h_R(g_R)}\), where \(g_R\) converges uniformly to a combination of functions \(\pm\pi\rho_z^t\) and of \(\sum_j\mu_jg_j\), and \(\int g_R\in\pi\Z\) is constant. By Lemma~\ref{lem:s-tests}(ii) and \eqref{eq:pl-Hchar} it converges to the corresponding expectation for \(H\).

\emph{The fields.} Let \(R\to\infty\) and then \(t\downarrow0\). By \eqref{eq:pl-jointTheta}, Lemma~\ref{lem:pl-L2} and \eqref{eq:pl-V} the expectation of every bounded Lipschitz function of the variables \(\varsigma\,\mathsf U^R_{s_i}(f_i)\) and \(h_R(g_j)\) converges to its expectation for the variables \(V_{s_i}(f_i)\) and \(H(g_j)\). The law of the limit is invariant under \(\chi\mapsto-\chi\), that is, under a common change of sign of all \(V_{s_i}(f_i)\), because \(\int g_j=0\). So the factor \(\varsigma\) can be dropped.

\emph{Moments.} All moments of \(\mathsf U_s^R(f)\) are bounded in \(R\): write \(f\) as a finite sum of bounded functions with supports in discs of radius one and use Lemma~\ref{lem:pl-moments}. All moments of \(h_R(g_j)\) are bounded by Lemma~\ref{lem:pl-expmoments}. So all joint moments converge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane}\textup{(iii)}]
This is Proposition~\ref{prop:pl-joint}.
\end{proof}

The proof shows more than convergence in law. By Lemma~\ref{lem:pl-L2} the averages of \(n(R)^{-1}U_\pm\) are close in \(L^2\), up to one sign \(\varsigma\) that depends on \(c\) only, to those of the exponential of a smooth average of the same height function.

\providecommand{\Gr}{\mathsf G}
\section{Heisenberg rings}\label{sec:rings}

In this section \(c=2\). So \(\theta=\pi\), \(K=\frac12\), \(\eta=0\), and \(\cE_\tau\) is the function \eqref{eq:cE} with \(\theta=\pi\) and \(2K=1\). We use the results on split edges in \cite{PeiS,PeiH} and Sections~\ref{sec:onefield} to~\ref{ssec:to-fields}, but nothing about electric fields for \(c<2\).

\subsection{Split edges}\label{ssec:r-split}

A \emph{split edge} is an edge whose two halves carry opposite arrows. Its charge is \(\sigma=1\) if both point away from the midpoint, and \(\sigma=-1\) if both point towards it. For a finite set \(S\) of edges with charges on \(\TT_{N,M}\) let \(\zeta_{N,M}(S)\) be the sum of the weights of the configurations in which exactly the edges in \(S\) are split, with these charges, divided by the partition function without split edges. It vanishes unless \(\sum_i\sigma_i=0\). Let \(S_x^\pm\) be the operators on the row of \(N\) vertical arrows that turn a down arrow at \(x\) into an up arrow, and conversely. A split vertical edge with the charge \(\sigma\) in the column \(x\) is the operator \(S^\sigma_x\) between two rows. It maps the block \(k\) to the block \(k-\sigma\). As in \cite[(1.14)]{PeiH} let
\begin{equation}\label{eq:r-F}
 F_N=\langle v_{-1},S_0^+v_0\rangle>0 .
\end{equation}
It is positive because \(v_0\) and \(v_{-1}\) have positive entries.

We use the following facts. Edges are horizontal or vertical. The position of an edge is its midpoint.
\begin{itemize}
\item[\inp{H1}] \cite[Theorem~6(a)]{PeiH}. Let \(M/N\to\tau\in(0,\infty)\), and let \(S\) consist of \(p\) split edges with fixed charges, \(\sum\sigma_i=0\), whose positions divided by \(N\) converge to distinct points \(w_i\) of \(\TT_\tau\). Then \(F_N^{-p}\zeta_{N,M}(S)\to\cE_\tau(w,\sigma)\) and \(F_M^2/F_N^2\to1/\tau\).
\item[\inp{H2}] \cite[(6.1) to~(6.3), Theorem~6(c)]{PeiH}. \(F_N^2=N^{-1+o(1)}\). For every \(p\ge2\), every compact set of aspect ratios and every \(\epsilon>0\) there is \(C\) such that \(\zeta_{N,M}(S)\le C\,d^{-(1+\epsilon)p/2}F_N^p\) for all \(d\in(0,1)\), \(N\ge N(d)\) and all \(S\) with \(p\) split edges at mutual distances at least \(dN\).
\item[\inp{H3}] \cite[Theorem~8(a)]{PeiH}. For distinct edges \(e_1,\dots,e_p\) of \(\TT_{N,M}\)
\begin{equation}\label{eq:r-stag}
 \EE_{N,M}\prod_{i=1}^p\hs_{e_i}=\sum_{\sigma\in\{1,-1\}^p}\zeta_{N,M}\bigl(\{(e_i,\sigma_i)\}_{i\le p}\bigr).
\end{equation}
\item[\inp{H4}] \cite[Theorem~7(a)]{PeiH}. There is \(f_0\in\R\) such that \(\ee^{-f_0NM}\) times the partition function of \(\TT_{N,M}\) converges to a number in \((0,\infty)\) if \(M/N\to\tau\in(0,\infty)\).
\item[\inp{H5}] \cite[Lemma~2.2]{PeiH}. Let \(\Gr=\prod_{x\text{ odd}}2S^z_x\). The ground state of \(\mathcal H_N\) is \(\Gr v_0\).
\item[\inp{H6}] \cite[Proposition~5.6, (6.7), Lemma~7.1]{PeiS}, at \(c=2\) by \cite[Table~2]{PeiH}. Let \(x/N\to u\), and let \(X\) be \(F_N^{-1}U^jS^\sigma_xU^l\), or \(F_N^{-1}U^j\mathsf I^\sigma U^l\), where \(\mathsf I^\sigma\) is the matrix of one row of vertices with a split horizontal edge at the position \(uN+o(N)\), divided by \(\Lambda_0\). Let \(j/N\to a>0\), \(l/N\to b>0\), and let the number of rows in \(X\) be even. Then for \(F,G\in\cV\), with test vectors in the blocks \(k\) and \(k-\sigma\),
\begin{equation}\label{eq:r-defect}
 \lim_{\delta\to0}\lim_{N\to\infty}\langle b_{G,\delta},Xb_{F,\delta}\rangle=\ee^{-\pi(bk^2+a(k-\sigma)^2)}\,\langle G,\cX F\rangle_{L^2(\nu)} .
\end{equation}
Here \(\cX\) acts on each of the coordinates \(\beta,Z_1,Z_2,\dots\) separately. On \(\ee^{2\pi\ii j'\beta}\) it is the factor \(\ee^{-\pi j'^2(a+b)}\ee^{-2\pi\ii j'\sigma(u+\frac12)}\). On the functions \(\mathsf e_{\alpha_1,\alpha_2}=\exp(\alpha_1Z_r+\alpha_2\overline{Z_r}-\alpha_1\alpha_2)\) it is given by \eqref{eq:r-mode} below with \eqref{eq:r-AB}.
\end{itemize}

In \inp{H2} the second statement is \cite[(6.1)]{PeiH} with \(n=\lfloor\varkappa dN\rfloor\) for a small constant \(\varkappa\), together with \cite[(6.2), (6.3)]{PeiH} and the limit of \(\beta(r)/F_N^2\) in Theorem~6(c) there. In \inp{H3} the right side is not negative. The reference direction of edges in \cite{PeiH} may differ from ours by one common sign. This does not matter, since for odd \(p\) both sides of \eqref{eq:r-stag} vanish.

\subsection{Staggered arrows on tori}\label{ssec:r-arrows}

\begin{proposition}\label{prop:r-arrows}
Let \(c=2\), \(N,M\) even and \(M/N\to\tau\in(0,\infty)\). Let \(e_1,\dots,e_p\) be edges whose positions divided by \(N\) converge to distinct points \(w_1,\dots,w_p\) of \(\TT_\tau\). Then
\begin{equation*}
 F_N^{-p}\,\EE_{N,M}\prod_{i=1}^p\hs_{e_i}\longrightarrow\sum_{s\in\{1,-1\}^p}\cE_\tau(w,s).
\end{equation*}
The same holds for \(\prod_i\Ss_{v_i}\) if the vertices \(v_i\) divided by \(N\) converge to the \(w_i\). For odd \(p\) the limit is zero.
\end{proposition}

\begin{proof}
The first claim follows from \inp{H3} and \inp{H1}. The second one follows from \eqref{eq:t-mean} by expanding the product.
\end{proof}

\begin{lemma}\label{lem:r-bounded}
For every \(\gamma>\frac12\) the set of all \(\hs_e\) is \(\gamma\)-bounded with the normalization \(F_N\).
\end{lemma}

\begin{proof}
This is \inp{H3} with \inp{H2}. By \inp{H1} \(F_{N'}/F_N\) is bounded if \(N'/N\) is bounded above and below.
\end{proof}

So Section~\ref{sec:onefield} applies to \(\hs_e\) with \(\gamma<1\) and \(\phi_N=F_N\). By Proposition~\ref{prop:o-all} \(c_1^{(k)}(q)=c_2^{(k)}(q)=0\). By \inp{H2} \(NF_N\to\infty\), so Lemma~\ref{lem:o-sym}(ii), (iii) hold. Let \(c_V^{(k)}\) and \(c_H^{(k)}\) be the numbers \(c_A^{(k)}\) in \eqref{eq:o-real} for vertical and for horizontal edges.

\begin{lemma}\label{lem:r-const}
Along every subsequence as in Proposition~\textup{\ref{prop:o-all}} there is \(c_{\hs}\in\{2,-2\}\) with \(c_V^{(k)}=c_H^{(k)}=c_{\hs}\) for all \(k\). So \(F_N^{-1}\hs_e\) at the place \(z_0\) is represented by
\begin{equation}\label{eq:r-rep}
 \frac{c_{\hs}}{2\ii}\sum_{s\in\{1,-1\}}s\,\wick{\ee^{\ii s\pi h(z_0)}} .
\end{equation}
\end{lemma}

\begin{proof}
We go through the proof of Proposition~\ref{prop:to-const} with \(q=1\) and \(M=N\), \(\tau=1\). The first reading for a vertical edge \(e\) gives \eqref{eq:to-first} with \(c_0^{(k)}(1)=-c_V^{(k)}/(2\ii)\) and \(c_1=c_2=0\). For the second reading we rotate by \(-\frac\pi2\) about the centre of a face next to \(e\). The distance between this centre and the position of \(e\) is \(O(1/N)\), and it does not matter by the last claim of Proposition~\ref{prop:o-all}. This rotation preserves the colours and maps vertical edges to horizontal ones. So there is no sign, and we get \eqref{eq:to-second} with \(1\) in place of \(s_q\tau^{Kq^2}\) and \(c_0'^{(m)}(1)=-c_H^{(m)}/(2\ii)\). By comparison of the Fourier coefficients \(c_V^{(k)}=c_H^{(m)}\) for all \(k,m\in\Z\). Let \(c_{\hs}\) be this number. \eqref{eq:r-rep} is \eqref{eq:to-rep} with \eqref{eq:o-real}.

Let \(e,f\) be two edges with \((e-f)/N\to z\) and \(z\notin\R+\ii\Z\). As in \eqref{eq:to-pair}
\begin{equation*}
 F_N^{-2}\,\EE_{N,N}[\hs_e\hs_f]\longrightarrow\Bigl(\frac{c_{\hs}}{2\ii}\Bigr)^2\sum_{s\in\{1,-1\}}(-1)\,\cE_1\bigl((z,0),(s,-s)\bigr)=\tfrac12c_{\hs}^2\,\cE_1\bigl((z,0),(1,-1)\bigr).
\end{equation*}
By Proposition~\ref{prop:r-arrows} the limit is \(2\,\cE_1((z,0),(1,-1))\). So \(c_{\hs}^2=4\).
\end{proof}

\subsection{Split edges and arrows at different heights}\label{ssec:r-heights}

On the ring of width \(N\) let \(p\) insertions be made at vertical edges in the columns \(x_1,\dots,x_p\), at heights that increase with the index in a given order. Let \(x_i/N\to u_i\) with distinct \(u_i\in[0,1)\), and let the heights divided by \(N\) converge to \(y_1<\dots<y_p\). All numbers of rows of vertices between two insertions are even. The insertions with index in \(I\) are the operators \(S^{\sigma_i}_{x_i}\), and those with index in \(J\) are \(\frac12\hs\) at the column \(x_a\). Let \(I\sqcup J=\{1,\dots,p\}\), \(\sum_{i\in I}\sigma_i=0\), and let \(|J|\) be even. Let \(\mathsf W_N(y)\) be \(F_N^{-p}\) times the matrix element between \(v_0\) and \(v_0\) of the product of the insertions and of the powers of \(U\) between them. Put
\begin{equation}\label{eq:r-W0}
 \mathsf W_0=\prod_{a\in J,\,i\in I}\sgn(u_a-u_i)\prod_{\substack{i<j\\i,j\in I}}D_{ij}^{\sigma_i\sigma_j}\;\;2^{-|J|}\sum_{\substack{s\in\{1,-1\}^J\\\sum s_a=0}}\ \prod_{\substack{a<b\\a,b\in J}}D_{ab}^{s_as_b},\qquad D_{ij}=2|\sin\pi(u_i-u_j)| .
\end{equation}

\begin{lemma}\label{lem:r-heights}
For fixed \(y_1<\dots<y_p\) the numbers \(\mathsf W_N(y)\) converge to a number \(\mathsf W(y)\) as \(N\to\infty\), and \(\mathsf W(y)\to\mathsf W_0\) if all differences \(y_j-y_i\) tend to zero, in every order of the heights.
\end{lemma}

\begin{proof}
Matrices that map each block \(k\) to the block \(k-\sigma\) are called strip operators if they have the properties in Definition~\ref{def:to-strip}, with test vectors \(b_G\) in the block \(k-\sigma\). Lemma~\ref{lem:to-trace} holds for products of such operators that preserve the blocks as a whole, with the same proof. By \inp{H6}, \eqref{eq:t-HS} for split edges and \inp{H2}, the matrices \(F_N^{-1}U^jS_x^\sigma U^l\) are strip operators. We cut the ring between the insertions. As \(Uv_0=v_0\), Lemma~\ref{lem:to-trace} shows that \(\mathsf W_N(y)\) converges to the matrix element between \(1\) and \(1\) of the product of the limit operators on \(L^2(\nu)\). We take a subsequence as in Lemma~\ref{lem:r-const} and compute this number. It does not depend on the subsequence, because \(|J|\) is even.

\emph{The operators for arrows.} By \eqref{eq:r-rep} we need the smooth strip with the factor \(\wick{\ee^{\ii s\pi h(z_0)}}\), \(z_0=u+\ii y_0\), in the block \(k\). In terms of the process \(\Yp\)
\begin{equation*}
 \tfrac12\Hf(x+\ii y)=\beta(y)+\sum_{r\ge1}(8\pi\theta r)^{-1/2}\bigl(Z_r(y)\,\ee^{2\pi\ii rx}+\overline{Z_r(y)}\,\ee^{-2\pi\ii rx}\bigr).
\end{equation*}
Put \(\lambda_r=\ii s\sqrt{K/r}\,\ee^{2\pi\ii ru}\) and \(\lambda_r'=\ii s\sqrt{K/r}\,\ee^{-2\pi\ii ru}\). Since \(2\pi(8\pi\theta r)^{-1/2}=\sqrt{K/r}\) and \(h=H+2kx\), the factor acts on functions of finitely many coordinates as the multiplication, at the height \(y_0\), by
\begin{equation}\label{eq:r-mult}
 \ee^{2\pi\ii sku}\,\ee^{2\pi\ii s\beta}\prod_{r\ge1}\mathsf e_{\lambda_r,\lambda_r'}(Z_r).
\end{equation}
To see this let \(f\) have support away from the height \(y_0\) and \(\int f=-s\pi\), and suppose that \(\Hf(f)\) depends on the modes \(r\le J_0\) only. By \eqref{eq:o-all} the expectation of \(\ee^{\ii\Hf(f)}\) with the insertion is \(\ee^{2\pi\ii sku}\exp(-\frac12\Gc(f,f)-s\pi\Gc(f,z_0))\). The expectation of \(\ee^{\ii\Hf(f)}\) times \eqref{eq:r-mult} is the same number. Indeed \(\EE\,\mathsf e_{\lambda_r,\lambda_r'}(Z_r)=1\) for \(r>J_0\), the normalization of \(\mathsf e_{\lambda_r,\lambda'_r}\) removes the variance of the exponent, and the covariance of \(\Hf(f)\) with \(s\pi\Hf(z_0)\) is \(s\pi\Gc(f,z_0)\).

\emph{One mode.} Fix \(r\), and let \(q(t)=\ee^{-2\pi rt}\). We show that for each insertion, with the distances \(b\) and \(a\) from the cuts below and above it, there are numbers \(A,B,A^*,B^*\) such that its operator maps
\begin{equation}\label{eq:r-mode}
 \mathsf e_{\alpha_1,\alpha_2}\longmapsto\exp\bigl(q(b)(\alpha_1B^*+\alpha_2A^*)\bigr)\;\mathsf e_{q(a+b)\alpha_1+q(a)A,\;q(a+b)\alpha_2+q(a)B} .
\end{equation}
For arrows and for split edges they are
\begin{equation}\label{eq:r-AB}
\begin{aligned}
 a\in J:&\quad A=A^*=\lambda_r,\quad B=B^*=\lambda_r';\\
 i\in I:&\quad A=-A^*=\overline\kappa,\quad B=-B^*=\kappa,\quad\kappa=\ii\sigma_i(2r)^{-1/2}\ee^{-2\pi\ii ru_i}.
\end{aligned}
\end{equation}
For split edges this is \cite[(6.7)]{PeiS} with \(\alpha=\theta/\pi=1\). For arrows, the conditional expectation of \(\mathsf e_{\alpha_1,\alpha_2}(Z_r(y_0-b))\) given \(Z_r(y_0)\) is \(\mathsf e_{q(b)\alpha_1,q(b)\alpha_2}(Z_r(y_0))\), and
\begin{equation*}
 \mathsf e_{\alpha_1,\alpha_2}\,\mathsf e_{\lambda,\lambda'}=\ee^{\alpha_1\lambda'+\alpha_2\lambda}\,\mathsf e_{\alpha_1+\lambda,\alpha_2+\lambda'} .
\end{equation*}
This gives \eqref{eq:r-mode}.

We start with the function \(1=\mathsf e_{0,0}\) and apply the operators one after the other. As \(\EE\,\mathsf e_{\alpha_1,\alpha_2}(Z_r)=1\), the matrix element between \(1\) and \(1\) is the product over all pairs \(i<j\) of the factors \(\exp[q(y_j-y_i)(A_iB_j^*+B_iA_j^*)]\). Put \(\zeta_{ij}=\exp(-2\pi(y_j-y_i)+2\pi\ii(u_i-u_j))\). We insert \eqref{eq:r-AB}, with \(\sqrt{K/r}\,(2r)^{-1/2}=\frac1{2r}\), and sum the exponents over \(r\). This gives
\begin{equation}\label{eq:r-pairs}
\begin{aligned}
 i,j\in J:&\quad-\frac{s_is_j}2\sum_{r\ge1}\frac{\zeta_{ij}^r+\overline{\zeta_{ij}}^r}r=s_is_j\log|1-\zeta_{ij}|,\\
 i,j\in I:&\quad\sigma_i\sigma_j\log|1-\zeta_{ij}|,\\
 \text{one of each}:&\quad\ii s\sigma\sum_{r\ge1}\frac{\operatorname{Im}\zeta_{ij}^r}r=-\ii s\sigma\arg(1-\zeta_{ij}),
\end{aligned}
\end{equation}
with \(\arg\in(-\frac\pi2,\frac\pi2)\), where \(s\) and \(\sigma\) are the signs of the two insertions. The last line is the same for both orders of the two insertions. All sums converge, since \(|\zeta_{ij}|<1\). The sequences \((q_r(a)A_r)_r\) and so on are square summable. So the product over all modes is the matrix element for all coordinates together.

\emph{The mean.} We start with the function \(1\) in the block \(0\). After the insertions \(1,\dots,l\) the block is \(k_l=-\sum_{i\le l,\,i\in I}\sigma_i\), and the function of \(\beta\) is a multiple of \(\ee^{2\pi\ii t_l\beta}\) with \(t_l=\sum_{a\le l,\,a\in J}s_a\). At the end the function must be constant, so \(\sum_{a\in J}s_a=0\). The gaps between the insertions give the factor \(\exp(-\pi\sum_l(y_{l+1}-y_l)(k_l^2+t_l^2))\). By \eqref{eq:r-mult} the insertion \(a\in J\) in the block \(k\) gives \(\ee^{2\pi\ii s_aku_a}\). By \inp{H6} the insertion \(i\in I\), applied to \(\ee^{2\pi\ii t\beta}\), gives \(\ee^{-2\pi\ii t\sigma_i(u_i+\frac12)}\). So a pair \(a\in J\), \(i\in I\) contributes the factor
\begin{equation}\label{eq:r-meanpair}
 \ee^{-2\pi\ii s_a\sigma_iu_a}\ \text{ if \(i\) is below \(a\)},\qquad-\ee^{-2\pi\ii s_a\sigma_iu_i}\ \text{ if \(a\) is below \(i\)}.
\end{equation}

\emph{Equal heights.} The product of the factors is a continuous function of the heights, and we let all differences tend to zero. The factors of the gaps tend to one, and \(|1-\zeta_{ij}|\to D_{ij}\). For \(\delta\in(-1,1)\setminus\{0\}\) we have \(\arg(1-\ee^{2\pi\ii\delta})=\pi\delta-\frac\pi2\sgn\delta\). If \(i\in I\) is below \(a\in J\), then the factors in \eqref{eq:r-pairs} and \eqref{eq:r-meanpair} for this pair give in the limit
\begin{equation*}
 \ee^{-2\pi\ii s_a\sigma_iu_a}\,\ee^{-\ii s_a\sigma_i(\pi(u_i-u_a)-\frac\pi2\sgn(u_i-u_a))}=-\ii s_a\sigma_i\,\sgn(u_a-u_i)\,\ee^{-\ii\pi s_a\sigma_i(u_a+u_i)} .
\end{equation*}
If \(a\) is below \(i\), they give
\begin{equation*}
 -\ee^{-2\pi\ii s_a\sigma_iu_i}\,\ee^{-\ii s_a\sigma_i(\pi(u_a-u_i)-\frac\pi2\sgn(u_a-u_i))},
\end{equation*}
which is the same number. Now we multiply over all pairs \((a,i)\). Since \(\sum_as_a=\sum_i\sigma_i=0\), \(\sum_{a,i}s_a\sigma_i(u_a+u_i)=0\). Since \(|I|\) and \(|J|\) are even, \((-\ii)^{|I||J|}=1\), \(\prod_{a,i}s_a=1\) and \(\prod_{a,i}\sigma_i=1\). So the product is \(\prod_{a,i}\sgn(u_a-u_i)\).

The factors \(\frac12\hs\) are represented by \(\frac{c_{\hs}}2\cdot\frac1{2\ii}\sum_ss\,\wick{\ee^{\ii s\pi h}}\), by \eqref{eq:r-rep}. We have \((c_{\hs}/2)^{|J|}=1\), and \(\prod_as_a=(-1)^{|J|/2}\) if \(\sum_as_a=0\). So \((2\ii)^{-|J|}\prod_as_a=2^{-|J|}\). Together with the first two lines of \eqref{eq:r-pairs} we get \eqref{eq:r-W0}.
\end{proof}

\subsection{Insertions in one row}\label{ssec:r-row}

\begin{lemma}\label{lem:r-row}
Let \(I,J,\sigma,x_i,u_i\) be as in Section~\textup{\ref{ssec:r-heights}}, and let all insertions be in one row of vertical edges. Then
\begin{equation*}
 F_N^{-p}\,\Bigl\langle v_0,\ \prod_{i\in I}S^{\sigma_i}_{x_i}\prod_{a\in J}\tfrac12\hs_{x_a}\,v_0\Bigr\rangle\longrightarrow\mathsf W_0 .
\end{equation*}
\end{lemma}

\begin{proof}
Let \(d_1,\dots,d_p\) be distinct fixed numbers. Consider a strip of about \(N\) rows of vertices between two cuts, and let \(\mathsf X_\varepsilon\) be its matrix, normalized by \(\Lambda_0\) for each row and by \(F_N\) for each insertion, in which the \(i\)-th insertion is \(2\lfloor\varepsilon d_iN/2\rfloor\) rows above the middle row. Here \(0\le\varepsilon\le\varepsilon_0\) with a small \(\varepsilon_0\). Then \(\langle v_0,\mathsf X_0v_0\rangle\) is the left side, and by Lemma~\ref{lem:r-heights} \(\lim_{\varepsilon\to0}\lim_N\langle v_0,\mathsf X_\varepsilon v_0\rangle=\mathsf W_0\). So it is enough to show
\begin{equation}\label{eq:r-vertical}
 \lim_{\varepsilon\to0}\limsup_{N\to\infty}\|\mathsf X_\varepsilon-\mathsf X_0\|_\HS=0 .
\end{equation}
We argue as in the general case of Proposition~\ref{prop:to-products}.

\emph{The bound \(\|\mathsf X_\varepsilon\|_\HS\le C\).} For a set \(\mathsf S\) of split edges and arrows \(\hs\) on a torus let \(Z(\mathsf S)\) be the sum over the configurations with these split edges of the weights times the product of the \(\hs\), and \(Z_{w,l}\) the partition function of \(\TT_{w,l}\) without insertions. As in \eqref{eq:t-HS}, \(\|\mathsf X_\varepsilon\|_\HS^2=2^{-2|J|}F_N^{-2p}\,\Tr U^L\,Z(\mathsf S)/Z_{N,L}\), where \(L\) is twice the height of the strip and \(\mathsf S\) consists of the \(p\) insertions and of their images under the reflection in a horizontal line. The image of a split edge has the opposite charge. The number \(p=|I|+|J|\) is even.

Choose \(p\) vertical lines through centres of faces that separate the \(p\) columns, at distances of order \(N\) from them. Let \(\mathsf M_i\) be the matrix of the strip between two consecutive lines, in the horizontal direction. It contains one insertion and its image. We have \(Z(\mathsf S)=\Tr(\mathsf M_1\cdots\mathsf M_p)\). By H\"older's inequality for the Schatten norms
\begin{equation*}
 |Z(\mathsf S)|\le\prod_{i=1}^p\Bigl(\Tr(\mathsf M_i\mathsf M_i^{\mathsf T})^{p/2}\Bigr)^{1/p} .
\end{equation*}
Let \(l_i\) be the width of the \(i\)-th strip. The trace on the right side is \(Z(\mathsf S_i)\) for the torus \(\TT_{pl_i,L}\) that consists of \(p\) copies of the \(i\)-th strip, alternately reflected. The set \(\mathsf S_i\) contains \(2p\) insertions of one type, at mutual distances of order \(N\). For split edges \inp{H2} gives \(Z(\mathsf S_i)\le CF_N^{2p}Z_{pl_i,L}\), and for arrows Lemma~\ref{lem:r-bounded} gives the same. By \inp{H4} and \(\sum_il_i=N\)
\begin{equation*}
 \prod_iZ_{pl_i,L}^{1/p}\le C\,\ee^{f_0NL}\le C'\,Z_{N,L} .
\end{equation*}
So \(|Z(\mathsf S)|\le CF_N^{2p}Z_{N,L}\). The bound also holds if a small part of the rows is removed at both ends of the strip.

\emph{Small horizontal shifts.} \eqref{eq:to-horizontal} holds with the same proof.

\emph{Small vertical shifts.} As in the proof of \eqref{eq:to-vertical} it is enough to show the following. Let \(\mathsf S\) consist of \(2p\) insertions on \(\TT_{N,L}\), \(L/N\) convergent, whose positions divided by \(N\) converge to points with distinct first coordinates. Then \(F_N^{-2p}Z(\mathsf S)/Z_{N,L}\) converges, and the limit is a continuous function of the second coordinates of the points. Rotate the torus by \(-\frac\pi2\). Now the insertions are at horizontal edges with distinct heights. We cut the torus between them. By \inp{H6}, Lemma~\ref{lem:r-const} and Lemma~\ref{lem:to-trace} the trace converges to the sum over \(k\) of the traces of products of \(2p\) operators on \(L^2(\nu)\). Here \(F_L/F_N\) converges by \inp{H1}. All these operators are Hilbert--Schmidt operators on the direct sum over the blocks, by Fatou's lemma. The second coordinates of the points have become horizontal positions. If an insertion is moved horizontally by \(u\), then its operator is conjugated by the unitary operator that acts on \(\Phi_{(j,\mathbf n)}\) in the block \(k\) as the factor \(\exp(-2\pi\ii u(jk+\sum_rr(n_r^+-n_r^-)))\), because the translation maps \(Z_r\) to \(\ee^{-2\pi\ii ru}Z_r\) and \(\frac12h\) has the slope \(k\). These operators form a strongly continuous group. So the conjugated Hilbert--Schmidt operator is continuous in \(u\) in the Hilbert--Schmidt norm, and the traces are continuous.
\end{proof}

\subsection{Proof of the theorem on rings}\label{ssec:r-proof}

\begin{lemma}\label{lem:r-pf}
Let \(u_1<\dots<u_p\) in \([0,1)\), and let \(\mathsf m\) be the antisymmetric matrix with the entries \(\mathsf m_{ij}=(2\sin\pi(u_j-u_i))^{-1}\).
\begin{enumerate}
\item[\textup{(a)}] For \(I\subset\{1,\dots,p\}\) and \(\sigma\in\{1,-1\}^I\) with \(\sum\sigma_i=0\)
\begin{equation*}
 \prod_{i<j,\ i,j\in I}D_{ij}^{\sigma_i\sigma_j}=\Pf\bigl[\one_{\{\sigma_i\ne\sigma_j\}}\,\mathsf m_{ij}\bigr]_{i,j\in I} .
\end{equation*}
\item[\textup{(b)}] For antisymmetric \(p\times p\) matrices \(\mathsf A,\mathsf B\) with even \(p\)
\begin{equation*}
 \Pf[\mathsf A+\mathsf B]=\sum_{I\sqcup J=\{1,\dots,p\}}\Bigl(\prod_{a\in J,\,i\in I}\sgn(u_a-u_i)\Bigr)\Pf[\mathsf A]_I\,\Pf[\mathsf B]_J ,
\end{equation*}
where \([\,\cdot\,]_I\) is the restriction to the indices in \(I\), and only sets with an even number of elements contribute.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The left side is \(\prod_{i<j}(2\sin\pi(u_j-u_i))^{\sigma_i\sigma_j}\). In this form both sides make sense for all distinct \(u_i\), and both change their sign if two neighbouring indices are exchanged, together with their charges. On the left one factor changes its sign and appears with the power \(\pm1\). So we may assume that the first \(r=|I|/2\) indices have \(\sigma=1\) and the last \(r\) have \(\sigma=-1\). Then the right side is \((-1)^{r(r-1)/2}\det[\mathsf m_{i,r+j}]_{i,j\le r}\), and the claim is Cauchy's formula for \(\det[1/(x_{r+j}-x_i)]\) with \(x_j=\ee^{2\pi\ii u_j}\).

(b) Expand the Pfaffian of \(\mathsf A+\mathsf B\) over pairings, and choose \(\mathsf A\) or \(\mathsf B\) for each pair. Let \(I\) be the union of the pairs with \(\mathsf A\). The sign of the pairing is the product of the signs of the pairings of \(I\) and of \(J\) and of the sign of the permutation that puts the elements of \(I\) before those of \(J\). The last sign is \((-1)\) to the number of the pairs \((i,a)\in I\times J\) with \(i>a\), that is with \(u_i>u_a\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:rings}}]
Let \(\widehat S^\pm_x=(-1)^xS^\pm_x\) and \(\widehat S^z_x=(-1)^xS^z_x\). In the row of the vertical edges the colours of the faces alternate, so \(\hs_x=\varsigma_0(-1)^x\,2S^z_x\) with one sign \(\varsigma_0\) for the whole row. Moreover \(\Gr S^\pm_x\Gr=(-1)^xS^\pm_x\), and \(\Gr\) commutes with \(S^z_x\). So by \inp{H5}, for disjoint sets \(I,J\) with \(I\sqcup J=\{1,\dots,p\}\) and \(\sigma\in\{1,-1\}^I\),
\begin{equation}\label{eq:r-chain}
 \Bigl\langle\prod_{i\in I}\widehat S^{\sigma_i}_{x_i}\prod_{a\in J}\widehat S^z_{x_a}\Bigr\rangle_N=\varsigma_0^{|J|}\Bigl\langle v_0,\ \prod_{i\in I}S^{\sigma_i}_{x_i}\prod_{a\in J}\tfrac12\hs_{x_a}\,v_0\Bigr\rangle .
\end{equation}
The operators commute, because the sites are distinct.

If \(\sum\sigma_i\ne0\), then \eqref{eq:r-chain} is zero, because \(v_0\) is in the block \(0\). If \(\sum\sigma_i=0\) and \(|J|\) is odd, it is also zero. Indeed the reversal of all arrows fixes \(v_0\) and shows that the values for \(\sigma\) and \(-\sigma\) are opposite numbers. By transposition they are equal, since \(v_0\) and all matrices are real. If \(p\) is odd, one of these two cases occurs, because \(\sum\sigma_i=0\) implies that \(|I|\) is even. So the correlation in the theorem vanishes for odd \(p\).

Let \(p\) be even. We expand
\begin{equation*}
 v\cdot\widehat{\Sb}_x=v^z\widehat S^z_x+\tfrac12(v^x-\ii v^y)\widehat S^+_x+\tfrac12(v^x+\ii v^y)\widehat S^-_x .
\end{equation*}
By Lemma~\ref{lem:r-row} and \eqref{eq:r-chain} the limit of \(F_N^{-p}\langle\prod_iv_i\cdot\widehat{\Sb}_{x_i}\rangle_N\) is the sum over all \(I\sqcup J\) with \(|I|,|J|\) even and all \(\sigma\) with \(\sum\sigma_i=0\) of the coefficients times \(\mathsf W_0\). Fix \(I\) and \(J\). By Lemma~\ref{lem:r-pf}(a) we expand the products of the \(D_{ij}\) over pairings and sum over \(\sigma\) for each pairing. Each pair must have opposite charges, and
\begin{equation*}
 \tfrac14(v_i^x-\ii v_i^y)(v_j^x+\ii v_j^y)+\tfrac14(v_i^x+\ii v_i^y)(v_j^x-\ii v_j^y)=\tfrac12(v_i^xv_j^x+v_i^yv_j^y).
\end{equation*}
The sum over \(\sigma\) gives \(\Pf[\frac12(v_i^xv_j^x+v_i^yv_j^y)\mathsf m_{ij}]_I\). In the same way each pair in \(J\) has two choices of opposite signs and the factor \(2^{-2}\), so
\begin{equation*}
 \prod_{a\in J}v_a^z\;2^{-|J|}\sum_{\sum s_a=0}\ \prod_{a<b}D_{ab}^{s_as_b}=\Pf\bigl[\tfrac12v_a^zv_b^z\,\mathsf m_{ab}\bigr]_J .
\end{equation*}
By Lemma~\ref{lem:r-pf}(b) the sum over \(I\) and \(J\) with the signs in \eqref{eq:r-W0} is
\begin{equation*}
 \Pf\bigl[\tfrac12\,v_i\cdot v_j\,\mathsf m_{ij}\bigr]_{1\le i<j\le p}=2^{-p/2}\,\Pf\Bigl[\frac{v_i\cdot v_j}{2\sin\pi(u_j-u_i)}\Bigr]_{1\le i<j\le p} .
\end{equation*}
This is the claim, with the numbers \(F_N\) in \eqref{eq:r-F}.
\end{proof}

For \(p=2\), for \(p=4\) and for directions in one plane this is contained in \cite[Theorem~3]{PeiH}. The limit is invariant under rotations of the spins, although the components \(S^\pm\) and \(S^z\) are treated in different ways in the proof.

\section{Remarks and open questions}\label{sec:remarks}

\subsection{Thermal exponents}\label{ssec:thermal}

Let \(\xi(p)\) be the correlation length of the random-cluster model at the edge parameter \(p\), and let \(\theta_\infty(p)\) be the probability that the origin is in an infinite cluster.

\begin{corollary}\label{cor:thermal}
Let \(1\le q<4\). As \(p\downarrow p_c\),
\begin{equation*}
 \xi(p)=(p-p_c)^{-\nu+o(1)},\quad\nu=\frac8{3(8-\kappa)},\qquad\qquad
 \theta_\infty(p)=(p-p_c)^{\beta+o(1)},\quad\beta=\frac{3\kappa-8}{12\kappa}.
\end{equation*}
For critical bond percolation on \(\Z^2\) these are \(\nu=\frac43\) and \(\beta=\frac5{36}\).
\end{corollary}
\begin{proof}
Let \(\pi_1(R)\) be the probability that the origin is joined to distance \(R\) at \(p_c\). As \(p\downarrow p_c\) we have \(\xi(p)\to\infty\) and
\begin{equation*}
 \xi(p)^2\,\mx(1,\xi(p))\asymp(p-p_c)^{-1},\qquad\theta_\infty(p)\asymp\pi_1(\xi(p)).
\end{equation*}
For \(1<q<4\) this is \cite[Theorem~1.11, (1.25) and (1.27)]{DM}. For \(q=1\), where \(\mx=\pi_4\), it is due to Kesten \cite{Kes}, see the account in \cite[Section~1]{DM}. Put \(\iota=\frac{3\kappa}8-1\). By Theorem~\ref{thm:arms} \(\mx(1,R)=R^{-\iota+o(1)}\) with \(\iota<2\), so \(\xi(p)^{2-\iota+o(1)}=(p-p_c)^{-1}\), and \(\nu=1/(2-\iota)\). By \cite[Theorem~1.4]{PeiN} \(\pi_1(R)=R^{-x_1+o(1)}\) with \(x_1=(8-\kappa)(3\kappa-8)/(32\kappa)\), and \(\beta=\nu x_1\). That theorem has not been refereed either. Its proof uses the nesting exponent and the comparison of loops with one arm in \cite{PeiFew}. The value of \(\nu\) does not depend on it.
\end{proof}
The value of \(\nu\) was conjectured by den Nijs \cite{dN79}. For the value of \(x_1\), and so of \(\beta\), see the references in \cite{PeiN}. For \(q=2\) they are classical. For \(1<q<4\) the corollary is in \cite{PeiMix}, and for \(q=1\) in \cite[Corollary~1.3]{OAI223a}, in both cases as a consequence of the convergence of loops. The other exponents in \cite{PeiMix} follow from Theorem~\ref{thm:arms} and the one-arm exponent in the same way as there.

\subsection{What the method does not give}\label{ssec:open}

\begin{enumerate}
\item \emph{Rates and constants.} The limits in Theorems~\ref{thm:torus} and~\ref{thm:plane} have no rate, and \(n(R)R^K\) is not shown to converge. So Theorem~\ref{thm:arms} contains the error \(o(1)\) in the exponents. The proofs in \cite{OAI223b,PeiArms} give the two-arm probability up to constants.
\item \emph{Other arm events.} The two equations for \(\pi_2\) and \(\mx\) come from the fields \(U_\pm\) and from the height. We do not know fields of the six-vertex model that give the other alternating arm exponents by this method.
\item \emph{The endpoint.} For \(q=4\) both exponents of Theorem~\ref{thm:arms} are \(\frac12\) \cite{CDHJKMX}. The comparison of Section~\ref{sec:compare} has a version at \(c=2\), but there we know the size of the pair only through \cite{PeiH}. No constant in this paper is shown to be uniform as \(c\uparrow2\).
\item \emph{The infinite Heisenberg chain.} Theorem~\ref{thm:rings} concerns rings. For products of six or more staggered spins in general directions on the infinite chain we have no comparison with the ring at separations of the order of its length. For four spins, and for any number of spins with directions in one plane, see \cite{PeiH}.
\item \emph{Other weights.} For \(\sqrt2<c<\sqrt3\) the corresponding random-cluster model has \(q<1\). Positive association, on which Sections~\ref{sec:pair} and~\ref{sec:compare} rest, is not available there.
\end{enumerate}

\subsection{Consequences for earlier papers}\label{ssec:earlier}

The theorems on the plane in \cite{PeiE,PeiEl} were proved from the convergence of interfaces or loops. By Theorem~\ref{thm:plane} they hold without this input. The paper \cite{PeiJ} on products of electric and magnetic charges uses these theorems for its electric part, and Theorem~\ref{thm:plane} can replace them there.

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described in Section~\ref{ssec:inputs}, searched the literature and prepared the manuscript under the author's direction. Separate instances of Claude, which took no part in the writing, reviewed the proofs. These checks are not a substitute for review by a human referee. No human referee has checked this paper.

\appendix
\providecommand{\Fb}{\overline{\mathsf F}}
\providecommand{\Pb}{\overline P}
\providecommand{\Kb}{\overline K}
\providecommand{\An}{\mathbb S}
\providecommand{\reach}{\rightsquigarrow}
\providecommand{\Fin}{\mathsf F^{\mathrm{in}}}
\providecommand{\Fout}{\mathsf F^{\mathrm{out}}}
\providecommand{\pin}{p_{\mathrm{in}}}
\providecommand{\pout}{p_{\mathrm{out}}}
\providecommand{\hx}{\mathsf x}
\providecommand{\hy}{\mathsf y}
\section{The increasing couplings}\label{app:coupling}

\subsection{The statement}\label{ssec:a-statement}

In this appendix \(1<q<4\) and \(p=p_c\). The boxes \(\Lambda_n\) are boxes of the primal lattice around a fixed vertex, and \(\mx\) is the mixing rate \eqref{eq:mxdef}. Flower domains, coherent conditions, boosting pairs and procedures are defined in Section~\ref{ssec:s-flower}.

\begin{main}[Increasing couplings]\label{thm:coupling}
Let \(1<q<4\). There are \(C\) and \(r_*\), and for every \(\delta\in(0,\frac12]\) there are \(r_*(\delta)\) and \(c_1(\delta)>0\), with the following properties.
\begin{enumerate}
\item[\textup{(i)}] Let \(r\ge r_*\) and \(R\ge4r\). There is a procedure for the bonds of \(\Lambda_R\setminus\Lambda_r\) such that the configurations for the free and for the wired condition on \(\partial\Lambda_r\) induce different partitions of \(\partial\Lambda_R\) with probability at most \(C\,\mx(r,R)\). Conditions between these two can be carried along, and their partitions lie between those two.
\item[\textup{(ii)}] Let \(\mathsf G\) be a \(\delta\)-well-separated outer flower domain on \(\Lambda_r\), \(r\ge r_*(\delta)\), \(R\ge4r\), and \((\zeta,\zeta')\) a boosting pair on \(\mathsf G\). There are a procedure for the two conditions and a stopping time \(\tau\) with the following property. If \(\tau<\infty\), then the set of the unrevealed bonds of \(\mathsf G\) is a \(\frac12\)-well-separated outer flower domain on \(\Lambda_R\) with four petals, and the revealed bonds induce a boosting pair on it. Moreover
\begin{equation*}
 \PP[\tau<\infty]\ge c_1(\delta)\,\mx(r,R).
\end{equation*}
\item[\textup{(iii)}] The statement \textup{(ii)} holds for inner flower domains on \(\Lambda_R\), with \(\Lambda_r\) and \(\Lambda_R\) exchanged.
\end{enumerate}
\end{main}

These are the couplings of \cite[Theorems~4.1 and~4.8]{DM}, in the form in which we use them. The statements there are for inner and for outer flower domains, and the proofs are written for inner ones. The statements remain as printed. Here we give a complete proof in both directions. It follows the plan of \cite[Section~4]{DM}: the bonds are revealed in stages from scale to scale, and one looks for \emph{promising} times at which the difference of the two conditions can be turned into a boosting pair. The following points are carried out in more detail, because we need them.
\begin{itemize}
\item We run the stages only for two pairs of conditions, the free and the wired condition on a box, and a flower domain with exactly four petals. Everything else is reduced to these two pairs.
\item The parts that the followed strands cut off are described by Lemma~\ref{lem:p-pockets} and its inner form, Lemma~\ref{lem:a-pockets}.
\item The crossing theorem of \cite{DMT} is used for preimages of smooth quads under a conformal map. Such a preimage is not a lattice domain. Proposition~\ref{prop:a-quad} contains the discretisation.
\item The coupling from outside to inside is needed also in a graph with a hole. This is used once, in the proof of Lemma~\ref{lem:a-startb}.
\end{itemize}

\subsection{Conventions and inputs}\label{ssec:a-inputs}

\paragraph{Boxes and bonds.} In this appendix we use the coordinates of the primal lattice. So the primal lattice is identified with \(\Z^2\), a bond has length one, and the fixed vertex is \(0\). In particular \(|x|\) is the Euclidean and \(|x|_\infty\) the maximum norm in these coordinates. For real \(t\ge0\) let \(\Lambda_t=[-t,t]^2\cap\Z^2\). A bond \emph{of} \(\Lambda_t\) has both ends in \(\Lambda_t\). All other bonds are \emph{outside} \(\Lambda_t\), and \(\Lambda_t^c\) denotes the set of these bonds. \(\partial\Lambda_t\) is the set of the vertices of \(\Lambda_t\) with a neighbour that is not in \(\Lambda_t\). The tile of a bond is the closed square whose diagonal is the bond. Its other diagonal is the dual bond. So a unit face \(f\) of \(\Z^2\) is covered by the tiles of its four sides, and \(f\), as the centre of the face, is a corner of these four tiles. If \(\mathsf F\) is a set of bonds, \(\partial\mathsf F\) is the set of the vertices that belong to a bond of \(\mathsf F\) and to a bond that is not in \(\mathsf F\).

\paragraph{Constants.} \(c,C,r_*>0\) depend on \(q\) only, \(c(\delta),C(\delta)\) depend also on \(\delta\), and so on. They may change from line to line, and \(r_*\) may be increased finitely many times. \(X\asymp Y\) means \(cY\le X\le CY\).

\paragraph{Conditions.} A condition on \(\mathsf F\) is a partition of \(\partial\mathsf F\). A vertex is \emph{single} if it is not wired to another vertex. \(\phi_{\mathsf F}^\zeta\) is the critical random-cluster law of the bonds of \(\mathsf F\) with the condition \(\zeta\). If \(\mathsf F\) is infinite, it is the infinite-volume law. This law is unique, because by \inp{F1} there are almost surely dual circuits around \(0\) at infinitely many scales. Given the bonds of a set, the other bonds have the law with the condition that is \emph{induced} by the given bonds and the old condition.

\paragraph{Four-petal domains.} By Lemma~\ref{lem:s-double} a double four-petal flower domain \((\Fin,\Fout)\) between \(\Lambda_n\) and \(\Lambda_{(1+\eta')n}\) exists with conditional probability at least \(c\), whatever the bonds outside \(\Lambda_{(1+2\eta')n}\) and the bonds of \(\Lambda_{(1-\eta')n}\) are. We use this for \(\eta'\in\{\frac16,\frac13\}\) in the centre \(0\), and for \(\eta'=1\) in other centres. We call \(\Fin\) and \(\Fout\), with the coherent condition \(\xi\) in which the two primal petals are not wired to each other, a \emph{standard} inner, respectively outer, four-petal domain. The condition with the two primal petals wired is called \(\xi^+\). All vertices that are not on the two primal petals are single in \(\xi\) and in \(\xi^+\).

\emph{The condition \(\xi\) is induced by a configuration of finitely many bonds.} Take the bonds between \(\Fin\) and \(\Fout\) as they were when the double domain was found. Then the vertices of each primal petal are joined by open bonds, and the inner vertices of the dual petals have only closed bonds. For \(\Fout\) close in addition all bonds of \(\Fin\). Then \(P_2^{\mathrm{out}}\) and \(P_4^{\mathrm{out}}\) are joined by a dual path through \(\Fin\), which separates \(P_1^{\mathrm{out}}\) from \(P_3^{\mathrm{out}}\). For \(\Fin\) close all bonds of \(\Fout\) that belong to a large box. Then a dual path in \(\Fout\) separates \(P_1^{\mathrm{in}}\) from \(P_3^{\mathrm{in}}\).

\paragraph{Explored domains and their regions.} All explored flower domains, inner and outer, are the classes called \(\mathsf F\) in Lemma~\ref{lem:p-pockets} and in Lemma~\ref{lem:a-pockets}, and the bonds in the pockets are revealed together with the bonds outside of \(\mathsf F\). By Lemma~\ref{lem:p-unrevealed} the law in \(\mathsf F\) is not changed by this. For such a domain \(|\mathsf F|\) is the region relative to the vertices on the primal petals: the interior of the union of the tiles of \(\mathsf F\), together with small open discs about the vertices of \(\partial\mathsf F\) that are not on a primal petal. By part (a) of the two lemmas \(|\mathsf F|\) and its complement are connected. The radius of the small discs is \(\frac1{10}\).

\paragraph{A hole and a far boundary.} Let \(K_1=16K_0\), with \(K_0\) from \inp{F4}. We consider two modifications of the plane.
\begin{itemize}
\item \emph{A hole}: a standard outer four-petal domain \(\mathsf H\) on \(\Lambda_\varrho\), with its condition \(\xi\) on \(\partial\mathsf H\). Only the bonds of \(\mathsf H\) are present. The missing bonds are bonds of \(\Lambda_\varrho\).
\item \emph{A far boundary}: a standard inner four-petal domain \(\mathsf D\) on \(\Lambda_N\), with its condition \(\xi\) on \(\partial\mathsf D\). Only the bonds of \(\mathsf D\) are present. The missing bonds are outside \(\Lambda_N\).
\end{itemize}
In both cases the law of the present bonds is a conditional law of the critical measure, given a configuration of finitely many bonds, namely the one described above, which induces \(\xi\). So every estimate that holds uniformly in the configuration of all other bonds remains true. The conditions on \(\partial\mathsf H\) and on \(\partial\mathsf D\) are called the \emph{fixed} conditions.

\paragraph{The crossing theorem.} Let \(\gamma_{\mathrm d}\) be a simple loop of the lattice, \(D\) the open set that it surrounds, \(\mathsf Q_{\mathrm d}\) the set of the bonds in \(\overline D\), including those of the loop, and let \(S_{\mathrm d},T_{\mathrm d}\) be two disjoint arcs of the loop that end at vertices. The \emph{extremal length} of a family \(\Gamma\) of curves is
\begin{equation}\label{eq:a-extremal}
 \lambda(\Gamma)=\sup_\varrho\frac{\bigl(\inf_{\gamma\in\Gamma}\int_\gamma\varrho\,|\dd z|\bigr)^2}{\int\varrho^2\,\dd A},
\end{equation}
where \(\varrho\ge0\) runs over the Borel functions for which the denominator is positive and finite. It is invariant under conformal maps, it does not increase if curves are added to the family, and \(\lambda(\Gamma)\le\lambda(\Gamma')\) if every curve of \(\Gamma'\) contains a curve of \(\Gamma\). The \emph{extremal distance} of \(S_{\mathrm d}\) and \(T_{\mathrm d}\) in \(D\) is the extremal length of the family of the curves in \(D\) with one end on \(S_{\mathrm d}\) and the other one on \(T_{\mathrm d}\). It is the number \(\ell\) for which a conformal map takes \(D\) to the rectangle \((0,1)\times(0,\ell)\) and \(S_{\mathrm d},T_{\mathrm d}\) to its lower and its upper side. So it is the extremal distance of \cite{DMT}.
\begin{itemize}
\item[\inp{S}] \emph{Strong crossing theorem} \cite[Theorem~1.2]{DMT}. For every \(M\ge1\) there is \(\beta(M)>0\) such that the following holds if the extremal distance of \(S_{\mathrm d}\) and \(T_{\mathrm d}\) in \(D\) is at most \(M\). For every condition on \(\gamma_{\mathrm d}\) an open path in \(\mathsf Q_{\mathrm d}\) joins \(S_{\mathrm d}\) to \(T_{\mathrm d}\) with probability at least \(\beta(M)\). Also with probability at least \(\beta(M)\) there is a dual path of dual bonds of \(\mathsf Q_{\mathrm d}\) whose first dual bond crosses a bond of \(S_{\mathrm d}\), whose last one crosses a bond of \(T_{\mathrm d}\), and whose other faces lie in \(D\).
\end{itemize}
The second claim follows from the second part of the theorem in \cite{DMT}. The other two arcs of the loop have the extremal distance \(1/\ell\ge1/M\) from each other. So with probability at least \(\beta(M)\) no open path in \(\mathsf Q_{\mathrm d}\) joins them, and then there is a dual path as described.

\paragraph{Separated petals.} We need \eqref{eq:s-flower} also with a hole and with a far boundary.

\begin{lemma}\label{lem:a-separated}
For every \(\epsilon>0\) there are \(\delta>0\) and \(C(\epsilon)\) such that the following holds for \(n\ge C(\epsilon)\).
\begin{enumerate}
\item[\textup{(i)}] Let \(\psi\) be a configuration of finitely many bonds outside \(\Lambda_{8K_0n}\). Given \(\psi\) and any configuration of the bonds of \(\Lambda_n\), the probability that the outer flower domain explored from \(\Lambda_n\) to \(\Lambda_{2n}\) exists and is not \(\delta\)-well-separated is at most \(\epsilon\).
\item[\textup{(ii)}] Let \(\psi\) be a configuration of bonds of \(\Lambda_{n/(8K_0)}\). Given \(\psi\) and any configuration of the bonds outside \(\Lambda_{2n}\), the probability that the inner flower domain explored from \(\Lambda_{2n}\) to \(\Lambda_n\) exists and is not \(\delta\)-well-separated is at most \(\epsilon\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\mathcal N\) be the event in question. It depends on the bonds of \(\Lambda_{2n}\setminus\Lambda_n\). Take \(\delta\) from \eqref{eq:s-flower} for \(\epsilon/3\). Let \(w\) be a bond at the vertex \(0\). In the notation of Section~\ref{sec:setup} all bonds of \(\Lambda_t\) lie in \(B(w,2t+2)\), and all bonds in \(B(w,t-2)\) are bonds of \(\Lambda_t\).

(i) Let \(\alpha\) be a configuration of the bonds of \(\Lambda_n\). By Bayes' formula
\begin{equation*}
 \PP[\mathcal N\mid\alpha,\psi]=\PP[\mathcal N\mid\alpha]\,\frac{\PP[\psi\mid\mathcal N,\alpha]}{\PP[\psi\mid\alpha]}\le3\,\PP[\mathcal N\mid\alpha]\le\epsilon .
\end{equation*}
Here \eqref{eq:s-mix} was used for the numerator and the denominator. They lie between \(\frac12\PP[\psi]\) and \(\frac32\PP[\psi]\), because \(\alpha\) and \(\mathcal N\cap\alpha\) depend on bonds of \(\Lambda_{2n}\).

(ii) Let \(\beta\) be a configuration of the bonds outside \(\Lambda_{2n}\). By \inp{F4} the probability of \(\psi\) lies between \(\frac12\PP[\psi]\) and \(\frac32\PP[\psi]\) for every condition on \(\Lambda_n\). So
\begin{equation*}
 \PP[\mathcal N\cap\psi\mid\beta]\le\tfrac32\,\PP[\psi]\,\PP[\mathcal N\mid\beta],\qquad\PP[\psi\mid\beta]\ge\tfrac12\,\PP[\psi],
\end{equation*}
and \(\PP[\mathcal N\mid\beta,\psi]\le3\,\PP[\mathcal N\mid\beta]\le\epsilon\).
\end{proof}

From Section~\ref{sec:setup} we use only \inp{F1}, \inp{F2}, the first two statements of \inp{F4}, which are \cite[Proposition~2.9]{DM}, and the definitions and lemmas of Sections~\ref{ssec:s-cross} and~\ref{ssec:s-flower}. In particular we do not use \eqref{eq:s-relmix}, \inp{F5} or \inp{F6}, whose proofs in \cite{DM} use the couplings.

\subsection{Pockets of strands that run inwards}\label{ssec:a-pockets}

Lemma~\ref{lem:p-pockets} concerns strands that are followed in a box, from inside to outside. The set \(\mathsf F_0\) of unrevealed tiles contains all tiles outside the box, \(\cX\) is the set of the vertices on the primal banks of the followed strands and of the starting vertices, and the unvisited tiles are divided into the class \(\mathsf F\) of the tiles outside the box and into pockets. For the inner direction we need the same statement for the complement of a box, and it is convenient to work on the sphere \(\C\cup\{\infty\}\). We write it out in full, because one definition has to be changed.

\paragraph{Setting.} Let \(\Lambda_m\) be a box, \(m\ge2\). Let \(\mathsf L_m\) be the interior of the union of the tiles of the bonds of \(\Lambda_m\). It is an open disc. Its boundary is a simple closed curve that consists of sides \([x,f]\) with \(x\in\partial\Lambda_m\). Let \(\mathsf S\) be the closed disc \((\C\cup\{\infty\})\setminus\mathsf L_m\). Let \(\omega\) be a configuration of the bonds outside \(\Lambda_m\), let \(\mathsf F_0\) be a finite set of tiles that contains all tiles of the bonds of \(\Lambda_m\), and \(X_0\) a finite nonempty set of vertices. Let \(|\mathsf F_0|\) be the region relative to \(X_0\), that is, the interior of the union of the tiles of \(\mathsf F_0\) together with small open discs about their primal corners that are not in \(X_0\). Let \(\mathsf K\) be its complement on the sphere. We suppose that
\begin{enumerate}
\item[\inp{Y1}] \(|\mathsf F_0|\) and \(\mathsf K\) are connected, and \(X_0\subset\mathsf K\);
\item[\inp{Y2}] every tile outside \(\mathsf F_0\) that has a common primal corner \(y\notin X_0\) with a tile of \(\mathsf F_0\) is closed in \(\omega\).
\end{enumerate}
So \(\infty\in\mathsf K\subset\mathsf S\). From each side \([x,f]\) with \(x\in X_0\) between a tile of \(\mathsf F_0\) and a tile outside \(\mathsf F_0\) follow the strand of \(\omega\) that starts there into \(\mathsf F_0\), outside \(\mathsf L_m\), until it arrives at another side of this kind (\emph{returning}) or at a side on the boundary of \(\mathsf L_m\) (\emph{crossing}). At a vertex \(y\notin X_0\) on the boundary of \(\mathsf K\) a strand turns around \(y\) inside the small disc about \(y\), as in Section~\ref{ssec:p-pockets}. This is possible because the tiles outside \(\mathsf F_0\) at \(y\) are closed. So all followed strands run in \(|\mathsf F_0|\cap\mathsf S\). A tile is \emph{visited} if a followed strand runs through it. No tile of a bond of \(\Lambda_m\) is visited.

Let \(\cX\) consist of \(X_0\) and of the vertices on the primal banks of the followed strands. Let \(\cY\) consist of the faces on their dual banks and of all dual faces that are corners of tiles outside \(\mathsf F_0\). The visited open bonds join all vertices of \(\cX\) to \(X_0\subset\mathsf K\). The dual bonds of visited closed tiles and of closed tiles outside \(\mathsf F_0\) join all faces of \(\cY\) to faces in \(\mathsf K\). Call two tiles of \(\mathsf F_0\) that are not visited \emph{neighbours} if they have a common primal corner that is not in \(\cX\), \emph{or if both are tiles of bonds of} \(\Lambda_m\). This divides them into classes. The class that contains the tiles of the bonds of \(\Lambda_m\) is called \(\mathsf F\), and the other classes are called \emph{pockets}. The second alternative is new. It is needed because both ends of a bond on the boundary of \(\Lambda_m\) can belong to \(\cX\). From now on the regions \(|O|\) are taken relative to \(\cX\).

\begin{lemma}[Pockets, inner form]\label{lem:a-pockets}
The statements \textup{(a), (b), (c), (c\('\))} and \textup{(d)} of Lemma~\ref{lem:p-pockets} hold in this setting, if complements are taken on the sphere. So for \(O=\mathsf F\) and for every pocket \(O\):
\begin{enumerate}
\item[\textup{(a)}] \(|O|\) and its complement are connected.
\item[\textup{(b)}] Let \([x,f]\) be a side on the boundary of \(|O|\) that is not the end of a crossing strand. Then either \(x\in\cX\) and \(f\notin\cY\) (a primal side), or \(x\notin\cX\) and \(f\in\cY\) (a dual side). So the boundary of a pocket has one colour, and the boundary of \(|\mathsf F|\) changes its colour exactly at the ends of the crossing strands.
\item[\textup{(c)}] All vertices of \(\cX\) on one primal piece of the boundary of \(|O|\) are joined to each other by visited open bonds.
\item[\textup{(c\('\))}] All faces on one dual piece of the boundary of \(|O|\) are joined to each other by dual bonds of tiles that are visited or outside \(\mathsf F_0\).
\item[\textup{(d)}] If \(y\notin\cX\) is a primal corner of a tile of \(O\), then all tiles at \(y\) that are not in \(O\) are visited or outside \(\mathsf F_0\), and they are closed in \(\omega\).
\end{enumerate}
Lemma~\ref{lem:p-unrevealed} holds too: given the revealed bonds, the bonds in \(\mathsf F\) and in the different pockets are independent, the law in a pocket has the free condition if its boundary is dual and the wired one if it is primal, and \(\omega\) induces on \(\mathsf F\) a condition in which the vertices of \(\partial\mathsf F\cap\cX\) on each primal piece are wired and all vertices of \(\partial\mathsf F\setminus\cX\) are single.
\end{lemma}

\begin{proof}
(d) A tile at \(y\) that is unvisited and in \(\mathsf F_0\) is a neighbour of a tile of \(O\), so it is in \(O\). A tile outside \(\mathsf F_0\) at \(y\) is closed by \inp{Y2}, since \(y\notin X_0\). If a visited tile is open, both its primal corners lie on the primal bank of the strand that visits it, so they are in \(\cX\), and \(y\) is not one of them.

(a) Two tiles of \(O\) with a common primal corner outside \(\cX\) are connected in \(|O|\) through the small disc about this corner. The region of the tiles of the bonds of \(\Lambda_m\) is connected, also relative to \(\cX\): every unit face in \(\Lambda_m\) is covered by the tiles of its four sides, any two consecutive ones of these tiles have a common side, and every bond of \(\Lambda_m\) is a side of such a face. So \(|O|\) is connected.

Each visited tile has a corner in \(\cX\), on the primal bank of the strand that visits it, and the visited open bonds join the vertices of \(\cX\) to \(\mathsf K\). So the union \(\mathsf V\) of \(\mathsf K\) and of the visited tiles, without the small discs about vertices outside \(\cX\), is connected. It does not meet \(|O|\). Let \(\mathsf Z\) be a component of the complement of \(|O|\). On the boundary of \(\mathsf Z\) lies a part of a side \([x,f]\) between a tile of \(O\) and a tile \(t'\) that is not in \(O\). If \(x\in\cX\), then \(x\) lies in \(\mathsf Z\) and in \(\mathsf V\). If \(x\notin\cX\), then by (d) the tile \(t'\) is visited or outside \(\mathsf F_0\), so without the small discs it belongs to \(\mathsf V\) and to \(\mathsf Z\). In both cases \(\mathsf Z\) meets \(\mathsf V\), so \(\mathsf Z\supset\mathsf V\). Hence there is only one component.

(b) Let \(t\in O\) and \(t'\notin O\) be the tiles at the side. Suppose first that \(x\notin\cX\). By (d) \(t'\) is outside \(\mathsf F_0\), or it is visited and closed. In the first case \(f\in\cY\) by definition. In the second case both dual corners of \(t'\) lie on the dual bank of the strand that visits it, so \(f\in\cY\) again.

Suppose now that \(x\in\cX\) and \(f\in\cY\). Let \(\sigma\) be the strand of \(\omega\) that crosses the side. It is not a followed strand. Otherwise the tile \(t\), which is not visited, would be the tile of a bond of \(\Lambda_m\), and \([x,f]\) would be the end of a crossing strand. Follow \(\sigma\) from the side in both directions in \(\mathsf S\), with the same rule at the vertices \(y\notin X_0\) on the boundary of \(\mathsf K\). It never arrives at a side \([x'',f'']\) with \(x''\in X_0\) between a tile of \(\mathsf F_0\) and a tile outside \(\mathsf F_0\), because a followed strand starts there. So we get a curve \(\gamma\) in \(|\mathsf F_0|\cap\mathsf S\) that is closed or has both ends on the boundary of \(\mathsf S\). The connected set \(\mathsf K\) does not meet \(\gamma\), so it lies in one component of \(\mathsf S\setminus\gamma\). The vertex \(x\) is joined to \(\mathsf K\) by visited open bonds, or lies in \(\mathsf K\), and \(f\) is joined to \(\mathsf K\) by dual bonds of closed tiles that are visited or outside \(\mathsf F_0\), or lies in \(\mathsf K\). All these bonds lie in \(\mathsf S\), and a strand crosses neither open bonds nor dual bonds of closed tiles. So \(x\) and \(f\) lie in the same component of \(\mathsf S\setminus\gamma\) as \(\mathsf K\). But if the side lies in the interior of \(\mathsf S\), then \(\gamma\) crosses the segment \([x,f]\) exactly once. If the side lies on the boundary of \(\mathsf S\), then \(\gamma\) has one end between \(x\) and \(f\), and the other end on another side. In both cases \(x\) and \(f\) lie in different components. This is a contradiction. So \(f\notin\cY\) if \(x\in\cX\).

By (a) the boundary of \(|O|\) is one closed curve. Two consecutive sides on it have a common corner \(x\) or \(f\), or they are separated by an arc of the small circle about a vertex \(y\notin\cX\), which is a corner of both. In the last case both are dual. So consecutive sides have the same colour, unless one of them is the end of a crossing strand. There \(x\in\cX\) and \(f\in\cY\), the next side with the corner \(x\) is primal and the next one with the corner \(f\) is dual, or it is again the end of a crossing strand. A crossing strand ends between a visited tile and a tile of \(\mathsf F\). So there are no such ends on the boundary of a pocket.

(c) Let \([x,f]\) and \([x',f]\) be consecutive primal sides with the common face \(f\). If the common corner of two consecutive primal sides is a vertex, there is nothing to show. Since \(f\notin\cY\), all four tiles at \(f\) are in \(\mathsf F_0\), and no followed strand crosses the two sides. Let \(\kappa\) and \(\kappa'\) be simple paths of visited open bonds from \(x\) and \(x'\) to vertices \(x_0,x_0'\in X_0\) that meet \(X_0\) only at their ends. If \(\kappa\) and \(\kappa'\) have a common vertex, then \(x\) and \(x'\) are joined. Suppose that they have none. The curve \(\kappa\cup[x,f]\cup[f,x']\cup\kappa'\) runs in \(|\mathsf F_0|\cap\mathsf S\) except for its two ends \(x_0\) and \(x_0'\) on the boundary of \(\mathsf K\). Together with a simple curve in \(\mathsf K\) from \(x_0'\) to \(x_0\) it forms a simple closed curve \(\mathsf c\) in \(\mathsf S\). Followed strands do not cross visited open bonds and do not meet the interior of \(\mathsf K\). So no followed strand crosses \(\mathsf c\). Let \(\mathsf B\) be the component of the complement of \(\mathsf c\) that does not contain \(\mathsf L_m\).

The part \(\mathsf B\cap|\mathsf F_0|\) that borders on \(\kappa\cup[x,f]\cup[f,x']\cup\kappa'\) is bounded by this curve and by an arc \(\mathsf b\) of the boundary of \(|\mathsf F_0|\) that leads from \(x_0\) to \(x_0'\). Let \(x_0=\xi_0,\xi_1,\dots,\xi_N=x_0'\) be the points of \(X_0\) that one meets along \(\mathsf b\), in this order. The same vertex may occur several times. On \(\mathsf b\) one followed strand starts next to \(\xi_0\), on the side of \(\xi_1\), one starts next to \(\xi_N\), on the side of \(\xi_{N-1}\), and two strands start next to each other \(\xi_i\), one on each side. All of them stay in \(\mathsf B\), so they are returning, and they end at starting points of the same kind on \(\mathsf b\). Consider the strand that starts next to \(\xi_0\). At its start the point \(\xi_0\) on its primal bank lies behind it, in the order of \(\mathsf b\), and its dual bank ahead. The strand and the part of \(\mathsf b\) between its two ends surround a region, and the dual bank is on the side of this region. So at its other end the primal bank lies ahead, in the order of \(\mathsf b\). Hence it ends on the side of \(\xi_{i-1}\) next to a point \(\xi_i\) with \(i\ge1\), and \(\xi_0\) is joined to \(\xi_i\) by the visited open bonds on its primal bank. If \(i<N\), take the strand that starts next to \(\xi_i\) on the side of \(\xi_{i+1}\). It does not cross the first one. So it ends further on along \(\mathsf b\), next to some \(\xi_{i'}\) with \(i'>i\), by the same argument, and \(\xi_i\) is joined to \(\xi_{i'}\). After finitely many steps we arrive at \(\xi_N\). So \(x_0\) and \(x_0'\), and hence \(x\) and \(x'\), are joined by visited open bonds.

(c\('\)) Two consecutive dual sides have a common face, or they are \([y,f]\) and \([y,f']\) with \(y\notin\cX\). In the second case the tiles between them at \(y\) are not in \(O\). By (d) they are visited or outside \(\mathsf F_0\), and closed. So their dual bonds join \(f\) to \(f'\).

\emph{The laws.} Let \(O\) be a pocket with a dual boundary. Then no primal corner of a tile of \(O\) is in \(\cX\). Indeed a vertex of \(\cX\) is a corner of a visited tile or of a tile outside \(\mathsf F_0\). If it were also a corner of a tile of \(O\), there would be a side at it on the boundary of \(|O|\), and this side would be primal by (b). So by (d) all bonds at the vertices of \(O\) that do not belong to \(O\) are revealed and closed, and the law in \(O\) has the free condition. Let \(O\) be a pocket with a primal boundary. Then all vertices that belong to a tile of \(O\) and to a tile outside \(O\) are in \(\cX\), since a vertex \(y\notin\cX\) of this kind would give dual sides by (d) and (b). By (c) they are joined by visited open bonds. So the law in \(O\) has the wired condition. In both cases the bonds in \(O\) are independent of all others, given the revealed ones. The statement on \(\mathsf F\) follows from (c) and (d).
\end{proof}

The double four-petal domains of Lemma~\ref{lem:s-double} are found by strands that start on an intermediate box and are followed inwards and outwards. For \(\Fin\) take \(\mathsf F_0\) as the set of the tiles of the bonds of the intermediate box and \(X_0\) as the set of the vertices on its boundary. Then \inp{Y1} and \inp{Y2} hold, because every primal corner that a tile of \(\mathsf F_0\) shares with a tile outside \(\mathsf F_0\) is in \(X_0\).

\subsection{Petals, corridors and tests}\label{ssec:a-corridors}

\begin{lemma}[Reaching a petal]\label{lem:a-petal}
Let \(\mathsf F\) be a \(\delta\)-well-separated outer flower domain on \(\Lambda_m\), \(m\ge C(\delta)\), \(P\) a primal petal and \(a\) one of its ends. Let \(\mathsf N\) be the disc of radius \(\frac\delta4m\) about \(a\), \(\sigma\) the segment from \(a\) to \(\partial\mathsf N\) that points away from \(0\), and \(\mathsf N_P\) the component of \((\mathsf N\setminus[-m,m]^2)\setminus\sigma\) that borders on the arc of the boundary of \([-m,m]^2\) between the two ends of \(P\). There are a disc \(\mathsf B\) of radius \(c\,\delta m\) such that the concentric disc of radius \(4c\,\delta m\) is contained in \(\mathsf N_P\), and a set \(U\) of bonds of \(\mathsf F\) in \(\mathsf N\), such that the following holds. For every condition on \(\mathsf F\) in which \(P\) is wired, and every configuration of the bonds of \(\mathsf F\) that are not in \(U\), an open path in \(U\) joins a vertex in \(\mathsf B\) to \(P\) with conditional probability at least \(c\). Here \(c\) depends on \(q\) only. The same holds for a dual petal and dual paths, and the sets \(U\) of the two petals that end at \(a\) are disjoint. The same holds for inner flower domains, with \([-m,m]^2\cap\mathsf N\) in place of \(\mathsf N\setminus[-m,m]^2\) and with \(\sigma\) pointing towards \(0\).
\end{lemma}

\begin{proof}
Let \(Q\) be the set of the bonds in the annulus \(\{\frac\delta8m\le|x-a|\le\frac\delta4m\}\) that have distance at least \(2\) from \(\sigma\). Going around \(a\) in this slit annulus one starts at one side of \(\sigma\) and ends at the other one. Let \(\mathsf B\) and \(\mathsf B'\) be two small discs in the slit annulus, close to \(\sigma\) and symmetric with respect to \(\sigma\), with \(\mathsf B\subset\mathsf N_P\), so small that the concentric discs with four times the radius do not meet \(\sigma\) or the boundary of the annulus. By \inp{F1} and \inp{F2}, applied to a chain of rectangles from \(\mathsf B\) to \(\mathsf B'\), an open path in \(Q\) joins \(\mathsf B\) to \(\mathsf B'\) with \(\phi_Q^0\)-probability at least \(c\).

The region of \(\mathsf F\) consists of the outside of \([-m,m]^2\) and of domains in \([-m,m]^2\), one for each petal, which is bounded by the petal and by the arc of the boundary of \([-m,m]^2\) between its ends. Let \(\mathsf F_P\) be the one of \(P\). All ends of petals other than \(a\) have a distance larger than \(\delta m\) from \(a\). So in \(\mathsf N\) the set \(\mathsf N_P\) borders along \(\partial[-m,m]^2\) only on \(\mathsf F_P\), and \(P\) leads from \(a\) to the outside of \(\mathsf N\). Let \(U\) be the set of the bonds of \(Q\) that belong to \(\mathsf F\) and lie in \(\mathsf N_P\cup\mathsf F_P\) and the common boundary arc. A path in \(Q\) from \(\mathsf B\) to \(\mathsf B'\) starts in \(\mathsf N_P\), does not meet \(\sigma\), and does not stay in \(\mathsf N_P\cup\mathsf F_P\), because \(\mathsf B'\) lies in the other component of \((\mathsf N\setminus[-m,m]^2)\setminus\sigma\). It leaves this set for the first time through the part of the boundary of \(\mathsf F_P\) in \([-m,m]^2\), and this is \(P\). It does so at a vertex of \(P\), because a path leaves the region \(|\mathsf F|\) only at vertices on primal petals. In the same way every vertex that belongs to a bond of \(U\) and to a bond of \(Q\setminus U\) lies on \(P\). So conditions (i) and (ii) of Lemma~\ref{lem:s-attach} hold, with the vertices of \(P\) as \(\Gamma\), and this lemma gives the claim.

The dual statement follows by self-duality, because by Lemma~\ref{lem:p-pockets}(c\('\)) or Lemma~\ref{lem:a-pockets}(c\('\)) a dual petal is wired for the dual model. The two sets \(U\) at \(a\) lie on different sides of \(\sigma\), and in the domains of two different petals. For inner flower domains the region consists of \([-m,m]^2\) and of domains outside of it, and the proof is the same. This case is Lemma~\ref{lem:s-petal}.
\end{proof}

A \emph{corridor} is a chain of rectangles as in \inp{F1}, with side ratios at most \(10\), such that crossings of consecutive rectangles in their long direction meet. If a corridor ends at a petal, the last rectangle leads into a disc \(\mathsf B\) of Lemma~\ref{lem:a-petal}, and we add the four rectangles whose crossings form a circuit around \(\mathsf B\) in the concentric disc of four times the radius, and the set \(U\). If all rectangles are crossed, the circuit exists and a path in \(U\) joins \(\mathsf B\) to the petal, then all these paths are connected, because the path in \(U\) and the crossing of the last rectangle meet the circuit.

\begin{lemma}[Corridors]\label{lem:a-corridors}
There is \(c_2\in(0,1)\), which depends on \(q\) only, and for \(\delta>0\) there are \(c(\delta),C(\delta)>0\) such that the following holds. Let \(m\ge C(\delta)\) and \(M\ge\frac54m\). Let \(\mathsf F\) be a \(\delta\)-well-separated outer flower domain on \(\Lambda_m\) with a coherent condition \(\zeta\), and \(\mathsf F'\) a \(\frac12\)-well-separated inner flower domain on \(\Lambda_M\) with exactly four petals \(P_1,\dots,P_4\), the first and the third primal. Let \(P_1',\dots,P_4'\) be petals of \(\mathsf F\) in cyclic order, \(P_1',P_3'\) primal and not wired in \(\zeta\), and \(P_2',P_4'\) dual. Let \(\mathcal H\) be the event that in \(\mathsf F\cap\mathsf F'\)
\begin{enumerate}
\item[\inp{h1}] \(P_i\) is joined to \(P_i'\), by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\);
\item[\inp{h2}] every other primal petal \(P'\) of \(\mathsf F\) is cut off by a dual path that joins the two dual petals next to \(P'\) and separates \(P'\) from the petals of \(\mathsf F'\) and from the other primal petals of \(\mathsf F\).
\end{enumerate}
Then, whatever the bonds outside \(\mathsf F\cap\mathsf F'\) are, \(\mathcal H\) has conditional probability at least \(c(\delta)\,c_2^{\log_4(M/m)}\). On \(\mathcal H\) the petals \(P_1\) and \(P_3\) are not joined by open bonds of \(\mathsf F\cap\mathsf F'\) and the wirings of \(\zeta\).

The same holds if \(\mathsf F\) is a \(\frac12\)-well-separated outer flower domain with exactly four petals \(P_i'\), \(\mathsf F'\) is a \(\delta\)-well-separated inner flower domain with a coherent condition \(\zeta\) and with petals \(P_1,\dots,P_4\) in cyclic order, \(P_1,P_3\) primal and not wired in \(\zeta\), \(P_2,P_4\) dual, and \inp{h2} is required for the other primal petals of \(\mathsf F'\). Then on \(\mathcal H\) the petals \(P_1'\) and \(P_3'\) are not joined by open bonds of \(\mathsf F\cap\mathsf F'\) and the wirings of \(\zeta\).
\end{lemma}

\begin{proof}
We prove the first form. The proof of the second one is the same, with the inside and the outside exchanged.

Choose disjoint curves in \([-M,M]^2\setminus[-m,m]^2\) from \(P_i\) to \(P_i'\), \(1\le i\le4\). This is possible because the cyclic orders agree. For every \(P'\) as in \inp{h2} choose a curve close to the part of \(\partial\Lambda_m\) that belongs to \(P'\), from the dual petal before \(P'\) to the one after \(P'\). Curves of different colours can be chosen disjoint, and they end at the discs of Lemma~\ref{lem:a-petal}. Thicken the curves to corridors such that the rectangles, circuits and sets \(U\) for open paths are disjoint from those for dual paths. The sizes are as follows.
\begin{itemize}
\item In each annulus \(\Lambda_{2\cdot4^{l+1}m}\setminus\Lambda_{2\cdot4^lm}\) with \(l\ge0\) and \(2\cdot4^{l+1}m\le\frac M2\) we use one fixed picture of four corridors, scaled by \(4^l\), with at most \(n_0\) rectangles, where \(n_0\) is an absolute number.
\item Near \(\mathsf F'\) we use at most \(C\) rectangles of size at least \(cM\), because \(\mathsf F'\) is \(\frac12\)-well-separated.
\item Near \(\mathsf F\) the positions of the petals are arbitrary. Their number is at most \(C/\delta\). We round the positions to multiples of \(c(\delta)m\). So there are finitely many pictures up to scaling, and we use at most \(C(\delta)\) rectangles of size at least \(c(\delta)m\).
\end{itemize}
If \(M/m\) is bounded, there are only rectangles of the last two kinds, with constants that depend on \(\delta\). Let \(\mathcal U^+\) be the set of all bonds in the open corridors, and \(\widetilde A^+\) the event that all crossings, circuits and paths in the sets \(U\) for the open corridors exist. Given the bonds outside \(\mathcal U^+\), each single one of these increasing events has a conditional probability that is bounded below by \inp{F1} or Lemma~\ref{lem:a-petal}. By \inp{F2} the conditional probability of \(\widetilde A^+\) is at least the product of these bounds. Let \(\eta_0\) be the constant of \inp{F1} for the ratio \(10\). There are at most \(\log_4(M/m)\) annuli of the first kind. So the product is at least \(c(\delta)\,\eta_0^{n_0\log_4(M/m)}\). The same holds for the dual corridors, with \(\mathcal U^-\) and \(\widetilde A^-\). By Lemma~\ref{lem:s-colours}, with the certain event for \(A^+\) and \(A^-\), the conditional probability of \(\widetilde A^+\cap\widetilde A^-\subset\mathcal H\) is at least the product of the two bounds, that is \(c(\delta)\,c_2^{\log_4(M/m)}\) with \(c_2=\eta_0^{2n_0}\).

For the last claim suppose \(\mathcal H\). The dual connections of \(P_2\) and \(P_4\) with \(P_2'\) and \(P_4'\) divide \(\mathsf F\cap\mathsf F'\) into two parts, one with \(P_1\) and \(P_1'\) on its boundary, the other one with \(P_3\) and \(P_3'\). An open path from \(P_1\) stays in the first part. It cannot reach a primal petal \(P'\) as in \inp{h2} directly, but only \(P_1'\) and vertices on dual petals, which are single. From \(P_1'\) it can continue through the wirings of \(\zeta\) at petals \(P'\) that are wired to \(P_1'\). Then \(P'\ne P_3'\), and there the path stays in the part that is cut off with \(P'\). So it does not reach \(P_3\).
\end{proof}

\paragraph{Tests.} Consider the outward direction: \(R\ge4r\), and the bonds of \(\Lambda_R\) will be revealed, in the plane or in the presence of a far boundary \(\mathsf D\) on \(\Lambda_N\) with \(N\ge K_1R\). A \emph{test} at \(\Lambda_R\) is an event \(\mathcal T\) that is a nondecreasing function of the bonds outside \(\Lambda_R\), of the partition of \(\partial\Lambda_R\) that is induced by the bonds of \(\Lambda_R\), and of the fixed condition, such that with a constant \(c_t>0\)
\begin{equation}\label{eq:a-test}
 \phi_{\mathsf F}^{\xi^+}[\mathcal T]-\phi_{\mathsf F}^{\xi}[\mathcal T]\ge c_t
\end{equation}
for every standard outer four-petal domain \(\mathsf F\) on \(\Lambda_R\). In \(\mathsf F\) the partition of \(\partial\Lambda_R\) is the one induced by the bonds of \(\mathsf F\) in \(\Lambda_R\) and by the condition.

\begin{lemma}\label{lem:a-tests}
Let \(R\ge r_*\). The following events are tests at \(\Lambda_R\), with \(c_t=c(q)\).
\begin{enumerate}
\item[\textup{(i)}] In the plane, \(X_R=\{\)an open path in \(\Lambda_{\lfloor R/8\rfloor}(z_R)\) joins its left side to its right side\(\}\), where \(z_R=(\lfloor\frac32R\rfloor,0)\).
\item[\textup{(ii)}] With a far boundary \(\mathsf D\) on \(\Lambda_N\), \(K_1R\le N\le2K_1R\), whose primal petals are \(P_1^{\mathsf D}\) and \(P_3^{\mathsf D}\), the event \(\mathcal Q_{\mathsf D}\) that \(P_1^{\mathsf D}\) and \(P_3^{\mathsf D}\) are joined by open bonds and wirings.
\end{enumerate}
\end{lemma}

\begin{proof}
Both events have the required form. Let \(\mathsf F\) have the petals \(P_1',\dots,P_4'\), the first and the third primal.

(ii) Take increasing configurations \(\omega\le\omega'\) with the laws \(\phi_{\mathsf F}^\xi\) and \(\phi_{\mathsf F}^{\xi^+}\). By Lemma~\ref{lem:a-corridors}, applied to \(\mathsf F\) and \(\mathsf D\), with probability at least \(c\) the petals \(P_i'\) are joined to \(P_i^{\mathsf D}\) in \(\omega\), by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\). Then \(\mathcal Q_{\mathsf D}\) does not hold for \(\omega\) with the condition \(\xi\), and it holds for \(\omega'\) with the condition \(\xi^+\). As \(\mathcal Q_{\mathsf D}\) is increasing, \eqref{eq:a-test} follows.

(i) The box \(D_R=\Lambda_{\lfloor R/8\rfloor}(z_R)\) lies in \(\Lambda_{2R}\) and does not meet \(\Lambda_R\). Let \(\varrho=\lfloor R/100\rfloor\), and consider the switch \(\Fin\) between \(\Lambda_\varrho(z_R)\) and \(\Lambda_{2\varrho}(z_R)\), with the event \(\mathcal J\) of \eqref{eq:p-switch}. We use it only if the ends of its petals lie within distance \(\frac\varrho4\) of the half axes that start at \(z_R\), as in Lemma~\ref{lem:s-double}. Then each petal of \(\Fout\) faces one corner of \(D_R\), and we may name them such that \(P_1^{\mathrm{out}},\dots,P_4^{\mathrm{out}}\) can be joined to the left, upper, right and lower side of \(D_R\), in this order, by disjoint curves. Consider the event \(\mathcal S\) that the switch exists with such ends and that outside of \(\Fin\) there are the following paths:
\begin{itemize}
\item open paths in \(D_R\) from \(P_1^{\mathrm{out}}\) to the left and from \(P_3^{\mathrm{out}}\) to the right side of \(D_R\), and dual paths in \(D_R\) from \(P_2^{\mathrm{out}}\) to the upper and from \(P_4^{\mathrm{out}}\) to the lower side;
\item continuations of these four paths outside \(D_R\) with the same colours, the open ones to \(P_1'\) and to \(P_3'\), the dual ones to the two dual petals of \(\mathsf F\).
\end{itemize}
Outside \(D_R\) and \([-R,R]^2\) one can draw four disjoint curves for the continuations, if the names of the two dual petals of \(\mathsf F\) are chosen suitably. As in the proof of Lemma~\ref{lem:a-corridors} one uses corridors of rectangles of size at least \(cR\), and gets \(\phi_{\mathsf F}^\xi[\mathcal S]\ge c\). Suppose \(\mathcal S\), and fix the bonds outside \(\Fin\). If \(\mathcal J\) occurs, then \(D_R\) is crossed by an open path, and \(P_1'\) and \(P_3'\) are joined, both through \(\Fin\). If \(\mathcal J\) does not occur, then a dual path through \(\Fin\) joins the upper to the lower side in \(D_R\), and its continuations join the two dual petals of \(\mathsf F\) and separate \(P_1'\) from \(P_3'\). So on \(\mathcal S\) we have \(\one_{X_R}=\one_{\mathcal J}=\one_{\mathcal Q}\), where \(\mathcal Q\) is the event that \(P_1'\) and \(P_3'\) are joined in \(\mathsf F\).

The bonds outside \(\Fin\) can be revealed by an exploration, first the switch and then all others. So by \eqref{eq:p-boost} and Lemma~\ref{lem:p-cov}
\begin{align*}
 \phi_{\mathsf F}^{\xi^+}[X_R]-\phi_{\mathsf F}^\xi[X_R]
 &\ge\Bigl(1-\frac1q\Bigr)\Cov_\xi(\one_{X_R},\one_{\mathcal Q})\\
 &\ge\Bigl(1-\frac1q\Bigr)\phi_{\mathsf F}^\xi\bigl[\one_{\mathcal S}\,\phi_{\mathsf F}^\xi[\mathcal J\mid\cdot\,]\,\phi_{\mathsf F}^\xi[\mathcal J^c\mid\cdot\,]\bigr]\ge c,
\end{align*}
where the inner probabilities are conditional on the bonds outside \(\Fin\). They are at least \(c\) by Section~\ref{ssec:p-tools}.
\end{proof}

\subsection{The conformal annulus}\label{ssec:a-annulus}

At a promising time we have to work in a region between two connected sets with rough boundaries. We map it to a round annulus. The next lemma is stated such that it applies in both directions.

\paragraph{Assumptions.} Let \(n>0\) and \(C_1\ge1\). Let \(K\) and \(\Kb\) be disjoint closed connected subsets of the sphere with connected complements, \(K\subset\C\) and \(\infty\in\Kb\), and let \(\Rs\) be the complement of \(K\cup\Kb\). So \(\Rs\) is a topological annulus. Let the boundary of \(\Rs\) consist of finitely many smooth arcs. Let the part of it on \(\Kb\) be divided into four arcs \(\Pb_1,\dots,\Pb_4\) with common ends. Let \(\Delta_1\subset\Delta_2\subset\Delta_3\) be closed Jordan domains in the plane, the first two contained in the interior of the next one. We suppose:
\begin{enumerate}
\item[\inp{G1}] \(K\subset\Delta_1\), the interior of \(\Delta_3\) does not meet \(\Kb\), and \(|x|\le C_1n\) for all \(x\notin\Kb\).
\item[\inp{G2}] \(\diam K\ge n/C_1\).
\item[\inp{G3}] The closed curves in the interior of \(\Delta_3\setminus\Delta_1\) that surround \(\Delta_1\) form a family with extremal length at most \(C_1\). Every curve that leads from \(\Delta_1\) to the boundary of \(\Delta_2\) has a part in \(\Delta_2\setminus\Delta_1\) of length at least \(n/C_1\).
\item[\inp{G4}] The two ends of each \(\Pb_l\) have a distance at least \(n/C_1\). There is \(c_4>0\), which depends on \(C_1\) only, such that the following holds. If \(\mathsf B\) is a disc of radius \(c_4n\), \(e\) an end of some \(\Pb_l\) and \(k\in K\), and both have a distance at least \(n/(4C_1)\) from the centre of \(\mathsf B\), then \(e\) is joined to \(k\) by a curve outside \(\mathsf B\) that runs in \(\Rs\) from \(e\) up to its first point in \(K\).
\end{enumerate}
Let \(\chi\) be a conformal map of \(\Rs\) onto \(\An=\{s<|z|<1\}\) such that the boundary of \(K\) corresponds to \(|z|=1\). Let \(J_l\) be the arc of \(|z|=s\) that corresponds to \(\Pb_l\).

\begin{lemma}[Geometry]\label{lem:a-geometry}
There are constants \(s_0,c_*,c_3>0\) and a nondecreasing function \(g\) on \((0,\infty)\) with \(g(u)\to0\) as \(u\to0\), which depend on \(C_1\) only, such that
\begin{enumerate}
\item[\inp{U1}] \(s_0\le s\le1-s_0\).
\item[\inp{U2}] The arcs \(J_1,\dots,J_4\) have length at least \(c_*\).
\item[\inp{U3}] If \(E\subset\Rs\) is connected and has diameter at most \(d\), then \(\chi(E)\) has diameter at most \(g(d/n)\).
\item[\inp{U4}] \(|\chi(x)|\le1-c_3\) for all \(x\in\Rs\) outside the interior of \(\Delta_2\).
\end{enumerate}
\end{lemma}

\begin{proof}
In this proof \(c,C\) depend on \(C_1\) only. By \inp{G1} the area of \(\Rs\) is at most \(\pi C_1^2n^2\). We use \eqref{eq:a-extremal} and its conformal invariance.

(U1) Let \(\Gamma\) be the family of the closed curves in \(\Rs\) that separate \(K\) from \(\Kb\). In \(\An\) one computes \(\lambda(\Gamma)=2\pi/\log(1/s)\). By \inp{G1} and \inp{G3} \(\Gamma\) contains a family with extremal length at most \(C_1\), so \(\lambda(\Gamma)\le C_1\). Each curve in \(\Gamma\) surrounds \(K\), so it has length at least \(2\diam K\ge2n/C_1\). With the metric \(\one_{\Rs}\) in \eqref{eq:a-extremal} we get \(\lambda(\Gamma)\ge c\). Both bounds together give (U1).

(U2) Let \(\vartheta\) be the length of \(J_l\) and \(z_J\) its midpoint. We may assume \(\vartheta<s_0/2\). For \(\vartheta<\varrho<s_0/2\) the circle \(|z-z_J|=\varrho\) has one arc in \(\An\). Its ends lie on \(|z|=s\), on both sides of \(J_l\), and it separates \(J_l\) from \(|z|=1\) in \(\An\). The family \(\Gamma\) of these arcs has \(\lambda(\Gamma)\le2\pi/\log(s_0/(2\vartheta))\). Let \(\gamma\) be the preimage of one of the arcs. It separates \(\Pb_l\) from \(K\) in \(\Rs\). We claim that its length is at least \(c_4n\). Otherwise it lies in a disc \(\mathsf B\) of radius \(c_4n\). By \inp{G4} one of the two ends of \(\Pb_l\), say \(e\), has a distance at least \(n/(2C_1)\) from the centre of \(\mathsf B\). By \inp{G2} there is \(k\in K\) with a distance at least \(n/(4C_1)\) from it. The curve from \(e\) to \(k\) of \inp{G4} joins an end of \(\Pb_l\) to \(K\) in \(\Rs\) and does not meet \(\gamma\). This is a contradiction. So \(\lambda(\Gamma)\ge c\), with the metric \(\one_{\Rs}\) in \eqref{eq:a-extremal}, and \(\vartheta\) is bounded below.

(U3) Let \(d\le c_5n\) with a small \(c_5\in(0,1)\), and \(x\in E\). For \(d<\varrho<(dn)^{1/2}\) let \(l(\varrho)\) be the length of \(\chi(\Rs\cap\{|y-x|=\varrho\})\). By the Cauchy--Schwarz inequality \(l(\varrho)^2\le2\pi\varrho\int|\chi'|^2\), with the integral over the same set, so
\begin{equation*}
 \int_d^{(dn)^{1/2}}l(\varrho)^2\,\frac{\dd\varrho}\varrho\le2\pi\int_{\Rs}|\chi'|^2\,\dd A\le2\pi^2 .
\end{equation*}
So there is such a \(\varrho\) with \(l(\varrho)\le\epsilon':=2\pi(\log(n/d))^{-1/2}\). Let \(\mathsf V\) be the component of \(\Rs\cap\{|y-x|<\varrho\}\) that contains \(E\). The boundary of \(\chi(\mathsf V)\) in \(\An\) is contained in a set of length at most \(\epsilon'\). So all circles \(|z|=t\) with \(s<t<1\) and all rays \(\{\arg z=\alpha\}\cap\An\) avoid it, except for a set of \(t\) of measure at most \(\epsilon'\) and a set of \(\alpha\) of measure at most \(\epsilon'/s_0\). Suppose that \(\chi(\mathsf V)\) contains two points at a distance larger than \(C'\epsilon'\). If \(C'\) is large, either such a circle separates them, or two such rays separate them in \(\An\). The set \(\chi(\mathsf V)\) is connected, so it meets this circle or one of the rays. It contains the circle or the ray completely, because its boundary does not meet it. If it contains a ray, it meets every circle \(|z|=t\), so it contains one of them. Hence in all cases \(\chi(\mathsf V)\) contains a circle \(|z|=t\). Its preimage is a closed curve that separates \(K\) from \(\Kb\) and lies in a disc of radius \(\varrho\le c_5^{1/2}n\). As \(\infty\in\Kb\), the set \(K\) lies in this disc. For small \(c_5\) this contradicts \inp{G2}. So \(\chi(E)\) has diameter at most \(C'\epsilon'\). For \(d>c_5n\) we put \(g=2\).

(U4) Let \(L=\chi(\partial\Delta_2)\). By \inp{G1} this is a closed curve in \(\An\) that surrounds \(\{|z|\le s\}\). Let \(1-\vartheta\) be the maximum of \(|z|\) on \(L\), taken at \(z_L\), and let \(z_1=z_L/|z_L|\). For \(\vartheta<\varrho<\frac12\) the circle \(|z-z_1|=\varrho\) meets \(L\), because \(L\) is connected, contains \(z_L\), and contains a point on the ray opposite to \(z_1\). Go along this circle from one of its two points on \(|z|=1\) into the unit disc, up to the first point on \(L\). This arc lies in \(\An\), because \(L\) separates \(|z|=1\) from \(|z|=s\). The family of these arcs has extremal length at most \(2\pi/\log(1/(2\vartheta))\). Their preimages join \(K\) to \(\partial\Delta_2\). By \inp{G3} each of them has a part in \(\Delta_2\setminus\Delta_1\) of length at least \(n/C_1\). With the metric \(\one_{\Delta_2\setminus\Delta_1}\) the extremal length is at least \(c\). So \(\vartheta\ge c_3\). The points of \(\Rs\) outside the interior of \(\Delta_2\) are mapped to \(L\) or to the side of \(L\) that contains \(|z|=s\). There \(|z|\le1-\vartheta\).
\end{proof}

\paragraph{Three consequences.} The boundary of \(\Rs\) consists of finitely many smooth arcs. So \(\chi^{-1}\) extends continuously to the closed annulus, and if a curve in \(\Rs\) ends at a point of the boundary of \(\Rs\), its image ends at a point of one of the two circles \cite[Chapter~2]{Pom}. We say that the end of the curve \emph{corresponds} to this point. By (U3), if the curve has diameter at most \(d\), all points of its image have distance at most \(g(d/n)\) from this point.

\paragraph{The two cases.} In the applications \(\mathsf F\) and \(\Fb\) are the domains of explored bonds from two sides, \(|\mathsf F|\) and \(|\Fb|\) are their regions as in Section~\ref{ssec:a-inputs}, and \(\Rs=|\mathsf F|\cap|\Fb|\). We check the assumptions here once.

\emph{Outward case.} Let \(m\ge C\). Let \(|\mathsf F|\) be connected with a connected complement \(K\), such that
\begin{equation}\label{eq:a-Kout}
 K\subset[-m-1,m+1]^2,\qquad\diam K\ge\frac m{20}.
\end{equation}
Let \(\Fb\) be a \(\frac12\)-well-separated inner flower domain on \(\Lambda_M\) with exactly four petals \(\Pb_1,\dots,\Pb_4\), \(\frac32m\le M\le3m\), and \(\Fb\subset\Lambda_{4m}\), and let \(\Kb\) be the complement of \(|\Fb|\) on the sphere. Then the assumptions hold with \(n=m\), an absolute \(C_1\), and
\begin{equation*}
 \Delta_1=[-m-1,m+1]^2,\qquad\Delta_2=\bigl[-\tfrac65m,\tfrac65m\bigr]^2,\qquad\Delta_3=[-M+1,M-1]^2 .
\end{equation*}
For \inp{G1} note that \(|\Fb|\) contains the interior of \([-M+1,M-1]^2\) and is contained in \([-4m-1,4m+1]^2\). \inp{G2} is \eqref{eq:a-Kout}, and \inp{G3} is clear, since \(M-1\ge\frac43m\). For \inp{G4}, the ends of the petals have distance at most one from \(\partial\Lambda_M\), and their mutual distances are at least \(\frac M2-2\). A disc of small radius cuts from the square \(\Delta_3\) at most a part near one of its corners. This part contains no point of \(K\), and all its points are close to the disc. So an end \(e\) that is not close to the disc is joined to \(k\) by a short curve from \(e\) into \(\Delta_3\) and a curve in \(\Delta_3\).

\emph{Inward case.} Let \(m\ge C\). Let \(|\mathsf F|\) be connected with a connected complement \(\widehat K\ni\infty\) on the sphere, such that
\begin{equation}\label{eq:a-Kin}
 |x|_\infty\ge m\ \text{ for all }x\in\widehat K,\qquad|x|_\infty\le2m+1\ \text{ for some }x\in\widehat K .
\end{equation}
Let \(\Fb\) be a \(\frac12\)-well-separated outer flower domain on \(\Lambda_M\) with exactly four petals \(\Pb_1,\dots,\Pb_4\), \(\frac m3\le M\le\frac{2m}3\), such that the complement \(\Kb_0\) of \(|\Fb|\) contains \([-\frac m5,\frac m5]^2\). Use the conformal map \(\iota(x)=1/x\) of the sphere. Then the assumptions hold for \(K=\iota(\widehat K)\), \(\Kb=\iota(\Kb_0)\) and \(\iota(\Rs)\), with \(n=\frac1m\), an absolute \(C_1\), and
\begin{equation*}
 \Delta_1=\iota\{|x|_\infty\ge m\},\qquad\Delta_2=\iota\bigl\{|x|_\infty\ge\tfrac56m\bigr\},\qquad\Delta_3=\iota\{|x|_\infty\ge M+1\},
\end{equation*}
where the point \(\infty\) is included in the three sets. Indeed:
\begin{itemize}
\item \inp{G1}: \(\iota(\widehat K)\) contains \(0=\iota(\infty)\) and lies in \(\Delta_1\). The region \(|\Fb|\) contains all \(x\) with \(|x|_\infty>M+1\). If \(1/x\notin\Kb\), then \(|x|\ge\frac m5\) and \(|1/x|\le\frac5m\).
\item \inp{G2}: \(\iota(\widehat K)\) contains \(0\) and a point of modulus at least \(1/(\sqrt2(2m+1))\ge\frac1{3m}\).
\item \inp{G3}: the image of the square annulus \(\{M+1<|x|_\infty<m\}\) under \(\iota\) has the same extremal length of closed curves as the square annulus itself, and \(m/(M+1)\ge\frac43\). A curve from \(|x|_\infty=m\) to \(|x|_\infty=\frac56m\) has length at least \(\frac m6\), and \(|\iota'(x)|=|x|^{-2}\ge\frac1{2m^2}\) on it. So its image has length at least \(\frac1{12m}\).
\item \inp{G4}: for two ends \(a,a'\) of petals \(|\frac1a-\frac1{a'}|=\frac{|a-a'|}{|a||a'|}\ge\frac{c}{m}\), because \(|a-a'|\ge\frac M2-2\). The set \(\{1/x:|x|_\infty\ge1\}\cup\{0\}\) is the union of the four closed discs with radius \(\frac12\) and centres \(\pm\frac12\), \(\pm\frac\ii2\). It is bounded by four circular arcs, contains a neighbourhood of \(0\), and has re-entrant corners at the four points \(\frac12(\pm1\pm\ii)\). \(\Delta_3\) is a multiple of this set with a factor between \(c/m\) and \(C/m\). A disc of small radius cuts off from it only points that are close to the disc, and the conclusion is the same as in the outward case.
\end{itemize}
In this case we write \(\chi\) also for the composition \(\chi\circ\iota\), which is a conformal map of \(\Rs\) itself onto \(\An\) that takes the side of \(\widehat K\) to \(|z|=1\), and we write \(K\) for \(\widehat K\).

\paragraph{Small sets.} Let \(E\subset\Rs\) be connected with a Euclidean diameter at most \(10\). In the outward case \(\diam\chi(E)\le g(\frac{10}m)\). In the inward case all points of \(E\) have modulus at least \(\frac m5\), so \(\iota(E)\) has diameter at most \(\frac{250}{m^2}\), and \(\diam\chi(E)\le g(\frac{250}m)\). So in both cases
\begin{equation}\label{eq:a-small}
 \diam\chi(E)\le\epsilon_m:=g\Bigl(\frac{250}m\Bigr)\quad\text{for connected }E\subset\Rs\text{ with }\diam E\le10,\qquad\epsilon_m\to0\ \text{ as }m\to\infty.
\end{equation}
Let \(\Sigma_m=\partial\Lambda_{5m/4}\) in the outward and \(\Sigma_m=\partial\Lambda_{4m/5}\) in the inward case. These vertices lie in \(\Rs\) and outside the interior of \(\Delta_2\) (in the inward case after the map \(\iota\)). So (U4) gives
\begin{equation}\label{eq:a-gate}
 |\chi(x)|\le1-c_3\qquad(x\in\Sigma_m).
\end{equation}

\subsection{Crossings of smooth quads}\label{ssec:a-quads}

We now transfer the crossing theorem \inp{S} to preimages of smooth quads under \(\chi\). This subsection uses only the following. \(\Rs=|\mathsf F|\cap|\Fb|\) is a topological annulus, \(\chi\) maps it conformally onto \(\An=\{s<|z|<1\}\) with \(s_0\le s\le1-s_0\), the circle \(|z|=1\) corresponds to the side of \(K\) and \(|z|=s\) to the side of \(\Kb\), and with some \(\epsilon>0\)
\begin{equation}\label{eq:a-eps}
 \diam\chi(E)\le\epsilon\qquad\text{for every connected }E\subset\Rs\text{ with }\diam E\le10 .
\end{equation}

\paragraph{Bonds of \(\Rs\).} A bond \emph{of} \(\Rs\) is a bond of \(\mathsf F\cap\Fb\). This holds if and only if the open segment of the bond lies in \(\Rs\). A \emph{boundary vertex} is a vertex that belongs to a bond of \(\Rs\) and to a bond that is not of \(\Rs\). It is on a primal petal and then not in \(\Rs\), or a small disc about it lies in \(\Rs\), and a bond at it that is not of \(\Rs\) leaves \(\Rs\) on the boundary circle of this disc. If a vertex belongs only to bonds of \(\Rs\), it is in \(\Rs\). A \emph{boundary face} is a face that is a corner of the tile of a bond of \(\Rs\) and of the tile of a bond that is not of \(\Rs\). It is a boundary point of \(\Rs\), because small discs were added at vertices only. A face whose four sides are bonds of \(\Rs\) is in \(\Rs\), and the closed unit square of this face, without its corners, lies in \(\Rs\).

\paragraph{Quads.} Let \(L\ge1\) and \(0<\varrho\le1\). A \emph{quad of type} \((L,\varrho)\) is a set \(\mathsf Q=\Psi([0,1]^2)\), where \(\Psi:[0,1]^2\to\overline\An\) is a \(C^1\) map with \(\Psi(x,0),\Psi(x,1)\in\partial\An\) and
\begin{align}
 \label{eq:a-bilip}
 &L^{-1}\varrho\,|w-w'|\le|\Psi(w)-\Psi(w')|\le L\varrho\,|w-w'|\qquad(w,w'\in[0,1]^2),\\
 \label{eq:a-ends}
 &\dist(\Psi(x,y),\partial\An)\ge L^{-1}\varrho\min(y,1-y).
\end{align}
Its \emph{ends} are \(\Psi([0,1]\times\{0\})\) and \(\Psi([0,1]\times\{1\})\). They lie on the two circles, possibly both on the same one. Its \emph{sides} are \(\Psi(\{0\}\times[0,1])\) and \(\Psi(\{1\}\times[0,1])\). A bond of \(\Rs\) \emph{is in} \(\chi^{-1}(\mathsf Q)\) if the image of its open segment is contained in \(\mathsf Q\).

\begin{proposition}[Crossing of a smooth quad]\label{prop:a-quad}
For every \(L\ge1\) there are \(\epsilon_0(L),c(L)>0\) such that the following holds for every quad \(\mathsf Q\) of type \((L,\varrho)\), if \eqref{eq:a-eps} holds with \(\epsilon\le\epsilon_0(L)\varrho\). Put \(a=L\epsilon/\varrho\). Consider any random-cluster law on a set of bonds that contains the bonds of \(\Rs\), such that no vertex that belongs only to bonds of \(\Rs\) is wired by the boundary condition. Given any configuration of the bonds that are not in \(\chi^{-1}(\mathsf Q)\), with conditional probability at least \(c(L)\) there is an open path of bonds in \(\chi^{-1}(\mathsf Q)\) with the following properties.
\begin{enumerate}
\item[\inp{O1}] Its first and its last vertex are boundary vertices, and no inner vertex of the path is one. So the path without its ends lies in \(\Rs\).
\item[\inp{O2}] The image of the first bond lies in \(\Psi([0,1]\times(0,a])\), and that of the last bond in \(\Psi([0,1]\times[1-a,1))\).
\end{enumerate}
The same holds for a dual path that consists of dual bonds of bonds in \(\chi^{-1}(\mathsf Q)\), with boundary faces in place of boundary vertices.
\end{proposition}

We say then that the path \emph{joins the two ends} of \(\mathsf Q\). If the first end lies on \(|z|=1\), then the first vertex or face of the path belongs to \(K\), or it is a vertex with a small disc whose boundary circle meets \(K\). Indeed the image of the first bond has distance at most \(L\varrho a=L^2\epsilon\) from \(|z|=1\). It is joined to the boundary of \(\Rs\) through the first vertex or face by a curve in \(\Rs\) of diameter at most \(10\). If this curve ended on \(\Kb\), we would have \(1-s\le L^2\epsilon+2\epsilon\), which is excluded by \(\epsilon_0(L)\le s_0/(4L^2)\). In the same way an end on \(|z|=s\) gives a vertex or face on the side of \(\Kb\).

\begin{proof}
Let \(\epsilon_0(L)=\min\bigl(\frac1{100L},\frac{s_0}{4L^2}\bigr)\). Then \(a\le\frac1{100}\).

\emph{Coordinates.} Let \(N=\Psi((0,1)^2)\). This is a Jordan domain in \(\An\). Let \(W=\chi^{-1}(N)\subset\Rs\) and \(H=\Psi^{-1}\circ\chi:W\to(0,1)^2\), a homeomorphism. We write \(H(u)=(\hx(u),\hy(u))\). So \(W\) is a simply connected domain in the plane. It has the following properties.
\begin{enumerate}
\item[\inp{H1}] If \(E\subset\Rs\) is connected with \(\diam E\le10\), and \(u,u'\in E\cap W\), then \(|H(u)-H(u')|\le a\).
\item[\inp{H2}] If \(u\in W\) is joined to the boundary of \(\Rs\) by a curve in \(\Rs\) of diameter at most \(10\), then \(\min(\hy(u),1-\hy(u))\le a\).
\item[\inp{H3}] If \(E\subset\Rs\) is connected with \(\diam E\le10\) and contains a point \(u\in W\) with \(a<\hx(u)<1-a\), then \(E\subset W\).
\end{enumerate}
(H1) follows from \eqref{eq:a-eps} and the lower bound in \eqref{eq:a-bilip}. In (H2) the image of the curve comes arbitrarily close to \(\partial\An\), so \(\dist(\chi(u),\partial\An)\le\epsilon\), and \eqref{eq:a-ends} gives the claim. In (H3) the distance of \(\chi(u)\) from the two sides of \(\mathsf Q\) is larger than \(L^{-1}\varrho a=\epsilon\), by \eqref{eq:a-bilip}. So the connected set \(\chi(E)\subset\An\) does not meet the sides. It does not meet the ends, which lie on \(\partial\An\). Hence it does not meet the boundary of \(N\), and it is contained in \(N\).

From now on we argue in the coordinates \(H\). So it makes no difference whether the two ends of \(\mathsf Q\) lie on two circles or on one.

\emph{Step 1: blocks.} Divide the plane into closed squares with side \(4\) and corners in \(4\Z^2\). We call them \emph{blocks}. Each block consists of \(16\) unit faces. A block is \emph{good} if all bonds at those vertices of the block that are not corners of the block are bonds of \(\Rs\). These bonds include all bonds of the block, since each of them has an end that is not a corner. So for a good block \(B\) the set \(B\) without its corners lies in \(\Rs\), and \(B\cap\Rs\) is connected.

Let \(B\) be a block that is not good. Then it has a vertex \(v_0\), not a corner of \(B\), that belongs to a bond \(e_0\) that is not of \(\Rs\). So every \(u\in B\cap\Rs\) is joined to the boundary of \(\Rs\) by a curve in \(\Rs\) of diameter at most \(10\) that runs in \(B\) or on \(e_0\): follow the segment from \(u\) towards \(v_0\) until it leaves \(\Rs\), and if it does not leave \(\Rs\), then \(v_0\in\Rs\), and one continues along \(e_0\) to the boundary of the small disc about \(v_0\). By (H2)
\begin{equation}\label{eq:a-bad}
 \min(\hy(u),1-\hy(u))\le a\qquad\text{for }u\in B\cap W,\ B\text{ not good.}
\end{equation}

Call a block \(B\) \emph{admissible} if it is good and \(B\cap\Rs\subset W\). Let \(W_*=\{u\in W:a<\hx(u)<1-a,\ a<\hy(u)<1-a\}\). Every block \(B\) that contains a point \(u\in W_*\) is admissible: it is good by \eqref{eq:a-bad}, and then \(B\cap\Rs\subset W\) by (H3). The set \(W_*\) is open and connected, and it remains connected if the corners of the blocks are removed. So any two blocks that meet \(W_*\) can be joined by a chain of blocks that meet \(W_*\), such that consecutive blocks have a common side. Let \(\mathsf Q_{\mathrm b}\) be the union of all blocks that can be reached from a block that meets \(W_*\) by a chain of admissible blocks in which consecutive ones have a common side. We write \(B\in\mathsf Q_{\mathrm b}\) if \(B\) is one of these blocks. If an admissible block has a common side with a block of \(\mathsf Q_{\mathrm b}\), it is itself in \(\mathsf Q_{\mathrm b}\).

\emph{Step 2: the union of the blocks is bounded by a simple loop.} First we show:
\begin{equation}\label{eq:a-inside}
 \text{if }\mathsf c\subset\mathsf Q_{\mathrm b}\cap\Rs\text{ is a simple closed curve, then the inside of }\mathsf c\text{ is contained in }\mathsf Q_{\mathrm b}.
\end{equation}
We have \(\mathsf c\subset W\), and \(W\) is simply connected, so the closure \(\overline I\) of the inside \(I\) of \(\mathsf c\) is contained in \(W\subset\Rs\). Let \(\mathcal Z\) be the set of the blocks that are not in \(\mathsf Q_{\mathrm b}\) and whose interior meets \(I\). The interior of such a block does not meet \(\mathsf Q_{\mathrm b}\supset\mathsf c\), so the block is contained in \(\overline I\). Suppose that \(\mathcal Z\) is not empty, and let \(B\in\mathcal Z\).

\emph{\(B\) is good.} Let \(v\) be a vertex of \(B\) that is not a corner of \(B\), and \(e\) a bond at \(v\). If \(e\) is a bond of \(B\), then \(e\subset\overline I\subset\Rs\). Otherwise \(e\) leaves \(B\) at \(v\) into the block \(B''\) on the other side of the side of \(B\) that contains \(v\). If \(B''\in\mathsf Q_{\mathrm b}\), then \(B''\) is good and \(v\) is not a corner of it, so \(e\) is a bond of \(\Rs\). If \(B''\notin\mathsf Q_{\mathrm b}\), then the common side of \(B\) and \(B''\), without its ends, does not meet \(\mathsf Q_{\mathrm b}\). So the interiors of \(B\) and \(B''\) lie on the same side of \(\mathsf c\), \(B''\in\mathcal Z\), and \(e\subset B''\subset\overline I\subset\Rs\).

So \(B\) is good, and \(B\cap\Rs\subset W\), that is, \(B\) is admissible. This holds for all blocks in \(\mathcal Z\). Go in \(I\) from an interior point of \(B\) to a point of \(\mathsf c\) that is not a corner of a block, on a curve that avoids the corners of blocks. The end point lies in \(\mathsf Q_{\mathrm b}\). So along this curve one passes for a first time from a block in \(\mathcal Z\), through a common side, to a block in \(\mathsf Q_{\mathrm b}\). Then the block in \(\mathcal Z\) is in \(\mathsf Q_{\mathrm b}\), a contradiction. So \(\mathcal Z\) is empty, and \eqref{eq:a-inside} is proved.

\emph{No contact at a corner only.} Suppose that two opposite blocks at a corner \(y\), say the north-eastern and the south-western one, \(B_1\) and \(B_2\), are in \(\mathsf Q_{\mathrm b}\), and the other two, \(B_3\) and \(B_4\), are not. Each of the four bonds at \(y\) lies on a side of \(B_1\) or of \(B_2\), and its other end is not a corner of this block. So all four bonds at \(y\) are bonds of \(\Rs\), and \(y\in\Rs\). Take a chain of different blocks in \(\mathsf Q_{\mathrm b}\) from \(B_1\) to \(B_2\) such that consecutive blocks have a common side. Join the centres of consecutive blocks through the midpoints of the common sides, and join \(y\) to the centres of \(B_1\) and \(B_2\) by segments. This gives a simple closed curve \(\mathsf c\subset\mathsf Q_{\mathrm b}\cap\Rs\), which is a straight line near \(y\). Near \(y\) the blocks \(B_3\) and \(B_4\) lie on different sides of this line, so one of them has interior points inside \(\mathsf c\). By \eqref{eq:a-inside} it is in \(\mathsf Q_{\mathrm b}\), a contradiction.

So at each corner of a block on the boundary of \(\mathsf Q_{\mathrm b}\) the blocks of \(\mathsf Q_{\mathrm b}\) form one sector, with one, two or three blocks, and the boundary of \(\mathsf Q_{\mathrm b}\) consists of disjoint simple loops of the lattice. The interior \(D\) of \(\mathsf Q_{\mathrm b}\) is connected, because the blocks are connected through sides. It lies in \(\Rs\), since a corner with four good blocks belongs only to bonds of \(\Rs\). If there were two loops, one of them would surround a bounded component of the complement of \(\mathsf Q_{\mathrm b}\), and a simple closed curve in \(D\) close to this loop would contradict \eqref{eq:a-inside}. So the boundary is one simple loop \(\gamma_{\mathrm d}\). We write \(\mathsf Q_{\mathrm d}=\mathsf Q_{\mathrm b}\). Then \(D\) is the open set surrounded by \(\gamma_{\mathrm d}\), and we are in the setting of \inp{S}. We collect the properties that we need.
\begin{enumerate}
\item[\inp{D1}] \(W_*\subset D\subset W\). The points of \(\mathsf Q_{\mathrm d}\) that are not in \(\Rs\) are corners of blocks on \(\gamma_{\mathrm d}\), and \(\mathsf Q_{\mathrm d}\cap\Rs\subset W\).
\item[\inp{D2}] All bonds of \(\mathsf Q_{\mathrm d}\), also those on \(\gamma_{\mathrm d}\), are bonds of \(\Rs\) and are in \(\chi^{-1}(\mathsf Q)\).
\item[\inp{D3}] A vertex of \(\mathsf Q_{\mathrm d}\) that is not on \(\gamma_{\mathrm d}\) belongs only to bonds of \(\mathsf Q_{\mathrm d}\). So given all bonds that are not in \(\mathsf Q_{\mathrm d}\), the law of the bonds in \(\mathsf Q_{\mathrm d}\) is a random-cluster law with a condition on \(\gamma_{\mathrm d}\).
\item[\inp{D4}] A vertex of \(\mathsf Q_{\mathrm d}\) that is a boundary vertex is a corner of a block on \(\gamma_{\mathrm d}\). No face in \(D\) is a boundary face.
\end{enumerate}
For the first inclusion in (D1) note that all blocks that contain a point of \(W_*\) are in \(\mathsf Q_{\mathrm b}\).

\emph{Step 3: the loop is close to the ends, away from the sides.} Let \(u\in\gamma_{\mathrm d}\cap\Rs\) with \(a<\hx(u)<1-a\). The point \(u\) lies on a common side of a block \(B\in\mathsf Q_{\mathrm d}\) and a block \(B'\notin\mathsf Q_{\mathrm d}\). We claim
\begin{equation}\label{eq:a-loop}
 \text{no such block }B'\text{ is good, and }\min(\hy(u),1-\hy(u))\le a .
\end{equation}
Suppose that \(B'\) is good. Then \((B\cup B')\cap\Rs\) is connected through the common side without its ends, and its diameter is at most \(\sqrt{80}<10\). It contains \(u\), so by (H3) it is contained in \(W\). So \(B'\) is admissible, and it has a common side with \(B\in\mathsf Q_{\mathrm b}\). Hence \(B'\in\mathsf Q_{\mathrm b}\), a contradiction. The second claim is \eqref{eq:a-bad} for \(u\in B'\cap W\).

\emph{Points of the loop that are not in \(\Rs\).} Let \(v\in\gamma_{\mathrm d}\setminus\Rs\). It is a corner of blocks. The blocks of \(\mathsf Q_{\mathrm d}\) at \(v\) form one sector. So the set \(D(v)\) of all points of \(\mathsf Q_{\mathrm d}\cap\Rs\) at distance at most \(2\) from \(v\) is connected, and by (H1)
\begin{equation}\label{eq:a-corner}
 |H(u)-H(u')|\le a\qquad(u,u'\in D(v)).
\end{equation}
So the function \(\hy\) on \(\gamma_{\mathrm d}\cap\Rs\) is continuous, and at the points of \(\gamma_{\mathrm d}\setminus\Rs\) it changes by at most \(a\).

\emph{Step 4: the arcs \(S\) and \(T\).} We use the following fact. If \(\kappa\) is a simple curve in a Jordan domain whose two ends converge to different points of the boundary (a \emph{crosscut}), then the complement of \(\kappa\) in the domain has two components, and they are the Jordan domains that are bounded by \(\kappa\) and by one of the two arcs of the boundary.

\emph{Vertical curves.} Let \(\frac14\le x\le\frac34\). By (D1) the set \(H(D)\) contains \(\{x\}\times(a,1-a)\). Let \((y_x^-,y_x^+)\) be the largest interval that contains \(\frac12\) and satisfies \(\{x\}\times(y_x^-,y_x^+)\subset H(D)\). So \(y_x^-\le a\) and \(y_x^+\ge1-a\). Put \(\kappa_x=H^{-1}(\{x\}\times(y_x^-,y_x^+))\). \emph{The curve \(\kappa_x\) is a crosscut of \(D\).} Consider the end where \(y\downarrow y_x^-\). If \(y_x^->0\), then \(H^{-1}(x,y)\) converges to \(q=H^{-1}(x,y_x^-)\in W\). The point \(q\) is not in \(D\), so \(q\in\gamma_{\mathrm d}\cap\Rs\). If \(y_x^-=0\), then the limit points of \(H^{-1}(x,y)\) as \(y\downarrow0\) are in \(\mathsf Q_{\mathrm d}\), but not in \(W\). By (D1) they are in the finite set \(\gamma_{\mathrm d}\setminus\Rs\). The set of the limit points is connected, so there is only one. The other end is treated in the same way. We call the end points \(q_x^-\) and \(q_x^+\).

\emph{For \(x\in\{\frac14,\frac34\}\) the four points \(q_x^\pm\) are different.} If two of them are in \(\Rs\), their images under \(H\) are different. If one is in \(\Rs\) and the other one is not, there is nothing to show. If they are the same point \(v\in\gamma_{\mathrm d}\setminus\Rs\), then \(D(v)\) contains points of the two curves, or of the two ends of one curve, close to \(v\). Their images under \(H\) differ by at least \(\frac12\) or by nearly \(1\), against \eqref{eq:a-corner}.

So \(\kappa_{1/4}\) and \(\kappa_{3/4}\) are disjoint crosscuts of \(D\) with four different end points. They divide \(D\) into three Jordan domains. Exactly one of them, \(D_{\mathrm m}\), has both curves on its boundary, and its boundary consists of the two curves and of two disjoint closed arcs \(S\) and \(T\) of \(\gamma_{\mathrm d}\), each of which joins an end point of \(\kappa_{1/4}\) to an end point of \(\kappa_{3/4}\). The horizontal segment \([\frac14,\frac34]\times\{\frac12\}\) lies in \(H(D)\) and joins the two curves. So \(H^{-1}(x,\frac12)\in D_{\mathrm m}\) for \(\frac14<x<\frac34\).

\emph{\(D_{\mathrm m}\) stays away from the sides.} We claim that
\begin{equation}\label{eq:a-middle}
 \tfrac14-a\le\hx(u)\le\tfrac34+a\qquad(u\in D_{\mathrm m}).
\end{equation}
This is not obvious, because \(H(D)\) can cross the lines \(\{\frac14\}\times(0,1)\) and \(\{\frac34\}\times(0,1)\) outside of the two curves. We extend \(\kappa_{1/4}\) to a curve \(\kappa^+\) that does not enter \(D\) again. If \(q=q_{1/4}^-\in\Rs\), then \(q\) lies on a side of a block \(B'\notin\mathsf Q_{\mathrm d}\), which is not good by \eqref{eq:a-loop}. By Step 1 there is a simple curve \(\beta\) in \(\Rs\) of diameter at most \(10\) that joins \(q\) to the boundary of \(\Rs\) and runs in \(B'\) or on a bond \(e_0\) that is not of \(\Rs\). It does not meet \(D\): a point of \(D\) is contained only in blocks of \(\mathsf Q_{\mathrm d}\), and by (D2) the open segment of \(e_0\) does not meet a block of \(\mathsf Q_{\mathrm d}\). By (H3) and (H1), \(\beta\subset W\), and \(H(\beta)\) lies in the disc of radius \(a\) about \(H(q)\). Along \(\beta\) the image under \(\chi\) tends to \(\partial\An\), so \(\min(\hy,1-\hy)\) tends to zero by \eqref{eq:a-ends}. As \(\hy(q)=y_{1/4}^-\le a\), we have \(\hy\le2a\) on \(\beta\), so \(\hy\) tends to zero. If \(q\notin\Rs\), then \(y_{1/4}^-=0\), and no extension is needed. We do the same at the other end. The result is a simple curve \(\kappa^+\) in \(W\) with \(\kappa^+\cap D=\kappa_{1/4}\), such that \(H(\kappa^+)\) is contained in \(\{|x-\frac14|\le a\}\), is closed in \((0,1)^2\), and leaves every compact subset of the open square at both ends.

By the Jordan curve theorem on the one-point compactification of \((0,1)^2\), the set \((0,1)^2\setminus H(\kappa^+)\) has two components, and each point of \(H(\kappa^+)\) is on the boundary of both. Near \((\frac14,\frac12)\) the curve \(H(\kappa^+)\) is a vertical segment, and the line \(y=\frac12\) meets it only in this point. So the two components are the one that contains \(\{x<\frac14-a\}\) and the one that contains \(\{x>\frac14+a\}\). The connected set \(H(D_{\mathrm m})\) does not meet \(H(\kappa^+)\) and contains \((\frac12,\frac12)\), so it lies in the second one. Hence \(\hx\ge\frac14-a\) on \(D_{\mathrm m}\). The other inequality follows in the same way with \(\kappa_{3/4}\).

\emph{\(S\) and \(T\) are close to one end each.} By \eqref{eq:a-middle} all \(u\in(S\cup T)\cap\Rs\) satisfy \(\frac14-a\le\hx(u)\le\frac34+a\). So \(\hy(u)\le a\) or \(\hy(u)\ge1-a\) by \eqref{eq:a-loop}. By \eqref{eq:a-corner} and the remark after it the same alternative holds on the whole arc \(S\), and also on \(T\). The point \(q_{1/4}^-\) is an end of one of the two arcs, which we call \(S\). Near \(q_{1/4}^-\) the values of \(\hy\) on \(\kappa_{1/4}\) are close to \(y_{1/4}^-\le a\). So, by continuity or by \eqref{eq:a-corner}, \(\hy\le a\) on \(S\cap\Rs\). The other end of \(S\) is \(q_{3/4}^-\) or \(q_{3/4}^+\), and by the same argument it is \(q_{3/4}^-\). So \(T\) joins \(q_{1/4}^+\) to \(q_{3/4}^+\), and \(\hy\ge1-a\) on \(T\cap\Rs\).

\emph{Longer arcs that end at vertices.} Let \(S_{\mathrm d}\) be the smallest arc of \(\gamma_{\mathrm d}\) that contains \(S\) and ends at two vertices that are not corners of blocks, and define \(T_{\mathrm d}\) in the same way. Two neighbouring corners of blocks have distance \(4\). So at each end a piece of length at most \(2\) is added, and it contains at most one corner of a block. By (H1) or \eqref{eq:a-corner} the coordinates \(H\) change by at most \(a\) on this piece. With \eqref{eq:a-loop} we get
\begin{equation}\label{eq:a-arcs}
 \tfrac14-2a\le\hx\le\tfrac34+2a\ \text{ on }(S_{\mathrm d}\cup T_{\mathrm d})\cap\Rs,\qquad\hy\le a\ \text{ on }S_{\mathrm d}\cap\Rs,\qquad\hy\ge1-a\ \text{ on }T_{\mathrm d}\cap\Rs .
\end{equation}
So \(S_{\mathrm d}\) and \(T_{\mathrm d}\) are disjoint. By \eqref{eq:a-corner} they do not meet at a point that is not in \(\Rs\) either.

\emph{Step 5: the extremal distance.} We show that the extremal distance of \(S_{\mathrm d}\) and \(T_{\mathrm d}\) in \(D\) is at most \(2L^4\). Let \(\frac14<x<\frac34\). The crosscut \(\kappa_x\) does not meet \(\kappa_{1/4}\) and \(\kappa_{3/4}\) and contains \(H^{-1}(x,\frac12)\in D_{\mathrm m}\). So it lies in \(D_{\mathrm m}\), and its end points lie in \(S\cup T\). Near \(q_x^-\) the values of \(\hy\) on \(\kappa_x\) are close to \(y_x^-\le a\), so \(q_x^-\in S\), and in the same way \(q_x^+\in T\). Hence \(\kappa_x\) joins \(S_{\mathrm d}\) to \(T_{\mathrm d}\) in \(D\). By the conformal invariance of \eqref{eq:a-extremal} it is enough to bound the extremal length of the family of the curves \(\chi(\kappa_x)\), \(\frac14<x<\frac34\), in \(\chi(D)\subset N\). Let \(\varrho_1\ge0\) be a function on \(\chi(D)\), extended by zero, and let \(I_1\) be the infimum of its integrals over these curves. The curve \(\chi(\kappa_x)\) is a part of the curve \(y\mapsto\Psi(x,y)\), and \(|\partial_y\Psi|\le L\varrho\). So
\begin{equation*}
 \tfrac12I_1\le\int_{1/4}^{3/4}\int_0^1\varrho_1(\Psi(x,y))\,L\varrho\,\dd y\,\dd x\le L\varrho\,\Bigl(\frac12\Bigr)^{1/2}\Bigl(\int_{[0,1]^2}\varrho_1(\Psi(w))^2\,\dd w\Bigr)^{1/2}.
\end{equation*}
By \eqref{eq:a-bilip} the Jacobian of \(\Psi\) is at least \(L^{-2}\varrho^2\). So the last integral is at most \(L^2\varrho^{-2}\int\varrho_1^2\,\dd A\), and \(I_1^2\le2L^4\int\varrho_1^2\,\dd A\). This is the claim. The factor \(\varrho\) has cancelled.

By \inp{S} and (D3), given all bonds that are not in \(\mathsf Q_{\mathrm d}\), with probability at least \(\beta(2L^4)\) an open path in \(\mathsf Q_{\mathrm d}\) joins \(S_{\mathrm d}\) to \(T_{\mathrm d}\), and with probability at least \(\beta(2L^4)\) there is a dual path as described there.

\emph{Step 6: the last bonds, open paths.} Take from the open path the piece between its last vertex on \(S_{\mathrm d}\) and the next vertex on \(T_{\mathrm d}\). It uses no bond that lies on \(S_{\mathrm d}\) or \(T_{\mathrm d}\). Let \(U_1\) be the set of the bonds of \(\mathsf Q_{\mathrm d}\) that do not lie on these two arcs. The event \(\mathcal E_1\) that such a piece exists depends only on the bonds in \(U_1\), and given the bonds that are not in \(\chi^{-1}(\mathsf Q)\) it has probability at least \(\beta(2L^4)\). If it occurs, choose one such piece by a fixed rule, and let \(y\) be its vertex on \(S_{\mathrm d}\). We extend the path from \(y\) to a boundary vertex by bonds that are not in \(U_1\).

If \(y\) is a boundary vertex, no extension is needed. Suppose that it is not. If \(y\) is not a corner of a block, put \(y'=y\). If \(y\) is a corner of a block, it is not an end of \(S_{\mathrm d}\). Then let \(y'\) be a neighbour of \(y\) on \(S_{\mathrm d}\), and use the bond \([y,y']\), which lies on \(S_{\mathrm d}\). In both cases \(y'\in S_{\mathrm d}\cap\Rs\) is not a corner of a block. It lies on the common side of a block \(B\in\mathsf Q_{\mathrm d}\) and a block \(B'\notin\mathsf Q_{\mathrm d}\), and \(B'\) is not good by \eqref{eq:a-arcs} and \eqref{eq:a-loop}. So \(B'\) has a vertex \(v_0\), not a corner, that belongs to a bond that is not of \(\Rs\). The vertices of \(B'\) other than its corners are joined to each other by the \(24\) bonds of \(B'\) whose open segments lie in the interior of \(B'\). These bonds are not in \(\mathsf Q_{\mathrm d}\). Go from \(y'\) along such bonds towards \(v_0\), up to the first boundary vertex. All bonds on the way are bonds of \(\Rs\), because each of them has an end that is not a boundary vertex. Their open segments and the vertices between them form together with \(y'\) a connected set in \(\Rs\) of diameter less than \(10\). By \eqref{eq:a-arcs} and (H3) this set is contained in \(W\). So all these bonds are in \(\chi^{-1}(\mathsf Q)\).

In the same way we extend the path at \(T_{\mathrm d}\). Together at most \(50\) bonds are used, they are not in \(U_1\), and they are determined by the configuration in \(U_1\). Given all other bonds, a bond is open with probability at least \(c\). So given the bonds that are not in \(\chi^{-1}(\mathsf Q)\), with probability at least \(c^{50}\beta(2L^4)\) all of them are open. Then we have an open path \(\kappa\) of bonds in \(\chi^{-1}(\mathsf Q)\) between two boundary vertices.

It remains to choose a part of \(\kappa\) with the properties (O1) and (O2). If a bond of \(\kappa\) has an end \(v\) that is a boundary vertex, then every point of its open segment is joined to the boundary of \(\Rs\) by a curve in \(\Rs\) of length at most two, through \(v\). So by (H2) its image lies in \(\{\hy\le a\}\) or in \(\{\hy\ge1-a\}\). We say that it is \emph{low} or \emph{high}. If \(v\) is an inner vertex of \(\kappa\) and a boundary vertex, then both bonds of \(\kappa\) at \(v\) are in \(\mathsf Q_{\mathrm d}\) by the construction, so by (H1) or \eqref{eq:a-corner} both are low or both are high. The first bond of \(\kappa\) is low, and the last one is high, by \eqref{eq:a-arcs}, (H1) and \eqref{eq:a-corner}. So there are two consecutive boundary vertices \(v,v'\) on \(\kappa\) such that the bond after \(v\) is low and the bond before \(v'\) is high. The part of \(\kappa\) from \(v\) to \(v'\), without superfluous loops, has the properties (O1) and (O2).

\emph{Step 7: the last bonds, dual paths.} The dual path of \inp{S} begins at a face \(f_0\) outside \(\mathsf Q_{\mathrm d}\) and crosses a bond \(e_1\) on \(S_{\mathrm d}\). This bond lies on the common side of a block of \(\mathsf Q_{\mathrm d}\) and a block \(B'\notin\mathsf Q_{\mathrm d}\) that contains \(f_0\), and \(B'\) is not good, as before. Let \(v_0\) be a vertex of \(B'\), not a corner, that belongs to a bond \(e_0\) that is not of \(\Rs\). If \(e_0\) lies in \(B'\), then it is a side of a face of \(B'\). If \(e_0\) leaves \(B'\) at \(v_0\), then \(v_0\) lies on a side of \(B'\), and the block on the other side of this side is not good either, so it is not in \(\mathsf Q_{\mathrm d}\). Then a bond \(e_0'\) at \(v_0\) on this side of \(B'\) is not in \(\mathsf Q_{\mathrm d}\), and by crossing it one gets from \(B'\) to a face with the side \(e_0\). So in all cases one can go from \(f_0\) through the faces of \(B'\), crossing bonds in the interior of \(B'\) and at the end possibly \(e_0'\), to a face that has a side that is not a bond of \(\Rs\). Stop at the first face of this kind. All bonds that were crossed are bonds of \(\Rs\), because they are sides of the faces before the last one. So the last face is a boundary face. If \(f_0\) itself has a side that is not of \(\Rs\), it is a boundary face, because \(e_1\) is a side of it.

At most \(16\) bonds are crossed, and they are not in \(\mathsf Q_{\mathrm d}\). The unit squares of the faces before the last one, without their corners, together with the bond \(e_1\) form a connected set in \(\Rs\) of diameter less than \(10\). As before it is contained in \(W\), so the bonds that are crossed are in \(\chi^{-1}(\mathsf Q)\). Do the same at \(T_{\mathrm d}\). Given all bonds of \(\mathsf Q_{\mathrm d}\) and all bonds that are not in \(\chi^{-1}(\mathsf Q)\), with probability at least \(c^{32}\) all these bonds are closed. Then we have a dual path between two boundary faces. By (D4) the faces between \(f_0\) and the corresponding face at \(T_{\mathrm d}\) are not boundary faces. So (O1) holds. The bond that is crossed last at \(S_{\mathrm d}\) is joined to the boundary of \(\Rs\) by half of its dual bond, so by (H2) and (H1) its image lies in \(\{\hy\le a\}\), and similarly at \(T_{\mathrm d}\). This is (O2).
\end{proof}

\paragraph{The quads that we use.} Two kinds occur below.
\begin{enumerate}
\item[\inp{q1}] \emph{Half annuli.} Let \(|z_0|=1\), \(0<\varrho\le s_0/8\) and \((\alpha,\beta)\in\{(\frac54,\frac74),(\frac94,\frac{11}4)\}\). The set \(\{z\in\overline\An:\alpha\varrho\le|z-z_0|\le\beta\varrho\}\) is a quad of type \((L_0,\varrho)\) with an absolute constant \(L_0\). Its two ends lie on \(|z|=1\). Indeed, a point \(z_0(1-t\ee^{\ii\varphi})\) with small \(t>0\) lies in the closed unit disc if and only if \(|\varphi|\le\arccos\frac t2\), so one can take
\begin{equation*}
 \Psi(x,y)=z_0\Bigl(1-t\,\ee^{\ii(2y-1)\arccos(t/2)}\Bigr),\qquad t=\varrho\bigl(\alpha+(\beta-\alpha)x\bigr).
\end{equation*}
The maps \((\Psi-z_0)/(\varrho z_0)\) depend smoothly on \(\varrho\in[0,s_0/8]\), and for \(\varrho=0\) one has a half annulus in a half-plane. So \eqref{eq:a-bilip} and \eqref{eq:a-ends} hold with one constant.
\item[\inp{q2}] \emph{Tubes.} These are quads of type \((L,1)\), where \(L\) depends on a number \(c_0\) that will be fixed before \(m\) is taken large.
\end{enumerate}

\subsection{The stages, from inside to outside}\label{ssec:a-stages}

\paragraph{Starts.} In the outward direction the bonds of \(\Lambda_R\) are revealed, \(R\ge4r\), in the plane or with a far boundary \(\mathsf D\) on \(\Lambda_N\), \(N\ge K_1R\). The stages are run for the following two pairs of conditions \((\xi,\xi')\) only.
\begin{enumerate}
\item[\inp{a}] \(\mathsf G=\Lambda_r^c\), \(\xi\) is the free and \(\xi'\) the wired condition on \(\partial\Lambda_r\). Let \(\mathsf W=\partial\Lambda_r\). Here \(|\mathsf G|\) is the region with small discs about all vertices of \(\partial\Lambda_r\).
\item[\inp{b}] \(\mathsf G\) is a standard outer four-petal domain on \(\Lambda_r\), \(\xi\) is its standard condition and \(\xi'=\xi^+\). Let \(\mathsf W\) be the set of the vertices on the two primal petals.
\end{enumerate}
In both cases the vertices of \(\partial\mathsf G\setminus\mathsf W\) are single in \(\xi\) and \(\xi'\), \(\mathsf W\) is one class in \(\xi'\), and \(\xi\) is induced by a configuration of finitely many bonds. In the case (a) one closes all bonds of \(\Lambda_r\).

If there is a far boundary, the missing bonds are counted as elements of \(\mathsf G\) and of every set of unrevealed bonds, and they are never revealed. A law \(\phi_{\mathsf F}^\zeta\) with \(\mathsf F\supset\Lambda_R^c\) is then the law of the present bonds of \(\mathsf F\) with the condition \(\zeta\) on \(\partial\mathsf F\) and the fixed condition on \(\partial\mathsf D\). The vertices of \(\partial\mathsf D\) lie outside \(\Lambda_{N-1}\) and belong to no revealed bond. So revealed bonds and the condition on \(\partial\mathsf G\) induce a partition of \(\partial\mathsf F\) only, and the fixed condition is the same for all configurations.

Let \(\omega\le\omega'\) be the configurations for \(\xi\) and \(\xi'\). Let \(\cC_t\) be the set of the vertices that are joined to \(\mathsf W\) by open bonds of \(\omega'\) that are revealed at time \(t\), with \(\mathsf W\subset\cC_t\). Let \(\mathsf F_t\) be the set of the unrevealed bonds of \(\mathsf G\). We call a vertex of \(\partial\mathsf F_t\) single for \(\omega\), if it is single in the condition on \(\mathsf F_t\) that is induced by \(\omega\) and \(\xi\), and similarly for \(\omega'\) and \(\xi'\).

\paragraph{Rule.} Only bonds of \(\Lambda_R\) are revealed. Before the time \(T\) that is defined in Lemma~\ref{lem:a-T}, only bonds that have an end in \(\cC_t\) are revealed, with two exceptions. In these exceptions whole classes of bonds are revealed in one step, and all statements below are for the times between such steps.
\begin{enumerate}
\item[\inp{E1}] Call two unrevealed bonds neighbours if they have a common end that is not in \(\cC_t\). This divides the unrevealed bonds into classes. Suppose that all bonds of a box \(\Lambda_n\) that have an end in \(\cC_t\) are revealed, and that only bonds of \(\Lambda_n\) are revealed. Then \(\cC_t\subset\Lambda_n\). So each bond outside \(\Lambda_n\) has an end that is not in \(\cC_t\), and all these bonds lie in one class. In this situation all bonds of the other classes may be revealed. They are bonds of \(\Lambda_n\) without an end in \(\cC_t\).
\item[\inp{E2}] In the first part of a stage, after some strands of \(\omega\) have been followed, the bonds in the pockets of Lemma~\ref{lem:p-pockets} are revealed.
\end{enumerate}

\begin{lemma}\label{lem:a-T}
As long as the rule is followed, the following holds.
\begin{enumerate}
\item[\textup{(i)}] Every vertex of \(\partial\mathsf F_t\setminus\cC_t\) is single for \(\omega\) and for \(\omega'\), and all revealed bonds at it are closed in \(\omega'\). The vertices of \(\partial\mathsf F_t\cap\cC_t\) are one class for \(\omega'\). So the two induced conditions on \(\mathsf F_t\) are equal if and only if there are no vertices in \(\partial\mathsf F_t\cap\cC_t\) or they are one class for \(\omega\) too.
\item[\textup{(ii)}] Let \(T\) be the first time at which the two conditions are equal. From this time on let the bonds of \(\Lambda_R\) be revealed in a fixed order. If \(T\) occurs, then \(\omega\) and \(\omega'\) agree on \(\mathsf F_T\) and induce the same partition of \(\partial\Lambda_R\). If all bonds of \(\Lambda_R\) that have an end in \(\cC_t\) are revealed and \(T\) has not occurred, let \(T=\infty\), and reveal the other bonds of \(\Lambda_R\) in a fixed order. Then \(\omega\) and \(\omega'\) induce different partitions of \(\partial\Lambda_R\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let \(y\in\partial\mathsf F_t\setminus\cC_t\), let \(e\) be a revealed bond at \(y\) and \(e'\in\mathsf F_t\) a bond at \(y\). Suppose that \(e\) was revealed at a time \(s\le t\) without use of an exception. Then its other end was in \(\cC_s\), and \(e\) is closed in \(\omega'\), because otherwise \(y\in\cC_t\). If \(e\) was revealed by (E1) at a time \(s\), then \(e\) and \(e'\) were neighbours at this time, since \(y\notin\cC_s\), so \(e'\) would have been revealed too. The same holds for (E2): there two bonds are neighbours if they have a common end outside a set \(\cX\), and \(\cX\subset\cC_s\), as we shall see when (E2) is applied. So all revealed bonds at \(y\) are closed in \(\omega'\), hence also in \(\omega\le\omega'\). As \(y\notin\mathsf W\), it is single in \(\xi\) and \(\xi'\) if it lies on \(\partial\mathsf G\). So \(y\) is single for \(\omega\) and \(\omega'\). The second claim holds by the definition of \(\cC_t\), since \(\mathsf W\) is one class in \(\xi'\). The third one follows.

(ii) If the conditions are equal, the conditional laws of the present bonds in \(\mathsf F_T\) are equal, and with the same uniform variables the configurations agree. The partition of \(\partial\Lambda_R\) is a function of the condition on \(\mathsf F_T\) and of the bonds in \(\mathsf F_T\cap\Lambda_R\). Now let \(T=\infty\), and consider the time at which all bonds of \(\Lambda_R\) with an end in \(\cC_t\) are revealed. Then the vertices of \(\partial\mathsf F_t\cap\cC_t\) lie on \(\partial\Lambda_R\). They are one class for \(\omega'\) and not for \(\omega\). The bonds that are revealed later have no end in \(\cC_t\) and do not change this.
\end{proof}

\paragraph{Scales.} Let \(k\ge1\) be the integer with \(4^kr\le R<4^{k+1}r\), and \(n_j=\lfloor4^{j-k}R\rfloor\) for \(0\le j\le k\). Then \(r\le n_0<4r\), \(n_k=R\) and \(4n_j\le n_{j+1}\le4n_j+3\).

\paragraph{Stage 0.} Reveal bonds of \(\mathsf G\cap\Lambda_{n_0}\) that have an end in \(\cC_t\) as long as there are any, and then use (E1) with \(n=n_0\). Let \(\tau_0\) be the end of this stage.

\paragraph{Stage \(j+1\), \(0\le j<k\).} It takes place if \(T>\tau_j\). At time \(\tau_j\) all bonds of \(\Lambda_{n_j}\) that have an end in \(\cC_{\tau_j}\) are revealed, only bonds of \(\Lambda_{n_j}\) are revealed, and \(\mathsf F_{\tau_j}\) is one class in the sense of (E1). So the vertices of \(X_0:=\partial\mathsf F_{\tau_j}\cap\cC_{\tau_j}\) lie on \(\partial\Lambda_{n_j}\). By Lemma~\ref{lem:a-T} there are at least two of them, since \(T\) has not occurred.

\emph{The complement at time \(\tau_j\).} Let \(|\mathsf F_{\tau_j}|\) be the region of \(\mathsf F_{\tau_j}\) relative to \(X_0\), and \(\mathsf K_j\) its complement. The region \(|\mathsf F_{\tau_j}|\) is connected, because \(\mathsf F_{\tau_j}\) is one class: two neighbours have a common end \(y\notin\cC_{\tau_j}\), and there is a small disc about \(y\) or \(y\) is an inner point. \emph{\(\mathsf K_j\) is connected too.} Let \(\mathsf V\) be the union of the tiles of all bonds that are not in \(\mathsf G\) and of all revealed bonds with an end in \(\cC_{\tau_j}\), without the small discs about the vertices of \(\partial\mathsf F_{\tau_j}\setminus X_0\). No vertex of \(\mathsf W\subset\cC_{\tau_j}\) is among these vertices. In the case (a) the tiles that are not in \(\mathsf G\) are those of the bonds of \(\Lambda_r\), and no disc is removed from them. In the case (b) the union of the tiles that are not in \(\mathsf G\) is connected even if the discs about all vertices on the dual petals are removed, by Lemma~\ref{lem:p-pockets}(a). The vertices of \(\cC_{\tau_j}\) are joined to \(\mathsf W\) by open bonds of \(\omega'\) between vertices of \(\cC_{\tau_j}\), and the tiles of these bonds are in \(\mathsf V\). So \(\mathsf V\) is connected, and it does not meet \(|\mathsf F_{\tau_j}|\). Let \(\mathsf Z\) be a component of \(\mathsf K_j\). On its boundary lies a part of a side \([x,f]\) between a tile of \(\mathsf F_{\tau_j}\) and a tile \(t'\) that is not in \(\mathsf F_{\tau_j}\). If \(x\in X_0\), then \(x\in\mathsf Z\cap\mathsf V\). If \(x\notin X_0\), then \(x\notin\cC_{\tau_j}\). By the proof of Lemma~\ref{lem:a-T} the tile \(t'\) belongs to a revealed bond whose other end is in \(\cC_{\tau_j}\), or it is not in \(\mathsf G\). In both cases it belongs to \(\mathsf V\) up to small discs, and it meets \(\mathsf Z\). So every component of \(\mathsf K_j\) contains \(\mathsf V\), and there is only one.

\emph{First part.} Put \(m=2n_j\). We apply Lemma~\ref{lem:p-pockets} to \(\omega\) with \(\Lambda=\Lambda_m\), \(\mathsf F_0=\mathsf F_{\tau_j}\), the set \(X_0\) and \(\mathsf K=\mathsf K_j\). Here \(\omega\) is extended to the bonds that are not in \(\mathsf G\) by the configuration of Section~\ref{ssec:a-inputs} that induces \(\xi\). All these bonds at vertices of \(\partial\mathsf G\setminus\mathsf W\) are closed. We just saw that \(|\mathsf F_0|\) and \(\mathsf K\) are connected. By Lemma~\ref{lem:a-T}(i) every tile outside \(\mathsf F_0\) at a vertex \(y\notin X_0\) of a tile of \(\mathsf F_0\) is closed in \(\omega\). So the assumptions hold. Follow the strands of \(\omega\) that start next to the vertices of \(X_0\) in \(\Lambda_m\), as in Section~\ref{ssec:p-pockets}. The visited open bonds of \(\omega\) are open in \(\omega'\), and they join the vertices of \(\cX\) to \(X_0\). So \(\cX\subset\cC_t\) during this exploration, each visited bond has an end in \(\cC_t\) when it is revealed, and the rule is observed. Then reveal the bonds in all pockets, (E2). Let \(h_j\) be the time after this, and \(h_j=\infty\) if \(T\) has occurred by then. Let \(\mathsf F=\mathsf F_{h_j}\). This is the class called \(\mathsf F\) in Lemma~\ref{lem:p-pockets}.

At this time (E1) is not used. A class in the sense of (E1) may have two vertices of \(\cC_t\setminus\cX\) in common with the rest of \(\mathsf F\). If it were revealed, its bonds could join these two vertices in \(\omega\), and the condition of \(\omega\) on the rest would be neither free nor coherent. The pockets have no vertex outside \(\cX\) in common with \(\mathsf F\).

\emph{The condition of \(\omega\) on \(\mathsf F\).} Let \(y\in\partial\mathsf F\setminus\cX\). By Lemma~\ref{lem:p-pockets}(d) all bonds at \(y\) that are not in \(\mathsf F\) are closed in \(\omega\). So \(y\) is single for \(\omega\). By Lemma~\ref{lem:p-pockets}(c) the vertices of \(\cX\) on one primal piece of the boundary of \(|\mathsf F|\) are joined by revealed open bonds of \(\omega\). By (b) the colour of the boundary changes only at the ends of the crossing strands. There are two cases.
\begin{itemize}
\item \emph{No strand reaches \(\partial\Lambda_m\).} Then the boundary of \(|\mathsf F|\) has one colour. If it were primal, all vertices of \(\partial\mathsf F\) would lie in \(\cX\) and would be one class for \(\omega\). Then \(T\) would have occurred by Lemma~\ref{lem:a-T}. So it is dual, no vertex of \(\partial\mathsf F\) is in \(\cX\), and \(\omega\) induces the free condition on \(\mathsf F\).
\item \emph{Some strands reach \(\partial\Lambda_m\).} Then \(\mathsf F\) is an outer flower domain on \(\Lambda_m\). Its petals are the pieces of the boundary between the ends of the crossing strands. The vertices on a primal petal are in \(\cX\) and are one class for \(\omega\), and all other vertices of \(\partial\mathsf F\) are single for \(\omega\). So \(\omega\) induces a coherent condition on \(\mathsf F\).
\end{itemize}
Let \(\cA=(\cC_{h_j}\cap\partial\mathsf F)\setminus\cX\). These are the vertices of \(\cC_{h_j}\) on \(\partial\mathsf F\) that are not on a primal petal. By Lemma~\ref{lem:a-T} \(\omega'\) induces on \(\mathsf F\) the condition in which \(\cA\) and all primal petals form one class and all other vertices are single.

\emph{The region of \(\mathsf F\).} Let \(|\mathsf F|\) be the region of \(\mathsf F\) relative to \(\cX\), so with small discs about all vertices of \(\partial\mathsf F\) that are not on a primal petal, also about those in \(\cA\), and let \(K\) be its complement. By Lemma~\ref{lem:p-pockets}(a) both are connected. We have \(K\subset[-m-1,m+1]^2\) and
\begin{equation}\label{eq:a-diamK}
 \diam K\ge\frac m{20}.
\end{equation}
For \(j=0\) this holds because the complement of \(|\mathsf G|\) contains, up to distance one, two points of \(\partial\Lambda_r\) at distance at least \(\frac r2\ge\frac{n_0}8=\frac m{16}\). For \(j\ge1\) the set \(K\) contains a vertex of \(X_0\subset\partial\Lambda_{n_j}\) and points of the complement of \(|\mathsf G|\) in \([-r-1,r+1]^2\), and \(r\le n_0\le\frac{n_j}4\). For the starts let \(K\) be the complement of \(|\mathsf G|\). Then the same holds with \(m=r\).

\emph{Second part.} Let \(\mathsf C\) be the set of the vertices that can be reached from \(\cA\) by paths of open bonds of \(\omega'\) in \(\mathsf F\cap\Lambda_{n_{j+1}}\), without use of wirings and without inner vertices on primal petals, with \(\cA\subset\mathsf C\). Reveal first \(\mathsf C\) and all bonds of \(\Lambda_{n_{j+1}}\) at those vertices of \(\mathsf C\) that are not on primal petals. Then reveal bonds of \(\Lambda_{n_{j+1}}\) that have an end in \(\cC_t\) as long as there are any, and then use (E1) with \(n=n_{j+1}\). The end of this part is \(\tau_{j+1}\), and \(\tau_{j+1}=\infty\) if \(T\) occurs before.

After stage \(k\) all bonds of \(\Lambda_R\) with an end in \(\cC_t\) are revealed. So \(\{T=\infty\}=\{\tau_k<T\}\) is the event that \(\omega\) and \(\omega'\) induce different partitions of \(\partial\Lambda_R\), by Lemma~\ref{lem:a-T}.

\subsection{Promising times}\label{ssec:a-promising}

We define states and promising states for both directions, because the step from a promising time to a boosting pair is the same. In the inward direction, which is described in Section~\ref{ssec:a-inner}, \(\mathsf F\) contains the bonds of \(\Lambda_m\), a hole is counted as a part of the region \(|\mathsf F|\), and complements are taken on the sphere.

\paragraph{States.} A \emph{state at scale} \(m\) consists of a set \(\mathsf F\) of bonds and of two conditions \(\zeta\le\zeta'\) on \(\mathsf F\) with the following properties. In the outward case \(\mathsf F\) contains all bonds outside \(\Lambda_m\), the region \(|\mathsf F|\) and its complement \(K\) are connected, and \eqref{eq:a-Kout} holds. In the inward case \(\mathsf F\) contains all bonds of \(\Lambda_m\) that are present, \(|\mathsf F|\) and its complement \(K\ni\infty\) on the sphere are connected, and \eqref{eq:a-Kin} holds. Moreover one of the following holds.
\begin{itemize}
\item \emph{Free type.} \(\zeta\) is free, and \(\zeta'\) wires a set \(\cA\subset\partial\mathsf F\) and nothing else. The region \(|\mathsf F|\) has small discs about all vertices of \(\partial\mathsf F\).
\item \emph{Flower type.} \(\mathsf F\) is an outer, respectively inner, flower domain on \(\Lambda_m\), \(\zeta\) is coherent, and in \(\zeta'\) all primal petals and a set \(\cA\) of vertices of \(\partial\mathsf F\) that are not on primal petals form one class, and all other vertices are single.
\end{itemize}
In the outward direction we have at time \(h_j<\infty\) a state at scale \(2n_j\), by Section~\ref{ssec:a-stages}. The starts are states at scale \(r\). The start (a) is of free type with \(\cA=\partial\Lambda_r\), the start (b) of flower type with \(\cA=\varnothing\). We put \(h_{-1}=0\).

\paragraph{Paths from \(\cA\).} For \(\cA'\subset\partial\mathsf F\) and a set \(B\) of vertices let \(\{\cA'\reach B\}\) be the event that an open path of bonds of \(\mathsf F\) joins \(\cA'\) to \(B\), without use of wirings and without inner vertices on primal petals. If \(\cA'\) contains no vertex on a primal petal, such a path runs in the region \(|\mathsf F|\), except possibly for its last vertex. Recall that \(\Sigma_m=\partial\Lambda_{5m/4}\) in the outward and \(\Sigma_m=\partial\Lambda_{4m/5}\) in the inward case.

A state at scale \(m\) is \emph{promising} with threshold \(\delta\) if one of the following holds.
\begin{enumerate}
\item[\inp{P1}] It is of flower type, \(\mathsf F\) is \(\delta\)-well-separated, and two primal petals are not wired in \(\zeta\).
\item[\inp{P2}] It is of free type, and \(\phi_{\mathsf F}^{\zeta'}[\cA\reach\Sigma_m]\ge\delta\).
\item[\inp{P3}] It is of flower type, \(\mathsf F\) is \(\delta\)-well-separated, all primal petals are wired in \(\zeta\), and \(\phi_{\mathsf F}^{\zeta'}[\cA\reach\Sigma_m]\ge\delta\).
\end{enumerate}
We call \(h_j\) promising if \(h_j<\infty\) and the state at time \(h_j\) is promising. If \(\delta\) is smaller than a constant that depends on \(q\) only, then \(h_{-1}\) is promising, by (P1) for the start (b), and by (P2) and a crossing of one rectangle from \(\partial\Lambda_r\) to \(\Sigma_r\) for the start (a). We suppose this from now on.

\begin{lemma}\label{lem:a-notpromising}
For every \(\epsilon>0\) there are \(\delta=\delta(\epsilon)>0\) and \(C(\epsilon)\) such that for \(r\ge C(\epsilon)\) and \(0\le j<k\), on \(\{\tau_j<T\}\),
\begin{equation*}
 \PP\bigl[h_j\text{ is not promising and }\tau_{j+1}<T\bigm|\text{bonds revealed at time }\tau_j\bigr]\le\epsilon .
\end{equation*}
\end{lemma}

\begin{proof}
If \(\tau_{j+1}<T\), then \(h_j<\infty\). Consider first the event that \(\mathsf F=\mathsf F_{h_j}\) is a flower domain that is not \(\delta\)-well-separated. Let \(\mathsf F^*\) be the outer flower domain that is explored in \(\omega\) from \(\Lambda_{n_j}\) to \(\Lambda_{2n_j}\). If a strand that starts next to \(X_0\) reaches \(\partial\Lambda_{2n_j}\), its part after the last visit to \(\Lambda_{n_j}\) is one of the strands that are followed for \(\mathsf F^*\). So \(\mathsf F^*\) exists, the ends of the petals of \(\mathsf F\) are among those of \(\mathsf F^*\), and \(\mathsf F^*\) is not \(\delta\)-well-separated. The law of \(\omega\) is a conditional law of the critical measure given finitely many bonds of \(\Lambda_r\) and, if there is a far boundary, finitely many bonds outside \(\Lambda_N\), where \(N\ge K_1R\ge8K_0n_j\). So by Lemma~\ref{lem:a-separated}(i), applied given all bonds of \(\Lambda_{n_j}\), the event has conditional probability at most \(\frac\epsilon2\), if \(\delta\) is small.

In the other cases \(h_j\) is not promising only if the primal petals of \(\mathsf F\), if there are any, are all wired in the condition of \(\omega\), and \(\phi_{\mathsf F}^{\zeta'}[\cA\reach\Sigma_m]<\delta\) with \(m=2n_j\). We have \(\frac54m\le4n_j\le n_{j+1}\). So with conditional probability at least \(1-\delta\) the set \(\mathsf C\) of the second part of the stage does not meet \(\Sigma_m\), and then it lies in \(\Lambda_{n_{j+1}}\) and all bonds at its vertices are bonds of \(\Lambda_{n_{j+1}}\). Consider the time \(t\) at which \(\mathsf C\) and all bonds at its vertices outside the primal petals are revealed. No vertex of \(\mathsf C\) outside the primal petals belongs to an unrevealed bond. The bonds that join such vertices to vertices outside \(\mathsf C\) are closed in \(\omega'\), by the definition of \(\mathsf C\), so \(\cC_t=\cC_{h_j}\cup\mathsf C\). Hence all vertices of \(\partial\mathsf F_t\cap\cC_t\) lie on primal petals of \(\mathsf F\). There are none, or they are one class for \(\omega\). So by Lemma~\ref{lem:a-T} the time \(T\) has occurred, before \(\tau_{j+1}\). Therefore the probability in question is at most \(\delta\) in these cases, and \(\delta\le\frac\epsilon2\) is enough.
\end{proof}

\subsection{From a promising time to a boosting pair}\label{ssec:a-boost}

\begin{lemma}[Boosting in the annulus]\label{lem:a-boost}
For \(\delta>0\) there are \(c(\delta),C(\delta)>0\) such that the following holds in both directions. Let \(m\ge C(\delta)\), let \((\mathsf F,\zeta,\zeta')\) be a state at scale \(m\) that is promising by \textup{(P2)} or \textup{(P3)} with threshold \(\delta\), and let \(\Fb\) and \(\Rs=|\mathsf F|\cap|\Fb|\) be as in the outward, respectively inward, case of Section~\ref{ssec:a-annulus}, with \(\Pb_1\) and \(\Pb_3\) primal. Suppose that a procedure for \(\omega\le\omega'\) has not revealed any bond of \(\Rs\), that \(\zeta\) and \(\zeta'\) are the conditions on \(\mathsf F\) that are induced by the revealed bonds outside \(\mathsf F\), and that all vertices of \(\Pb_1\) are joined by revealed open bonds of \(\omega\), and also those of \(\Pb_3\). Then the procedure can be continued with the bonds of \(\Rs\) such that with conditional probability at least \(c(\delta)\)
\begin{itemize}
\item in \(\omega'\) the petals \(\Pb_1\) and \(\Pb_3\) are joined by open bonds of \(\Rs\) and the wirings of \(\zeta'\);
\item in \(\omega\) they are not joined by open bonds of \(\Rs\) and the wirings of \(\zeta\).
\end{itemize}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.5,line width=0.7pt]
\fill[dualc!16] (100:0.42) .. controls (108:0.65) .. (120:1) arc (120:128:1) .. controls (116:0.62) .. (118:0.42) arc (118:100:0.42);
\fill[dualc!16] (-10:0.42) .. controls (20:0.62) .. (52:1) arc (52:60:1) .. controls (36:0.66) .. (8:0.42) arc (8:-10:0.42);
\fill[ink!16] (45:0.42) .. controls (62:0.62) .. (80:0.86) -- (90:0.8) -- (100:0.86) .. controls (84:0.62) .. (68:0.42) arc (68:45:0.42);
\fill[ink!16] (90:1) circle (0.2);
\fill[white] (62:1.005) arc (62:118:1.005) -- (118:1.25) arc (118:62:1.25) -- cycle;
\fill[ink!16] (222:0.42) .. controls (225:0.6) .. (222:0.85) -- (238:0.85) .. controls (240:0.6) .. (246:0.42) arc (246:222:0.42);
\fill[ink!16] (230:1) circle (0.2);
\fill[white] (202:1.005) arc (202:258:1.005) -- (258:1.25) arc (258:202:1.25) -- cycle;
\draw (0,0) circle (1) (0,0) circle (0.42);
\draw[ink,line width=1.6pt] (25:0.42) arc (25:88:0.42) (205:0.42) arc (205:262:0.42);
\draw[dualc,line width=1.6pt] (92:0.42) arc (92:200:0.42) (267:0.42) arc (267:380:0.42);
\fill (90:1) circle (0.6pt) (230:1) circle (0.6pt) (124:1) circle (0.6pt) (56:1) circle (0.6pt);
\node[font=\small] at (90:1.12) {\(a_i\)};
\node[font=\small] at (230:1.13) {\(a_j\)};
\node[font=\small] at (124:1.13) {\(b_2\)};
\node[font=\small] at (56:1.13) {\(b_4\)};
\node[font=\small] at (56:0.31) {\(J_1\)};
\node[font=\small] at (146:0.3) {\(J_2\)};
\node[font=\small] at (232:0.3) {\(J_3\)};
\node[font=\small] at (322:0.3) {\(J_4\)};
\node[font=\small] at (82:0.72) {\(V_1\)};
\node[font=\small] at (121:0.7) {\(V_2\)};
\node[font=\small] at (229:0.68) {\(V_3\)};
\node[font=\small] at (31:0.66) {\(V_4\)};
\end{tikzpicture}
\caption{The four sets in the annulus \(\An\). The circle \(|z|=1\) corresponds to the boundary of \(K\), the inner circle to the four petals of \(\Fb\). In \(V_2\) and \(V_4\) there are dual paths of \(\omega\), in \(V_1\) and \(V_3\) open paths of \(\omega'\) that end in \(\cA\).}
\label{fig:a-tubes}
\end{figure}

\begin{proof}
We write \(\epsilon_m\) for the number in \eqref{eq:a-small}. So \eqref{eq:a-eps} holds with \(\epsilon=\epsilon_m\). The constants \(s_0,c_*,c_3\) of Lemma~\ref{lem:a-geometry} are absolute here. The numbers are chosen in the order \(\delta\), \(\delta_*\), \(c_0\), \(L\), \(m\). In the inward case with a hole the hole is not in \(\Rs\), and all statements below about conditional laws hold given any configuration outside of the sets that are considered. So we do not mention the hole again.

\emph{Step 1: one dual petal, and points of the circle.} In the case (P2) let \(\mathsf L\) be the whole boundary of \(|\mathsf F|\) and \(\delta_*=\delta\). In the case (P3) \(\mathsf F\) has at most \(C/\delta\) petals. A path from \(\cA\) starts at a vertex on a dual petal. So there is a dual petal \(\mathsf L\) such that with \(\phi_{\mathsf F}^{\zeta'}\)-probability at least \(c\delta^2=:\delta_*\) such a path to \(\Sigma_m\) starts in \(\cA\cap\mathsf L\). The image of \(\mathsf L\) under \(\chi\) is the circle \(|z|=1\) or an arc of it.

Let \(z\) be a vertex of \(\partial\mathsf F\) that is not on a primal petal. Let \(e\) be a bond at \(z\) that is not in \(\mathsf F\), and \(p\in e\) the point at distance \(\frac1{10}\) from \(z\). So \(p\) is a point of the boundary of \(K\), the segment from \(z\) to \(p\) lies in \(\Rs\) up to its end \(p\), and no bond of \(\mathsf F\) meets this segment outside \(z\). The end \(p\) of the segment corresponds to a point \(\hat z\) of \(|z|=1\), and \(|\chi(z)-\hat z|\le\epsilon_m\). We say that \(z\) corresponds to \(\hat z\). If there are several bonds \(e\), then \(z\) corresponds to several points. For a vertex of \(\cA\cap\mathsf L\) we choose one bond \(e\) with \(p\in\mathsf L\), and use only this one. The vertices that correspond to points of \(\chi(\mathsf L)\) are single in \(\zeta\), and those of them that are in \(\cA\) are one class in \(\zeta'\).

Conversely, let \(v\in\partial\mathsf F\) be a vertex of a bond of \(\Rs\) whose image has distance at most \(\epsilon\) from a point \(z_1\in\chi(\mathsf L)\), and let the distance of \(z_1\) from the ends of the arc \(\chi(\mathsf L)\) be larger than \(\epsilon+3\epsilon_m\). Then \(v\) is not on a primal petal. Otherwise the open segment of the bond ends at the point \(v\) of a primal petal, and it corresponds to a point of \(|z|=1\) outside the arc \(\chi(\mathsf L)\) or at its end, at distance at most \(\epsilon+\epsilon_m\) from \(z_1\).

Let \(c_0\le\frac1{100}\min(c_3,s_0)\) be a small number that will be fixed in Step 2 and depends on \(\delta\) only, such that \(\mathsf n=2\pi/c_0\) is an integer. Divide \(|z|=1\) into half-open arcs \(I_i\) of length \(c_0\) from \(a_i\) to \(a_{i+1}\), \(1\le i\le\mathsf n\). Let \(\cA_i\) be the set of the vertices \(z\in\cA\cap\mathsf L\) with \(\hat z\in I_i\). So each vertex of \(\cA\cap\mathsf L\) is in exactly one \(\cA_i\), and its image has distance at most \(c_0+\epsilon_m\) from \(a_i\). Let \(B_\varrho(z_0)=\{z\in\An:|z-z_0|<\varrho\}\). Let \(\mathcal X_i\) be the event that an open path of bonds of \(\mathsf F\) that starts in \(\cA_i\), without use of wirings and without inner vertices on primal petals, leaves \(\chi^{-1}(B_{2c_0}(a_i))\). Put \(\theta_i=\phi_{\mathsf F}^{\zeta'}[\mathcal X_i]\).

\emph{Step 2: two good arcs.} For an arc \(I\) of \(|z|=1\) of length \(u\le c_3\) let \(\mathcal V_I\) be the set of the vertices of \(\partial\mathsf F\), not on primal petals, that correspond to a point of \(I\). For every condition on \(\mathsf F\)
\begin{equation}\label{eq:a-decay}
 \phi_{\mathsf F}[\mathcal V_I\reach\Sigma_m]\le C\,u^{c}\qquad\text{for }m\ge C(u).
\end{equation}
To prove this let \(z_I\) be the midpoint of \(I\), and \(\varrho=2^lu\) with \(l\ge1\) and \(\varrho\le\frac1{16}\min(c_3,s_0)\). By Proposition~\ref{prop:a-quad} for the half annulus \inp{q1} with \(\alpha=\frac54,\beta=\frac74\) about \(z_I\), with conditional probability at least \(c(L_0)\) a dual path \(\mathsf d\) in the preimage joins its two ends, whatever the other bonds are, if \(\epsilon_m\le\epsilon_0(L_0)u\). Both its end faces belong to \(K\), because both ends of the quad lie on \(|z|=1\). So the image of \(\mathsf d\) without its end faces is a curve in \(\{\varrho<|z-z_I|<2\varrho\}\) whose two ends converge to \(|z|=1\) on the two sides of \(z_I\). It separates \(B_\varrho(z_I)\) from \(\An\setminus B_{2\varrho}(z_I)\) in \(\An\). Consider an open path of the kind \(\mathcal V_I\reach\Sigma_m\) up to its first vertex on \(\Sigma_m\). It lies in \(\Rs\). Its image starts in \(B_\varrho(z_I)\), since \(\frac u2+\epsilon_m<\varrho\), and by \eqref{eq:a-gate} it ends outside \(B_{2\varrho}(z_I)\), since \(2\varrho<c_3\). So it crosses the image of \(\mathsf d\). This is impossible, since an open bond and the dual bond of a closed bond do not meet. So the event in \eqref{eq:a-decay} does not occur if there is such a dual path for one \(l\). The preimages for different \(l\) are disjoint sets of bonds, and there are at least \(c\log\frac1u-C\) values of \(l\). This gives \eqref{eq:a-decay}.

Choose \(c_0\) such that three times the right side of \eqref{eq:a-decay} for \(u=24c_0\) is at most \(\frac{\delta_*}2\), and let \(\delta_1=\delta_*c_0/20\). So \(\mathsf n\delta_1<\frac{\delta_*}2\). We call \(i\) good if \(\theta_i\ge\delta_1\). We claim: \emph{there are two good indices \(i\) and \(j\) such that \(a_i\) and \(a_j\) have distance at least \(10c_0\) along \(|z|=1\), and in the case \textup{(P3)} both have distance at least \(10c_0\) from the ends of the arc \(\chi(\mathsf L)\).} Suppose not. If \(i\) is good, then in the case (P3) \(a_i\) is within \(10c_0\) of an end of \(\chi(\mathsf L)\), or it belongs to the remaining good indices, whose points \(a_i\) are all within \(10c_0\) of one of them. So the arcs \(I_i\) with good \(i\) are contained in three arcs of length \(24c_0\). A path from \(\cA\cap\mathsf L\) to \(\Sigma_m\) starts in some \(\cA_i\). If \(i\) is good, it starts at a vertex that corresponds to a point of one of the three arcs. By \eqref{eq:a-decay} the probability of this is at most \(\frac{\delta_*}2\). If \(i\) is not good, the path leaves \(\chi^{-1}(B_{2c_0}(a_i))\), by \eqref{eq:a-gate}. The probability of this is at most \(\sum\theta_i<\mathsf n\delta_1<\frac{\delta_*}2\), where the sum is over the indices that are not good. So the probability of a path from \(\cA\cap\mathsf L\) to \(\Sigma_m\) is less than \(\delta_*\), a contradiction.

\emph{Step 3: four sets in the annulus.} Fix such \(i\) and \(j\). Let \(b_2\) and \(b_4\) be the points of \(|z|=1\) at distance \(5c_0\) from \(a_i\) on the two sides of \(a_i\), such that \(b_4,a_i,b_2,a_j\) is the cyclic order. In the case (P3) let \(b_2\) be the one that lies between \(a_i\) and \(a_j\) in the arc \(\chi(\mathsf L)\). Then all four points lie in \(\chi(\mathsf L)\), and so does the part of the circle from \(b_4\) to \(b_2\) that contains \(a_i\). We choose the names of the two dual petals \(\Pb_2,\Pb_4\) such that \(J_4,J_1,J_2,J_3\) have the same cyclic order as \(b_4,a_i,b_2,a_j\). We use the following closed sets in \(\overline\An\), see Figure~\ref{fig:a-tubes}.
\begin{itemize}
\item \(V_2\) is a quad. One end is the arc of length \(c_0\) of \(|z|=1\) with midpoint \(b_2\), the other end lies in the middle third of \(J_2\). \(V_4\) is defined in the same way with \(b_4\) and \(J_4\).
\item \(V_1=\overline{B_{3c_0}(a_i)}\cup\mathsf Q_+\cup\mathsf Q_-\). To define the quads \(\mathsf Q_\pm\) let \(\ell_+\) and \(\ell_-\) be the left and the right half of the arc \(\{z\in\overline\An:|z-a_i|=2c_0\}\), as seen from \(a_i\). The quad \(\mathsf Q_-\) starts at the middle third of \(J_1\), its first end. It enters \(B_{2c_0}(a_i)\) through \(\ell_-\), at a distance at least \(cc_0\) from \(\ell_+\) and from \(|z|=1\). Then it follows the half annulus \(\{\frac54c_0\le|z-a_i|\le\frac74c_0\}\) from right to left up to the left one of the two arcs in which this half annulus meets \(|z|=1\). This arc is its second end. So \(\mathsf Q_-\) meets \(\{|z-a_i|=2c_0\}\) only in \(\ell_-\). \(\mathsf Q_+\) is defined in the same way with left and right exchanged.
\item \(V_3\) is defined like \(V_1\), with \(a_j\) and \(J_3\).
\end{itemize}
The arcs of \(|z|=1\) that belong to the four sets are disjoint, since \(3c_0<5c_0-\frac{c_0}2\) and \(5c_0+\frac{c_0}2<10c_0-3c_0\), and they have the same cyclic order as the arcs \(J_4,J_1,J_2,J_3\). So \(V_1,\dots,V_4\) can be chosen disjoint. \emph{The quads \(V_2,V_4,\mathsf Q_\pm\) and those for \(V_3\) can be chosen of type \((L,1)\) with a number \(L\) that depends on \(c_0\) only.} Indeed, by (U1) and (U2) the data \(s,J_1,\dots,J_4,a_i,a_j\) vary in a compact set. If the sets are chosen for one datum, then for all data close to it one can take the images of these sets under a diffeomorphism of the closed annuli that is \(C^1\)-close to the identity, takes one datum to the other one and is a rotation near \(a_i\) and near \(a_j\). This changes \(L\) by a factor at most two. So finitely many choices are enough. Let \(m\ge C(\delta)\) be so large that \(\epsilon_m\le\epsilon_0(L)\), \(\epsilon_m\le\epsilon_0(L_0)c_0\) and \(L^2\epsilon_m\le\frac1{100}\min(c_0,c_*)\), where also \(L\ge1/c_*\). So the end of a path that lies near the middle third of an arc \(J_l\) corresponds to a point of \(J_l\).

For \(1\le l\le4\) let \(G_l\) be the set of the bonds of \(\Rs\) whose open segments have their image in \(V_l\). These sets are disjoint. Reveal first the bonds of \(\Rs\) outside of \(G_1\cup\dots\cup G_4\), then those in \(G_2\), \(G_4\), \(G_1\), \(G_3\), in this order. In each \(G_l\) we give a lower bound \(c(\delta)\) for the conditional probability of an event, given everything that has been revealed before. The product of the four bounds is the lower bound in the lemma.

\emph{Step 4: dual paths in \(\omega\).} For \(l=2,4\) the event is that in \(\omega\) a dual path of dual bonds of \(G_l\) joins the two ends of \(V_l\). By Proposition~\ref{prop:a-quad} its conditional probability is at least \(c(L)\).

\emph{Step 5: open paths in \(\omega'\).} The event for \(V_1\) is that in \(\omega'\) an open path of bonds in \(G_1\) joins \(\cA_i\) to \(\Pb_1\). Let \(\phi_1\) be the law of the bonds of \(G_1\) with the condition in which the vertices of \(\cA\) are one class, the vertices of \(\Pb_1\) are one class, and all others are single. The conditional law of \(\omega'\) in \(G_1\) dominates \(\phi_1\), by \inp{F2}, since \(\cA\) is one class in \(\zeta'\) and the vertices of \(\Pb_1\) are joined in \(\omega\le\omega'\).

\emph{Step 5a: \(\phi_1[\mathcal X_i]\ge c\,\delta_1\).} The event \(\mathcal X_i\) depends only on the bonds of \(\Rs\) that have a point in \(\chi^{-1}(B_{2c_0}(a_i))\). Their images lie in \(B_{2c_0+\epsilon_m}(a_i)\), so they are in \(G_1\). Consider the law \(\phi_{\mathsf F}^{\zeta'}\), and let \(\mathcal D\) be the event that a dual path joins the two ends of the half annulus \(\{\frac94c_0\le|z-a_i|\le\frac{11}4c_0\}\) of the kind \inp{q1}. Given all bonds that are not in the preimage of this half annulus, it has probability at least \(c(L_0)\). So \(\phi_{\mathsf F}^{\zeta'}[\mathcal X_i\cap\mathcal D]\ge c\,\theta_i\ge c\,\delta_1\). If \(\mathcal D\) occurs, there is an outermost such dual path \(\mathsf d\), that is, the one for which the part of \(\Rs\) on the side of \(a_i\) is largest. It is found by revealing the bonds that it crosses and the bonds on its outer side. Let \(G_{\mathsf d}\subset G_1\) be the set of the bonds on its inner side. All bonds that join a vertex on the inner side to one on the outer side are crossed by \(\mathsf d\) and closed. The vertices of \(\partial\mathsf F\) at bonds of \(G_{\mathsf d}\) are not on primal petals, by the last remark in Step 1. So given \(\mathsf d\) and the revealed bonds, the law in \(G_{\mathsf d}\) has the condition in which the vertices of \(\cA\) are one class and all others are single. This law is dominated by the law of the bonds in \(G_{\mathsf d}\) under \(\phi_1\). Hence \(\phi_{\mathsf F}^{\zeta'}[\mathcal X_i\mid\mathsf d]\le\phi_1[\mathcal X_i]\), and the mean over \(\mathsf d\) gives \(\phi_1[\mathcal X_i]\ge\phi_{\mathsf F}^{\zeta'}[\mathcal X_i\cap\mathcal D]\ge c\,\delta_1\).

\emph{Step 5b: the leftmost path.} An open path from \(\cA_i\) that leaves \(\chi^{-1}(B_{2c_0}(a_i))\) does so for the first time at a point whose image is on \(\ell_+\) or on \(\ell_-\). Let \(\mathcal X_i^\pm\) be the event that there is such a path for \(\ell_\pm\). One of the two has \(\phi_1\)-probability at least \(\frac c2\delta_1\). We suppose that it is \(\mathcal X_i^+\). In the other case exchange left and right below. So in \(\omega'\) the event \(\mathcal X_i^+\) has conditional probability at least \(\frac c2\delta_1\).

Let \(B=B_{2c_0}(a_i)\). Let \(\gamma\) be a simple path of the kind in \(\mathcal X_i^+\), with the first vertex \(z_0\in\cA_i\), up to the point where it leaves \(\chi^{-1}(B)\). Let \(\hat\gamma\) be the image of this path and of the segment from \(z_0\) to the boundary of \(K\) that was chosen in Step 1. This is a crosscut of the Jordan domain \(B\) from \(\hat z_0\in I_i\) to a point of \(\ell_+\). Let \(B_{\mathrm l}(\gamma)\) be the component of \(B\setminus\hat\gamma\) whose boundary contains the left end of \(\ell_+\) on \(|z|=1\). The boundary of \(B_{\mathrm l}(\gamma)\) consists of \(\hat\gamma\), of a part of \(\ell_+\), and of the arc of \(|z|=1\) from the left end of \(\ell_+\) to \(\hat z_0\). If \(\mathcal X_i^+\) occurs, there is a leftmost open path of this kind, that is, one for which \(B_{\mathrm l}(\gamma)\) is contained in the corresponding set of all others. We call it \(\gamma\) from now on. Let \(\mathcal R(\gamma)\) be the set of the bonds that belong to \(\gamma\) or have a point with image in \(B_{\mathrm l}(\gamma)\). For a given path the event that it is the leftmost one depends on the bonds in this set only. So \(\gamma\) can be found by an exploration that reveals exactly the bonds in \(\mathcal R(\gamma)\).

\emph{Step 5c: from \(\Pb_1\) to the leftmost path.} Let \(\mathsf Q=\mathsf Q_-\), and let \(Q\) be the set of the bonds in \(\chi^{-1}(\mathsf Q)\). So \(Q\subset G_1\). Let \(\Psi\) be the map for \(\mathsf Q\), and \(a=L\epsilon_m\). Let \(S\) be the set of the boundary vertices of \(\Rs\) that belong to a bond of \(Q\) with image in \(\Psi([0,1]\times(0,a])\), and \(T\) the set of those that belong to a bond of \(Q\) with image in \(\Psi([0,1]\times[1-a,1))\). By Proposition~\ref{prop:a-quad}, applied with all bonds outside \(Q\) closed, an open path in \(Q\) joins \(S\) to \(T\) with \(\phi_Q^0\)-probability at least \(c(L)\). We use:
\begin{itemize}
\item \emph{\(S\subset\Pb_1\).} The first end of \(\mathsf Q\) lies in the middle third of \(J_1\). So a bond of \(Q\) with image in \(\Psi([0,1]\times(0,a])\) and with an end \(v\in S\) leads to a boundary point of \(\Rs\) that corresponds to a point of \(J_1\), directly if \(v\notin\Rs\), and through the small disc about \(v\) if \(v\in\Rs\). The second case is impossible, since small discs belong to dual petals only. So \(v\) is on \(\Pb_1\).
\item \emph{The vertices of \(\partial\mathsf F\) at bonds with a point in \(\chi^{-1}(B_{3c_0}(a_i))\) are not on primal petals}, so they lie in \(\Rs\). This is the last remark in Step 1. In particular \(T\subset\Rs\). Each \(v\in T\) corresponds to points of \(|z|=1\) at distance at most \(\frac{c_0}{10}\) from the second end of \(\mathsf Q\), so on the left side of \(a_i\) and at distance larger than \(c_0\) from \(a_i\). These points are on the boundary of \(B_{\mathrm l}(\gamma)\) and different from \(\hat z_0\).
\end{itemize}
Let \(\Gamma\) be the set of the vertices of \(\gamma\) and \(U=Q\setminus\mathcal R(\gamma)\). First we note:
\begin{equation}\label{eq:a-left}
 \text{if }e\in Q\cap\mathcal R(\gamma)\text{ has an end }v\notin\Gamma,\text{ then }v\in\Rs\text{ and }\chi(v)\in B_{\mathrm l}(\gamma).
\end{equation}
Indeed, \(e\) does not belong to \(\gamma\). So its image has a point in \(B_{\mathrm l}(\gamma)\). The open segment of \(e\) meets neither the bonds of \(\gamma\) nor the segment at \(z_0\), so its image does not meet \(\hat\gamma\). It lies in \(\mathsf Q\), which does not meet \(\ell_+\). So it does not leave \(B_{\mathrm l}(\gamma)\), and it lies in \(B\). Hence \(v\in\Rs\), and \(\chi(v)\) is in \(B_{\mathrm l}(\gamma)\) too, since \(v\notin\Gamma\).

\emph{Condition \textup{(i)} of Lemma~\ref{lem:s-attach}.} Let \(v_0,v_1,\dots,v_N\) be the vertices of a path in \(Q\) with \(v_0\in S\) and \(v_N\in T\). We claim that there is a smallest index \(\nu\) such that \(v_\nu\in\Gamma\) or \([v_\nu,v_{\nu+1}]\in\mathcal R(\gamma)\), and that \(v_\nu\in\Gamma\). Suppose that there is no such index. Then \(v_N\in T\) is not in \(\Gamma\), and the segment from \(v_N\) to a boundary point of \(K\) as in Step 1 does not meet \(\gamma\) and the segment at \(z_0\). Its image does not meet \(\hat\gamma\) and ends at a boundary point of \(B_{\mathrm l}(\gamma)\) on \(|z|=1\) that is different from \(\hat z_0\). So \(\chi(v_N)\in B_{\mathrm l}(\gamma)\). Then the last bond of the path has a point with image in \(B_{\mathrm l}(\gamma)\), so it is in \(\mathcal R(\gamma)\), a contradiction. So there is a smallest index \(\nu\). Suppose that \(v_\nu\notin\Gamma\). Then \([v_\nu,v_{\nu+1}]\in\mathcal R(\gamma)\), and \(\chi(v_\nu)\in B_{\mathrm l}(\gamma)\) by \eqref{eq:a-left}. If \(\nu=0\), this is impossible, since \(v_0\notin\Rs\). If \(\nu\ge1\), the bond \([v_{\nu-1},v_\nu]\) has points with image in \(B_{\mathrm l}(\gamma)\), so it is in \(\mathcal R(\gamma)\), against the choice of \(\nu\). So \(v_\nu\in\Gamma\), and the bonds before \(v_\nu\) are in \(U\).

\emph{Condition \textup{(ii)}.} Let \(v\) belong to a bond \(e_1\in Q\setminus U=Q\cap\mathcal R(\gamma)\) and to a bond \(e_2\in U\). If \(v\notin\Gamma\), then \(\chi(v)\in B_{\mathrm l}(\gamma)\) by \eqref{eq:a-left}. So \(e_2\) has points with image in \(B_{\mathrm l}(\gamma)\), and \(e_2\in\mathcal R(\gamma)\), a contradiction.

So Lemma~\ref{lem:s-attach} applies, and given \(\gamma\) and all bonds outside \(U\), an open path in \(U\) joins \(S\subset\Pb_1\) to \(\gamma\) with conditional probability at least \(c(L)\) in \(\omega'\). Then \(\Pb_1\) is joined to \(z_0\in\cA_i\). So the event for \(V_1\) has conditional probability at least \(\frac c2\delta_1c(L)\ge c(\delta)\). The same proof applies to \(V_3\), with \(\cA_j\) and \(\Pb_3\).

\emph{Step 6: conclusion.} Suppose that the four events occur. In \(\omega'\) the petal \(\Pb_1\) is joined to a vertex of \(\cA_i\) and \(\Pb_3\) to one of \(\cA_j\), and \(\cA_i\) and \(\cA_j\) lie in one class of \(\zeta'\). So \(\Pb_1\) and \(\Pb_3\) are joined as claimed. In \(\omega\) the images of the two dual paths, without their end faces, are disjoint curves in \(\An\) that join \(|z|=s\) to \(|z|=1\). They end on \(|z|=s\) in \(J_2\) and in \(J_4\), and on \(|z|=1\) within distance \(c_0\) of \(b_2\) and of \(b_4\). So they divide \(\An\) into two parts. The part with \(J_1\) on its boundary contains on \(|z|=1\) only points between \(b_4\) and \(b_2\) on the side of \(a_i\), up to distance \(c_0\). These points belong to \(\chi(\mathsf L)\). So the vertices of \(\partial\mathsf F\) that correspond to them, or whose image lies in this part close to them, are single in \(\zeta\). An open path of \(\omega\) in \(\Rs\) that starts on \(\Pb_1\) does not cross the dual paths. So it stays in this part, it cannot use a wiring of \(\zeta\), and it does not reach \(\Pb_3\).
\end{proof}

\subsection{Boosting pairs on the last box}\label{ssec:a-continue}

\begin{lemma}\label{lem:a-continue}
Let \(c_2\) be the constant of Lemma~\ref{lem:a-corridors}. For \(\delta>0\) there are \(c(\delta),C(\delta)>0\) such that the following holds in the outward direction. Suppose that a procedure for \(\omega\le\omega'\) has led to a state \((\mathsf F,\zeta,\zeta')\) at scale \(m\ge C(\delta)\) that is promising with threshold \(\delta\), and that no bond of \(\mathsf F\) has been revealed. Let \(R\ge2m\), in the plane or with a far boundary on \(\Lambda_N\), \(N\ge K_1R\). The procedure can be continued up to a time \(\sigma\le\infty\) with the following property. If \(\sigma<\infty\), then the unrevealed bonds form a standard outer four-petal domain \(\Fout\) on \(\Lambda_R\), \(\omega\) induces on it the condition \(\xi\) in which \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are not wired, and the condition induced by \(\omega'\) is at least \(\xi^+\). Moreover
\begin{equation}\label{eq:a-reach}
 \PP[\sigma<\infty\mid\text{the past}]\ge c(\delta)\,c_2^{\log_4(R/m)} .
\end{equation}
\end{lemma}

\begin{proof}
First explore in \(\omega\) a double four-petal domain \((\Fin,\Fout)\) between \(\Lambda_{3R/4}\) and \(\Lambda_R\), with \(\eta'=\frac13\). Its existence depends on bonds of \(\Lambda_{5R/4}\setminus\Lambda_{R/2}\). They are in \(\mathsf F\), since \(\frac R2\ge m\), and they are present, since \(\frac54R\le N\). By Lemma~\ref{lem:s-double} it exists with conditional probability at least \(c\). If it does not exist, let \(\sigma=\infty\). If it exists, all vertices on \(P_i^{\mathrm{out}}\), \(i=1,3\), are joined by revealed open bonds of \(\omega\) to \(P_i^{\mathrm{in}}\), the dual petals \(P_i^{\mathrm{out}}\), \(i=2,4\), are joined to \(P_i^{\mathrm{in}}\) by dual bonds, and the vertices of \(\partial\Fout\) outside \(P_1^{\mathrm{out}}\cup P_3^{\mathrm{out}}\) are single for \(\omega\), by Lemma~\ref{lem:p-pockets}(d).

\emph{Case \textup{(P1)}.} Let \(P_1',P_3'\) be primal petals of \(\mathsf F\) that are not wired in \(\zeta\). In each of the two arcs of the boundary of \(|\mathsf F|\) between them choose a dual petal, \(P_2'\) and \(P_4'\). Reveal all bonds of \(\mathsf F\) that are not in \(\Fout\). Let \(\sigma\) be the end of this if the event \(\mathcal H\) of Lemma~\ref{lem:a-corridors} occurs in \(\omega\), for \(\mathsf F\) and \(\mathsf F'=\Fin\) on \(\Lambda_M\) with \(M=\frac34R\ge\frac32m\). Otherwise let \(\sigma=\infty\). Lemma~\ref{lem:a-corridors} gives \eqref{eq:a-reach}. Let \(\sigma<\infty\). The dual paths from \(P_2^{\mathrm{out}}\) through \(P_2^{\mathrm{in}}\) to \(P_2'\) and from \(P_4^{\mathrm{out}}\) through \(P_4^{\mathrm{in}}\) to \(P_4'\) separate \(P_1^{\mathrm{out}}\) from \(P_3^{\mathrm{out}}\) in \(\mathsf F\setminus\Fout\). By the last argument in the proof of Lemma~\ref{lem:a-corridors} the wirings of \(\zeta\) do not join them either. So \(\omega\) induces \(\xi\). In \(\omega'\ge\omega\) the petals \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are joined through \(P_1'\) and \(P_3'\), which are wired in \(\zeta'\).

\emph{Cases \textup{(P2)} and \textup{(P3)}, \(2m\le R<4m\).} Reveal all bonds that are neither in \(\Fin\) nor in \(\Fout\), and then the bonds of \(\Rs=|\mathsf F|\cap|\Fin|\) as in Lemma~\ref{lem:a-boost}, with \(\Fb=\Fin\) and \(M=\frac34R\). We have \(\frac32m\le M\le3m\) and \(\Fin\subset\Lambda_R\subset\Lambda_{4m}\), so this is the outward case of Section~\ref{ssec:a-annulus}. By Lemma~\ref{lem:p-pockets}(c) or Lemma~\ref{lem:a-pockets}(c) the vertices of \(P_1^{\mathrm{in}}\) are joined by revealed open bonds of \(\omega\), and so are those of \(P_3^{\mathrm{in}}\). Let \(\sigma\) be the end of this if the two events of Lemma~\ref{lem:a-boost} occur, and \(\sigma=\infty\) otherwise. This gives \eqref{eq:a-reach}, since \(R/m\) is bounded. Let \(\sigma<\infty\). In \(\omega'\) the petals \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are joined, through \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\). Suppose that they are joined in \(\omega\) outside \(\Fout\). Between \(\Fin\) and \(\Fout\) the dual connections of \(P_2^{\mathrm{in}}\) with \(P_2^{\mathrm{out}}\) and of \(P_4^{\mathrm{in}}\) with \(P_4^{\mathrm{out}}\) separate \(P_1^{\mathrm{out}}\cup P_1^{\mathrm{in}}\) from \(P_3^{\mathrm{out}}\cup P_3^{\mathrm{in}}\). At vertices on the dual petals of \(\Fin\) all bonds outside \(\Fin\) are closed in \(\omega\). So \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) would be joined by open bonds of \(\Rs\) and wirings of \(\zeta\), against Lemma~\ref{lem:a-boost}.

\emph{Cases \textup{(P2)} and \textup{(P3)}, \(R\ge4m\).} Explore in \(\omega\) in addition a double four-petal domain \((\Fb{}^{\mathrm{in}},\Fb{}^{\mathrm{out}})\) between \(\Lambda_{3m/2}\) and \(\Lambda_{7m/4}\), with \(\eta'=\frac16\) and petals \(\Pb{}_i^{\mathrm{in}}\), \(\Pb{}_i^{\mathrm{out}}\). It depends on bonds of \(\Lambda_{2m}\setminus\Lambda_{5m/4}\), and \(2m\le\frac R2\). So both double domains exist with conditional probability at least \(c\). Then reveal all bonds of \(\mathsf F\) that are neither in \(\Fb{}^{\mathrm{in}}\) nor in \(\Fout\). Among them are those in \(\Fb{}^{\mathrm{out}}\cap\Fin\). Apply Lemma~\ref{lem:a-corridors} to the outer domain \(\Fb{}^{\mathrm{out}}\) on \(\Lambda_{7m/4}\), with its standard condition, and to \(\Fin\) on \(\Lambda_{3R/4}\). This is possible, since \(\frac34R\ge3m\ge\frac54\cdot\frac74m\). We name the petals such that the numbers agree. So with conditional probability at least \(c\,c_2^{\log_4(R/m)}\) the petal \(\Pb{}_i^{\mathrm{out}}\) is joined to \(P_i^{\mathrm{in}}\) in \(\omega\) for \(1\le i\le4\), by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\). Finally reveal the bonds of \(\Rs=|\mathsf F|\cap|\Fb{}^{\mathrm{in}}|\) as in Lemma~\ref{lem:a-boost}, with \(\Fb=\Fb{}^{\mathrm{in}}\), \(M=\frac32m\) and \(\Fb{}^{\mathrm{in}}\subset\Lambda_{7m/4}\). Let \(\sigma\) be the end if all these events occur, and \(\sigma=\infty\) otherwise. The conclusion is the same as in the last case, where now \(\Pb{}_i^{\mathrm{in}}\) is joined to \(P_i^{\mathrm{out}}\) through \(\Pb{}_i^{\mathrm{out}}\) and \(P_i^{\mathrm{in}}\), for all four \(i\).
\end{proof}

\subsection{The estimate for the two starts}\label{ssec:a-starts}

Fix \(\epsilon=\frac{c_2}2\) and let \(\delta=\delta(\epsilon)\) be the number of Lemma~\ref{lem:a-notpromising}. So \(\delta\) depends on \(q\) only. Let \(r_*\) be larger than the constants \(C(\epsilon)\) and \(C(\delta)\) in Lemmas~\ref{lem:a-notpromising}, \ref{lem:a-boost} and~\ref{lem:a-continue}. We write \(\PP[T=\infty]\) for the probability under the procedure of Section~\ref{ssec:a-stages}, and \(\widehat\PP\) for that under another procedure.

\begin{lemma}\label{lem:a-starts}
Let \(r\ge r_*\), \(R\ge4r\), let the start be \textup{(a)} or \textup{(b)}, in the plane or with a far boundary on \(\Lambda_N\), \(N\ge K_1R\), and let \(\mathcal T\) be a test at \(\Lambda_R\) with constant \(c_t\). Let
\begin{equation*}
 \mathsf d=\phi_{\mathsf G}^{\xi'}[\mathcal T]-\phi_{\mathsf G}^{\xi}[\mathcal T],
\end{equation*}
where with a far boundary only the bonds of \(\mathsf G\cap\mathsf D\) are present and the fixed condition is imposed. There is a procedure \(\widehat\PP\) for \(\xi\) and \(\xi'\) with a time \(\tau\le\infty\) such that for \(\tau<\infty\) the unrevealed bonds form a standard outer four-petal domain on \(\Lambda_R\), \(\omega\) induces its standard condition, and the condition induced by \(\omega'\) is at least the one with the two primal petals wired in addition. Moreover
\begin{equation}\label{eq:a-three}
 \PP[T=\infty]\asymp\widehat\PP[\tau<\infty]\asymp\mathsf d,
\end{equation}
with constants that depend on \(q\) and \(c_t\) only. If \(R\le C_2r\), all three are at least \(c(q,c_t,C_2)>0\).
\end{lemma}

\begin{proof}
If \(T<\infty\), then \(\omega\) and \(\omega'\) induce the same partition of \(\partial\Lambda_R\). Reveal the bonds outside \(\Lambda_R\), with the same uniform variables. Then the two configurations agree there, and \(\mathcal T\) has the same value for both. So
\begin{equation}\label{eq:a-upper}
 \mathsf d\le\PP[T=\infty].
\end{equation}

\emph{First step.} We show that for \(-1\le j<k\)
\begin{equation}\label{eq:a-first}
 \mathsf d\ge c\,c_2^{k-j}\,\PP[h_j\text{ is promising}],\qquad c=c(q,c_t)>0 .
\end{equation}
Follow the procedure of Section~\ref{ssec:a-stages} up to the time \(h_j\). If \(h_j\) is promising, continue as in Lemma~\ref{lem:a-continue}. The scale is \(m=r\) for \(j=-1\) and \(m=2n_j\) for \(j\ge0\). In both cases \(R\ge2m\) and \(\frac Rm\le4^{k-j}\), because \(R<4^{k+1}r\), \(4n_j\le R\) and \(n_j\ge\frac12\,4^{j-k}R\). If \(\sigma<\infty\), then by \eqref{eq:a-test} and \inp{F2} the conditional probabilities of \(\mathcal T\) for \(\omega'\) and for \(\omega\) differ by at least \(c_t\). In all other cases the difference is nonnegative, since \(\mathcal T\) is increasing. So \eqref{eq:a-reach} gives \eqref{eq:a-first}. For \(j=-1\) the time \(h_j=0\) is always promising. If \(R\le C_2r\), then \(k\) is bounded, and we get the last claim of the lemma for \(\mathsf d\), and by \eqref{eq:a-upper} also for \(\PP[T=\infty]\).

\emph{Second step.} We show that there is \(\ell=\ell(q,c_t)\) with
\begin{equation}\label{eq:a-second}
 \PP\bigl[T=\infty,\ \text{no }h_i\text{ with }\max(-1,k-\ell)\le i<k\text{ is promising}\bigr]\le\tfrac12\,\PP[T=\infty].
\end{equation}
On this event let \(j\) be the largest index \(<k\) for which \(h_j\) is promising. It exists because \(h_{-1}\) is promising, and \(j\le k-\ell-1\). For \(j<i<k\) the time \(h_i\) is not promising and \(\tau_{i+1}<T\). By Lemma~\ref{lem:a-notpromising}, applied for \(i=k-1,k-2,\dots,j+1\), this has probability at most \(\epsilon^{k-1-j}\,\PP[h_j\text{ is promising}]\). With \eqref{eq:a-first} and \eqref{eq:a-upper} the left side of \eqref{eq:a-second} is at most
\begin{equation*}
 C\,\PP[T=\infty]\sum_{j\le k-\ell-1}\epsilon^{k-1-j}\,c_2^{-(k-j)}\le C'\,\PP[T=\infty]\sum_{i\ge\ell}2^{-i}.
\end{equation*}
This gives \eqref{eq:a-second} for large \(\ell\).

\emph{Third step.} Let \(\widehat\PP\) follow the procedure of Section~\ref{ssec:a-stages} up to the first promising time \(h_i\) with \(\max(-1,k-\ell)\le i<k\), and then continue as in Lemma~\ref{lem:a-continue}, with \(\tau=\sigma\). If there is no such time, let \(\tau=\infty\). By \eqref{eq:a-second} and \eqref{eq:a-reach} \(\widehat\PP[\tau<\infty]\ge\frac12\,\PP[T=\infty]\,c\,c_2^\ell\). As in the first step \(\mathsf d\ge c_t\,\widehat\PP[\tau<\infty]\). With \eqref{eq:a-upper} this proves \eqref{eq:a-three}.
\end{proof}

\subsection{From outside to inside, also with a hole}\label{ssec:a-inner}

\paragraph{Setting.} Let \(r\ge r_*\) and \(R\ge4r\). The bonds outside \(\Lambda_r\) will be revealed, from outside to inside. The graph is the plane, or the plane with a hole \(\mathsf H\) on \(\Lambda_\varrho\), where \(K_1\varrho\le r\). In the second case the bonds that are not in \(\mathsf H\) are missing, and the vertices of \(\partial\mathsf H\) have the fixed condition \(\xi\) of \(\mathsf H\). All missing bonds are bonds of \(\Lambda_\varrho\), and \(\partial\mathsf H\subset\Lambda_\varrho\). The conditions \((\xi,\xi')\) are now imposed at the outer boundary:
\begin{enumerate}
\item[\inp{a}] \(\mathsf G\) is the set of the bonds of \(\Lambda_R\), \(\xi\) is the free and \(\xi'\) the wired condition on \(\partial\Lambda_R\). Let \(\mathsf W=\partial\Lambda_R\).
\item[\inp{b}] \(\mathsf G\) is a standard inner four-petal domain on \(\Lambda_R\), \(\xi\) is its standard condition and \(\xi'=\xi^+\). Let \(\mathsf W\) be the set of the vertices on the two primal petals.
\end{enumerate}
The vertices of \(\partial\mathsf G\setminus\mathsf W\) are single in \(\xi\) and \(\xi'\), \(\mathsf W\) is one class in \(\xi'\), and \(\xi\) is induced by a configuration of finitely many bonds outside \(\mathsf G\).

\emph{Convention.} The missing bonds are counted as elements of \(\mathsf G\) and of every set of unrevealed bonds. They are never revealed. So \(\mathsf F_t\), the set of the unrevealed bonds of \(\mathsf G\), contains them, their tiles belong to the region \(|\mathsf F_t|\), and the vertices of \(\partial\mathsf H\) are not in \(\partial\mathsf F_t\). A law \(\phi_{\mathsf F}^\zeta\) with \(\mathsf F\supset\Lambda_r\) is the law of the present bonds of \(\mathsf F\) with the condition \(\zeta\) on \(\partial\mathsf F\) and the fixed condition on \(\partial\mathsf H\). Revealed bonds lie outside \(\Lambda_r\), so they have no end in \(\Lambda_\varrho\). Hence revealed bonds and the condition on \(\partial\mathsf G\) induce a partition of \(\partial\mathsf F_t\) only, and the conditional law of the present bonds in \(\mathsf F_t\) is \(\phi_{\mathsf F_t}^\zeta\), where \(\zeta\) is this partition.

\paragraph{Rule.} Let \(\omega\le\omega'\) be the configurations for \(\xi\) and \(\xi'\), and let \(\cC_t\supset\mathsf W\) be the set of the vertices that are joined to \(\mathsf W\) by open bonds of \(\omega'\) that are revealed at time \(t\). Only bonds of \(\mathsf G\) outside \(\Lambda_r\) are revealed. Before the time \(T\) only bonds that have an end in \(\cC_t\) are revealed, with two exceptions.
\begin{enumerate}
\item[\inp{E1}] Suppose that only bonds outside a box \(\Lambda_n\), \(n\ge r\), are revealed, and that all bonds outside \(\Lambda_n\) that have an end in \(\cC_t\) are revealed. Call two unrevealed bonds neighbours if they have a common end that is not in \(\cC_t\), \emph{or if both are bonds of} \(\Lambda_n\). This divides the unrevealed bonds into classes, and all bonds of \(\Lambda_n\) lie in one class. In this situation all bonds of the other classes may be revealed. They are bonds outside \(\Lambda_n\) without an end in \(\cC_t\).
\item[\inp{E2}] In the first part of a stage, after some strands of \(\omega\) have been followed, the bonds in the pockets of Lemma~\ref{lem:a-pockets} are revealed.
\end{enumerate}
The second alternative in (E1) is new. In the outward direction the bonds outside \(\Lambda_n\) are in one class automatically. In the inward direction a bond between two vertices of \(\partial\Lambda_n\) can have both ends in \(\cC_t\), and without the second alternative it would form a class of its own.

\begin{lemma}\label{lem:a-Tin}
As long as the rule is followed, the following holds.
\begin{enumerate}
\item[\textup{(i)}] Every vertex of \(\partial\mathsf F_t\setminus\cC_t\) is single for \(\omega\) and for \(\omega'\), and all revealed bonds at it are closed in \(\omega'\). The vertices of \(\partial\mathsf F_t\cap\cC_t\) are one class for \(\omega'\). So the two induced conditions on \(\mathsf F_t\) are equal if and only if there are no vertices in \(\partial\mathsf F_t\cap\cC_t\) or they are one class for \(\omega\) too.
\item[\textup{(ii)}] Let \(T\) be the first time at which the two conditions are equal. From this time on let the bonds outside \(\Lambda_r\) be revealed in a fixed order. If \(T\) occurs, then \(\omega\) and \(\omega'\) agree on the present bonds of \(\mathsf F_T\), and they induce the same partition of \(\partial\Lambda_r\). If all bonds outside \(\Lambda_r\) that have an end in \(\cC_t\) are revealed and \(T\) has not occurred, let \(T=\infty\), and reveal the other bonds outside \(\Lambda_r\) in a fixed order. Then \(\omega\) and \(\omega'\) induce different partitions of \(\partial\Lambda_r\).
\end{enumerate}
Here the partition of \(\partial\Lambda_r\) is the one that is induced by the bonds of \(\mathsf G\) outside \(\Lambda_r\) and by \(\xi\), respectively \(\xi'\).
\end{lemma}

\begin{proof}
(i) Let \(y\in\partial\mathsf F_t\setminus\cC_t\), let \(e\) be a revealed bond at \(y\) and \(e'\in\mathsf F_t\) a bond at \(y\). If \(e\) was revealed at a time \(s\le t\) without use of an exception, its other end was in \(\cC_s\), and \(e\) is closed in \(\omega'\), because \(y\notin\cC_t\). If \(e\) was revealed by (E1) at a time \(s\), then \(y\notin\cC_s\), so \(e\) and \(e'\) were neighbours and \(e'\) would have been revealed too. The same holds for (E2), where two bonds are neighbours if they have a common end outside \(\cX\), or if both are bonds of \(\Lambda_m\), and \(\cX\subset\cC_s\), as we shall see. So all revealed bonds at \(y\) are closed in \(\omega'\) and in \(\omega\). As \(y\notin\mathsf W\), it is single in \(\xi\) and \(\xi'\) if it lies on \(\partial\mathsf G\). The other claims follow as in Lemma~\ref{lem:a-T}.

(ii) If the two partitions of \(\partial\mathsf F_T\) are equal, then \(\omega\) and \(\omega'\) have the same conditional law \(\phi_{\mathsf F_T}^\zeta\) of the present bonds in \(\mathsf F_T\), because the fixed condition is the same for both. With the same uniform variables they agree there. The partition of \(\partial\Lambda_r\) is a function of the condition on \(\partial\mathsf F_T\) and of the bonds of \(\mathsf F_T\) outside \(\Lambda_r\). Now let \(T=\infty\), and consider the time at which all bonds outside \(\Lambda_r\) with an end in \(\cC_t\) are revealed. A vertex of \(\partial\mathsf F_t\cap\cC_t\) belongs to an unrevealed bond, which is then a bond of \(\Lambda_r\), and to a bond that is not in \(\mathsf F_t\). So it lies on \(\partial\Lambda_r\). These vertices are one class for \(\omega'\) and not for \(\omega\). The bonds that are revealed later have no end in \(\cC_t\) and do not change this.
\end{proof}

\paragraph{Scales and stage 0.} Let \(k\ge1\) be the integer with \(4^kr\le R<4^{k+1}r\), and \(n_j=4^{k-j}r\) for \(0\le j\le k\). Then \(\frac R4<n_0\le R\), \(n_k=r\) and \(n_j=4n_{j+1}\). In stage 0 reveal bonds of \(\mathsf G\) outside \(\Lambda_{n_0}\) that have an end in \(\cC_t\) as long as there are any, and then use (E1) with \(n=n_0\). Let \(\tau_0\) be the end of this stage.

\paragraph{Stage \(j+1\), \(0\le j<k\).} It takes place if \(T>\tau_j\). At time \(\tau_j\) only bonds outside \(\Lambda_{n_j}\) are revealed, all those with an end in \(\cC_{\tau_j}\) are revealed, and \(\mathsf F_{\tau_j}\) is one class in the sense of (E1). Let \(X_0=\partial\mathsf F_{\tau_j}\cap\cC_{\tau_j}\). As in the proof of Lemma~\ref{lem:a-Tin}(ii), \(X_0\subset\partial\Lambda_{n_j}\), and \(X_0\) has at least two elements, since \(T\) has not occurred.

\emph{The complement at time \(\tau_j\).} Let \(|\mathsf F_{\tau_j}|\) be the region of \(\mathsf F_{\tau_j}\) relative to \(X_0\), and \(\mathsf K_j\) its complement on the sphere. The region is connected. Indeed the region of the bonds of \(\Lambda_{n_j}\) is connected, as in the proof of Lemma~\ref{lem:a-pockets}(a), and two unrevealed bonds with a common end \(y\notin\cC_{\tau_j}\) are connected at \(y\). The tiles of the missing bonds belong to the region. \emph{\(\mathsf K_j\) is connected too.} Let \(\mathsf V\) consist of \(\infty\), of the tiles of all bonds that are not in \(\mathsf G\) and of the tiles of all revealed bonds with an end in \(\cC_{\tau_j}\), without the small discs about the vertices of \(\partial\mathsf F_{\tau_j}\setminus X_0\). No vertex of \(\mathsf W\) is among these vertices. In the case (a) the tiles that are not in \(\mathsf G\) are those of the bonds outside \(\Lambda_R\). Together with \(\infty\) they form a connected set, and no disc is removed from it. In the case (b) the union of these tiles, without the discs about the vertices on the dual petals, is connected by Lemma~\ref{lem:a-pockets}(a). The open bonds of \(\omega'\) between vertices of \(\cC_{\tau_j}\) join these vertices to \(\mathsf W\), and their tiles are in \(\mathsf V\). So \(\mathsf V\) is connected, and it does not meet \(|\mathsf F_{\tau_j}|\). Let \(\mathsf Z\) be a component of \(\mathsf K_j\). On its boundary lies a part of a side \([x,f]\) between a tile of \(\mathsf F_{\tau_j}\) and a tile \(t'\) that is not in \(\mathsf F_{\tau_j}\). If \(x\in X_0\), then \(x\in\mathsf Z\cap\mathsf V\). If \(x\notin X_0\), then \(x\notin\cC_{\tau_j}\), and by the proof of Lemma~\ref{lem:a-Tin}(i) the bond of \(t'\) is revealed and has its other end in \(\cC_{\tau_j}\), or it is not in \(\mathsf G\). So \(t'\) belongs to \(\mathsf V\) up to small discs, and it meets \(\mathsf Z\). Hence every component of \(\mathsf K_j\) contains \(\mathsf V\), and there is only one.

\emph{First part.} Put \(m=\frac12n_j=2n_{j+1}\). So \(m\ge2r\). We apply Lemma~\ref{lem:a-pockets} to \(\omega\) with \(\Lambda_m\), \(\mathsf F_0=\mathsf F_{\tau_j}\), \(X_0\) and \(\mathsf K=\mathsf K_j\). Here \(\omega\) is extended to the bonds outside \(\mathsf G\) by the configuration that induces \(\xi\). The lemma uses \(\omega\) only outside \(\Lambda_m\), so the missing bonds play no role. (Y1) was just shown, and (Y2) is Lemma~\ref{lem:a-Tin}(i). Follow the strands of \(\omega\) that start next to the vertices of \(X_0\), outside \(\Lambda_m\). The visited open bonds of \(\omega\) are open in \(\omega'\) and join the vertices of \(\cX\) to \(X_0\). So \(\cX\subset\cC_t\), and the rule is observed. Then reveal the bonds in all pockets, (E2). Let \(h_j\) be the time after this, and \(h_j=\infty\) if \(T\) has occurred by then. Let \(\mathsf F=\mathsf F_{h_j}\). This is the class called \(\mathsf F\) in Lemma~\ref{lem:a-pockets}. It contains the bonds of \(\Lambda_m\).

\emph{The conditions on \(\mathsf F\).} By Lemma~\ref{lem:a-pockets}(d) every vertex of \(\partial\mathsf F\setminus\cX\) is single for \(\omega\).
\begin{itemize}
\item \emph{No strand reaches the boundary of \(\mathsf L_m\).} Then the boundary of \(|\mathsf F|\) has one colour, by (b). If it were primal, then all vertices of \(\partial\mathsf F\) would lie in \(\cX\), they would be one class for \(\omega\) by (c), and \(T\) would have occurred. So it is dual, no vertex of \(\partial\mathsf F\) is in \(\cX\), and \(\omega\) induces the free condition on \(\partial\mathsf F\).
\item \emph{Some strands reach it.} Then \(\mathsf F\) is an inner flower domain on \(\Lambda_m\), whose petals are the pieces of the boundary between the ends of the crossing strands. By (c) and (d) \(\omega\) induces a coherent condition on it.
\end{itemize}
Let \(\cA=(\cC_{h_j}\cap\partial\mathsf F)\setminus\cX\). By Lemma~\ref{lem:a-Tin}(i) \(\omega'\) induces on \(\mathsf F\) the condition in which \(\cA\) and all primal petals form one class and all other vertices are single.

\emph{The region.} Let \(|\mathsf F|\) be the region relative to \(\cX\) and \(K\) its complement on the sphere. Both are connected by Lemma~\ref{lem:a-pockets}(a). As \(|\mathsf F|\supset\mathsf L_m\supset\{|x|_\infty<m\}\), all points of \(K\) satisfy \(|x|_\infty\ge m\). And \(K\) contains the vertices of \(X_0\subset\partial\Lambda_{2m}\). So \eqref{eq:a-Kin} holds, and at time \(h_j<\infty\) we have a state at scale \(m=\frac12n_j\) in the sense of Section~\ref{ssec:a-promising}. The starts are states at scale \(R\), since the complement of \(|\mathsf G|\) is connected, does not meet \(\{|x|_\infty<R\}\) and contains points with \(|x|_\infty\le R+1\).

\emph{Second part.} Let \(\mathsf C\) be the set of the vertices that can be reached from \(\cA\) by paths of open bonds of \(\omega'\) in \(\mathsf F\) outside \(\Lambda_{n_{j+1}}\), without use of wirings and without inner vertices on primal petals, with \(\cA\subset\mathsf C\). Reveal first \(\mathsf C\) and all bonds outside \(\Lambda_{n_{j+1}}\) at those vertices of \(\mathsf C\) that are not on primal petals. Then reveal bonds outside \(\Lambda_{n_{j+1}}\) that have an end in \(\cC_t\) as long as there are any, and then use (E1) with \(n=n_{j+1}\). The end of this part is \(\tau_{j+1}\), and \(\tau_{j+1}=\infty\) if \(T\) occurs before.

So \(\{T=\infty\}=\{\tau_k<T\}\) is the event that \(\omega\) and \(\omega'\) induce different partitions of \(\partial\Lambda_r\).

\paragraph{Promising times.} Promising states are defined in Section~\ref{ssec:a-promising}, with \(\Sigma_m=\partial\Lambda_{4m/5}\). The time \(h_j\) is promising if \(h_j<\infty\) and the state at time \(h_j\) is promising, and \(h_{-1}=0\). For small \(\delta\) the time \(h_{-1}\) is promising, by (P1) for the start (b) and by (P2) and the crossing of a rectangle from \(\partial\Lambda_R\) to \(\partial\Lambda_{4R/5}\) for the start (a).

\begin{lemma}\label{lem:a-notpromisingin}
For every \(\epsilon>0\) there are \(\delta>0\) and \(C(\epsilon)\) such that for \(r\ge C(\epsilon)\) and \(0\le j<k\), on \(\{\tau_j<T\}\),
\begin{equation*}
 \PP\bigl[h_j\text{ is not promising and }\tau_{j+1}<T\bigm|\text{bonds revealed at time }\tau_j\bigr]\le\epsilon .
\end{equation*}
\end{lemma}

\begin{proof}
Let \(m=\frac12n_j\). If \(\tau_{j+1}<T\), then \(h_j<\infty\). First consider the event that \(\mathsf F=\mathsf F_{h_j}\) is a flower domain that is not \(\delta\)-well-separated. Let \(\mathsf F^*\) be the inner flower domain that is explored in \(\omega\) from \(\Lambda_{2m}\) to \(\Lambda_m\). If a strand that starts next to \(X_0\) reaches the boundary of \(\mathsf L_m\), its part after the last visit to the outside of \(\Lambda_{2m}\) is one of the strands that are followed for \(\mathsf F^*\). So \(\mathsf F^*\) exists, the ends of the petals of \(\mathsf F\) are among those of \(\mathsf F^*\), and \(\mathsf F^*\) is not \(\delta\)-well-separated. The law of \(\omega\) is a conditional law of the critical measure, given bonds outside \(\Lambda_R\) and, if there is a hole, a configuration of bonds of \(\Lambda_\varrho\). We have \(\varrho\le r/K_1\le m/(32K_0)\). So by Lemma~\ref{lem:a-separated}(ii), with \(n=m\) and applied given the revealed bonds, which lie outside \(\Lambda_{2m}\), the event has conditional probability at most \(\frac\epsilon2\), if \(\delta\) is small.

In the other cases \(h_j\) is not promising only if the primal petals of \(\mathsf F\), if there are any, are all wired in the condition of \(\omega\), and \(\phi_{\mathsf F}^{\zeta'}[\cA\reach\Sigma_m]<\delta\). The vertices of \(\cA\) are not in \(\Lambda_{4m/5}\), and \(\frac45m\ge\frac m2=n_{j+1}\). So with conditional probability at least \(1-\delta\) the set \(\mathsf C\) of the second part does not meet \(\Lambda_{4m/5}\), and then all bonds at its vertices are outside \(\Lambda_{n_{j+1}}\). Consider the time \(t\) at which \(\mathsf C\) and all bonds at its vertices outside the primal petals are revealed. As in the proof of Lemma~\ref{lem:a-notpromising}, \(\cC_t=\cC_{h_j}\cup\mathsf C\), and all vertices of \(\partial\mathsf F_t\cap\cC_t\) lie on primal petals of \(\mathsf F\). There are none, or they are one class for \(\omega\), and \(T\) has occurred by Lemma~\ref{lem:a-Tin}. So the probability in question is at most \(\delta\le\frac\epsilon2\) in these cases.
\end{proof}

\paragraph{From a promising time to a boosting pair.} Lemma~\ref{lem:a-boost} was stated and proved for both directions. The next lemma is the inner form of Lemma~\ref{lem:a-continue}. The numbers are different, so we give the proof.

\begin{lemma}\label{lem:a-continuein}
For \(\delta>0\) there are \(c(\delta),C(\delta)>0\) such that the following holds for \(r\ge C(\delta)\). Suppose that a procedure for \(\omega\le\omega'\) has led to a state \((\mathsf F,\zeta,\zeta')\) of the inward direction at scale \(m\ge2r\) that is promising with threshold \(\delta\), and that no bond of \(\mathsf F\) has been revealed. The procedure can be continued up to a time \(\sigma\le\infty\) with the following property. If \(\sigma<\infty\), then the unrevealed bonds, with the missing ones, form a standard inner four-petal domain \(\Fin\) on \(\Lambda_r\), \(\omega\) induces on it the condition \(\xi\) in which \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are not wired, and the condition induced by \(\omega'\) is at least \(\xi^+\). Moreover
\begin{equation}\label{eq:a-reachin}
 \PP[\sigma<\infty\mid\text{the past}]\ge c(\delta)\,c_2^{\log_4(m/r)} .
\end{equation}
\end{lemma}

\begin{proof}
First explore in \(\omega\) a double four-petal domain \((\Fin,\Fout)\) between \(\Lambda_r\) and \(\Lambda_{4r/3}\), with \(\eta'=\frac13\). Its existence depends on bonds of \(\Lambda_{5r/3}\setminus\Lambda_{2r/3}\). They are in \(\mathsf F\), since \(\frac53r\le m\), and they are present, since \(\varrho\le r/K_1<\frac23r\). By Lemma~\ref{lem:s-double} it exists with conditional probability at least \(c\). If it does not exist, let \(\sigma=\infty\). If it exists, \(P_i^{\mathrm{in}}\) is joined to \(P_i^{\mathrm{out}}\) in \(\omega\), by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\), and the vertices of \(\partial\Fin\) outside \(P_1^{\mathrm{in}}\cup P_3^{\mathrm{in}}\) are single for \(\omega\), by Lemma~\ref{lem:a-pockets}(d).

\emph{Case \textup{(P1)}.} \(\mathsf F\) is a \(\delta\)-well-separated inner flower domain on \(\Lambda_m\). Choose two primal petals \(P_1,P_3\) of \(\mathsf F\) that are not wired in \(\zeta\), and dual petals \(P_2,P_4\) in the two arcs between them. Reveal all bonds of \(\mathsf F\) that are not in \(\Fin\). Use the second form of Lemma~\ref{lem:a-corridors} for the \(\frac12\)-well-separated outer domain \(\Fout\) on \(\Lambda_{4r/3}\) and the inner domain \(\mathsf F\) on \(\Lambda_m\). The ratio is \(m/(\frac43r)\ge\frac32\). Let \(\sigma\) be the end if the event \(\mathcal H\) occurs in \(\omega\), and \(\sigma=\infty\) otherwise. This gives \eqref{eq:a-reachin}. Let \(\sigma<\infty\). By the last claim of Lemma~\ref{lem:a-corridors} \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are not joined in \(\omega\) by open bonds of \(\mathsf F\cap\Fout\) and the wirings of \(\zeta\). Between \(\Fin\) and \(\Fout\) the dual connections of \(P_i^{\mathrm{in}}\) with \(P_i^{\mathrm{out}}\), \(i=2,4\), separate \(P_1^{\mathrm{in}}\cup P_1^{\mathrm{out}}\) from \(P_3^{\mathrm{in}}\cup P_3^{\mathrm{out}}\), and one can enter \(\Fout\) by open bonds of \(\omega\) only on its primal petals. So \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are not joined in \(\omega\) outside \(\Fin\). In \(\omega'\) they are joined through \(P_1\) and \(P_3\), which are wired in \(\zeta'\).

\emph{Cases \textup{(P2)} and \textup{(P3)}, \(2r\le m<4r\).} Reveal all bonds that are neither in \(\Fin\) nor in \(\Fout\), and then the bonds of \(\Rs=|\mathsf F|\cap|\Fout|\) as in Lemma~\ref{lem:a-boost}, with \(\Fb=\Fout\) and \(M=\frac43r\). We have \(\frac m3<M\le\frac{2m}3\), and \(\Fout\) contains no bond of \(\Lambda_r\), where \(r>\frac m4\). So the complement of \(|\Fout|\) contains \([-\frac m5,\frac m5]^2\), and this is the inward case of Section~\ref{ssec:a-annulus}. The petals \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are joined to \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\). If the two events of Lemma~\ref{lem:a-boost} occur, let \(\sigma\) be the end, and otherwise \(\sigma=\infty\). As \(m/r\) is bounded, \eqref{eq:a-reachin} holds. If \(\sigma<\infty\), then \(P_1^{\mathrm{in}}\) and \(P_3^{\mathrm{in}}\) are joined in \(\omega'\) and, by the same argument as in the case (P1), not in \(\omega\).

\emph{Cases \textup{(P2)} and \textup{(P3)}, \(m\ge4r\).} Explore in \(\omega\) in addition a double four-petal domain \((\Fb{}^{\mathrm{in}},\Fb{}^{\mathrm{out}})\) between \(\Lambda_{4m/7}\) and \(\Lambda_{2m/3}\), with \(\eta'=\frac16\) and petals \(\Pb{}_i^{\mathrm{in}}\), \(\Pb{}_i^{\mathrm{out}}\). It depends on bonds of \(\Lambda_{16m/21}\setminus\Lambda_{10m/21}\). We have \(\frac{10}{21}m\ge\frac{40}{21}r>\frac53r\) and \(\frac{16}{21}m<m\). So the two double domains use disjoint sets of bonds of \(\mathsf F\), and both exist with conditional probability at least \(c\). Reveal all bonds of \(\mathsf F\) that are neither in \(\Fin\) nor in \(\Fb{}^{\mathrm{out}}\). Among them are those in \(\Fout\cap\Fb{}^{\mathrm{in}}\). Apply Lemma~\ref{lem:a-corridors} to the outer domain \(\Fout\) on \(\Lambda_{4r/3}\) and the inner domain \(\Fb{}^{\mathrm{in}}\) on \(\Lambda_{4m/7}\). The ratio is \(\frac{3m}{7r}\ge\frac{12}7\). So with conditional probability at least \(c\,c_2^{\log_4(m/r)}\) the petal \(P_i^{\mathrm{out}}\) is joined to \(\Pb{}_i^{\mathrm{in}}\) in \(\omega\) for \(1\le i\le4\), with the right colours. Finally reveal the bonds of \(\Rs=|\mathsf F|\cap|\Fb{}^{\mathrm{out}}|\) as in Lemma~\ref{lem:a-boost}, with \(\Fb=\Fb{}^{\mathrm{out}}\) and \(M=\frac23m\). \(\Fb{}^{\mathrm{out}}\) contains no bond of \(\Lambda_{4m/7}\), so this is again the inward case of Section~\ref{ssec:a-annulus}. Let \(\sigma\) be the end if all these events occur, and \(\sigma=\infty\) otherwise. The conclusion is as before, where \(\Pb{}_i^{\mathrm{out}}\) is joined to \(P_i^{\mathrm{in}}\) through \(\Pb{}_i^{\mathrm{in}}\) and \(P_i^{\mathrm{out}}\).
\end{proof}

\paragraph{Tests.} A \emph{test} at \(\Lambda_r\) is an event \(\mathcal T\) that is a nondecreasing function of the present bonds of \(\Lambda_r\), of the partition of \(\partial\Lambda_r\) that is induced by the bonds outside \(\Lambda_r\), and of the fixed condition, such that \(\phi_{\mathsf F}^{\xi^+}[\mathcal T]-\phi_{\mathsf F}^\xi[\mathcal T]\ge c_t\) for every standard inner four-petal domain \(\mathsf F\) on \(\Lambda_r\).

\begin{lemma}\label{lem:a-testsin}
Let \(r\ge r_*\). The following events are tests at \(\Lambda_r\), with \(c_t=c(q)\).
\begin{enumerate}
\item[\textup{(i)}] Without a hole, the event \(\mathcal C(\Lambda_{\lfloor r/2\rfloor})\) that an open path in \(\Lambda_{\lfloor r/2\rfloor}\) joins its left side to its right side.
\item[\textup{(ii)}] With a hole \(\mathsf H\) on \(\Lambda_\varrho\), \(r=K_1\varrho\), whose primal petals are \(P_1^{\mathsf H}\) and \(P_3^{\mathsf H}\), the event \(\mathcal Q_{\mathsf H}\) that \(P_1^{\mathsf H}\) and \(P_3^{\mathsf H}\) are joined by open bonds and wirings.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\mathsf F\) have the petals \(P_1,\dots,P_4\), the first and the third primal.

(ii) Take \(\omega\le\omega'\) with the laws \(\phi_{\mathsf F}^\xi\) and \(\phi_{\mathsf F}^{\xi^+}\). By Lemma~\ref{lem:a-corridors}, applied to the outer domain \(\mathsf H\) on \(\Lambda_\varrho\) and the inner domain \(\mathsf F\) on \(\Lambda_{K_1\varrho}\), with probability at least \(c\) the petal \(P_i^{\mathsf H}\) is joined to \(P_i\) in \(\omega\), by open bonds for \(i=1,3\) and by dual bonds for \(i=2,4\). The fixed condition does not wire \(P_1^{\mathsf H}\) to \(P_3^{\mathsf H}\), and \(\xi\) does not wire \(P_1\) to \(P_3\). So \(\mathcal Q_{\mathsf H}\) does not hold for \(\omega\), and it holds for \(\omega'\).

(i) Let \(D=\Lambda_{\lfloor r/2\rfloor}\), and consider the switch between \(\Lambda_{\lfloor r/100\rfloor}\) and \(\Lambda_{2\lfloor r/100\rfloor}\), with the event \(\mathcal J\) of \eqref{eq:p-switch}. As in the proof of Lemma~\ref{lem:a-tests}(i), corridors of rectangles of size at least \(cr\) give an event \(\mathcal S\) with \(\phi_{\mathsf F}^\xi[\mathcal S]\ge c\), which depends on the bonds outside the switch, such that on \(\mathcal S\) the switch exists, its petals \(P_1^{\mathrm{out}},\dots,P_4^{\mathrm{out}}\) are joined in \(D\) to the left, upper, right and lower side of \(D\), and these four paths are continued outside \(D\) to \(P_1\), \(P_2\), \(P_3\) and \(P_4\), all with the right colours. If \(\mathcal S\) and \(\mathcal J\) occur, then \(D\) is crossed from left to right, and \(P_1\) is joined to \(P_3\). If \(\mathcal S\) occurs and \(\mathcal J\) does not, then a dual path crosses \(D\) from the upper to the lower side, and it is continued to \(P_2\) and \(P_4\). So on \(\mathcal S\) the indicators of \(\mathcal C(D)\), of \(\mathcal J\) and of the event \(\mathcal Q\) that \(P_1\) and \(P_3\) are joined in \(\mathsf F\) agree. By \eqref{eq:p-boost} and Lemma~\ref{lem:p-cov}
\begin{equation*}
 \phi_{\mathsf F}^{\xi^+}[\mathcal C(D)]-\phi_{\mathsf F}^\xi[\mathcal C(D)]\ge\Bigl(1-\frac1q\Bigr)\phi_{\mathsf F}^\xi\bigl[\one_{\mathcal S}\,\phi_{\mathsf F}^\xi[\mathcal J\mid\cdot\,]\,\phi_{\mathsf F}^\xi[\mathcal J^c\mid\cdot\,]\bigr]\ge c . \qedhere
\end{equation*}
\end{proof}

\begin{lemma}\label{lem:a-startsin}
Let \(r\ge r_*\), \(R\ge4r\), let the start be \textup{(a)} or \textup{(b)} of this subsection, without a hole or with a hole on \(\Lambda_\varrho\), \(K_1\varrho\le r\), and let \(\mathcal T\) be a test at \(\Lambda_r\) with constant \(c_t\). Then
\begin{equation}\label{eq:a-threein}
 \PP[T=\infty]\asymp\widehat\PP[\tau<\infty]\asymp\phi_{\mathsf G}^{\xi'}[\mathcal T]-\phi_{\mathsf G}^{\xi}[\mathcal T]=:\mathsf d,
\end{equation}
with constants that depend on \(q\) and \(c_t\) only, for a procedure \(\widehat\PP\) and a time \(\tau\) with the following property. If \(\tau<\infty\), then the unrevealed bonds, with the missing ones, form a standard inner four-petal domain on \(\Lambda_r\), \(\omega\) induces its standard condition, and the condition induced by \(\omega'\) is at least the one with the two primal petals wired in addition. If \(R\le C_2r\), all three numbers are at least \(c(q,c_t,C_2)>0\).
\end{lemma}

\begin{proof}
Let \(\epsilon=\frac{c_2}2\), \(\delta=\delta(\epsilon)\) from Lemma~\ref{lem:a-notpromisingin}, and \(r_*\) larger than the constants of Lemmas~\ref{lem:a-boost}, \ref{lem:a-notpromisingin} and~\ref{lem:a-continuein}.

If \(T<\infty\), then by Lemma~\ref{lem:a-Tin}(ii) the partitions of \(\partial\Lambda_r\) agree, and \(\omega\) and \(\omega'\) agree on the present bonds of \(\mathsf F_T\), which include those of \(\Lambda_r\). So \(\mathcal T\) has the same value for both, and \(\mathsf d\le\PP[T=\infty]\). This is \eqref{eq:a-upper}.

For \eqref{eq:a-first} follow the stages up to the time \(h_j\), \(-1\le j<k\), and if it is promising, continue as in Lemma~\ref{lem:a-continuein}. The scale is \(m=R\) for \(j=-1\) and \(m=\frac12n_j=\frac12\,4^{k-j}r\) for \(j\ge0\). So \(m\ge2r\) and \(\frac mr\le4^{k-j}\). By \eqref{eq:a-reachin} and the definition of a test \(\mathsf d\ge c\,c_2^{k-j}\,\PP[h_j\text{ is promising}]\).

The second and the third step in the proof of Lemma~\ref{lem:a-starts} use only these two inequalities, the fact that \(h_{-1}\) is promising, Lemma~\ref{lem:a-notpromising} and Lemma~\ref{lem:a-continue}. In place of the last two we have Lemmas~\ref{lem:a-notpromisingin} and~\ref{lem:a-continuein}, with the same exponents. So these steps apply without change, and so does the argument for \(R\le C_2r\).
\end{proof}

\paragraph{Where the hole could enter.} We list the places. In all cases \(\varrho\le r/K_1\).
\begin{enumerate}
\item[(1)] \emph{Topology.} Strands are followed outside \(\Lambda_m\), \(m\ge2r\), the pockets lie outside \(\Lambda_m\), and \(\Rs\) lies outside \(\Lambda_{4m/7-1}\) or \(\Lambda_{r-1}\). The tiles of the missing bonds are counted in \(|\mathsf F_t|\) and in \(|\mathsf F|\). So the hole is not in \(\Rs\), and Lemmas~\ref{lem:a-pockets} and~\ref{lem:a-geometry} do not see it.
\item[(2)] \emph{Wirings.} No revealed bond has an end on \(\partial\mathsf H\), and the fixed condition is the same for \(\omega\) and \(\omega'\). So Lemma~\ref{lem:a-Tin} compares partitions of \(\partial\mathsf F_t\) only.
\item[(3)] \emph{Estimates.} The crossing estimates \inp{F1} and \inp{S}, Proposition~\ref{prop:a-quad} and Lemmas~\ref{lem:s-double}, \ref{lem:a-petal} and~\ref{lem:a-corridors} bound conditional probabilities of events in sets of bonds outside \(\Lambda_{2r/3}\), uniformly in the configuration and the wirings of all other bonds. The missing bonds and the fixed condition are a special case of this.
\item[(4)] \emph{Separation of petals.} Lemma~\ref{lem:a-separated}(ii) needs the hole to be much smaller than \(m\). This is the reason for the number \(K_1\).
\item[(5)] \emph{The law in the centre.} The law of the bonds in \(\Lambda_r\) enters only through the test, and Lemma~\ref{lem:a-testsin}(ii) contains the test for the graph with a hole.
\end{enumerate}

\subsection{The mixing rate and the starts (a)}\label{ssec:a-rate}

Recall from \eqref{eq:mxdef} that \(\mx(r,R)=\phi^1_{\Lambda_R}[\mathcal C(\Lambda_r)]-\phi^0_{\Lambda_R}[\mathcal C(\Lambda_r)]\), where \(\mathcal C(\Lambda_r)\) is the event that \(\Lambda_r\) is crossed from left to right by an open path. By \inp{F2} \(\mx(r,R)\) does not increase if \(R\) increases. Let \(\pin(r,R)\) be the probability \(\PP[T=\infty]\) for the start (a) of Section~\ref{ssec:a-inner} without a hole, and \(\pout(r,R)\) the one for the start (a) of Section~\ref{ssec:a-stages} in the plane. Let
\begin{equation*}
 \mathsf S(r,R)=\phi^1_{\Lambda_r^c}[X_R]-\phi^0_{\Lambda_r^c}[X_R],
\end{equation*}
with the event \(X_R\) of Lemma~\ref{lem:a-tests}(i).

\paragraph{Two tools.} Let \(\phi\) be a law, \(B\) an event, and let \(A^\circ\) and \(A^*\) be events with positive probability. As \(\phi[B\mid A]=\phi[B]\,\phi[A\mid B]/\phi[A]\),
\begin{equation}\label{eq:a-bayes}
 \phi[B\mid A^\circ]-\phi[B\mid A^*]=\phi[B]\biggl(\frac{\phi[A^\circ\mid B]-\phi[A^\circ]}{\phi[A^\circ]}+\frac{\phi[A^*]-\phi[A^*\mid B]}{\phi[A^*]}\biggr).
\end{equation}
For \(n\ge r_*\) let \(A_n^\circ\) be the event that there is an open circuit around \(\Lambda_n\) with vertices in \(\Lambda_{2n}\setminus\Lambda_n\), and \(A_n^*\) the event that there is a dual circuit around \(\Lambda_n\) that consists of dual bonds of bonds of \(\Lambda_{2n}\) outside \(\Lambda_n\). By \inp{F1} and \inp{F2} both have probability at least \(c\), whatever the bonds outside \(\Lambda_{2n}\) and the bonds of \(\Lambda_n\) are. Both events depend only on the bonds of \(\Lambda_{2n}\) outside \(\Lambda_n\). The event \(A_n^\circ\) is increasing and \(A_n^*\) is decreasing.

\begin{lemma}[Circuits]\label{lem:a-circuits}
Let \(n\ge r_*\).
\begin{enumerate}
\item[\textup{(i)}] Let \(\phi\) be the critical law in the plane, or \(\phi=\phi_{\mathsf G}^\xi\) for a standard outer four-petal domain \(\mathsf G\) on \(\Lambda_\varrho\), \(\varrho\le n\). Let \(B\) be an increasing event that depends on the bonds outside \(\Lambda_{2n}\). Then
\begin{equation*}
 \phi[B\mid A_n^\circ]\ge\phi^1_{\Lambda_n^c}[B],\qquad\phi[B\mid A_n^*]\le\phi^0_{\Lambda_n^c}[B].
\end{equation*}
\item[\textup{(ii)}] Let \(\phi\) be the critical law in the plane, or \(\phi=\phi_{\mathsf G}^\xi\) for a standard inner four-petal domain \(\mathsf G\) on \(\Lambda_N\), \(N\ge2n\). Let \(B\) be an increasing event that depends on the bonds of \(\Lambda_n\). Then
\begin{equation*}
 \phi[B\mid A_n^\circ]\ge\phi^1_{\Lambda_{2n}}[B],\qquad\phi[B\mid A_n^*]\le\phi^0_{\Lambda_{2n}}[B].
\end{equation*}
\item[\textup{(iii)}] Let \(\mathsf G\) be a standard outer four-petal domain on \(\Lambda_\varrho\), \(\varrho\le n\), with the primal petals \(P_1,P_3\), and \(\mathcal Q\) the event that \(P_1\) and \(P_3\) are joined by open bonds and wirings. Let \(\phi^{\xi,1}\) and \(\phi^{\xi,0}\) be the laws on the bonds of \(\mathsf G\cap\Lambda_{2n}\) with the condition \(\xi\) on \(\partial\mathsf G\) and the wired, respectively the free condition on \(\partial\Lambda_{2n}\). Then
\begin{equation*}
 \phi_{\mathsf G}^\xi[\mathcal Q\mid A_n^\circ]\ge\phi^{\xi,1}[\mathcal Q],\qquad\phi_{\mathsf G}^\xi[\mathcal Q\mid A_n^*]\le\phi^{\xi,0}[\mathcal Q].
\end{equation*}
\item[\textup{(iv)}] The same holds for a standard inner four-petal domain \(\mathsf G\) on \(\Lambda_N\), \(N\ge2n\), with the laws \(\phi^{\xi,1}\) and \(\phi^{\xi,0}\) on the bonds of \(\mathsf G\) outside \(\Lambda_n\) with the condition \(\xi\) on \(\partial\mathsf G\) and the wired, respectively the free condition on \(\partial\Lambda_n\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) On \(A_n^\circ\) let \(\mathsf c\) be the innermost open circuit. It is found by revealing the bonds on it and inside of it. Given these bonds, the law of the bonds outside \(\mathsf c\) is the one with the vertices of \(\mathsf c\) wired. The missing bonds and the fixed condition of \(\mathsf G\) are inside \(\mathsf c\), and they do not enter. The same law arises from \(\phi^1_{\Lambda_n^c}\) under the condition that all bonds outside \(\Lambda_n\) that lie on \(\mathsf c\) or inside of it are open. This is an increasing event. So by \inp{F2} the conditional probability of \(B\) given \(\mathsf c\) is at least \(\phi^1_{\Lambda_n^c}[B]\). On \(A_n^*\) let \(\mathsf c\) be the innermost dual circuit. The law of the bonds outside of it is the one with the free condition, and it arises from \(\phi^0_{\Lambda_n^c}\) under the condition that all bonds outside \(\Lambda_n\) that are crossed by \(\mathsf c\) or lie inside of it are closed. This gives the second inequality.

(ii) The proof is the same with the outermost circuits, which are found from outside, and with \(\Lambda_{2n}\) in place of \(\Lambda_n^c\).

(iii) On \(A_n^\circ\) let \(\mathsf c\) be the outermost open circuit. Given the bonds on it and outside of it, the law inside is the one with \(\mathsf c\) wired and with \(\xi\) on \(\partial\mathsf G\). A path that leaves the inside of \(\mathsf c\) meets \(\mathsf c\) when it leaves and when it returns. So \(\mathcal Q\) holds if and only if \(P_1\) and \(P_3\) are joined by open bonds inside \(\mathsf c\), by \(\mathsf c\) as one class, and by \(\xi\). The same law and the same event arise from \(\phi^{\xi,1}\) under the condition that all bonds of \(\Lambda_{2n}\) that lie on \(\mathsf c\) or outside of it are open. This is an increasing event, and \(\mathcal Q\) is increasing. So \inp{F2} gives the first inequality. On \(A_n^*\) let \(\mathsf c\) be the outermost dual circuit. No open path crosses it. So \(\mathcal Q\) holds if and only if \(P_1\) and \(P_3\) are joined by open bonds inside \(\mathsf c\) and by \(\xi\). The same law and the same event arise from \(\phi^{\xi,0}\) under the condition that all bonds of \(\Lambda_{2n}\) that are crossed by \(\mathsf c\) or lie outside of it are closed. This gives the second inequality.

(iv) The proof is the same with the innermost circuits.
\end{proof}

\begin{lemma}\label{lem:a-rate}
For \(r\ge r_*\) and \(R\ge4r\)
\begin{equation}\label{eq:a-rate}
 \pin(r,R)\asymp\mx(r,R),\qquad\pout(r,R)\asymp\mathsf S(r,R)\asymp\mx(r,R),
\end{equation}
\begin{equation}\label{eq:a-change}
 \mx\bigl(\lfloor\tfrac r2\rfloor,R\bigr)\asymp\mx(r,R)\asymp\mx(r,2R).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Inward direction.} If \(\omega\) and \(\omega'\) induce the same partition of \(\partial\Lambda_r\), they agree in \(\Lambda_r\) by Lemma~\ref{lem:a-Tin}. So for every increasing event \(B\) that depends on the bonds of \(\Lambda_r\)
\begin{equation}\label{eq:a-pin}
 0\le\phi^1_{\Lambda_R}[B]-\phi^0_{\Lambda_R}[B]\le\pin(r,R).
\end{equation}
In particular \(\mx(r',R)\le\pin(r,R)\) for \(r'\le r\). By Lemma~\ref{lem:a-startsin} with the test of Lemma~\ref{lem:a-testsin}(i), \(\pin(r,R)\le C\,\mx(\lfloor\frac r2\rfloor,R)\). If \(R\ge8r\), we use this also for \(2r\) in place of \(r\), and get
\begin{equation*}
 \pin(r,R)\le C\,\mx\bigl(\lfloor\tfrac r2\rfloor,R\bigr)\le C\,\pin(2r,R)\le C^2\,\mx(r,R).
\end{equation*}
If \(4r\le R<8r\), then \(\mx(r,R)\ge\mx(r,8r)\ge C^{-2}\pin(r,8r)\ge c\) by the case \(R=8r\) and the last claim of Lemma~\ref{lem:a-startsin}. So in all cases \(\pin(r,R)\asymp\mx(r,R)\asymp\mx(\lfloor\frac r2\rfloor,R)\).

\emph{Upper bound for \(\pout\).} By Lemmas~\ref{lem:a-starts} and~\ref{lem:a-tests}(i), \(\pout(r,R)\asymp\mathsf S(r,R)\). If \(R<8r\), then \(\mx(r,R)\ge c\), and there is nothing to show. Let \(R\ge8r\), and let \(\phi\) be the critical law in the plane. By Lemma~\ref{lem:a-circuits}(i) with \(n=r\) and by \eqref{eq:a-bayes}
\begin{equation*}
 \mathsf S(r,R)\le\phi[X_R\mid A_r^\circ]-\phi[X_R\mid A_r^*]\le C\bigl(\phi[A_r^\circ\mid X_R]-\phi[A_r^\circ]+\phi[A_r^*]-\phi[A_r^*\mid X_R]\bigr).
\end{equation*}
\(X_R\) depends on bonds outside \(\Lambda_R\). So the laws of the bonds of \(\Lambda_R\) under \(\phi\) and under \(\phi[\,\cdot\mid X_R]\) lie between \(\phi^0_{\Lambda_R}\) and \(\phi^1_{\Lambda_R}\). The event \(A_r^\circ\) and the complement of \(A_r^*\) are increasing and depend on the bonds of \(\Lambda_{2r}\). By \eqref{eq:a-pin} for \(2r\) in place of \(r\) the right side is at most \(2C\,\pin(2r,R)\), and this is at most \(C'\mx(r,R)\), as we saw.

\emph{Lower bound for \(\pout\), first part.} Let \(B=\mathcal C(\Lambda_r)\). By Lemma~\ref{lem:a-circuits}(ii) with \(n=R\) and by \eqref{eq:a-bayes}
\begin{equation*}
 \mx(r,2R)\le\phi[B\mid A_R^\circ]-\phi[B\mid A_R^*]\le C\bigl(\phi[A_R^\circ\mid B]-\phi[A_R^\circ]+\phi[A_R^*]-\phi[A_R^*\mid B]\bigr).
\end{equation*}
\(B\) depends on the bonds of \(\Lambda_r\). So the laws of the bonds outside \(\Lambda_r\) under \(\phi\) and under \(\phi[\,\cdot\mid B]\) lie between those with the free and with the wired condition on \(\partial\Lambda_r\). The circuit events depend on bonds outside \(\Lambda_R\), and if the partitions of \(\partial\Lambda_R\) agree, the configurations agree outside \(\Lambda_R\). So
\begin{equation}\label{eq:a-lower}
 \mx(r,2R)\le C\,\pout(r,R).
\end{equation}

\emph{A change of \(R\).} Follow the procedure \(\widehat\PP\) of Lemma~\ref{lem:a-starts} for the start (a) up to \(\Lambda_R\). If \(\tau<\infty\), the unrevealed bonds form a standard outer four-petal domain \(\mathsf F\) on \(\Lambda_R\), \(\omega\) induces its condition \(\xi\), and \(\omega'\) a condition that is at least \(\xi^+\). By the last claim of Lemma~\ref{lem:a-starts}, for the start (b) on \(\mathsf F\), the box \(\Lambda_{4R}\) and the test \(X_{4R}\), \(\phi_{\mathsf F}^{\xi^+}[X_{4R}]-\phi_{\mathsf F}^\xi[X_{4R}]\ge c\). In the other case the conditional probability of \(X_{4R}\) for \(\omega'\) is not smaller than that for \(\omega\). So \(\mathsf S(r,4R)\ge c\,\widehat\PP[\tau<\infty]\ge c'\pout(r,R)\). With \eqref{eq:a-lower} and the upper bound for \(\mathsf S(r,4R)\)
\begin{equation*}
 \mx(r,2R)\le C\,\pout(r,R)\le C'\,\mathsf S(r,4R)\le C''\mx(r,4R)\qquad(R\ge4r).
\end{equation*}
So \(\mx(r,R_1)\le C\,\mx(r,2R_1)\) for even \(R_1\ge8r\). For odd \(R_1>8r\) we use that \(\mx(r,\cdot)\) is nonincreasing, and we use the bound for the even numbers \(R_1-1\) and \(2(R_1-1)\). As \(4(R_1-1)\ge2R_1\),
\begin{equation*}
 \mx(r,R_1)\le\mx(r,R_1-1)\le C^2\,\mx(r,4(R_1-1))\le C^2\,\mx(r,2R_1).
\end{equation*}
For \(4r\le R_1<8r\) we have \(\mx(r,2R_1)\ge\mx(r,16r)\ge c\,\pin(r,16r)\ge c'\). This proves \eqref{eq:a-change}, and \eqref{eq:a-lower} gives \(\pout(r,R)\ge c\,\mx(r,2R)\ge c'\mx(r,R)\).
\end{proof}

By \eqref{eq:a-change}, applied several times, a change of \(r\ge r_*\) or of \(R\) by a bounded factor changes \(\mx(r,R)\) by a bounded factor, as long as \(R\ge4r\) before and after the change. For the first argument one also uses \(\mx(r',R)\le\pin(r,R)\le C\,\mx(r,R)\) for \(r'\le r\).

\subsection{The starts (b)}\label{ssec:a-startb}

\begin{lemma}\label{lem:a-startb}
Let \(r\ge r_*\), \(R\ge4r\), and let \(\mathsf G,\xi,\xi'\) be a start \textup{(b)} of Section~\ref{ssec:a-stages} in the plane. Then \(\PP[T=\infty]\asymp\widehat\PP[\tau<\infty]\asymp\mx(r,R)\).
\end{lemma}

\begin{proof}
The first relation is in Lemma~\ref{lem:a-starts}. Let \(p=\PP[T=\infty]\).

\emph{Upper bound.} Given the bonds of \(\mathsf G\cap\Lambda_r\), the laws of the bonds outside \(\Lambda_r\) under \(\phi_{\mathsf G}^\xi\) and \(\phi_{\mathsf G}^{\xi'}\) lie between those with the free and with the wired condition on \(\partial\Lambda_r\). So \(p\le C(\phi_{\mathsf G}^{\xi'}[X_R]-\phi_{\mathsf G}^\xi[X_R])\le C\,\mathsf S(r,R)\le C'\mx(r,R)\) by Lemmas~\ref{lem:a-starts}, \ref{lem:a-tests}(i) and~\ref{lem:a-rate}.

\emph{Lower bound.} If \(R<2K_1r\), then \(p\ge c\) by Lemma~\ref{lem:a-starts}. Let \(R\ge2K_1r\). Let \(\mathcal Q\) be the event that \(P_1\) and \(P_3\) are joined by open bonds of \(\mathsf G\) and the wirings of \(\xi\).

\emph{Step 1: from the last box to \(\mathcal Q\).} The events \(A_R^\circ\) and \(A_R^*\) depend on bonds outside \(\Lambda_R\). So \(p\ge\phi_{\mathsf G}^{\xi'}[A_R^\circ]-\phi_{\mathsf G}^\xi[A_R^\circ]\) and \(p\ge\phi_{\mathsf G}^\xi[A_R^*]-\phi_{\mathsf G}^{\xi'}[A_R^*]\). By \eqref{eq:p-boost} these differences are at least \((1-\frac1q)\Cov_\xi(\one_{A_R^\circ},\one_{\mathcal Q})\) and \(-(1-\frac1q)\Cov_\xi(\one_{A_R^*},\one_{\mathcal Q})\). We have \(\Cov_\xi(\one_A,\one_{\mathcal Q})=\phi_{\mathsf G}^\xi[A]\,(\phi_{\mathsf G}^\xi[\mathcal Q\mid A]-\phi_{\mathsf G}^\xi[\mathcal Q])\), and the two circuit events have probability at least \(c\). So with Lemma~\ref{lem:a-circuits}(iii) for \(n=R\)
\begin{equation*}
 Cp\ge\phi_{\mathsf G}^\xi[\mathcal Q\mid A_R^\circ]-\phi_{\mathsf G}^\xi[\mathcal Q\mid A_R^*]\ge\phi^{\xi,1}[\mathcal Q]-\phi^{\xi,0}[\mathcal Q]=:\mathsf d_1,
\end{equation*}
where \(\phi^{\xi,1}\) and \(\phi^{\xi,0}\) are the laws on \(\mathsf G\cap\Lambda_{2R}\) with \(\xi\) on \(\partial\mathsf G\) and the wired, respectively the free condition on \(\partial\Lambda_{2R}\).

\emph{Step 2: the inner coupling with a hole.} We use Lemma~\ref{lem:a-startsin} with the hole \(\mathsf H=\mathsf G\) on \(\Lambda_\varrho\), \(\varrho=r\), with the start (a) on \(\Lambda_{2R}\), and with the box \(\Lambda_{K_1r}\) in place of \(\Lambda_r\). This is allowed, because \(\mathsf G\) is a standard outer four-petal domain with its standard condition \(\xi\), and \(2R\ge4K_1r\). By Lemma~\ref{lem:a-testsin}(ii) \(\mathcal Q=\mathcal Q_{\mathsf H}\) is a test at \(\Lambda_{K_1r}\). The number \(\mathsf d\) in \eqref{eq:a-threein} is \(\mathsf d_1\). So \(\mathsf d_1\ge c\,p_{\mathsf H}\), where \(p_{\mathsf H}\) is the probability that the configurations for the free and for the wired condition on \(\partial\Lambda_{2R}\) induce different partitions of \(\partial\Lambda_{K_1r}\).

\emph{Step 3: from \(p_{\mathsf H}\) to the mixing rate.} If the partitions of \(\partial\Lambda_{K_1r}\) agree, the two configurations agree in \(\mathsf G\cap\Lambda_{K_1r}\). The events \(A_{4r}^\circ\) and \(A_{4r}^*\) depend on bonds of \(\Lambda_{8r}\subset\Lambda_{K_1r}\). So \(p_{\mathsf H}\) is at least the difference of the probabilities of \(A_{4r}^\circ\) under \(\phi^{\xi,1}\) and \(\phi^{\xi,0}\), and at least that of \(A_{4r}^*\) under \(\phi^{\xi,0}\) and \(\phi^{\xi,1}\). The event \(B=X_{2R}\) depends on bonds outside \(\Lambda_{2R}\). So the laws of the bonds of \(\mathsf G\cap\Lambda_{2R}\) under \(\phi_{\mathsf G}^\xi\) and under \(\phi_{\mathsf G}^\xi[\,\cdot\mid B]\) lie between \(\phi^{\xi,0}\) and \(\phi^{\xi,1}\). By \eqref{eq:a-bayes} and Lemma~\ref{lem:a-circuits}(i) with \(n=4r\)
\begin{equation*}
 C\,p_{\mathsf H}\ge\phi_{\mathsf G}^\xi[B\mid A_{4r}^\circ]-\phi_{\mathsf G}^\xi[B\mid A_{4r}^*]\ge\phi^1_{\Lambda_{4r}^c}[X_{2R}]-\phi^0_{\Lambda_{4r}^c}[X_{2R}]=\mathsf S(4r,2R).
\end{equation*}
By Lemma~\ref{lem:a-rate} and the remark after it \(\mathsf S(4r,2R)\ge c\,\mx(4r,2R)\ge c'\mx(r,R)\). Together \(p\ge c\,\mathsf d_1\ge c'p_{\mathsf H}\ge c''\mx(r,R)\).
\end{proof}

\begin{lemma}\label{lem:a-startbin}
Let \(r\ge3r_*\), \(R\ge4r\), and let \(\mathsf G,\xi,\xi'\) be a start \textup{(b)} of Section~\ref{ssec:a-inner} without a hole. Then \(\PP[T=\infty]\asymp\widehat\PP[\tau<\infty]\ge c\,\mx(r,R)\).
\end{lemma}

\begin{proof}
The first relation is in Lemma~\ref{lem:a-startsin}, with the test of Lemma~\ref{lem:a-testsin}(i). Let \(p=\PP[T=\infty]\). If \(R<4K_1r\), then \(p\ge c\) by the same lemma. Let \(R\ge4K_1r\), \(n=\lfloor\frac r2\rfloor\ge r_*\) and \(R'=\lfloor R/K_1\rfloor\). So \(R'\ge4r-1\ge4n\) and \(K_1R'\le R\le2K_1R'\). Let \(\mathcal Q\) be the event that \(P_1\) and \(P_3\) are joined by open bonds of \(\mathsf G\) and the wirings of \(\xi\).

\emph{Step 1.} The events \(A_n^\circ\) and \(A_n^*\) depend on bonds of \(\Lambda_{2n}\subset\Lambda_r\). If the partitions of \(\partial\Lambda_r\) agree, \(\omega\) and \(\omega'\) agree in \(\Lambda_r\). So, as in Step 1 of the last proof, with Lemma~\ref{lem:a-circuits}(iv)
\begin{equation*}
 Cp\ge\phi_{\mathsf G}^\xi[\mathcal Q\mid A_n^\circ]-\phi_{\mathsf G}^\xi[\mathcal Q\mid A_n^*]\ge\phi^{\xi,1}[\mathcal Q]-\phi^{\xi,0}[\mathcal Q]=:\mathsf d_2,
\end{equation*}
where \(\phi^{\xi,1}\) and \(\phi^{\xi,0}\) are the laws on the bonds of \(\mathsf G\) outside \(\Lambda_n\) with \(\xi\) on \(\partial\mathsf G\) and the wired, respectively the free condition on \(\partial\Lambda_n\).

\emph{Step 2.} We use Lemma~\ref{lem:a-starts} for the start (a) on \(\Lambda_n^c\) with the far boundary \(\mathsf D=\mathsf G\) on \(\Lambda_N\), \(N=R\), and with the box \(\Lambda_{R'}\). By Lemma~\ref{lem:a-tests}(ii) \(\mathcal Q=\mathcal Q_{\mathsf D}\) is a test at \(\Lambda_{R'}\). So \(\mathsf d_2\ge c\,p'\), where \(p'\) is the probability that the configurations for the free and for the wired condition on \(\partial\Lambda_n\) induce different partitions of \(\partial\Lambda_{R'}\).

\emph{Step 3.} Let \(B=\mathcal C(\Lambda_n)\). The laws of the bonds of \(\mathsf G\) outside \(\Lambda_n\) under \(\phi_{\mathsf G}^\xi\) and under \(\phi_{\mathsf G}^\xi[\,\cdot\mid B]\) lie between \(\phi^{\xi,0}\) and \(\phi^{\xi,1}\). The events \(A_{R'}^\circ\) and \(A_{R'}^*\) depend on bonds of \(\Lambda_{2R'}\) outside \(\Lambda_{R'}\), and \(2R'\le R\). If the partitions of \(\partial\Lambda_{R'}\) agree, the two configurations agree outside \(\Lambda_{R'}\). So by \eqref{eq:a-bayes} and Lemma~\ref{lem:a-circuits}(ii), with \(R'\) in place of \(n\),
\begin{equation*}
 C\,p'\ge\phi_{\mathsf G}^\xi[B\mid A_{R'}^\circ]-\phi_{\mathsf G}^\xi[B\mid A_{R'}^*]\ge\phi^1_{\Lambda_{2R'}}[B]-\phi^0_{\Lambda_{2R'}}[B]=\mx(n,2R')\ge\mx(n,R)\ge c\,\mx(r,R).
\end{equation*}
The last inequality is \eqref{eq:a-change}. Together \(p\ge c\,\mathsf d_2\ge c'p'\ge c''\mx(r,R)\).
\end{proof}

\subsection{Proof of Theorem \texorpdfstring{\ref{thm:coupling}}{on the couplings}}\label{ssec:a-proof}

(i) The procedure of Section~\ref{ssec:a-stages} for the start (a) in the plane has the property, by Lemma~\ref{lem:a-T}(ii) and \(\pout(r,R)\le C\,\mx(r,R)\) in Lemma~\ref{lem:a-rate}. For a condition \(\zeta\) between the free and the wired one use the same uniform variables. The configuration for \(\zeta\) lies between \(\omega\) and \(\omega'\), and so does its partition of \(\partial\Lambda_R\).

(ii) By the definition of a boosting pair there are coherent conditions \(\xi_1<\xi_2\) on \(\mathsf G\) with \(\zeta\le\xi_1\) and \(\xi_2\le\zeta'\), and two primal petals \(P,P'\) that are wired together in \(\xi_2\) and not in \(\xi_1\). Let \(\xi_1^+\) be the condition \(\xi_1\) with \(P\) and \(P'\) wired in addition. So \(\zeta\le\xi_1\le\xi_1^+\le\zeta'\). Follow the four configurations \(\omega_\zeta\le\omega_1\le\omega_2\le\omega_{\zeta'}\) for these conditions with the same uniform variables. Let \(r_*(\delta)\ge2r_*\) be larger than the constant \(C(\delta)\) in Lemma~\ref{lem:a-continue}. The case (P1) in the proof of this lemma uses only that the flower domain is \(\delta\)-well-separated and that two of its primal petals are wired in the larger condition and not in the smaller one, which is coherent. So it applies to \(\mathsf G\), \(\xi_1\), \(\xi_1^+\), with \(m=r\).

\emph{If \(R<8r\)}, apply it with the box \(\Lambda_R\). With probability at least \(c(\delta)\ge c(\delta)\,\mx(r,R)\) the unrevealed bonds form a standard outer four-petal domain on \(\Lambda_R\), \(\omega_1\) induces its condition \(\xi\), and \(\omega_2\) a condition that is at least \(\xi^+\).

\emph{If \(R\ge8r\)}, apply it with the box \(\Lambda_{2r}\). With probability at least \(c(\delta)\) the same holds with \(\Lambda_{2r}\). Now follow the procedure \(\widehat\PP\) of Lemma~\ref{lem:a-starts} for the start (b) that consists of this domain, \(\xi\) and \(\xi^+\), from \(\Lambda_{2r}\) to \(\Lambda_R\). The other configurations are carried along with the same uniform variables. The configuration for \(\xi^+\) lies between \(\omega_1\) and \(\omega_2\). By Lemma~\ref{lem:a-startb} and the remark after Lemma~\ref{lem:a-rate} the procedure ends with \(\tau<\infty\) with conditional probability at least \(c\,\mx(2r,R)\ge c'\mx(r,R)\). Then the unrevealed bonds form a standard outer four-petal domain on \(\Lambda_R\), \(\omega_1\) induces its condition \(\xi\), and \(\omega_2\) a condition that is at least \(\xi^+\).

In both cases the condition induced by \(\omega_\zeta\) is at most \(\xi\), and the one induced by \(\omega_{\zeta'}\) is at least \(\xi^+\). The conditions \(\xi<\xi^+\) are coherent, and the two primal petals are wired in \(\xi^+\) and not in \(\xi\). So the two induced conditions are a boosting pair, and the domain is \(\frac12\)-well-separated with four petals.

(iii) The proof is the same with the inward statements. Let \(r_*(\delta)\ge3r_*\) be larger than the constant in Lemma~\ref{lem:a-continuein}. If \(R<8r\), apply the case (P1) in the proof of this lemma with \(m=R\) and the box \(\Lambda_r\). If \(R\ge8r\), apply it with \(m=R\) and the box \(\Lambda_{\lfloor R/2\rfloor}\), and then the procedure \(\widehat\PP\) of Lemma~\ref{lem:a-startsin} for the start (b) without a hole, from \(\Lambda_{\lfloor R/2\rfloor}\) to \(\Lambda_r\). We have \(\lfloor R/2\rfloor\ge4r\). By Lemma~\ref{lem:a-startbin} the second part succeeds with conditional probability at least \(c\,\mx(r,\lfloor R/2\rfloor)\ge c\,\mx(r,R)\). \qed

\paragraph{Remark.} The proof uses neither \eqref{eq:s-relmix} nor \inp{F5} nor \inp{F6}. We quote these facts from \cite{DM}, where they are deduced from the couplings. So the argument is not circular.

\section{What is quoted from our earlier papers}\label{app:trace}

The papers \cite{PeiE,PeiEl} contain theorems that rest on the convergence of interfaces or loops \cite{OAI223a,OAI223b} or on the mixing exponent \cite{PeiMix}, which uses \cite{OAI223f}. This appendix lists every statement that we quote from our own papers, with the place where we use it and with the inputs of its proof. The numbers are those of the released versions. None of the proofs listed for \(c<2\) uses \cite{OAI223a,OAI223b,OAI223f,PeiMix}, and none of them uses a bound of the form \(\mx(r,R)\le C(r/R)^{\epsilon}\pi_2(r,R)\) for \(q>1\). In this paper that bound is Lemma~\ref{lem:pl-gain}.

\subsection{Sections \ref{sec:setup}, \ref{sec:pair}, \ref{sec:compare} and \ref{sec:plane}}\label{ssec:trace-plane}

Table~\ref{tab:trace-plane} contains the statements that we use without proof. Table~\ref{tab:trace-proved} contains the statements whose proof is repeated here. For these the last column refers to the proof in this paper.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Statement & Used in & Inputs of its proof\\
\midrule
\cite[Lemma~A.2]{PeiE}, paths to petals & Lemma~\ref{lem:s-petal}; Sections~\ref{ssec:p-tools}, \ref{ssec:p-lower} & \inp{F1}, \inp{F2}, attachment (Lemma~\ref{lem:s-attach})\\
\addlinespace
\cite[Lemma~5.1]{PeiEl}, size of the pair for \(q=1\); only the lower bound is quoted & Proposition~\ref{prop:p-order} for \(q=1\); proof of Theorem~\ref{thm:arms} for \(q=1\) & The loop representation and the formula for \(k_w\) (here Proposition~\ref{prop:s-identity} and Lemma~\ref{lem:s-kappabar}); box crossings, independence, and separation and localization of two and four arms \cite[Propositions~6.2, 6.3, 6.5]{DMT}\\
\addlinespace
\cite[Lemmas~2.2 and~A.1]{PeiN}, tail of the number of strands & Lemma~\ref{lem:s-strands}; Section~\ref{ssec:c-law} & Crossings with the wired boundary condition and comparison of boundary conditions, \inp{F1}, \inp{F2}; a deterministic subdivision\\
\addlinespace
\cite[Theorem~1.1]{PeiN}, nesting & Theorem~\ref{thm:s-nest}, only in the proof of Lemma~\ref{lem:s-MM} & \cite{DST}, \cite[Theorem~2.1, Proposition~2.9]{DM}, \cite{BKW,Lis}, \cite[Theorem~1.1(1)]{OAI225} with \cite{DKLM}, \cite[Theorem~1.2]{PeiU}. In \cite{PeiN} the manuscripts \cite{OAI223a,OAI223b} are named for comparison only, outside the proofs\\
\addlinespace
\cite[Theorem~1.4]{PeiN}, one arm & Corollary~\ref{cor:thermal}, only for \(\beta\) & \cite[Theorem~1.1]{PeiN} with its inputs, and \cite[Theorem~1, Corollary~2]{PeiFew}, a comparison at finite scales whose proof uses crossing estimates only\\
\addlinespace
\cite[Corollary~4]{PeiT}, value of the variance & Theorem~\ref{thm:s-gff} & \cite[Propositions~7.3, 7.5]{OAI225} with an unknown constant, \cite{DKLM,ADHLM,DKMO}, \cite{PeiU}, transfer matrices\\
\addlinespace
\cite[Theorem~1.2]{PeiU}, uniqueness for slope zero & Section~\ref{ssec:s-identity}, where the Gaussian limit is used & \cite{DKLM}, published results on gradient Gibbs measures and cluster swapping\\
\bottomrule
\end{tabular}
\caption{Statements quoted without proof in the plane half.}
\label{tab:trace-plane}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Statement & Here & Inputs of the proof given here\\
\midrule
\cite[Proposition~4.1, (4.2)]{PeiE}, \cite[Proposition~4.1]{PeiEl} & Proposition~\ref{prop:s-identity} & \cite{BKW}, \cite[Theorem~1.1, Lemma~3.1]{Lis}\\
\addlinespace
\cite[Lemmas~3.3, 3.4]{PeiE} & Lemmas~\ref{lem:s-attach}, \ref{lem:s-colours} & \inp{F2}\\
\addlinespace
\cite[Lemmas~3.6, 3.7]{PeiE}, \cite[Lemmas~3.2, 3.3]{PeiEl} & Lemma~\ref{lem:s-tilt} & Lemma~\ref{lem:s-strands}\\
\addlinespace
\cite[Lemma~7.1, (8.2)]{PeiE} & Lemmas~\ref{lem:s-relevant}, \ref{lem:s-zero} & Lemma~\ref{lem:s-tilt}, \inp{F4}, symmetry of \(\PP\)\\
\addlinespace
\cite[Section~5.2, (5.3), Section~5.3]{PeiE}, \cite[Sections~5.2, 5.3]{PeiEl} & Lemma~\ref{lem:s-kappabar} & \eqref{eq:s-looplaw}, planar duality\\
\addlinespace
\cite[Lemma~4.2]{PeiE}, \cite[Lemma~4.2]{PeiEl} & Lemma~\ref{lem:s-tests} & Theorem~\ref{thm:s-gff}, Lemma~\ref{lem:s-strands}\\
\addlinespace
\cite[Lemma~7.2]{PeiE} & Lemma~\ref{lem:s-MM} & Lemmas~\ref{lem:s-tests}, \ref{lem:s-tilt}, Theorem~\ref{thm:s-nest}\\
\addlinespace
\cite[Lemma~12.2]{PeiE} & Lemma~\ref{lem:pl-moments} & Lemma~\ref{lem:pl-E2}, which replaces \cite[Lemma~12.1]{PeiE}\\
\addlinespace
\cite[Lemma~12.3]{PeiE} & Lemma~\ref{lem:pl-L2} & Proposition~\ref{prop:pl-products}, Lemmas~\ref{lem:pl-mixed}, \ref{lem:pl-E2}, \ref{lem:s-tests}. They replace \cite[Proposition~11.1, Corollary~11.2]{PeiE}\\
\addlinespace
\cite[Section~12.3, Lemma~12.4]{PeiE} & Sections~\ref{ssec:pl-fields}, \ref{ssec:pl-joint}, Lemma~\ref{lem:pl-expmoments} & Lemmas~\ref{lem:s-tests}, \ref{lem:s-strands}\\
\bottomrule
\end{tabular}
\caption{Statements of earlier papers whose proof is given here.}
\label{tab:trace-proved}
\end{table}

The following parts of \cite{PeiE,PeiEl} use one of the excluded inputs, or a bound that rests on them, and we use none of them: in \cite{PeiE} the upper bound in Theorem~A(ii), the two-arm exponent (Theorem~1.2), the mixing exponent (Theorem~1.3), the bound (1.6), the second bound in (3.9), Lemma~8.1, the comparison of letters in Sections~9 and~10, Proposition~11.1, Corollary~11.2, Lemmas~12.1 to~12.3 as printed there, and Theorems~B and~C. In \cite{PeiEl} these are Propositions~1.2 and~6.1 and what follows from them. The lower bound \cite[Proposition~6.1]{PeiE} uses none of the excluded inputs. We mention it in Section~\ref{sec:pair}, but we do not use it.

\subsection{Sections \ref{sec:transfer} to \ref{sec:tori} and Section \ref{sec:rings}}\label{ssec:trace-torus}

Table~\ref{tab:trace-torus} lists the statements of \cite{PeiT,PeiS} that we use without proof in Sections~\ref{sec:transfer} to~\ref{sec:tori}. We followed the references in each proof. For \(\sqrt3\le c<2\) all of them rest on the following external inputs, and on no others: estimates for level lines and the plane law from \cite{DKLM} and \cite{DKMO}; approximate independence and approximate harmonicity of the height from \cite{ADHLM}, with \cite[Appendices~B and~C]{PeiT}; the Gaussian limit in the plane \cite[Propositions~7.3 and~7.5]{OAI225}, with \cite[Appendix~D]{PeiT}; the uniqueness of the plane law \cite{PeiU}; and the coordinate Bethe ansatz. In the table these are called the level lines, \inp Q, \inp H, \inp P, uniqueness and Bethe. The bibliographies of the released versions of \cite{PeiT} and \cite{PeiS} do not contain \cite{OAI223a,OAI223b,OAI223f,PeiMix}. One earlier paper of the author on electric fields, at \(\Delta=-\frac12\), is mentioned in \cite{PeiT}, in a remark on the case \(c=\sqrt3\). No proof there uses it.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Statement & Used as & Inputs of its proof\\
\midrule
\cite[Theorem~1]{PeiT}, \cite[(2.8)]{PeiS}, partition function & \inp{T1}, \eqref{eq:t-trace} & Level lines, \inp Q, \inp H, \inp P, uniqueness, Bethe\\
\addlinespace
\cite[Theorem~2]{PeiT}, the height on the torus & \inp{T5}, \eqref{eq:to-smoothtrace} & As Theorem~1 there\\
\addlinespace
\cite[Theorems~3 and~5]{PeiT}, low spectrum and blocks & \inp{T2}, \inp{T3} & As Theorem~1 there, and test vectors\\
\addlinespace
\cite[Proposition~6.1]{PeiT}, one vacuum & \inp{T4} & Level lines (circuits and positive association), reflections\\
\addlinespace
\cite[Corollary~4.5, Proposition~4.6]{PeiT}, \cite[Lemma~2.2(a)]{PeiS}, moments & \inp{T6} & Level lines, conditional laws in finite sets\\
\addlinespace
\cite[Proposition~4.7]{PeiT}, \cite[Lemma~2.2(b)]{PeiS}, comparison with the plane & \inp{T7} & Level lines, \inp Q; for the law of all configurations also \inp{T2}\\
\addlinespace
\cite[(2.8), Appendix~C]{PeiT}, approximate harmonicity & \inp{T8} & \cite[Theorem~2.5]{ADHLM}, level lines, \inp P\\
\addlinespace
\cite[Lemma~5.3]{PeiS}, the cylinder & \inp{T9} & \inp{T2}, \inp{T5}, \cite[(9.4), Proposition~9.1]{PeiT}\\
\addlinespace
\cite[Sections~9.3, 9.4, Lemma~9.2]{PeiT}, \cite[Lemma~6.2]{PeiS}, test vectors & \inp{T10} & \inp{T2}, \inp{T3}, \inp{T5}, \cite[Proposition~9.1]{PeiT}\\
\bottomrule
\end{tabular}
\caption{Statements quoted without proof in Sections~\ref{sec:transfer} to~\ref{sec:tori}, for \(\sqrt3\le c<2\).}
\label{tab:trace-torus}
\end{table}

Some arguments of \cite{PeiS} for split edges are used here for electric fields, with the proofs written out: Lemma~2.1 there is the model for Lemma~\ref{lem:to-E}, Lemma~5.4 for Lemma~\ref{lem:o-SD}, Proposition~5.5 for Proposition~\ref{prop:o-pole}, Section~6.1 for Lemma~\ref{lem:to-trace}, Section~7.1 for Proposition~\ref{prop:to-const} and Section~7.3 for the last part of the proof of Proposition~\ref{prop:to-products}.

\paragraph{What enters from the plane part.} Proposition~\ref{prop:to-index}, which is part (i) of Theorem~\ref{thm:torus}, uses Propositions~\ref{prop:p-order} and~\ref{prop:c-raw}, Corollaries~\ref{cor:p-ratio} and~\ref{cor:c-torus-lower} and \eqref{eq:s-univ}. It does not use Theorem~\ref{thm:s-nest}. Lemma~\ref{lem:to-mix}, and so Propositions~\ref{prop:to-products} and~\ref{prop:to-mixed}, use in addition \eqref{eq:c-law}, \eqref{eq:c-loop}, Lemmas~\ref{lem:c-words}, \ref{lem:c-boxes}, \ref{lem:c-moments} and~\ref{lem:s-AS}, the pair \eqref{eq:s-gausspair}, and Lemma~\ref{lem:s-MM}. Through Lemma~\ref{lem:s-MM} they use the nesting exponent \cite[Theorem~1.1]{PeiN}. The bound \(\mx(r,R)\le C(r/R)^\epsilon\pi_2(r,R)\) is not used in Sections~\ref{sec:transfer} to~\ref{sec:tori}.

\paragraph{The case \(c=2\).} Table~\ref{tab:trace-rings} lists the statements that we use at \(c=2\). They are used in Section~\ref{sec:rings} only. Here one of the excluded manuscripts does occur, with one statement. The proof of \cite[Lemma~5.2]{PeiH} on the Gaussian limit at \(c=2\) uses \cite[Theorem~16.1]{OAI223f}, the invariance of the correlations of the height under the isometries of the plane in the limit at \(q=4\). In \cite{PeiH} this manuscript has the label OAI223. So Theorem~\ref{thm:rings} and Proposition~\ref{prop:r-arrows} rest on this theorem. It is a statement on the height and not on interfaces, and its proof does not use Section~9.3 of \cite{OAI223f}. It rests on the rotation invariance of critical random-cluster models \cite{DKKMO}. Nothing at \(c=2\) uses \cite{OAI223a,OAI223b,PeiMix}, \cite{PeiE,PeiEl}, the nesting exponent, or Sections~\ref{sec:setup} to~\ref{sec:compare}.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Statement & Used as & Inputs of its proof\\
\midrule
\cite[Propositions~5.3, 5.4 and~5.6]{PeiH}, the height in the plane & \inp{T8} at \(c=2\) & \cite[Theorems~6.1 and~7.1]{DKLM} with the statements in their proofs, \cite[Theorem~16.1]{OAI223f}, \cite{DST}, \cite[Theorem~2.5]{ADHLM}, \cite[Appendix~C]{PeiT}; for the variance also the Bethe eigenvalues \cite[Proposition~3.1]{PeiH} and the parts of \cite{PeiT} named in \cite[Lemma~5.5]{PeiH}\\
\addlinespace
\cite[Theorem~7 and Table~1]{PeiH}, the statements of \cite{PeiT} at \(c=2\) & \inp{T1} to \inp{T7}, \inp{T9}, \inp{T10} at \(c=2\); \inp{H4} & The proofs in \cite{PeiT} with the previous line in place of \inp P; level lines \cite{DKLM,DKMO}; \inp Q; Bethe, proved in \cite[Section~3, Appendix~A]{PeiH}\\
\addlinespace
\cite[Theorem~6(a), (c), (6.1) to~(6.3), Table~2]{PeiH}, split edges & \inp{H1}, \inp{H2}, \inp{H6} & The proofs in \cite{PeiS} with \inp{T1} to \inp{T10} at \(c=2\), reflections, \cite[Lemma~4.1]{PeiH} on loops, and approximate independence \cite[Appendix~B]{PeiT}\\
\addlinespace
\cite[Proposition~5.6, (6.7), Lemma~7.1]{PeiS}, one split edge between low states & \inp{H6} & \inp{T1} to \inp{T10}, \cite[Proposition~4.1]{PeiS}\\
\addlinespace
\cite[Theorem~8(a)]{PeiH} on tori, staggered arrows and split edges & \inp{H3} & Loops at \(c=2\) \cite{BKW}; a finite identity\\
\addlinespace
\cite[Lemma~2.2]{PeiH}, the ground state & \inp{H5} & Commuting transfer matrices; finite\\
\bottomrule
\end{tabular}
\caption{Statements quoted without proof in Section~\ref{sec:rings}, for \(c=2\).}
\label{tab:trace-rings}
\end{table}

\end{document}